\documentclass[11pt,leqno]{amsart}
\PassOptionsToPackage{dvipsnames}{xcolor}
\ifdefined\XeTeXversion\else\ifdefined\pdfoutput\pdfoutput=1\fi\fi
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[letterpaper,textwidth=6.25in,textheight=9in,centering,headheight=14pt,headsep=18pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{microtype}
\usepackage{booktabs,tabularx,array,longtable,multirow}
\usepackage{xcolor,graphicx,tikz}
\usetikzlibrary{arrows.meta,positioning,calc,fit,patterns,decorations.pathreplacing,matrix,backgrounds}
\usepackage{enumitem}
\usepackage{placeins}
\usepackage{caption}
\definecolor{Ink}{HTML}{22364B}
\definecolor{Blue}{HTML}{285D8F}
\definecolor{Teal}{HTML}{007D79}
\definecolor{Rust}{HTML}{A64836}
\definecolor{PaleBlue}{HTML}{EDF3F8}
\definecolor{PaleTeal}{HTML}{EAF5F2}
\definecolor{PaleRust}{HTML}{F9EEE9}
\definecolor{Ochre}{HTML}{A5752E}
\definecolor{PaleOchre}{HTML}{F7F0E4}
\usepackage[colorlinks=true,linkcolor=Blue,citecolor=Blue,urlcolor=Blue,bookmarksnumbered=true]{hyperref}
\hypersetup{pdfauthor={Eren Ercan},pdfsubject={Mathematics; eren321@gmail.com}}
\usepackage{needspace,float,mathrsfs,xurl}
\setlist{itemsep=3pt,topsep=5pt,leftmargin=2.1em}
\renewcommand{\arraystretch}{1.12}
\allowdisplaybreaks[1]

\colorlet{dark}{Ink}\colorlet{teal}{Teal}\colorlet{rust}{Rust}
\colorlet{blue}{Blue}\colorlet{mist}{PaleTeal}\colorlet{muted}{Ink!77}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}
\newtheorem{producttheorem}{Theorem}

\newtheorem{productcorollary}[producttheorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newtheorem{question}[theorem]{Question}
\newcommand{\proofstep}[1]{\par\smallskip\noindent\emph{#1.}\enspace}
\newcommand{\result}[2]{\hyperref[#1]{\ref*{#1}}\enspace\hyperref[#2]{p.~\pageref*{#2}}}
\newcommand{\bref}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\one}{\mathbf1}\newcommand{\R}{\mathbb R}\newcommand{\E}{\mathbb E}
\newcommand{\Tr}{\operatorname{Tr}}\newcommand{\diag}{\operatorname{diag}}

\newcommand{\Var}{\operatorname{Var}}\newcommand{\Cov}{\operatorname{Cov}}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\Law}{\operatorname{Law}}

\newcommand{\dd}{\,\mathrm d}
\newcommand{\id}{\mathrm{id}}

\hypersetup{pdftitle={Critical fluctuations, entropy contraction and Gaussian observations for Ptolemaic and Lorentzian laws},bookmarksdepth=2}
\title[Ptolemy inequalities and entropy contraction]{Critical fluctuations, entropy contraction and Gaussian observations for Ptolemaic and Lorentzian laws}
\author{Eren Ercan}
\email{eren321@gmail.com}
\date{}
\begin{document}
\begin{abstract}
We determine the sharp relative entropy contraction profile for weak triangular matroid laws of rank $r$ throughout the window $rq\log 2/4=1+(b+o(1))/\sqrt r$, $b\in\R$. At $j\sim s\sqrt r$ the worst fraction retained by a uniform $j$-subset tends to the squared maximal correlation of $X$ and $\sqrt s X+G$, where $X$ has density proportional to $e^{bx^2/2-x^4/12}$ and $G$ is an independent standard Gaussian. Conditional refill gives the square of this fraction. For one deletion the sharp loss is asymptotic to $\lambda_b r^{-3/2}$, and refill doubles it, where $\lambda_b$ is the Poincar\'e rate of $X$. The scaled generators converge in each fixed spectral index to a one-dimensional diffusion operator whenever a critical fluctuation survives. For varying long samples the refill operators converge on the sum of their time scales, in any prescribed order. Two Ptolemaic metrics per conditional pair suffice to attain the sharp sampling, refill and modified logarithmic Sobolev limits. A two-point heat equation comparison gives sharp Gaussian entropy contraction and hypercontractivity under a quartic modulus of convexity. For the modified logarithmic Sobolev constant we give a convergent series with error bounds at every $s>0$. As $s\downarrow0$ the sharp constant is $1-Bs^4+o(s^4)$. We determine $B$ and show that a nonzero field improves on every symmetric law for small $s$ at each $b$. In that range a function of one signed count approximates every near extremizer in relative entropy.
\end{abstract}
\maketitle

The scalar experiment in the abstract has squared maximal correlation
\[
 \Phi_b(s)=\sup_{\Var f(X)>0}
         \frac{\Var(\E[f(X)\mid\sqrt{s}X+G])}{\Var f(X)} .
\]
\enlargethispage{18pt}\begingroup\footnotesize\linespread{.795}\selectfont\tableofcontents\par\endgroup
\par\newpage
\phantomsection\pdfbookmark[1]{Table of results}{results}
\begin{center}
\textsc{Table of results}
\end{center}
\begingroup\footnotesize\setlength{\tabcolsep}{4pt}\renewcommand{\arraystretch}{1.06}
\noindent\begin{tabularx}{\linewidth}{@{}>{\raggedright\arraybackslash}p{.31\linewidth}>{\raggedright\arraybackslash}X>{\raggedright\arraybackslash}p{.14\linewidth}@{}}
\toprule
Hypotheses & Conclusion & Result, proof\\
\midrule
Weak triangular weights, $j\sim s\sqrt r$, $s>0$ & The worst relative entropy ratio tends to $\Phi_b(s)$. Keeping the sample and refilling gives $\Phi_b(s)^2$. & \result{allprofile}{stopprofile}, \ref{gapprofile}\\[3pt]
Same laws, every $b\in\R$ and $s>0$ & A series gives the sharp modified logarithmic Sobolev rate, strictly decreasing in $b$. & \result{allrho}{cutden}, \ref{ordering}\\[3pt]
First $r\to\infty$, then $s\downarrow0$ & The first correction has order $s^4$. A nonzero field improves the constant strictly. & \result{weaksharp}{twocost}, \ref{weakrigid}, \ref{strictfield}\\[3pt]
Near equality at $j\sim s\sqrt r$ & The input either approaches a centred eigenfunction after rescaling or is determined in relative entropy by one signed count. & \result{nearbasis}{nearbasissec}, \ref{eigenuniq}\\[3pt]
Same laws, $j\gg\sqrt r$, $\tau=(1-j/r)\sqrt r/j$ & Losses start at $\lambda_b\tau$ and $2\lambda_b\tau$. Refill times add across different sample sizes. & \result{gapprofile}{omit}, \ref{varstep}\\[3pt]
Individual critical sequences & Every fixed spectral index converges. The limiting energy is the integral of the squared derivative. & \result{operatorprofile}{noovershoot}, \ref{rhoprofile}\\[3pt]
Quartic density times a log-concave factor & Gaussian observation contracts by at most $\Phi_b(s)$ in either direction. The bare quartic attains it. & \result{gaussprofile}{twopoint}, \ref{multithm}, \ref{powersharp}\\[3pt]
All weak triangular weights, $b\in\R$ & The sharp one-site constant is $C(b)$, with $C(0)=\sqrt{12}\,\Gamma(3/4)/\Gamma(1/4)$. & \result{anyb}{continuation}, \ref{full}\\[3pt]
Nonconstant critical fluctuations & Bounded-energy limits are functions of one coordinate with quartic curvature. & \result{full}{oplim}, \ref{gaussall}\\[3pt]
Log-concave generating polynomial, field strength $1+b/\sqrt r$ & The sharp one-site ratio is $C(b)/\sqrt r$ to leading order in arbitrary dimension. & \result{allpriors}{priors}\\[3pt]
One-site covariance at most the identity, log-concave field weight & All critical limits lie on a line. Every allowed quartic density with a log-concave factor occurs in two variables. & \result{fluct}{proof:fluct}\\[3pt]
Nonvanishing scaled variance, $j\asymp\sqrt r$ & One Gaussian observation is asymptotically equivalent to the whole sample on each bounded relative entropy ball. & \result{gaussall}{weakexperiment}, \ref{decision}\\[3pt]
Weak triangular weights, $rq\log 2/4\to c<1$ & At fraction $a>0$ the sharp ratio tends to $a/(1-c+ca)$. & \result{phase}{propagate}\\[3pt]
Same scaling, $c\ge1$ & The ratio can approach one. For $c>1$ local mixing can take exponential time. & \result{phase}{split}\\[3pt]
Weak triangular weights in the critical window, $\sqrt r\,\eta_1\ge c>0$ & A last link contains an approximate split of size $\Omega(\sqrt r)$ at fixed accuracy. & \result{necessary}{splitstability}\\[3pt]
Bounded entries, varying type space, $\sqrt r(\gamma_r-1)\to b$ & The worst one-site ratio is asymptotic to $C(b)/\sqrt r$. Deletion and refill lose order $r^{-3/2}$ in entropy. & \result{windowth}{window}\\[3pt]
Ptolemaic kernel with bounded logarithm & A pair ratio detects attainment of the sharp critical constant. & \result{equivsplit}{proof:equivsplit}\\[3pt]
Fixed symmetric interaction on repeatable types & The maximum quadratic form on the zero-sum $\ell_1$ ball gives the transition. & \result{meanfield}{individual}\\[3pt]
Averages of at most $k$ labels after inversion & Two disjoint-support tests give the sharp finite loss and the threshold for Lorentzianity. & \result{bary}{proof:bary}\\[3pt]
Two Ptolemaic factors, $u\ge\log_2 3$ & A fixed product attains the sample and refill profiles. A log-concave count weight gives every limiting prior. & \result{productrate}{productproof}\\[3pt]
Positive off-diagonal pair weights & Tensor moments determine the change of the extremal field ratio under entrywise powers. & \result{power}{proof:power}\\[3pt]
Integrable products on a measure space & The conditional pair estimate controls entropy for arbitrary sample sizes. & \result{general}{gas}\\[3pt]
\bottomrule
\end{tabularx}\par\endgroup

Write $\eta_j$ for the largest ratio of output to input relative entropy. Theorems~\ref{allprofile} and~\ref{gapprofile} give the sample and refill profiles. Theorem~\ref{operatorprofile} identifies the limiting operators for an individual sequence. For one label, $\sqrt r\sup_\mu\eta_1\to C(b)=\Var X$. The optimal uniform fractional log-concavity parameter is asymptotic to $1/(C(b)\sqrt r)$.

\medskip

\section{The transition}
\begin{figure}[!htb]
\centering
\begin{tikzpicture}[>=Latex,font=\small,line join=round,line cap=round]

\foreach \b/\pos/\col/\tagg in {-1/0/blue/{-1},0/4.95/teal/{0},1/9.9/rust/{1}}{
 \begin{scope}[shift={(\pos,0)}]
 \draw[->,muted](-2.17,0)--(2.19,0)node[below]{$t$};
 \draw[muted!55] (0,-.05)--(0,2.37);
 \node at (0,2.78) {$b=\tagg$};
 \draw[very thick,\col,domain=-3.3:3.3,samples=93] plot ({.625*\x},{2.05*exp(\b*\x*\x/2-\x*\x*\x*\x/12-max(0,\b)*.75)});
 \foreach \x in {-2,2}{\draw[muted](.625*\x,.06)--(.625*\x,-.06)node[below]{$\x$};}
 \ifnum\b=1
 \foreach \z in {-1,1}{\draw[rust,densely dashed](1.0825*\z,0)--(1.0825*\z,2.05);\fill[rust](1.0825*\z,2.05)circle(1.6pt);}
 \else\fill[\col](0,2.05)circle(1.6pt);\fi
 \end{scope}}
 \node at (4.95,-.97){$\displaystyle t=M/r^{3/4}\qquad f_b(t)\ \propto\ \exp\big(bt^2/2-t^4/12\big)$};
\end{tikzpicture}
\caption{The split law in the window $rq\log 2/4=1+b/\sqrt r$, with $M$ the excess of one group. Each limiting density is scaled to unit peak before plotting. At zero the quadratic term disappears. For positive $b$ the two modes are at $\pm\sqrt{3b}$. The variance of the normalized law gives the sharp constant in Theorem~\ref{windowth}.}\label{firstpic}
\end{figure}

Give the bases of a matroid of rank $r\ge2$ positive weights $w$, extended by zero to the remaining $r$-sets. In each link obtained by fixing an independent $(r-2)$-set $U$, put $W_{ij}=w(U+i+j)$ for distinct remaining sites, $W_{ii}=0$. Assume that $d_{ij}=W_{ij}^{1/q}$ satisfies
\begin{equation}\label{pt}
 d_{ik}d_{jl}\le d_{ij}d_{kl}+d_{il}d_{kj}
\end{equation}
in every order. These are the weak triangular relations of Baker, Huh, Kummer and Lorscheid \cite{bhkl}. An ordinary triangle inequality is unnecessary. Multiplying each basis weight by $\prod_{i\in B}z_i$, $z_i>0$, preserves the hypothesis.

For homogeneous Lorentzian laws the matrix entropy bound in \cite{matrixlaw} gives the uniform fraction $j/r$. Here we study scalar entropy under the four-point assumption \eqref{pt}. The two-set inequalities of \cite{twosets} concern powers of a single Ptolemaic distance. We allow the last link to change at each contraction.

Normalize the resulting law to $\mu$. For an alternative law $\nu$ on its bases, let $D_j$ be the relative entropy of a uniform $j$-subset under $\nu$ relative to its law under $\mu$. Equivalently, randomly order each basis and use the first $j$ positions. Write $\eta_j(\mu)$ for the supremum of $D_j/D_r$ over $0<D_r<\infty$, with empty supremum zero. All logarithms are natural unless a base is displayed.

\begin{theorem}\label{phase}
Put $L=\tanh(q\log 2/4)$. When $(r-1)L<1$,
\begin{equation}\label{down}
 \eta_j(\mu)\le \frac{j(1+L)}{r[1-(r-j-1)L]},\qquad 1\le j<r.
\end{equation}
The generating polynomial $F$ satisfies concavity of $\log F(z^\alpha)$ on the positive orthant for $\alpha=(1-(r-2)L)/(1+L)$.

Let $q=q_r>0$, $r q_r\log 2/4\to c$. Take the supremum over all ground sets, matroids and weights as above.
\begin{enumerate}[label=(\roman*)]
\item If $0\le c<1$, then uniformly for $1\le j<r$,
\[
 \sup_\mu\eta_j(\mu)=(1+o(1))\frac{j/r}{1-(1-j/r)c}.
\]
The largest universal fractional log-concavity parameter tends to $1-c$.
\item If $c\ge1$, including $c=\infty$, then for $j/r\to a>0$ the supremum tends to one. The universal fractional log-concavity parameter tends to zero, and $\sup_\mu r\eta_1(\mu)\to\infty$.
\item If $c>1$, there are positive uniform-matroid examples and a constant $\delta>0$ for which every Markov chain preserving the stated law changing at most $\delta r$ sites per step takes exponential time to mix from the worst start. In these examples $\liminf\eta_1>0$.
\end{enumerate}
\end{theorem}

A single family gives the lower bounds. Divide the labels into two equal groups. The distance between groups is one and the distance within a group is $\sqrt2$. The product of all pair distances in a basis, raised to power $q$, rewards a large excess in either group. The critical size of this reward agrees with the bound forced by \emph{every} link obeying \eqref{pt}.

\section{The largest correlation under external fields}

Let $W$ be symmetric, hollow and positive off the diagonal on $n\ge2$ points. Use $W(u,v)=u^\top Wv$. Define
\begin{equation}\label{ratio}
 R(W)=\max\left\{1,\ \max_{u,v}\frac{W(u,u)W(v,v)}{W(u,v)^2}\right\},
\end{equation}
where $u,v$ are probability vectors on disjoint supports. The quotient is unchanged by separate positive scalings. It is also unchanged, after optimizing, by positive diagonal congruence.

For $z>0$ use the ordered pair law $\pi_{ij}\propto z_iW_{ij}z_j$ with marginal $p$. Write $P_{ij}=\pi_{ij}/p_i$ and $\lambda_2$ for the largest eigenvalue on the $p$-centred subspace.
\begin{proposition}\label{fields}
The positive part of the worst centred eigenvalue is
\begin{equation}\label{tanh}
 \sup_{z>0}\max(0,\lambda_2(P))
 =\frac{\sqrt{R(W)}-1}{\sqrt{R(W)}+1}
 =\tanh\big(\tfrac14\log R(W)\big).
\end{equation}
In particular $R(W)=1$ precisely when $W$ has one positive eigenvalue.
\end{proposition}
\begin{proof}
For $\lambda=\lambda_2>0$ split a centred eigenfunction into its positive and negative parts $u-v$. Put $b=\pi(u,v)$, $m=E_pu=E_pv$, $A=E_pu^2$, $B=E_pv^2$. Then
\[
 \pi(u,u)=b+\lambda A,\quad \pi(v,v)=b+\lambda B,\quad
 4b\le4(1-\lambda)m^2 .
\]
The last bound follows by centring $u+v$ and applying the variational definition of $\lambda$. Cauchy--Schwarz on the disjoint supports gives $\sqrt{AB}\ge2m^2$. Thus
$2\lambda m^2\le(\sqrt R-1)b$, giving the upper bound.

For $R>1$ choose maximizing vectors, scaling so that $W(u,u)=W(v,v)=\sqrt R\,W(u,v)$. With field $u+v$, the group sign has mean zero and Rayleigh quotient equal to the middle expression in \eqref{tanh}. Vanishing fields are limits of positive fields, using the centred sign as a trial function. Finally $P$ is similar to a positive diagonal congruence of $W$ after normalization, and constants give its Perron eigenvector.
\end{proof}

\section{Differentiating the optimal field}

Write $W_t=(W_{ij}^t)$ and $H(t)=\log R(W_t)$. The next statement applies with no quartet assumption.
\begin{theorem}\label{power}
For $0<s<t$,
\begin{equation}\label{decrease}
 R(W_s)\le R(W_t)^{s/t}.
\end{equation}
The inequality is strict if $R(W_t)>1$. At a differentiability point with $H(t)>0$, take any maximizing pair $u,v$. There are centred probability measures $\rho,\sigma$ on a common Euclidean unit sphere, supported on the two groups of labels respectively, with
\begin{equation}\label{derivative}
 t^2\frac{d}{dt}\frac{H(t)}t
 =\sum_{h=2}^{\infty}\frac{1}{h(h-1)}
 \left\|\int x^{\otimes h}\dd\rho(x)-\int y^{\otimes h}\dd\sigma(y)\right\|^2 .
\end{equation}
The right side is at most two.
\end{theorem}

\phantomsection\label{proof:power}\begin{proof}
Put $M=W_t$. On the two active sets form the probability matrices
\[
 A_{ik}=\frac{u_i M_{ik}u_k}{M(u,u)},\qquad
 B_{jl}=\frac{v_j M_{jl}v_l}{M(v,v)},\qquad
 C_{ij}=\frac{u_i M_{ij}v_j}{M(u,v)} .
\]
Vary $u_i$ to $u_i(1+\epsilon f_i)$ and $v_j$ to $v_j(1+\epsilon g_j)$. Stationarity for arbitrary $f,g$ says that $A$ and $C$ have the same row sums $p$, and $B$ and $C^\top$ have the same row sums $s$. For $p^\top f=s^\top g=0$ the second-order coefficient in the log quotient is
\[
 f^\top Af+g^\top Bg-2f^\top Cg\le0.
\]
Changing the sign of $g$ and removing constants shows that
\begin{equation}\label{jointgram}
 \begin{pmatrix}pp^\top-A&ps^\top-C\\sp^\top-C^\top&ss^\top-B\end{pmatrix}\succeq0.
\end{equation}
This single matrix records how the two optimizing measures can move together.

\begin{figure}[!htbp]\centering
\begin{tikzpicture}[font=\small,>=Latex,line width=.8pt]
\foreach \x/\y/\a in {0/0/128,0/0/248,0/0/8}{
 \draw[teal,->] (\x,\y)--++(\a:1.05);}
\foreach \a in {64,184,304}{\draw[rust,->] (0,0)--++(\a:1.05);}
\draw[muted!55] (0,0) circle (1.07);
\node at (0,-1.44) {Two centred measures};
\draw[muted,->] (1.8,0)--(2.6,0);
\begin{scope}[shift={(3.25,-.72)}]
\fill[teal!13] (0,.72) rectangle (1.02,1.44);
\fill[rust!15] (1.02,0) rectangle (2.04,.72);
\fill[blue!11] (1.02,.72) rectangle (2.04,1.44);
\fill[blue!11] (0,0) rectangle (1.02,.72);
\draw[dark] (0,0) rectangle (2.04,1.44) (0,.72)--(2.04,.72) (1.02,0)--(1.02,1.44);
\node at (.51,1.08) {$A$};\node at (1.53,.36) {$B$};\node at (1.53,1.08) {$C$};\node at (.51,.36) {$C^\top$};
\node at (1.02,-.72) {Pair distributions};
\end{scope}
\draw[muted,->] (5.9,0)--(6.7,0);
\node[align=center,text=dark] at (9,0) {$\displaystyle I(A)+I(B)-2I(C)$\\[3pt]$\displaystyle =\sum_{h\ge2}\frac{\|\Delta_h\|^2}{h(h-1)}$};
\node at (9,-1.44) {Difference of moments};
\end{tikzpicture}
\caption{The second variation puts both measures on one sphere. After division by the marginal products each block entry is half a squared chord length. The cross block then contributes the inner product in each squared difference $\|\Delta_h\|^2$.}
\end{figure}

Divide rows and columns in \eqref{jointgram} by their marginal masses. The diagonal is one, so the matrix is the Gram matrix of unit vectors $x_i,y_j$. The respective averages vanish. Take their laws with weights $p,s$. In particular
\[
 A_{ik}/(p_i p_k)=1-\ip{x_i}{x_k},\qquad
 C_{ij}/(p_i s_j)=1-\ip{x_i}{y_j},
\]
and the corresponding formula holds for $B$. Write $I(D)$ for the divergence of a joint distribution $D$ from its marginal product. Differentiating at fixed $u,v$ gives
\[
 tH'(t)=H(t)+I(A)+I(B)-2I(C).
\]
Indeed the factors $u,v$ and the marginal logarithms cancel by stationarity. The fixed quotient touches the maximum from below. On compact positive intervals $H$ is Lipschitz, since the log derivatives of all positive sums in the quotient are bounded by $\max_{i\ne j}|\log W_{ij}|$.

For $-1\le z\le1$ use the absolutely convergent expansion
\[
 (1-z)\log(1-z)=-z+\sum_{h\ge2}z^h/[h(h-1)] .
\]
The linear terms integrate to zero. Each power gives the inner product of two tensor moments. This proves \eqref{derivative}. Each of $I(A),I(B)$ is at most $\log 2$, since its density ratio is at most two. Equality to zero in the sum would give equal measures by polynomial interpolation on the finite union of their supports. The cross entries are positive, which excludes a common atom. At differentiability points with $H=0$ its derivative vanishes. Integration proves both assertions about \eqref{decrease}.
\end{proof}

\begin{corollary}\label{quartet}
If $d$ satisfies \eqref{pt}, then $R((d_{ij}^q))\le2^q$ for $q>0$ on distinct nonparallel labels. The sharp supremum of the centred eigenvalue over all sizes and fields is $\tanh(q\log 2/4)$.
\end{corollary}
\begin{proof}
Sum \eqref{pt} against $u_i u_k v_j v_l$ to obtain $R(d)\le2$. Theorem~\ref{power} handles $q<1$. For $q\ge1$ raise \eqref{pt} to power $q$, use the convexity factor $2^{q-1}$ and sum. Nonloop parallel labels in a matroid link have proportional rows by the two orientations of \eqref{pt} with one product zero. Combining each class adds only zero eigenvalues when the classes are split again. The two equal groups described after Theorem~\ref{phase}, of size $b$ each, give ratio $2^q(1-1/b)^2$ for uniform group weights. Send $b$ to infinity.
\end{proof}

\subsection{Every zero direction at a finite threshold}

There is a pointwise counterpart of \eqref{derivative} that determines all eigenvalue crossings, including multiple ones. Suppose $M=W_{t_0}$ has one positive eigenvalue. Take $a>0$ with $a^\top Ma=1$ and put $b=Ma$. Then $bb^\top-M\succeq0$ by restriction to the form-orthogonal complement of $a$. Dividing rows and columns by $b$ gives a Gram matrix $G$ of distinct unit vectors $x_i$, with $\sum_i a_i b_i x_i=0$. Thus $M_{ij}=b_i b_j(1-\ip{x_i}{x_j})$.

\begin{proposition}\label{crossing}
For every nonzero $z\in\ker M$,
\[
 t_0 z^\top W'_{t_0}z
 =\sum_{j\ge2}\frac{\|\sum_i b_i z_i x_i^{\otimes j}\|^2}{j(j-1)}>0 .
\]
Consequently all zero eigenvalues become positive immediately above $t_0$ and negative immediately below it. At a finite endpoint of Lorentzianity for coefficient powers on a matroid, this holds simultaneously in every singular last link after parallel reduction.
\end{proposition}
\begin{proof}
The degree-zero and degree-one moments of $b_i z_i$ vanish by $b^\top z=0$ and the Gram representation. Differentiate the entries, dropping the two diagonal scaling derivatives since $Mz=0$. Expand $(1-u)\log(1-u)$ as above. Polynomial interpolation forces strict positivity. On splitting off the invertible part of $M$ the Schur complement has this positive definite derivative on the kernel. In a Lorentzian matroid link parallel rows are proportional, as one sees from the Gram representation with zero distance. Those proportionalities persist under powers. There are only finitely many links, and support does not change.
\end{proof}

The two derivative formulas test the same null direction. In \eqref{jointgram} put the blocks $A,C,C^\top,B$ into one matrix and divide each row and column by its marginal. The result is a squared chord matrix with the vector $(p,-s)$ in its kernel. The crossing formula for this matrix is the right side of \eqref{derivative}, even when the original $W_t$ has several positive eigenvalues.

\section{From two remaining positions to all sample sizes}\label{propagate}
We give the propagation argument for any bound $0\le L<1/(r-1)$ on the largest centred eigenvalue in every last link and every field. The proof uses local spectral expansion and the variational argument for entropic independence \cite{op,an}. The matroid assumption ensures connectivity at each step.

Let $P_m$ be the conditional transition from one letter to another in any prefix leaving $m$ positions. Take a centred unit eigenfunction with eigenvalue $\lambda$ equal to the largest centred eigenvalue. Given the first letter, the means of its values on the next two letters both equal $\lambda$ times its value on the first. If the centred eigenvalue bound with one fewer position is $l$, the law of total covariance gives
\[
 \lambda\le \lambda^2+l(1-\lambda^2).
\]
Distinct nonparallel nonloops of a contracted matroid occur together in some basis, so the walk is connected and $\lambda<1$. Thus $\lambda\le l/(1-l)$. Iteration gives $l_m=L/(1-(m-2)L)$ for $m\ge2$.

Normalize the generating polynomial $G$ in such a link to $G(\one)=1$ and write $p$ for the first-letter law. For $\alpha_m=1/(1+(m-1)l_m)$ the second derivative of $\log G(z^{\alpha_m})$ in direction $z_i h_i$ is
\[
 \alpha_m^2\Var\Big(\sum_{a=1}^m h(X_a)\Big)
 -m\alpha_m\E h(X_1)^2\le0
\]
under the tilted distribution. The tangent at $\one$, optimized along rays by homogeneity, gives
$G(z)\le (\sum_i p_i z_i^{1/\alpha_m})^{m\alpha_m}$.
Apply the divergence variational formula with test $\alpha_m\sum_a h(X_a)$ and optimize $h$. The first letter costs at most $c_m=1/(m\alpha_m)$ of the divergence in that link. Applying this estimate under each alternative prefix and using the chain rule leaves a fraction at least
\[
 \prod_{m=r-j+1}^r(1-c_m)
 =\frac{r-j}{r}\frac{1-(r-1)L}{1-(r-j-1)L}
\]
after paying for the first $j$ letters. This proves \eqref{down} and the concavity in Theorem~\ref{phase}. In particular deletion of one random element followed by conditional refill contracts divergence by a factor at most $1-[1-(r-1)L]/r$. This counts conditional draws. Their implementation depends on access to the weights.

\section{The extremal law at growing rank}\label{split}
Take $N$ sites of each sign with $N/r^2\to\infty$ and put $w(B)=\prod_{\{i,j\}\subset B}d_{ij}^q$ with the split distances above. In a link each fixed site contributes only a field. To check \eqref{pt} it suffices to consider two sites in each group, where $2=1+1$. For $M$ the sum of signs in the basis, the number of same-group pairs is $(r^2+M^2-2r)/4$. Hence relative to $r$ independent fair signs the law of their ordered signs has density proportional to
\begin{equation}\label{ising}
 \exp\{c_r M^2/(2r)\}
 \frac{(N)_{(r+M)/2}(N)_{(r-M)/2}}{N^r},
 \qquad c_r=rq_r\log 2/4,
\end{equation}
where $(N)_a$ denotes the falling factorial. The last factor is uniformly $1+o(1)$.

Suppose $c_r\to c<1$. For independent signs $\Pr(|M|>s\sqrt r)\le2e^{-s^2/2}$ by the exponential Markov bound. This gives uniform integrability even after weighting by the exponential and multiplying by $M^2/r$. The central limit theorem therefore gives
\[
 V_r=\Var_\mu M/r\longrightarrow 1/(1-c).
\]
The second derivative at one in the sign direction forces any fractional parameter to be at most $1/V_r$. Let $M_j$ be the sum of the first $j$ signs. Perturb $\mu$ by density $1+\epsilon M$ and let $\epsilon\to0$ for each $r$. The divergence ratio tends to the variance ratio for the conditional mean of $M$. Projection onto $M_j$ gives
\begin{equation}\label{trial}
 \eta_j\ge\frac{\Cov(M,M_j)^2}{\Var(M)\Var(M_j)}
 =\frac{(j/r)V_r}{1+(j-1)(V_r-1)/(r-1)}.
\end{equation}
Here $\E[M_j\mid M]=(j/r)M$ and two different positions have covariance $(V_r-1)/(r-1)$. Comparing with \eqref{down} proves (i), including bounded $j$.

If $c_r\to c\ge1$, the second moment in \eqref{ising} is increasing in $c_r$ by differentiation. Comparison with each fixed $c'<1$ gives $V_r\to\infty$. Equation~\eqref{trial} and data processing prove (ii).

For $1<c<\infty$, the log probability at $M/r=x$, divided by $r$ and up to an additive constant, is uniformly
\[
 -\tfrac{1+x}2\log\tfrac{1+x}2-\tfrac{1-x}2\log\tfrac{1-x}2+\tfrac c2x^2+o(1).
\]
Its second derivative at zero is positive, so some interval $[-2\delta,2\delta]$ has exponentially small probability by comparison with a lattice point near a fixed larger value of the expression. Increasing the tilt can only decrease that probability, which covers $c=\infty$. Now $V_r$ is of order $r$. From stationarity the chance of a visit to that interval by time $h$ is bounded by $(h+1)$ times its mass. Conditioning the start on $M>0$ costs at most a factor three for large $r$. Every path changing at most $\delta r$ sites per step must visit the interval to change sides. This proves (iii), without reversibility.

\section{How much averaging forces the Lorentzian sign?}

Fix a positive off-diagonal hollow matrix $W$. At a root $o$ on its $n$ labels set
\[
 T_{ij}=W_{ij}/(W_{oi}W_{oj})\qquad(i,j\ne o).
\]
For probability vectors $p,q$ on the other labels use the squared distance prescribed by the Euclidean barycentre formula,
\begin{equation}\label{energy}
 d_o(p,q)^2=-\tfrac12(p-q)^\top T(p-q).
\end{equation}
Test nonnegativity and the triangle inequalities for triples of probabilities each supported on at most $k$ labels, at every root. For $k=1$ these are precisely the Ptolemy inequalities for $\sqrt{W_{ij}}$. The formula for general $k$ uses only the original entries. No embedding is assumed. By the quadratic criterion of Brändén and Huh \cite{bh}, applied in every last link of a matroid, the one-positive-eigenvalue sign characterizes Lorentzianity.

Write $g(m)=1-1/m$, $a=\lfloor n/2\rfloor$, $b=\lceil n/2\rceil$. For $n\ge4$ define
\[
 C_{n,k}=\frac{g(a)g(b)}{g(\min(a,k+1))g(\min(b,2k))}.
\]
\begin{theorem}\label{bary}
The tests at $k$ hold if and only if
\begin{equation}\label{small}
 W(u,u)W(v,v)\le W(u,v)^2
\end{equation}
for nonnegative vectors of disjoint supports of sizes at most $(k+1,2k)$ or $(k,2k+1)$, in either order. They imply $R(W)\le C_{n,k}$, sharply for every $n,k$. In particular the first $k$ that always forces the Lorentzian sign is
\[
 \max\{a-1,\lceil b/2\rceil\}.
\]
\end{theorem}

\phantomsection\label{proof:bary}\begin{proof}
On the span of the two differences in a triple, \eqref{energy} is a nonnegative quadratic form precisely when the three lengths are real and obey the triangle inequalities. This is the two-vector Gram determinant criterion, including zero lengths. A linear combination of the three measures with coefficients summing to zero has one sign supported on at most $k$ labels and the other on at most $2k$. Conversely any such signed vector of total mass zero is obtained by splitting its larger support in two and normalizing each part.

Undoing the diagonal scaling, the resulting test is $W(z,z)\le0$ for these sign sizes off $o$, with $z_o=0$ and $(Wz)_o=0$. A positive violation can be changed by any multiple of $e_o$ without altering its energy. Choose this multiple to ensure $W(u,u)=W(v,v)$ for the resulting positive and negative parts $u,v$. As the root coefficient goes to either infinity the difference of internal energies has opposite signs. Then positivity gives $W(u,u)=W(v,v)>W(u,v)$. Both signs occur off the root by $(Wz)_o=0$.

Conversely maximize the quotient on a violating support pair, dropping zero coordinates. Write $A=W(u,u)$, $B=W(v,v)$, $D=W(u,v)$. Stationarity gives $(Wu)_i=(A/D)(Wv)_i$ on the first support. Choose the root there when removing one label from that side gives the required sizes $k,2k$, exchanging sides first if necessary. Then $z=u-(A/D)v$ satisfies $(Wz)_o=0$ and
$W(z,z)=A(AB/D^2-1)>0$. Delete the root coordinate. This recovers a failed test.

\proofstep{Deleting labels}
At a maximizing pair with active sizes $s,t\ge2$, pick a first-side label of smallest mass $p_i=u_i(Wu)_i/A\le1/s$. Deleting it multiplies the ratio by
\[
 \frac{1-2p_i}{(1-p_i)^2}\ \ge\
 \frac{g(s-1)}{g(s)} .
\]
Reoptimize at each step. Formally, the maximum on two fixed supports divided by $g(s)g(t)$ cannot decrease on passing to a suitable deletion when the deleted side has at least three sites. For a zero coordinate this is immediate. Hence reducing to any sizes $s',t'\ge2$ covered by \eqref{small} bounds the original ratio by $g(s)g(t)/(g(s')g(t'))$.

Enlarge the two supports to a partition, $s\le t$, $s+t=n$. If $s\ge k+1$, reduce to $(k+1,\min(t,2k))$. For $t\le2k$ use $s\le a$. For $t>2k$ use $g(s)g(t)\le g(a)g(b)$, since $st$ is maximal at balance. In both cases the bound is at most $C_{n,k}$. If $s\le k$, only $t>2k+1$ requires work. Reduce to $(s,2k+1)$. The excess over one is bounded by
\[
 \frac{t-2k-1}{2kt}\le\frac{n-2k-3}{2k(n-2)}
 \le\frac{a-k-1}{ka}=\frac{g(a)}{g(k+1)}-1.
\]

\proofstep{Sharpness}
Use groups of sizes $a,b$, cross weight one and within weight
$T_*=[g(\min(a,k+1))g(\min(b,2k))]^{-1/2}$. Uniform group vectors attain $C_{n,k}$. If some permitted support pair violates \eqref{small}, maximize there and scale the vectors to equal internal energies. Then $W(u-v)$ is strictly positive on the first active side and strictly negative on the second by stationarity. A group cannot meet both sides, since on that group the value is a common number minus $T_*(u_i-v_i)$. Thus the active sides lie in separate groups. Their ratio is at most $T_*^2 g(s)g(t)$ for the sorted active sizes $s\le t$. Here $s\le a,t\le b$. For $t\le2k$ we have $s\le k+1$. For $t=2k+1$ use $g(k)g(2k+1)\le g(k+1)g(2k)$, since $b\ge2k+1$ implies $a\ge k+1$. This excludes the violation and proves sharpness.
\end{proof}

\begin{corollary}\label{average}
Impose the preceding tests on the simplified last links of a matroid law. The best size-free upper bound on their centred eigenvalues is
\[
 L_k=\tanh\left(\tfrac14\log\frac1{g(k+1)g(2k)}\right).
\]
Theorem~\ref{phase} holds with $L_k$ in place of $L$ and $c=\lim 3r/(8k)$ for $k=k_r$.
\end{corollary}
\begin{proof}
For parallel labels require proportional rows before merging, as already forced by the original quartets. Links of size at most three have the sign. Use Theorem~\ref{bary} and \eqref{tanh}. In the product construction of Section~\ref{split} use within-group pair factor $[g(k+1)g(2k)]^{-1/2}$ and cross factor one. Each link differs by fields from a restriction of this array. The proof of sharpness covers these restrictions by inheritance. Now $c_r=(r/4)\log(1/[g(k+1)g(2k)])$, giving the asserted limits.
\end{proof}

\section{Products of interactions on a general space}\label{gas}
Let $d\ge0$ be symmetric, finite and measurable on a probability space, satisfying \eqref{pt} almost everywhere on independent quadruples. Use density proportional to $\prod_{i<j}d(x_i,x_j)^q$ against the $r$-fold product, with finite positive integral. This includes every measurable Ptolemaic distance with this integrability. A one-body field can be incorporated into the base.

\begin{proposition}\label{general}
The entropy bound \eqref{down} holds for these symmetric laws. More generally put $R_*$ equal to the supremum of \eqref{ratio} over finite samples of the pair factor, using essential suprema and hollow diagonals. For a positive almost everywhere pair factor, one can use $L=\tanh(\tfrac14\log R_*)$ whenever $(r-1)L<1$.
\end{proposition}
\begin{proof}
Sample $N$ independent labels and use distinct indices. Almost surely all distinct-index quartets hold. The positive edges form a complete multipartite graph after removing isolates. Indeed two missing edges $ij,jk$ and a positive edge $ik$ contradict the inequality with any neighbour of $j$. The positive $r$-sets thus form a truncated partition matroid whenever the total weight is positive. In the general positive case the support is uniform. Apply the finite result.

For bounded measurable $h$ on the $r$ positions, symmetric under permutations, reweight by $e^h$. Expectations of bounded functions of these positions under both empirical laws converge in probability to their target expectations. For bounded integrands this follows by counting intersecting index tuples in the second moment. Truncate the integrable weighted kernels and use Markov's inequality for the remainder. In particular the input divergence converges. Test the output divergence against any bounded measurable function of $j$ positions by the variational formula and pass to the limit, then optimize. Approximate any symmetric finite-divergence alternative by clipping its density above and below and normalizing. Input divergences converge by integration and the output divergence is lower semicontinuous under total variation. This proves the claim.
\end{proof}

\section{The threshold of an individual interaction}\label{individual}

The preceding estimates optimize over whole classes. For a fixed interaction one can read off the transition from its entries, including the order at the critical point. Let $K$ be any real symmetric matrix on $d\ge2$ types. Repetition of a type is allowed. For a word of length $r$, let $X$ denote the empirical probability vector. Use the exchangeable law
\begin{equation}\label{mf}
 \mu_h(x_1,\ldots,x_r)\ \propto\
 \exp\{r h^\top X+\tfrac r2 X^\top K X\},\qquad h\in\mathbb R^d.
\end{equation}
Thus the pair factor is $\exp(K_{ij}/r)$ with a diagonal correction absorbed in the field. The entropy comparison is on exchangeable alternatives, equivalently on count vectors with a uniform sample without replacement. Define
\begin{equation}\label{curv}
 \gamma=\max_{\one^\top v=0,\ \norm v_1\le1}v^\top K v.
\end{equation}
The constant ignores sums of one-body terms. Equivalently it is the positive part of the supremum of $v^\top K v/\sum_i v_i^2/p_i$ over interior probability vectors $p$ and nonzero tangent vectors $v$. Indeed minimize the denominator at $p_i\propto |v_i|$, taking limits at zeros. Thus $\gamma\le1$ is precisely convexity of $\sum p_i\log p_i-p^\top Kp/2$.

\begin{theorem}\label{meanfield}
For the law \eqref{mf} take the worst field, allowing fields to vary with $r$. Write $\alpha_r$ for the largest uniform fractional log-concavity parameter. Then
\begin{equation}\label{exact}
 \alpha_r^{-1}=r\sup_h\eta_1(\mu_h)=
 \sup_{h,f}\frac{r\Var_{\mu_h}(f^\top X)}{\Var_{\E_{\mu_h}X}(f)},
\end{equation}
where $f$ is a nonconstant score on the types.
\begin{enumerate}[label=(\roman*)]
\item For $\gamma<1$, $\alpha_r\to1-\gamma$ and uniformly over $1\le j<r$,
\[
 \sup_h\eta_j(\mu_h)=(1+o(1))\frac{j/r}{1-(1-j/r)\gamma}.
\]
\item For $\gamma=1$, $\alpha_r=\Theta_K(r^{-1/2})$ and $\sup_h\eta_1(\mu_h)=\Theta_K(r^{-1/2})$. The multiplicative constant in the upper bound on $\eta_1$ depends only on $\max |K_{ij}|$, uniformly in the number of types.
\item For $\gamma>1$, $\alpha_r=\Theta_K(1/r)$ and $\liminf_r\sup_h\eta_1(\mu_h)>0$. Some bounded sequence of fields has a fixed neighbourhood of the mean empirical vector of exponentially small probability.
\end{enumerate}
At and above the threshold $\sup_h\eta_j\to1$ whenever $j/r$ tends to a positive fraction.
\end{theorem}

\begin{proof}
Let $V$ be the right side of \eqref{exact}. The derivative calculation of Section~\ref{propagate}, with scores centred by the one-site marginal, gives $\alpha_r=1/V$. The tangent argument gives the entropy upper bound, while perturbation by the centred sum in \eqref{trial} gives the reverse inequality after taking the supremum. In \eqref{trial} use the variance ratio for the chosen score, normalized to have one-site variance one. The calculation uses only exchangeability.

\proofstep{Below the threshold}
In a last link the pair law is a common field on $\exp(K_{ij}/r)$, including $i=j$. Its worst log quotient over arbitrary probability vectors $u,v$ is
\[
 \max_{u,v}\left\{\frac{(u-v)^\top K(u-v)}{r}+O_K(r^{-2})\right\}
 =4\gamma/r+O_K(r^{-2}).
\]
This follows from Taylor expansion of three log averages, uniformly in the probability vectors. Every zero-sum vector of norm at most two is a difference of probability vectors. The upper bound in Proposition~\ref{fields} applies unaltered with a diagonal. Thus $L=\gamma/r+O_K(r^{-2})$ suffices and all intervening walks are positive. This gives the upper bound in (i).

For any interior $p$, choose $h_i=\log p_i-(Kp)_i$. The empirical vector has rate function relative to $p$
\begin{equation}\label{ratefunction}
 F_p(x)=D(x\Vert p)-\tfrac12(x-p)^\top K(x-p).
\end{equation}
For $\gamma<1$ this is bounded below by $(1-\gamma)\norm{x-p}_1^2/2$ by Pinsker's inequality. Stirling's formula gives convergence of the centred fluctuations $\sqrt r(X-p)$ in moments to the Gaussian on the tangent space with precision $\diag(1/p)-K$ restricted to that space. In detail, outside any fixed interior neighbourhood the multinomial bound and the polynomial number of count vectors give an exponentially small contribution. Inside, Stirling's prefactor after common scaling tends locally to a positive constant and the quadratic lower bound dominates the rescaled Riemann sums. The largest limiting variance ratio is the reciprocal of
\[
 1-\sup_{\one^\top v=0,\ v\ne0}\frac{v^\top K v}{\sum_i v_i^2/p_i}
\]
by the generalized Rayleigh quotient on the tangent space. Indeed the multinomial covariance inverts the entropy Hessian there, as a map from scores modulo constants. Vary $p$ and use \eqref{curv}. If every quotient is negative its supremum is still zero by approaching a face. This proves the lower bound by \eqref{trial}, uniformly in $j$ by continuity of the ratio after dividing by $j/r$.

\proofstep{Critical upper bound}
Assume $\gamma=1$ and put $B=\max |K_{ij}|$. Let $p$ minimize the free energy $\sum x_i\log x_i-x^\top Kx/2-h^\top x$. It is interior by the entropy derivative at zero. Put
\[
 g_i(x)=\frac{\exp(h_i+(Kx)_i)}{\sum_j\exp(h_j+(Kx)_j)} .
\]
Then $g(p)=p$, $g_i(x)/p_i$ is between $e^{-4B}$ and $e^{4B}$, and $g$ is $2B$-Lipschitz in $\ell_1$ by differentiation. In the rest of this step constants depend only on $B$.

For any vector function $a(x)$ bounded by $M$ in sup norm and $M$-Lipschitz from $\ell_1$ to sup norm,
\begin{equation}\label{stein}
 |\E (X-g(X))^\top a(X)|\le C_B M/r .
\end{equation}
Condition on all positions except the first. The conditional probabilities are proportional to $\exp(h_i+(K X_{-})_i+K_{ii}/(2r))$, where $X_-$ omits the first occurrence but retains divisor $r$. Thus for each completion they agree with $g_i(X)$ up to a multiplicative $1+O_B(1/r)$. Replace $a(X)$ by its value at one common completion at cost $2M/r$ and use exchangeability.

Write $Y=g(X)$. The sum of the two divergences between $Y$ and $p$ equals $(Y-p)^\top K(X-p)$. For any two probability vectors the sum is at least $u^2+u^4/12$, $u$ their $\ell_1$ distance. Indeed merge by the sign of their difference. For binary probabilities differing by $u/2$, the integral of the logit derivative over an interval of that length is least at the centred interval. Multiplying by $u/2$ gives $u\log((1+u/2)/(1-u/2))$. Hence
\[
 \E\big[\norm{Y-p}_1^2+\norm{Y-p}_1^4/12\big]
 \le \E (Y-p)^\top K(Y-p)+O_B(1/r)
 \le \E\norm{Y-p}_1^2+O_B(1/r)
\]
by \eqref{stein} with $a=K(g-p)$. It follows that $\E\norm{Y-p}_1^2\le C_B/\sqrt r$.

To transfer this estimate to a score without losing small coordinates, normalize $p^\top f=0$, $\sum p_i f_i^2=1$. For every bounded vector $b$ with $\norm b_\infty\le B$,
\[
 \E[(b^\top(X-Y))^2]\le C_B/r
\]
by \eqref{stein} with $a(x)=b b^\top(x-g(x))$. Apply this to individual rows of $K$. The exponential formula for $g$ and the bounded likelihood ratios give
\[
 |f^\top(Y-p)|^2\le C_B\sum_i p_i |(K(X-p))_i|^2 .
\]
Indeed subtract one in the numerator of the tilted mean and use Cauchy--Schwarz. Splitting $X-p=(X-Y)+(Y-p)$ gives an expectation of order $O_B(r^{-1/2})$.

For completeness, $\E[(f^\top(X-Y))^2]\le C_B/r$ also for this possibly unbounded score. Write $T=f^\top(X-Y)$ and use exchangeability to express the left side as $\E[(f_{x_1}-f^\top Y)T]$. Given the other positions, take an independent conditional copy $x_1'$ and the corresponding $T'$. Subtract the conditional mean of $f_{x_1}$ in the first factor. Its difference from $f^\top Y$ is bounded by $C_B/r$ by the relative probability comparison and the bounded conditional second moment. For the centred part replace $T$ by $T-T'$. The difference is bounded by $(|f_{x_1}|+|f_{x_1'}|+C_B)/r$, since changing a single position changes each $g_i$ relatively by $O_B(1/r)$. Taking expectations proves the bound, using also $\E|T|\le C_B$. Finally $\E X_i$ is comparable to $p_i$ by the same conditional probabilities. Thus the one-site variance is bounded below and \eqref{exact} gives the critical upper estimate.

\proofstep{Critical lower bound}
Take $v$ attaining \eqref{curv}, restrict to its nonzero support and put $p_i=|v_i|$, $s_i=\operatorname{sign}(v_i)$. Restriction is a limit of fields. At the field for \eqref{ratefunction}, $p$ is the unique minimum by strict Pinsker away from equality, also obtained by integrating the binary entropy Hessian. The Hessian on the tangent space is nonnegative with kernel equal to $\mathbb R v$. Indeed any null vector must attain equality in $\norm w_1^2\le\sum w_i^2/p_i$, so its absolute coordinates are proportional to $p$. A linear space of dimension two cannot consist of these finitely many lines.

Write $x=p+t v+w$ with $\one^\top w=s^\top w=0$ and let $J$ be the Hessian. The cubic term in $t$ vanishes since $\sum v_i^3/p_i^2=0$, and the $t^2 w$ term vanishes since $\sum v_i^2 w_i/p_i^2=0$. Consequently
\[
 F_p(x)=t^4/12+\tfrac12 w^\top J w+o(t^4+\norm w^2).
\]
All other cubic and quartic terms have this remainder bound, including $t^3 w$ by Young's inequality. Thus $r^{1/4}s^\top X=r^{1/4}t$ converges in moments to the law with density proportional to $e^{-u^4/12}$. For the Riemann sums use coordinates $(r^{1/4}t,\sqrt r\,w)$, whose transformed lattice cells have diameter $O(r^{-1/2})$. The local lower bound by a positive multiple of $t^4+\norm w^2$ gives integrable tails, and the complement is exponentially small by uniqueness. In particular
\[
 \liminf_{r\to\infty}\sqrt r\sup_h\eta_1(\mu_h)
 \ \ge\ \sqrt{12}\,\Gamma(3/4)/\Gamma(1/4).
\]

\proofstep{Above the threshold}
Choose interior $p$ where the free energy Hessian has a negative direction. For each $r$ choose a field making $\E X=p$. Such a field minimizes $r^{-1}\log Z_r(h)-h^\top p$ modulo constants, coercive by the constant words and interiority. The conditional probabilities above give $|\log(p_i/p_j)-(h_i-h_j)|\le 3B$ for $r\ge1$. Thus these fields are bounded after fixing one coordinate. The free energy at $p$ exceeds its minimum by a uniform positive amount: on a short segment through $p$ the average of the two endpoint values is strictly less than the value at $p$, independently of the field. Boundedness gives the same gap on a neighbourhood. Multinomial bounds, or Stirling's formula with a nearest lattice point to a minimizer, give exponentially small probability there. Thus some coordinate has variance bounded below by a positive constant. Use \eqref{exact}, the trivial bound $\eta_1\le1$ and \eqref{trial}. This proves (iii) and the final assertion.
\end{proof}

\section{The sharp critical window for a varying interaction}\label{window}

The second moment in the two-group example has a stronger interpretation. It is the largest leading constant for every bounded interaction at criticality. Even a growing collection of types has only one possible direction of critical fluctuation.

Use the function $C$ defined in the introduction. In particular $C(0)=\sqrt{12}\,\Gamma(3/4)/\Gamma(1/4)$. The field in the next result is unrestricted. It can suppress any number of types.

\begin{theorem}[Critical window]\label{windowth}
In \eqref{mf} allow both the type space and $K=K_r$ to vary. Suppose $\sup_{r,i,j}|K_{ij}|<\infty$ and $\sqrt r(\gamma_r-1)\to b\in\mathbb R$, with $\gamma_r$ as in \eqref{curv}. Then
\[
 \sqrt r\sup_h\eta_1(\mu_h)=\frac1{\sqrt r\,\alpha_r}\longrightarrow C(b).
\]
If $1\le j=o(\sqrt r)$, then $\sup_h\eta_j\sim C(b)j/\sqrt r$. Uniformly for $1\le j<r$,
\begin{equation}\label{allret}
 1-\sup_h\eta_j\ \asymp\ \frac{r-j}{r}\frac{\sqrt r}{\sqrt r+j}.
\end{equation}
The constants in the comparison may be chosen using only the entry bound and a bound on $\sqrt r\,|\gamma_r-1|$.
\end{theorem}

\begin{proof}
\proofstep{Reduction to one direction}
Use an interior stationary point $p$ of the free energy, so $p=g(p)$. A minimum works. The proof will also use other stationary points. Put $\epsilon=r^{-1/4}$ and $Y=g(X)$. The argument for \eqref{stein} did not require minimality. Its two-divergence estimate now gives
\[
 \E\|Y-p\|_1^4/12\le (\gamma_r-1)\E\|Y-p\|_1^2+O(\epsilon^4),
 \qquad \E\|Y-p\|_1^4=O(\epsilon^4).
\]
We use the real Hilbert space of centred functions in $L^2(p)$ and write $P$ for centring. Define
\[
 T f=PK\diag(p) f,\qquad v=PK(X-p),\qquad y=Y/p-\one .
\]
Division is coordinatewise. Then $T$ is self-adjoint on this space and
\begin{equation}\label{splitnorm}
 \langle f,Tf\rangle_p\le\gamma_r(\E_p |f|)^2 .
\end{equation}
In particular the largest eigenvalue $\lambda$ is at most $\gamma_r$. Along any subsequence we can pass to one where $\lambda$ stays below one by a fixed amount or tends to one. In the second case take a unit eigenvector $u$. Since $T$ has uniformly bounded kernel, $\|u\|_\infty$ is bounded. Moreover
\begin{equation}\label{almostsign}
 \|\,|u|-1\|_{2,p}^2\le 2(1-\sqrt{\lambda/\gamma_r}).
\end{equation}
All other eigenvalues stay below one by a fixed amount. Otherwise two orthogonal unit eigenvectors and their normalized sum would all have absolute value tending to one in $L^2(p)$. The absolute value of the normalized sum of two signs belongs to $\{0,\sqrt2\}$.

For any deterministic score $f$, the conditional-copy argument following \eqref{stein} gives
\[
 \E |f^\top(X-Y)|^2\le O(\epsilon^4)\|f\|_{2,p}^2.
\]
Apply this also to the bounded rows of $PK$. Together with the fourth moment of $Y-p$ and boundedness of $v$, it gives
\[
 \sup_i\E|v_i|^4=O(\epsilon^4),\qquad
 \E\|v-Ty\|_{2,p}^2=O(\epsilon^4).
\]
Indeed the contribution of $X-Y$ to each fourth moment is bounded by a constant times its second moment. Since $1+y=e^v/\E_p e^v$, Taylor expansion with $\E_p v=0$ gives $\E\|y-v\|_{2,p}^2=O(\epsilon^4)$. Hence $\E\|(I-T)v\|_{2,p}^2=O(\epsilon^4)$. If there is a fixed gap the variance of every centred unit score on $X$ is $O(\epsilon^4)$. In the second case put $z=u^\top(X-p)$. Then
\begin{equation}\label{perp}
 v=\lambda z u+w,\qquad w\perp u,\qquad
 \E\|w\|_{2,p}^2=O(\epsilon^4),\qquad \E z^4=O(\epsilon^4).
\end{equation}
The last estimate uses $\langle u,v\rangle_p=\lambda z$. Each centred unit score $f$ therefore satisfies
\[
 f^\top (X-p)=\lambda\langle f,u\rangle_p z+O_{L^2}(\epsilon^2).
\]
Uniformly in the type, $\E X_i/p_i=1+O(\epsilon)$, by the relative conditional comparison in \eqref{stein} and the fourth moment bound for $v_i$. Thus $\Var_{\E X}f=1+O(\epsilon)$ even for scores concentrated on rare types. By \eqref{exact} it remains to bound the variance of $Z=z/\epsilon$.

\proofstep{The one-dimensional equation}
Set $a_r=(1-\lambda)/\epsilon^2$ and $d_r=\E_p u^3/\epsilon$. By \eqref{almostsign},
\[
 |\E_p u^3|\le 2\|\,|u|-1\|_{2,p}+O(\|\,|u|-1\|_{2,p}^2).
\]
Indeed expand $u(u^2-1)$ using $|u|-1$ and use $\E_pu=0$. The following expansion is in mean absolute error:
\begin{equation}\label{drift}
 u^\top(Y-p)=\lambda z+\tfrac12\lambda^2 z^2\E_p u^3
                  -\tfrac13 z^3+o_{L^1}(\epsilon^3).
\end{equation}
To verify it, expand the exponential quotient through order three. The quadratic cross term is $\lambda z\langle u^2-1,w\rangle_p$, of mean absolute value $o(\epsilon^3)$ by \eqref{perp}. The term in $w^2$ costs $O(\epsilon^4)$. In the cubics each term involving $w$ costs $O(\epsilon^4)$ by Cauchy--Schwarz, the fourth moments and boundedness of $w$. The remaining coefficient is $\lambda^3(\E_p u^4/6-1/2)\to-1/3$. The fourth-order remainder costs $O(\epsilon^4)$.

If $a_r\to+\infty$, subtract \eqref{drift} from $z$ and integrate against any fixed smooth bounded function $\phi(Z)$ with bounded derivative. The left side $\E[(u^\top(X-Y))\phi(Z)]$ is $O(\epsilon^3)$ by conditioning on all but one position, since a change of that position changes $Z$ by $O(\epsilon^3)$. Dividing by $a_r\epsilon^3$ and using $d_r=O(1+\sqrt{a_r})$ shows that every limit satisfies $\E[Z\phi(Z)]=0$. Its variance vanishes by the fourth moment bound.

Otherwise pass to a subsequence on which $a_r\to a$, $d_r\to d$. Equation \eqref{almostsign} gives $d^2\le4(a+b)$. More precisely, for smooth compactly supported $\phi$,
\[
 \E[(u^\top(X-Y))\phi(Z)]=\epsilon^3\E\phi'(Z)+o(\epsilon^3).
\]
Condition on the other positions and use the conditional mean of $u_{x_1}$ in place of $u^\top Y$, at cost $O(\epsilon^4)$. Expand $\phi$ around $Z-\epsilon^3 u_{x_1}$. The conditional variance multiplying $\epsilon^3\phi'$ tends to one in $L^1$, by $\E\|Y-p\|_1\to0$, bounded scores and the relative conditional comparison. Thus every limit satisfies
\[
 \E\phi'(Z)=\E[(aZ-dZ^2/2+Z^3/3)\phi(Z)] .
\]
Multiplication by the integrating factor in this distributional identity gives density proportional to $\exp(-Z^4/12+dZ^3/6-aZ^2/2)$. Second moments converge.

\proofstep{The largest variance}
Translate by writing $Z=t+d/2$. The resulting density is proportional to
$\exp(-t^4/12+\beta t^2/2+ht)$ with $\beta=d^2/4-a\le b$. Its variance is at most $C(b)$. To see the effect of $h$, take two independent copies $t_1,t_2$, and put $U=(t_1+t_2)/2$, $V=(t_1-t_2)/2$. Given $U$, the density of $V$ is proportional to
\[
 \exp\{-V^4/6+(\beta-U^2)V^2\}.
\]
Thus $\E[V^2\mid U]$ decreases in $|U|$, whereas the field reweights $|U|$ by $\cosh(2h|U|)$. The variance $2\E V^2$ is largest at zero field. Finally $C'(\beta)$ is half the variance of $t^2$ at zero field. This proves the upper bound along every sequence.

For attainment maximize \eqref{curv} at $v_*$, restrict to its support and put $p=|v_*|$, $u=\operatorname{sign}v_*$. The support restriction is a limit of fields. The two signs each have mass one half. Differentiating within the two faces of fixed signed mass gives $PKv_*=\gamma_r u$. Hence $Tu=\gamma_r u$. Choose $h=\log p-Kp$ so that $p$ is stationary. The proof now gives $a=-b$, $d=0$ and limiting variance $C(b)$. It does not require the chosen stationary point to be a minimum.

\proofstep{Every sample size}
After $k$ reveals, $m=r-k$ positions remain with interaction $(m/r)K$ and a changed field. For $k=o(\sqrt r)$ their worst one-site ratio is $(C(b)+o(1))/\sqrt r$ uniformly, by the sequential result just proved. The entropy chain rule gives the upper bound for such $j$ and \eqref{trial} with the attaining fields gives the lower bound. The same trial yields the upper bound on the deficit in \eqref{allret} by subtracting from one.

Take $k_0=\lceil A\sqrt r\rceil$ with $A$ sufficiently large in terms of the window bound. Up to $k_0$ each conditional ratio is $O(1/\sqrt r)$ by subsequence compactness of the window parameters and the preceding proof. Thus the residual entropy fraction stays bounded below. For $k\ge k_0$ the last-link estimate from the subcritical proof gives $L=\gamma_r/r+O(r^{-2})$ with uniform remainder. We may take a common upper bound of this form, since the pair interaction is still $K/r$. The product of the remaining conditional factors through $j>k_0$ is bounded below by
\[
 \frac{r-j}{r-k_0}\,
 \frac{1-(r-k_0-1)L}{1-(r-j-1)L}.
\]
The numerator of the last ratio is comparable to $r^{-1/2}$ and its denominator to $j/r$. This proves \eqref{allret}.
\end{proof}

\begin{corollary}[Random deletion and conditional refill]\label{slowfast}
In the critical window the optimal entropy loss guaranteed uniformly in the field for the down-up chain on counts has order $r^{-3/2}$ per step.
\end{corollary}
\begin{proof}
Apply \eqref{allret} at $j=r-1$ and use data processing for the refill. Conversely the chain is the product of the deletion operator and its adjoint. For the centred sum of the attaining scores, the Rayleigh quotient is at least the right hand side of \eqref{trial} at $j=r-1$. Perturb the stationary density along that sum. The limiting entropy ratio is at least the square of the Rayleigh quotient, by Cauchy--Schwarz. Its deficit is $O(r^{-3/2})$.
\end{proof}

\subsection{Measurable interactions and the Ptolemy constant}

Let $\xi$ be any probability measure. For a bounded symmetric measurable kernel $K$ consider the law
\[
 \frac1{Z}\exp\left(\frac1r\sum_{a<b}K(x_a,x_b)\right)
 \prod_{a=1}^r \nu(dx_a),\qquad \nu\ll\xi .
\]
The field is the choice of $\nu$. Use exchangeable alternatives, with the first $j$ letters as the report. Define
\[
 \gamma=\sup\left\{\int K(x,y)v(x)v(y)\,d\xi(x)d\xi(y):
                \int v\,d\xi=0,\ \int|v|\,d\xi\le1\right\}.
\]

\begin{theorem}\label{meas}
The conclusions for the entropy coefficients and the deletion and refill chain in Theorem~\ref{windowth} and Corollary~\ref{slowfast} hold on these spaces, allowing the reference measures and kernels to vary and using a common essential bound.

In particular, let $d$ satisfy \eqref{pt} on almost every independent quadruple, with $|\log d|\le D$ almost everywhere. For the product of the pair factors $d^{q_r}$ at
\[
 q_r=\frac{4}{r\log 2}\left(1+\frac{b}{\sqrt r}\right)
 \quad\text{one has}\quad
 \limsup_{r\to\infty}\sqrt r\sup_\nu\eta_1\le C(b).
\]
The bound is sharp even for distances on an atomless space, with $D=(\log 2)/4$.
\end{theorem}
\begin{proof}
For the upper bound, a violating sequence could be approximated one rank at a time by finite partitions. We give the details since the error must be small even for a nearly singular field. Replace $K$ by its conditional means on pairs of cells. These kernels have no greater $\gamma$ by averaging $v$ on cells. They approximate $K$ in $L^1(\xi^2)$ since finite unions of measurable rectangles approximate product events. The energy of any fixed test $v$ converges by boundedness and absolute continuity, so the partitions can also approximate $\gamma$ within $r^{-3}$.

At fixed $r$ the change in the law tends to zero in total variation for any chosen $\nu$. One may use bounded positive symmetric tilts for alternatives and bounded tests of output divergence, by the argument in Proposition~\ref{general}. Approximate the tilt and test in product measure by functions of the cells, symmetrizing the tilt. Refinements preserve the energy approximation by conditional averaging and the preceding convergence argument. Both input divergence and the tested output value can thus be approximated with arbitrarily small errors relative to the chosen positive input divergence. The cell law is \eqref{mf} after modifying the field, with the diagonal correction absorbed there. Null cell probabilities are limits of positive ones. This proves the upper estimates, including the lower estimate for the loss.

For attainment take a unit $L^1$ test $v$ of energy at least $\gamma-r^{-3}$, put $dp=|v|\,d\xi$ and $\sigma=\operatorname{sign}v$. Use $\nu$ proportional to $e^{-Kp}p$, where $(Kp)(x)=\int K(x,y)\,dp(y)$. Approximate $K$ now in $L^1(p^2)$ with the sign fixed on every cell. The first two moments of the empirical sign average can be approximated within $r^{-3}$ using this prescription for the field on both spaces. The cell energy of the sign is unchanged and the cell maximum is at most $\gamma$, since cell densities with respect to $p$ give admissible densities with respect to $\xi$.

On these cells use $g$ from \eqref{stein} with $h=\log p-Kp$. Omitting the diagonal term in the word law changes the one-position conditional probabilities by a relative $1+O(1/r)$, which is already allowed throughout that proof and the proof of Theorem~\ref{windowth}. The largest eigenvalue of $T$ is within $r^{-3}$ of $\gamma$. By the fixed gap on the orthogonal complement its oriented unit eigenvector differs from $\sigma$ by $O(r^{-3/2})$ in $L^2(p)$. Both scores are bounded, so $d_r\to0$ and $a_r\to-b$. The sign therefore realizes the limiting variance. The trial in \eqref{trial} and the adjoint argument for the refill apply unchanged to symmetric functions of the word.

Finally set $K_0=4\log d/\log 2$. For a unit test $v$ draw labels independently in two groups with laws $2v_+\,d\xi,2v_-\,d\xi$. Apply Corollary~\ref{quartet} to distinct indices with uniform weights in each group. As the sizes tend to infinity, the product of the two within-group averages of $d^t$ is bounded by $2^t$ times the squared cross average. This follows by the bounded second moment argument of Proposition~\ref{general}. Differentiate at $t=0$ from the right. The two within-group expectations of $\log d$ minus twice the cross expectation sum to at most $\log 2$. Thus $\gamma(K_0)\le1$. For $(1+b/\sqrt r)K_0$ take subsequences of the window parameter. Finite limits are at most $b$ and $C$ is increasing. At limit $-\infty$ the last-link bound $\gamma/r+O_D(r^{-2})$ and \eqref{down} give $o(r^{-1/2})$ by the same finite approximation. Two equal atomless groups with within-group distance $2^{1/4}$ off the diagonal and cross distance $2^{-1/4}$ attain equality. Set the diagonal to zero. The triangle inequality and \eqref{pt} hold, and the sign test attains $\gamma(K_0)=1$.
\end{proof}

\section{The same sharp constant for log-concave generating polynomials}\label{priors}

The product assumption used in \eqref{stein} can be removed. One can also change the distribution of the field that produces the interaction. The reason is a trace bound. If one coordinate accounts for nearly all the variance allowed by a one-particle observation, the other coordinates have little influence on its marginal density.

Let $N$ be a random vector of nonnegative integer counts with $\sum_i N_i=r$. Denote its law by $\rho$ and its generating polynomial by $F$. For vectors $v_i$ in the Euclidean unit ball put $S=\sum_i N_i v_i$. Consider
\begin{equation}\label{priorlaw}
 \mu(N)\propto \rho(N)\exp\{h\cdot N+\lambda |S|^2/(2r)\}.
\end{equation}
The observations are again uniform samples without replacement from the counts. We allow the more general law
\begin{equation}\label{latent}
 \mu(N)\propto \rho(N)e^{h\cdot N}
 \int \exp\{y\cdot S-r|y|^2/(2\lambda)\}\,\omega(y)\,dy,
\end{equation}
where $\omega$ is any log-concave function of positive integral against the Gaussian, possibly the indicator of a convex region. Taking $\omega=1$ gives \eqref{priorlaw}. In particular, the interaction in the theorem need not be quadratic in the counts.

\begin{theorem}\label{allpriors}
Suppose $\sqrt r(\lambda-1)\to b$. Over all homogeneous $F$ log-concave on the positive orthant, all fields, all such vectors in arbitrary dimensions and all $\omega$ in \eqref{latent},
\[
                  \sqrt r\sup\eta_1(\mu)\longrightarrow C(b).
\]
Equivalently, the best uniform fractional log-concavity parameter is asymptotic to $1/(C(b)\sqrt r)$. If the nonzero coordinate derivatives of all orders are also log-concave, the worst ratios satisfy
\[
 \sup\eta_j\sim C(b)j/\sqrt r\quad (1\le j=o(\sqrt r)),
 \qquad 1-\sup\eta_j\asymp\frac{r-j}r\frac{\sqrt r}{\sqrt r+j}
 \quad (1\le j<r).
\]
This includes all Lorentzian priors and hence every matroid basis law with external fields. Within matroid basis laws alone the same sharp constant and orders hold.
\end{theorem}

\begin{proof}
\proofstep{A Gaussian representation}
Put $\epsilon=r^{-1/4}$ and $\beta_r=(1-1/\lambda)/\epsilon^2\to b$. Write $W=-\log\omega$. Given the counts, reweight the Gaussian of mean $\lambda S/r$ and covariance $(\lambda/r)I$ by $\omega$. The marginal density of the resulting field $Y$ is proportional to $e^{-U}$ with
\[
 U(y)=W(y)+r|y|^2/(2\lambda)-\log \E_\rho\exp(h\cdot N+y\cdot S).
\]
We may take $W$ smooth convex with bounded Hessian, with no uniform bound in the sequence. Replace it by the infimum of $W(x)+n|x-y|^2/2$ over $x$, then smooth at a vanishing scale. An affine lower bound on $W$ provides domination. This approximates all the finitely many weights at a fixed rank, and one can choose the accuracy separately at each rank. Given $Y=y$ we have simply changed the field on $\rho$. Use subscript $y$ for this conditional law. Let $p=p_y=\E_y N/r$ and put
\[
 m=\E_y S/r,\quad H=\sum p_i v_iv_i^\top,\quad
 A=\nabla_y m=\Cov_y(S)/r.
\]
The Hessian test for $\log F$ gives $\Cov_y(N)/r\preceq\diag(p)-pp^\top$ by first centring each score. Thus
\begin{equation}\label{smalltrace}
 0\preceq A\preceq H-mm^\top,\qquad \Tr H\le1,\qquad
 I-A\succeq |m|^2 I .
\end{equation}
For the last assertion use $\|A\|_{\rm op}\le\Tr A$. These estimates hold at every $y$.

We shall work in the variable $Z=(Y-\E Y)/\epsilon$ and write $V$ for its potential. Thus
\[
 \nabla^2 V=\epsilon^{-2}(I-A)-\beta_r I+\epsilon^2\nabla^2 W(Y) .
\]
The law of $Z$ and every restriction of its density to an affine subspace satisfy
\begin{equation}\label{slicels}
 \operatorname{Ent}(f^2)\le C\int |\nabla f|^2,\qquad
 \Var f\le C\int |\nabla f|^2 ,
\end{equation}
with respect to the corresponding normalized densities, with a constant depending only on a bound for $|\beta_r|$. Indeed in a unit direction $u$ the derivative of $u\cdot m$ is at most $1-(u\cdot m)^2$. Integration of the derivative of the inverse hyperbolic tangent gives an increment at most $2\tanh(t/2)$ over an interval of length $t$. Along such an interval the excess of $U$ above its initial tangent is at least
\[
 r[t^2/(2\lambda)-4\log\cosh(t/2)].
\]
Here $t^2/2-4\log\cosh(t/2)\ge c\min(t^4,t^2)$, by expansion and strict positivity. At $t=\epsilon s$ this implies that $V-|z|^2/2$ lies above each of its tangent planes minus a bounded constant, for large $r$. The supremum of those planes is a convex function differing by a bounded amount. This works also on each slice.

For clarity, a potential with Hessian at least $I$ gives the first inequality with constant two. Under the diffusion with generator $\Delta-\nabla V\cdot\nabla$, the derivative of the flow contracts by $e^{-t}$. Thus the Fisher information $\int|\nabla g|^2/g$ decreases at least by the factor $e^{-2t}$ by Cauchy--Schwarz. Integrate the entropy derivative, which is minus this information, starting at $g=f^2$. Synchronous coupling with a stationary start gives convergence for bounded smooth positive tests bounded away from zero. Smooth the convex summand by infimal convolution with increasing quadratic penalties and then mollification. A common affine lower bound gives domination in the limit. Truncation extends the inequality, and a bounded potential change costs at most the exponential of its oscillation by minimizing the mean of $g\log(g/a)-g+a$ over $a>0$. Linearization gives the variance bound. Applying the first inequality to exponentials and integrating the derivative of the scaled log moment generating function gives Gaussian tails about the mean for every Lipschitz function, with variance proxy $C$ times its squared Lipschitz constant.

\proofstep{Which scores can have a large variance?}
In this proof all limits are along arbitrary sequences of data. Put $\bar p=\E p_Y$. Take any score $f$ with $\E_{\bar p} f=0$, $\E_{\bar p} f^2=1$. Set
\[
 g(y)=\sum p_i f_i,\qquad c(y)=\sum p_i f_i v_i,\qquad G(Z)=g(Y)/\epsilon.
\]
Write $B_y=\diag(p)-pp^\top-\Cov_y(N)/r\succeq0$. For a vector $a$, with $v a$ denoting the column $(v_i\cdot a)_i$, one has
\begin{equation}\label{missing}
 a\cdot\nabla_ZG=a\cdot(c-gm)-f^\top B_y(v a),\qquad
 |f^\top B_y(v a)|^2\le \E_p f^2\,a^\top(I-A)a.
\end{equation}
Also $|\nabla_ZG|^2\le\E_p f^2$ by conditional covariance. More generally the sum of squared $y$-gradients of the components of $\sum p_i w_i$ is at most $\sum p_i |w_i|^2$, by applying the same bound to each component. By \eqref{slicels}, $G$ is bounded in $L^2$, and
\[
 \E|c-\E c|^2+\E\|H-\E H\|_{\rm HS}^2=O(\epsilon^2).
\]
The subscript denotes the Hilbert--Schmidt norm. In particular, these estimates are uniform even for $f$ supported on labels of vanishing probability.

Use $L=\Delta-\nabla V\cdot\nabla$ and solve $-Lh=G$. Integration by parts twice gives
\begin{equation}\label{bochner}
 \E G^2=\E\|\nabla^2 h\|_{\rm HS}^2+
             \E(\nabla h)^\top\nabla^2 V\nabla h .
\end{equation}
Here and below the identity also applies to the conditional densities on slices. To justify it, the Poincar\'e inequality gives the centred weak solution by the Hilbert space representation theorem, with $\E|\nabla h|^2\le C\E G^2$. The smooth positive density gives local Sobolev regularity by the Laplace equation $\Delta h=\nabla V\cdot\nabla h-G$. Multiply by smooth cutoffs on balls of radii $R,2R$ with derivatives of orders $R^{-1},R^{-2}$. For each fixed problem the Hessian of $V$ is bounded, so the cutoff functions times $h$ converge in the graph norm of $L$ by the product rule and square integrability of $h,\nabla h$. Smooth approximation on compact sets and the integrated identity for differences then give \eqref{bochner}.

It follows that
\[
 \E\|\nabla^2 h\|_{\rm HS}^2=O(1),\qquad
 \E(\nabla h)^\top(I-A)\nabla h=O(\epsilon^2).
\]
In particular $|\nabla h|^2$ is uniformly integrable by the entropy bound in \eqref{slicels}. Using \eqref{missing}, first with $a=\nabla h$ and then testing the equation for $h$ with the coordinates of $Z$, gives
\begin{equation}\label{reduceprior}
 \E G^2=\E(\nabla h\cdot\nabla G)=(\E c)\cdot\E\nabla h+o(1)
       =(\E c)\cdot\E[ZG]+o(1).
\end{equation}
Indeed $g$ has $L^2$ norm $O(\epsilon)$, and the error from $B_y$ costs $O(\epsilon)$ by Cauchy--Schwarz.

If the top eigenvalue of $\E H$ stays below one by a fixed amount, then $\E|\nabla h|^2=o(1)$. To see this, replace $H$ by $\E H$ in the quadratic form using concentration and uniform integrability, and use $A\preceq H$. Thus $\E G^2=o(1)$. Otherwise pass to a subsequence where the top eigenvalue tends to one and take its unit eigenvector $e$. The trace bound forces the remaining eigenvalues to tend to zero. The same argument shows that the perpendicular part of $\nabla h$ tends to zero in $L^2$. Since $|\E c|\le1$, \eqref{reduceprior} gives
\begin{equation}\label{onesoft}
                  \E G^2\le\Var(e\cdot Z)+o(1).
\end{equation}
The conditional variance of $f\cdot N/r$ given $Y$ averages at most $1/r$. Thus \eqref{exact}, whose proof applies to any all-field family, reduces the problem to the marginal variance in \eqref{onesoft}.

\proofstep{Curvature after integrating the other coordinates}
Write $Z=se+z$ with $z\perp e$. Let $e^{-\phi(s)}$ be the normalized marginal density of $s$, and use $\E_s$ for the conditional average on the slice. Put $J=\Tr((I-ee^\top)H)$. Then $0\le J\le1$, $\E J=o(1)$ and $J$ is $\epsilon$-Lipschitz in $Z$ by the gradient bound with $w_i=|v_i-(v_i\cdot e)e|^2$.

On the slice solve $-L_s u=\partial_e V-\E_s\partial_e V$ with its conditional diffusion generator, and put $w=-\nabla_z u$. Differentiating the integral and using \eqref{bochner} gives
\begin{align}
 \phi''(s)&=\E_s\partial_{ee}V-\Var_s(\partial_e V),\nonumber\\
 \phi''(s)&=\E_s\left[(e+w)^\top\nabla^2 V(e+w)+
                       \|\nabla_z w\|_{\rm HS}^2\right].\label{marginal}
\end{align}
Indeed the cross term in the second expression is minus twice the conditional variance, and the terms quadratic in $w$ and its derivatives restore it once. If the perpendicular space is zero take $w=0$.

\proofstep{Controlling the perpendicular second moments}
The marginal laws have uniform Gaussian tails by \eqref{slicels}. Pass to a weak limit with convergence of second moments and suppose it is not a point mass. We show that $\E_sJ=o(1)$ uniformly on each compact subinterval of the interior of the convex hull of its support. A pointwise estimate is important here, since $\omega$ in \eqref{latent} can concentrate on a thin convex region.

Here is the needed comparison of slices. Let $\widetilde V$ be the strongly convex approximation to $V$ used in \eqref{slicels}. Adjust its additive constant to normalize the density. It differs from $V$ by at most a constant. Its marginal potential $\widetilde\phi$ is convex and for any $s,t$ there is a coupling $(X,X')$ of its perpendicular conditional laws such that
\[
 \widetilde\phi((s+t)/2)
 \le \tfrac12(\widetilde\phi(s)+\widetilde\phi(t))
            -\tfrac18\E|X-X'|^2 .
\]
Indeed map the first conditional density to the second by successive increasing quantile maps of the coordinates, conditioning on the earlier ones. The resulting triangular map $T$ has positive diagonal derivatives and the product of these derivatives is the ratio of the two normalized densities at $x,T(x)$, by one-dimensional substitution. In the midpoint integral substitute $(x+T(x))/2$. Its diagonal Jacobian product is at least the square root of that ratio by arithmetic-geometric mean. Strong convexity bounds the midpoint density below by the geometric mean of the endpoint densities times $\exp(|x-T(x)|^2/8)$. Integrate and use Jensen. These substitutions need only the derivatives in the coordinate being changed, by successive integration from the last coordinate. The densities are positive and continuous with Gaussian domination.

On compact intervals strictly inside the stated hull, $\widetilde\phi$ is uniformly bounded. Two separated intervals of positive limiting mass on either side give points of bounded upper potential by density comparison. Convexity interpolates the bound. A value tending to minus infinity on any compact set would give a subinterval of diverging density by interpolation toward the more distant point. This lower bound on every compact also excludes atoms, including at the endpoints. Thus the coupling above has bounded quadratic cost for the slices in an interior compact interval. The two conditional expectations of $J$ for the approximating law differ there by $O(\epsilon)$ by Lipschitz continuity. On an interval of positive limiting mass their infimum is $o(1)$ since $\E J=o(1)$ and the densities are comparable. Enlarging the compact interval if necessary and comparing conditional densities proves the assertion for $\E_sJ$.

For large ranks $\E_s J\le1/4$. By \eqref{slicels}, $\Pr_s(J>1/2)\le C\exp(-c/\epsilon^2)$. For any vector field $w$ on the slice this implies
\[
 \E_s[|w|^2\mathbf1_{\{J>1/2\}}]\le
 C\epsilon^2\big(\E_s\|\nabla_z w\|_{\rm HS}^2+\E_s|w|^2\big).
\]
Apply the entropy variational inequality to $|w|^2$ with test $c\mathbf1_{\{J>1/2\}}/(2\epsilon^2)$ and then \eqref{slicels}. On the complementary event, $A$ on the perpendicular space has norm at most $J$ and its cross column has length at most $\sqrt J$ by positivity. Hence
\[
 (e+w)^\top(I-A)(e+w)\ge |w|^2/4-4J .
\]
Put $D_s=\E_s[(e+w)^\top(I-A)(e+w)]$ and $R_s=\E_s\|\nabla_z w\|_{\rm HS}^2$. We conclude
\[
 \E_s|w|^2\le C(D_s+\E_sJ+\epsilon^2 R_s),\qquad
 \phi''\ge\epsilon^{-2}D_s+R_s-\beta_r(1+\E_s|w|^2).
\]
Absorb the term with $\E_s|w|^2$ into the two nonnegative terms. Uniformly on every compact interior interval we obtain
\begin{equation}\label{margbound}
 \phi''\ge (1-O(\epsilon^2))(\epsilon^{-2}D_s+R_s)-\beta_r-o(1),
 \qquad D_s\ge \E_s|m|^2 .
\end{equation}
The last inequality uses \eqref{smalltrace} and $|e+w|\ge1$. The coefficient one here is needed for the sharp constant.

\proofstep{Comparison on a line}
The potentials $\phi$ are locally bounded in the interior by comparison with $\widetilde\phi$. Their second derivatives are bounded below by \eqref{margbound}. By convexity after addition of a fixed quadratic, their first derivatives are bounded on smaller compact intervals and the potentials converge locally uniformly along a subsequence. In particular $\int D_s\,ds=O(\epsilon^2)$ on each such interval. Put $a_r(s)=\E_s[e\cdot m]/\epsilon$. Its local square integrals are bounded, and differentiation using the slice equation gives
\[
 a_r'(s)=\E_s[e^\top A(e+w)],\qquad
 |1-a_r'(s)|\le\sqrt{D_s}
\]
by Cauchy--Schwarz for $I-A$. Thus $a_r(s)\to s+a$ locally uniformly along a subsequence for a single real $a$. In the distributional sense the limiting potential satisfies $\phi_\infty''(s)\ge (a+s)^2-b$. After translating by $a$ the density therefore has the form
\begin{equation}\label{convexreweight}
             e^{-t^4/12+bt^2/2}l(t)
\end{equation}
with $l$ log-concave, allowed to vanish outside an interval. Its variance is at most $C(b)$. Indeed choose the exponential tilt of the quartic density having the same mean, which exists by strict increase and the two infinite end limits of the tilted mean. The ratio of \eqref{convexreweight} to this tilt is log-concave. Thus the difference of normalized densities is positive on an interval and nonpositive outside it. Unless the densities agree, equality of the means and masses forces two finite crossings. Integrate their difference against the monic quadratic vanishing at the crossings to compare second moments. The two-copy calculation in Theorem~\ref{windowth} bounds the tilted variance by $C(b)$.

\proofstep{All sample sizes and sharpness}
For $0\le\lambda<1$, direct strong convexity of $U$ gives the variance bound $\Var g(Y)\le\lambda/[r(1-\lambda)]$ since $\E|\nabla_y g|^2\le1$. Adding the conditional contribution gives $\eta_1\le1/[r(1-\lambda)]$. At zero use the original Hessian bound. With $m$ letters remaining the prior is a coordinate derivative up to normalization, the coupling is $\lambda m/r$ and $\omega$ is multiplied by the exponential of the observed linear score, which preserves log-concavity. Through $k_0=\lceil A_0\sqrt r\rceil$ observations use the uniform critical upper bound as in Theorem~\ref{windowth}. Thereafter the product of the residual fractions is at least
\[
 \prod_{m=r-j+1}^{r-k_0}\left(1-\frac1{m(1-\lambda m/r)}\right).
\]
For $A_0$ sufficiently large this is comparable to $(r-j)\sqrt r/(rj)$ for $j>k_0$. Indeed the summands subtracted from one are $1/m+\lambda/(r-\lambda m)$, are bounded away from one and have bounded sum of squares. Summing the two harmonic terms and exponentiating gives the comparison. For $j=o(\sqrt r)$ sum the sharp one-step bounds. The two-group law \eqref{ising}, with $v_i$ the signs, gives all the matching lower examples already on uniform matroids. The finite-population factor tends uniformly to one, so its limiting sign variance is the same as for the binomial by the quartic calculation. Apply \eqref{trial}.
\end{proof}

\subsection{Classification of all critical fluctuations}

\begin{theorem}\label{fluct}
In Theorem~\ref{allpriors} let $I$ be a uniformly sampled label and take any fixed number $d$ of scores, written as a column $f_i\in\mathbb R^d$ at label $i$. Assume $\Cov(f_I)\preceq I_d$ under the interacting law. The possible subsequential limits of
\[
            r^{-3/4}\sum_i f_i(N_i-\E N_i)
\]
are precisely
\begin{equation}\label{limitlist}
     u(T-\E T),\qquad |u|\le1,\qquad
     \Pr(T\in dt)\ \propto\ e^{-t^4/12+bt^2/2}l(t)\,dt ,
\end{equation}
where $l$ is log-concave and the displayed integral is finite and positive. Second moments converge along each convergent subsequence. Every law on this list occurs for a two-variable Lorentzian polynomial with the pure quadratic interaction \eqref{priorlaw}. It also occurs with a uniform matroid prior and a log-concave field weight in \eqref{latent}.

Thus every nonconstant limit is supported on a line. Attaining variance $C(b)$ in any unit direction forces the unweighted quartic density on that line, and the one-site scores projected onto the attaining direction, after centring, approach two equiprobable signs in squared mean under a coupling.
\end{theorem}
\phantomsection\label{proof:fluct}\begin{proof}
Use the notation of the preceding proof for a scalar score with variance at most one. If the top eigenvalue stays below one, the limit is zero. Otherwise write $\kappa=e\cdot\E c$. Apply the same Poisson equation argument to $G-\kappa s$ in place of $G$. Its second moment is bounded by \eqref{slicels}. The perpendicular gradient of the solution still tends to zero in $L^2$. Consequently
\[
 \E(G-\kappa s)^2=(\E c-\kappa e)\cdot\E\nabla h+o(1)=o(1).
\]
All error bounds are uniform over the scalar scores. The conditional variance given $Y$ contributes at most $r^{-1/2}$ on the displayed fluctuation scale. Applying this argument to each coordinate gives the same $s$ for all of them, with a column of slopes of norm at most one by Cauchy--Schwarz in every direction. Pass to a subsequence on which these slopes converge. The marginal calculation leading to \eqref{convexreweight} proves necessity and convergence of second moments, including when $s$ collapses to zero. Approximation of nonsmooth weights can be chosen to preserve these laws and moments to arbitrarily small error at each finite rank.

The two variance comparisons following \eqref{convexreweight} give equality in the final bound only if the reweighting is constant almost everywhere. Indeed the quadratic comparison is strict for differing densities, and the two-copy comparison is strict for nonzero tilt. Equality also requires $|\kappa|\to1$ for the attaining score. Since $\kappa$ is its covariance with the bounded variable $e\cdot v_I$, equality in the limit forces the latter to have vanishing mean and second moment tending to one. The centred score is within $o(1)$ in $L^2$ of this variable up to sign. Rounding to the nearer sign, then correcting the vanishing imbalance, proves the claim.

To realize the list let $k$ be the number of positive signs. Use as prior weights
\[
                 \binom{r}{k}l((2k-r)/r^{3/4}).
\]
The support is an interval for all sufficiently large $r$. After division by the binomial coefficients the weights are log-concave on the lattice. Each quadratic derivative therefore has nonpositive determinant by the middle log-concavity inequality, proving Lorentzianity. Use $v_\pm=\pm1$, $f_\pm=\pm u$ and $\lambda=1+b/\sqrt r$. Stirling's formula with $t=(2k-r)/r^{3/4}$ gives \eqref{limitlist}. An exponential of an affine function majorizes $l$ by a supporting line to its logarithm at an interior point. On $|2k-r|\le r/2$ the entropy series therefore gives an integrable bound $C\exp(C|t|+C t^2-t^4/12)$ for the rescaled summands. Outside that range the total is exponentially small. Endpoint discontinuities of $l$ do not affect the Riemann sums.

Alternatively take a uniform matroid with the two groups in \eqref{ising} and $\omega(y)=l(y/\epsilon)$. The field density at $y=\epsilon t$, up to a constant and a uniform relative factor $1+o(1)$ from sampling without replacement, is
\[
              l(t)\exp\{r\log\cosh(\epsilon t)-r\epsilon^2t^2/(2\lambda)\}.
\]
The expansion of $\log\cosh$ gives the same limit. Domination follows from $x^2/2-\log\cosh x\ge c\min(x^4,x^2)$. Given this field the sign average differs from $\tanh(\epsilon t)$ by $O_{L^2}(r^{-1/2})$ by the same uniform density comparison with independent signs. Thus the two constructions realize the same limits.
\end{proof}

\begin{corollary}\label{continuum}
The upper bounds and the necessary form of the fluctuation limits hold also for exchangeable $r$-tuples on a probability space when the prior counts of every finite measurable partition have log-concave generating polynomial. Use the derivative hypothesis on these polynomials for the conclusions about all sample sizes. The marks may be measurable unit-ball-valued functions in arbitrary finite dimension and the initial one-body tilt may be any bounded positive function.
\end{corollary}
\begin{proof}
For fixed $r$ first use simple marks and tilts. Passing to finer partitions leaves the interaction a function of the cell counts. Bounded symmetric density tilts of the law and output tests can be approximated by cell functions as in Theorem~\ref{meas}. For general marks approximate by simple unit-ball-valued maps. The Gaussian factor times an exponential of at most linear growth dominates the field integral at fixed rank. This proves the entropy assertion by total variation and tested divergence. For the fluctuation statement approximate each score in the one-site $L^2$ norm, first by bounded functions. The squared error of the sum is bounded by $r^2$ times the one-site squared error by Cauchy--Schwarz. At fixed rank all required bounded moments then converge with the interaction. Divide the scores by $1+o(1)$ if necessary to enforce the covariance bound before passing to the sequence.
\end{proof}

\section{What the entire sample reveals at the critical scale}\label{posterior}

The order estimates change at $j\asymp\sqrt r$. On this scale a list of labels may have an arbitrarily large alphabet. We show that one real statistic recovers the conditional mean of every bounded observable of the counts, with an error uniform over the observables. In the limit the observation is a Gaussian measurement of the critical fluctuation.

\begin{figure}[!htb]
\centering
\begin{tikzpicture}[>=Latex,font=\small,line join=round,line cap=round]
\foreach \x/\z/\cc in {0/-1/rust,4.95/0/teal,9.9/1/blue}{
 \begin{scope}[xshift=\x cm]
 \draw[->,muted](-2.12,0)--(2.15,0)node[below]{$u$};
 \draw[muted!55](0,-.08)--(0,2.15);
 \draw[muted,dashed,domain=-3.4:3.4,samples=104]plot({.59*\x},{1.97*exp(.5*\x*\x-\x*\x*\x*\x/12-.75)});
 \draw[very thick,\cc,domain=-3.4:3.4,samples=104]plot({.59*\x},{1.97*exp(\z*\x-\x*\x*\x*\x/12-abs(\z)*1.081687)});
 \node at (0,2.6){$x=\z$};
 \foreach \s in {-2,2}{\draw[muted](.59*\s,.04)--(.59*\s,-.04)node[below]{$\s$};}
 \end{scope}}
\node at (4.95,-1.02){$\displaystyle
 e^{u^2/2-u^4/12}\ \times\ e^{xu-u^2/2}\ \propto\ e^{xu-u^4/12}$};
\end{tikzpicture}
\caption{At $b=t=1$ a sample of size $\sqrt r$ cancels the positive quadratic term in the limiting density of the split law. The dashed curve is the prior, and each solid curve is the posterior for a reported score $x$. Heights are scaled to a common peak. Formula~\eqref{fullposterior} shows why retaining every label gives the same limiting conditional means.}\label{observationfig}
\end{figure}

\begin{theorem}\label{experiment}
Consider either of the following models.
\begin{enumerate}[label=(\roman*)]
\item The bounded matrices of Theorem~\ref{windowth}, with arbitrary fields.
\item The laws \eqref{latent} of Theorem~\ref{allpriors}, with log-concavity after all coordinate derivatives.
\end{enumerate}
There are deterministic uniformly bounded one-label scores $a_i$ of one-site mean zero with the following property. Write $I_1,\ldots,I_r$ for the random ordering, $\epsilon=r^{-1/4}$ and
\[
 T_r=r^{-3/4}\sum_{i}a_i N_i,\qquad
 X_j=\epsilon\sum_{u\le j}a_{I_u},\qquad t_j=j/\sqrt r .
\]
For every fixed $0<d<D<\infty$, uniformly over $d\le t_j\le D$,
\begin{equation}\label{fullposterior}
 \sup_{|F(N)|\le1}
 \E\left|\E[F\mid I_1,\ldots,I_j]-
 \left.\frac{\E[F\exp(xT_r-t_jT_r^2/2)]}
            {\E[\exp(xT_r-t_jT_r^2/2)]}\right|_{x=X_j}\right|\longrightarrow0 .
\end{equation}
The expectations in the quotient use the original law. The supremum is outside the mean absolute error.

Along every subsequence one can extract a further subsequence on which either every count observable bounded by one has vanishing mean absolute change under observation, uniformly as in \eqref{fullposterior}, or
\[
 (T_r,X_j)\ \Longrightarrow\ (T,tT+\sqrt t\,Z_0),
 \qquad t_j\to t>0 ,
\]
with $Z_0$ a standard normal independent of $T$. The centred variable $T$ is a translation of a variable with density \eqref{convexreweight}. In model \textup{(i)} the additional factor, after translation, can be taken to be an exponential of a concave quadratic or affine function. In model \textup{(ii)} every such log-concave factor is possible.
\end{theorem}

\begin{proof}
\proofstep{One observation given a prefix}
Let $\mathcal F_k$ record the first $k$ labels, and use $\E_k$ for conditional expectation. Here $N$ is the vector of type counts also in (i). In model (ii) take $a_i=e\cdot(v_i-\E v_{I_1})$, where $e$ is a top unit eigenvector of the original $\E H$. If the mark space is trivial take zero. In model (i) take the top eigenfunction from the proof of Theorem~\ref{windowth} at a minimizing $p$, centred at the one-site mean. Set it to zero when the top eigenvalue is below $1/2$. This choice is bounded by the kernel bound and the eigenvector equation. The sign can be chosen arbitrarily.

For each prefix let $p_k$ denote the next-label law, and let $\overline f$ be the empirical average of $f$ over the remaining positions. Define
\[
 B_k=\epsilon^{-2}\sup\{\Var_k\overline f:
     \E_{p_k} f=0,\ \E_{p_k} f^2=1,\ \E_{p_k}fa=0\}.
\]
An empty supremum is zero. We need $\E B_k=o(1)$ uniformly for $k\le D\sqrt r$. Without the orthogonality condition the corresponding quantity is bounded by a constant, by the conditional versions of the critical bounds. Indeed the remaining size is $r-k$, the interaction is multiplied by $(r-k)/r$, and the window parameter stays in a bounded interval. For (ii) the same log-concavity hypotheses hold for the new prior and field weight.

In model (ii) the conditional second moment matrix $\E_{p_k}v_iv_i^\top$ differs from the original $\E H$ by $o(1)$ in mean square Hilbert--Schmidt norm. To see this, the empirical average of $v_iv_i^\top$ over the entire sample has variance in this norm at most $C/\sqrt r$ by the one-site variance bound, applied to the entries and summed. Removing the prefix costs $O(k/r)$ in norm. Take the conditional expectation. If the original top eigenvalue stays below one by a fixed amount then the conditional one does too with probability tending to one. Otherwise pass to a subsequence where it tends to one. The conditional top direction converges in probability to $e$ up to sign by the trace bound. In the Poisson equation calculation \eqref{reduceprior} the component of $\E c$ on this direction is $o(1)$ for every score orthogonal to $a$ under $p_k$. This proves the assertion by boundedness and the sequential form of that calculation.

For model (i) any conditional stationary vector $p'$ satisfies the original fixed point equation up to an additive $O(k/r)$ in each log weight, uniformly in the prefix. With $u=\|p'-p\|_1$, the two-divergence comparison used in \eqref{stein} gives
\[
                  u^2+u^4/12\le\gamma_r u^2+O(k/r)u .
\]
Thus $u=o(1)$ and $p'_i/p_i=1+o(1)$ uniformly by the exponential formula. In ordinary Euclidean coordinates the centred operator is the matrix with entries $\sqrt{p_i}K_{ij}\sqrt{p_j}$ compressed perpendicular to $\sqrt p$. Both this matrix in Hilbert--Schmidt norm and the orthogonal projection in operator norm change by $o(1)$. The conditional label probabilities are $p'_i(1+O(\epsilon))$ by \eqref{stein} and the estimates after \eqref{perp}. Hence a top eigenvalue approaching one again has the original direction up to $o(1)$ in the weighted norm and sign. Use \eqref{perp} and the score expansion following it. A fixed gap gives $o(1)$ even without orthogonality. This proves the claim for $B_k$.

Pass to a subsequence where either the original top value has a fixed gap or it tends to one. In the first case the conditional bound without orthogonality tends to zero in expectation, uniformly through $D\sqrt r$. For $|F|\le1$, the squared norm of $\E_{k+1}F-\E_k F$ conditional on the prefix is the supremum of $|\Cov_k(F,\overline f)|^2$ over centred unit scores, by uniform sampling. Summing these squared increments gives $o(1)$. Also $T_r\to0$ in $L^2$ and $X_j$ is tight by sampling variance, giving \eqref{fullposterior}.

In the other case $\E a_{I_1}^2\to1$. For (i) this follows from the normalization at $p$. For (ii) we also need $\E(e\cdot v_{I_1})\to0$. If this fails then $m$ has a component bounded away from zero with probability tending to one along a subsequence, by \eqref{slicels} and $0\preceq A\preceq I$. In this case \eqref{smalltrace} and uniform integrability in \eqref{bochner} force every rescaled score variance to vanish. This argument also holds conditionally with probability tending to one, by concentration of the conditional first moment as for the second moment above. The preceding vanishing-increment argument applies. Thus we may assume $\E a_{I_1}^2\to1$. The same empirical variance argument for $a,a^2$ gives
$\Var_{p_k}a\to1$ in $L^1$ uniformly in $k$.

Put $M_k=\E_k T_r$, $\xi_{k+1}=a_{I_{k+1}}-\E_k a_{I_{k+1}}$. Then
\begin{equation}\label{increment}
 \E_k a_{I_{k+1}}
 =\frac{\epsilon M_k-X_k/(r\epsilon)}{1-k/r}
 =\epsilon M_k+O(\epsilon^2).
\end{equation}
The last bound uses bounded scores and $k=O(\sqrt r)$. For every bounded function $B$ of the counts, allowed also to depend on the prefix, projection onto $\xi_{k+1}$ gives
\begin{equation}\label{predict}
 \E_{k+1}B-\E_kB
   =\epsilon\Cov_k(B,T_r)\xi_{k+1}+e_{k+1}(B),
 \qquad \E_k e_{k+1}(B)=0,\quad \E e_{k+1}(B)^2=o(\epsilon^2).
\end{equation}
Indeed the part perpendicular to $\xi_{k+1}$ has conditional squared norm at most $\epsilon^2 B_k\|B\|_\infty^2$. The projection coefficient is $\epsilon\Cov_k(B,T_r)/[(1-k/r)\Var_{p_k}a]$ when the denominator is positive. The conditional variance of $T_r$ is uniformly bounded by the unprojected estimate. On the exceptional prefixes where $\Var_{p_k}a<1/2$ bound both terms directly in conditional $L^2$ by $C\epsilon\|B\|_\infty$. All errors are uniform for a fixed bound on $B$.

\proofstep{Removing the dependence on the order of the reports}
For $|F|\le1$ supported on $|T_r|\le L_0$ put
\[
 R_k(F)=\E_k[F\exp(-T_r X_k+t_kT_r^2/2)].
\]
Stop before a step if either $|X_k|$ or $|M_k|$ exceeds a fixed $K$. The probability of stopping through $D\sqrt r$ is $O_D(K^{-2})$ by the martingale maximal inequality for $M_k$ and $\epsilon\sum\xi_{u}$, and \eqref{increment}. The second moments of $T_r$ are bounded. Until stopping we have
\begin{equation}\label{linearstep}
 R_{k+1}(F)=(1-\epsilon M_k\xi_{k+1})R_k(F)+q_{k+1}+d_{k+1},
\end{equation}
where the $q$ are centred martingale differences with $\sum\E q_{k+1}^2=o(1)$ and $\sum\E|d_{k+1}|=o(1)$.

For the cancellation write $B=F\exp(-T_r X_k+t_kT_r^2/2)$, $a'=a_{I_{k+1}}$. Expand the exponential increment to get
\[
 \E_{k+1}B-\epsilon a'\E_{k+1}(BT_r)
 +\tfrac12\epsilon^2(1+(a')^2)\E_{k+1}(BT_r^2)+O_{K,L_0}(\epsilon^3).
\]
Apply \eqref{predict} to the three terms. The first-order random terms give precisely the multiplier in \eqref{linearstep}. After division by $\epsilon^2$, the conditional drift is, up to $o(1)$ in $L^1$,
\[
 -M_k\E_k(BT_r)-\Cov_k(BT_r,T_r)+\E_k(BT_r^2)=0.
\]
Here $\E_k(a'\xi_{k+1})$ and $\E_k[(a')^2]$ tend to one in $L^1$, and in \eqref{increment} the error on the stopped range is $O_K(\epsilon^3)$. The remaining centred terms have squared norms $o(\epsilon^2)$ by \eqref{predict} and boundedness. This proves \eqref{linearstep}.

Let $P_k$ be the product of these multipliers, starting at one, frozen at stopping. For fixed $K$, both its maximum and the maximum of its reciprocal are bounded in probability. Indeed the log product is a sum of martingale differences with bounded total variance plus a bounded remainder by Taylor expansion. Divide \eqref{linearstep} by $P_{k+1}$. With the reciprocal further stopped at a large bound, the sum of $q_{k+1}/P_k$ tends to zero in $L^2$. Replacing $P_k$ by $P_{k+1}$ costs $o(1)$ in mean by Cauchy--Schwarz and $\sum\epsilon^2=O_D(1)$. The drift sum vanishes as well. Consequently $R_j(F)=P_j\E F+o_{\Pr}(1)$ up to stopping, uniformly for bounded $F$ of the indicated support.

Apply this to $F\exp(xT_r-t_j T_r^2/2)$ on $|T_r|\le L_0$ and then take $x=X_j$. Finite grids in $[-K,K]$ suffice by the uniform derivative bound there, for fixed $L_0$. Use the same calculation with $F=1$ on the cutoff. The omitted conditional mass has expectation $O(L_0^{-2})$. The ordinary exponential factor on the right is at most $\exp(K^2/(2d))$, and its expectation is bounded below on this range by tightness of $T_r$. Dividing the two estimates, taking $L_0$ large at fixed $K$ and finally removing the stop proves \eqref{fullposterior} by boundedness.

\proofstep{The limiting observation}
Take any converging subsequence of $T_r$. Its possible limits follow from \eqref{drift} and the subsequent translation in (i), or Theorem~\ref{fluct} with score $a$ in (ii). In (ii) the slope for this specific score tends to one. In (i) the normalized projection also has limiting slope one. If the limit is a point mass \eqref{fullposterior} gives the first alternative. Otherwise the empirical score variance tends to one in probability. Given the counts, the mean of $X_j$ is $t_jT_r$. The characteristic function of the centred increment sum converges to $e^{-t u^2/2}$ at every real frequency $u$. Indeed sampling without replacement changes each next conditional mean and second moment from the empirical ones by $O(j/r)$ for these bounded scores. The first-order total error is $O(\epsilon j^2/r)=o(1)$ and the cubic Taylor remainder is $O(j\epsilon^3)=o(1)$. Iterating the conditional characteristic function comparison gives the asserted independent Gaussian noise. The constructions in Theorem~\ref{fluct} have the sign as their selected score and realize all the stated factors.
\end{proof}

\begin{corollary}\label{suff}
In either model, replacing the entire report by $X_j$ changes the output relative entropy by $o(1)$, uniformly for alternatives of density bounded by any fixed constant, for $d\le j/\sqrt r\le D$. More precisely, let $0\le F_r\le A$, $\E F_r=1$ and suppose $(T_r,F_r)\Rightarrow(T,F)$ in the nonconstant case. Then the output divergence tends to
\[
         \E[L\log L],\qquad L=\E[F\mid tT+\sqrt t\,Z_0],
\]
where $t_j\to t>0$ and $Z_0$ is independent of $(T,F)$.
\end{corollary}
\begin{proof}
The two output densities are conditional means of $F_r$. By \eqref{fullposterior} both are within $o(1)$ in $L^1$ of the same function of $X_j$. Use uniform continuity of $x\log x$ on $[0,A]$. On compact intervals the quotients converge uniformly by boundedness of the exponential kernel and its $x$-derivative there. Completing the square identifies the limit as the conditional mean in the statement.
\end{proof}

\subsection{Equivalence for statistical decisions}

Consider the experiment indexed by all input laws $\nu$ on counts satisfying $D(\nu\Vert\mu)\le A$. The statistician observes a sample of $j$ labels. A second experiment draws counts from $\nu$ and reports only
\[
                         W_j=t_j T_r+\sqrt{t_j}\,Z_0
\]
with independent standard Gaussian noise. In the following statement a randomization is a Markov kernel acting only on the observation. It may depend on the reference law and on $j$ but must be the same for every $\nu$.

\begin{theorem}\label{decision}
For each fixed $A<\infty$ the two experiments have Le Cam distance tending to zero, uniformly for $d\le j/\sqrt r\le D$ as in Theorem~\ref{experiment}. In other words, there are randomizations in both directions whose largest total variation error over the indicated alternatives tends to zero. Consequently the optimal risks for any decision problem with loss in $[0,1]$ agree up to $o(1)$, for both minimax risk and every choice of prior on the alternatives.
\end{theorem}

\begin{proof}
Under the reference law couple the sample and $W_j$ by the common quantile coupling of $X_j,W_j$, drawing the sample given $X_j$ from its reference law. Randomize within atoms of $X_j$ to form the common uniform variable. The two conditional laws of this coupling are the required randomizations. For any density $F$ on counts write $L_1,L_2$ for the two corresponding likelihood ratios on the observation spaces. For either randomization the total variation error is at most $\tfrac12\E|L_1-L_2|$ under the coupling, by conditioning on its output.

First take $F$ bounded above by a fixed number. The ratio $L_2$ is the quotient in \eqref{fullposterior} evaluated at $W_j$ by the Gaussian density formula. Theorem~\ref{experiment} approximates $L_1$ by the same quotient at $X_j$. These functions are uniformly bounded and equicontinuous on compact intervals, since the denominator there is bounded below and both the exponential and its first derivative in $x$ are bounded uniformly over $T_r$. Along a subsequence with a nonconstant limit, $X_j$ and $W_j$ converge to the same distribution with positive continuous density. Their common quantiles therefore differ by $o_{\Pr}(1)$. Along a subsequence with $T_r\to0$ in probability, both functions converge uniformly on compact sets to the constant $\E F$, and both arguments are tight. This also covers the vanishing-variance cases in the proof of Theorem~\ref{experiment}. The conclusion follows along every sequence by subsequence extraction.

Finally use $F\wedge K$ with $K>1$, without normalizing. The bounded case is homogeneous, and each likelihood ratio changes in $L^1$ by at most
\[
 \E[F\mathbf1_{\{F>K\}}]\le\frac{A+1/e}{\log K}
\]
by the bound on negative entropy density. Let $K$ go to infinity after taking the limit in rank. Composing a decision rule with either randomization changes its risk at every parameter by at most the total variation error. This proves both assertions.
\end{proof}

\section{Large entropy forces a large Ptolemaic split}\label{splitstability}

The critical examples in Section~\ref{split} have a converse. It concerns the geometry of the original link before the small power is taken. Multiplying $d_{ij}$ by $z_i z_j$ is allowed, as this leaves all opposite-product quotients unchanged.

\begin{theorem}\label{necessary}
Let $q_r=4(1+b_r/\sqrt r)/(r\log 2)$ with $|b_r|\le B$ and take arbitrary weak triangular matroid weights as in Theorem~\ref{phase}. Suppose $\sqrt r\,\eta_1\ge c>0$. For every $0<\tau<1/4$, some simplified last link has two disjoint sets of labels, each of size at least $\lfloor c_{B,c}\tau\sqrt r\rfloor$, with the following property. After positive rescaling of the labels, all cross distances $d_{ij}$ are within $\tau$ of one and all distinct within-group distances are within $\tau$ of $\sqrt2$. The same link works for every $\tau$, with possibly different sets.

More precisely, let $R_*$ be the largest $R(d)$ among the simplified last links, taking the value one for trivial links. Then
\[
                         2-R_*\le C_{B,c}/\sqrt r .
\]
Thus if at some fixed accuracy the largest such group size over all links is $o(\sqrt r)$, then $\eta_1=o(r^{-1/2})$ uniformly over fields.
\end{theorem}

\begin{proof}
Take $L=\tanh(q_r\log R_*/4)$ in Section~\ref{propagate} by Theorem~\ref{power}, for $r$ large. When $(r-1)L\ge1$ the ratio estimate follows at once from $L\le q_r\log R_*/4$. Otherwise \eqref{down} implies $1-(r-2)L\le (1+L)/(c\sqrt r)$, giving the same estimate.

\proofstep{A stability estimate by taking marginals}
Take probability measures $u,v$ on the two optimizing groups. We give the argument also for measures on a common space, with independent draws in the two groups. Write $A,B,C$ for the averages of $d$ under $u^2,v^2,u\otimes v$, respectively, with $AB/C^2=2-\delta>0$. Let $P_2,Q_2,R_2$ be the three pair laws with densities $d/A,d/B,d/C$ on those spaces. Write $P,Q$ for the marginals of $R_2$. Draw two independent cross pairs with law $R_2$ and randomly interchange their second endpoints with probability one half. The resulting law $J$ on $(x,x',y,y')$ has density
\[
 \frac{d(x,y)d(x',y')+d(x,y')d(x',y)}{2C^2}
             \ \ge\ (1-\delta/2)\frac{d(x,x')d(y,y')}{AB}
\]
relative to $u^2\otimes v^2$. Hence $\|J-P_2\otimes Q_2\|_{\rm TV}\le\delta/2$, using total variation as supremum over events. Marginalizing to the first and second groups gives
\begin{equation}\label{independentblocks}
 \|P_2-P^2\|_{\rm TV},\ \|Q_2-Q^2\|_{\rm TV}\le\delta/2,\qquad
 \|R_2-P\otimes Q\|_{\rm TV}\le3\delta .
\end{equation}
Indeed the $(x,y)$ marginal of $J$ is $(R_2+P\otimes Q)/2$, and each one-site marginal of $P_2,Q_2$ differs from the corresponding marginal of $R_2$ by at most $\delta/2$.

On the first group put $\alpha(x)=\int d(x,y)\,dv(y)/C$ and on the second put $\beta(y)=\int d(x,y)\,du(x)/C$. These are the densities of $P,Q$. Rescale by
\[
           z(x)=\frac{(B/A)^{1/4}}{\sqrt C\,\alpha(x)},\qquad
           z(y)=\frac{(A/B)^{1/4}}{\sqrt C\,\beta(y)}
\]
on the respective supports. The cross distance after scaling is the density of $R_2$ relative to $P\otimes Q$. The internal distances are $\sqrt{2-\delta}$ times the densities of $P_2,Q_2$ relative to $P^2,Q^2$. Thus the three mean absolute errors from the split distances sum to at most $12\delta$ by \eqref{independentblocks}.

In the finite link the two supports are disjoint. Draw $m$ independent labels from each of $P,Q$. The expected number of pairs violating the tolerance is at most $12m^2\delta/\tau$, counting internal repetitions as violations since $d_{ii}=0$. Take $m=\lfloor\tau/(48\delta)\rfloor$. Some draw has at most $m/4$ bad pairs. Delete an endpoint of every such pair, leaving at least half the positions on each side. The floor and bounded ranks are covered by decreasing $c_{B,c}$, proving the claim.
\end{proof}

\begin{corollary}\label{equivsplit}
For a measurable Ptolemaic kernel with $|\log d|\le D$ almost everywhere let $R_*$ be the supremum of $AB/C^2$ over $u,v\ll\xi$, and set $\gamma=\gamma(4\log d/\log 2)$ as in Theorem~\ref{meas}. Then
\[
         \frac{2-R_*}{2\log 2}\ \le\ 1-\gamma\ \le\ C_D(2-R_*).
\]
In particular, for a varying family with a common bound $D$ at power $q_r=4(1+b/\sqrt r)/(r\log 2)$, the sharp value $\sqrt r\sup_\nu\eta_1\to C(b)$ holds if and only if $\sqrt r(2-R_*)\to0$. The scaled ratio tends to zero if and only if $\sqrt r(2-R_*)\to\infty$.
\end{corollary}
\phantomsection\label{proof:equivsplit}\begin{proof}
The supremum at power $0<t<1$ is at most $R_*^t$. For a finite partition take conditional cell averages of $d$. Their ratio at power one cannot increase, by using constant densities on the cells. Replicate each cell into arbitrarily many distinct labels with its cell distances, setting the new diagonal to zero. Every disjoint ratio of this hollow matrix is bounded by $R_*$ since the deleted diagonal terms can only decrease the numerator. Apply Theorem~\ref{power}, distribute the two test measures on disjoint copies of each cell and let the numbers of copies increase. Approximation in $L^1(\xi^2)$ by conditional cell averages and boundedness above and below give the desired inequality for each fixed pair of test measures. Differentiating at zero as in Theorem~\ref{meas} gives $\gamma\le\log R_*/\log 2$.

Conversely use \eqref{independentblocks} with near optimizers. The three scaled distances are bounded above and away from zero in terms of $D$. Their mean log errors are therefore at most $C_D\delta$. Taking the sum of the two internal log averages less twice the cross log average cancels the two rescalings, even if the two measures overlap. It gives at least $\log 2-C_D\delta$. Now $(P-Q)/2$ has total mass zero and norm at most one. Its energy gives the second estimate. Finally the window parameter for the interaction in Theorem~\ref{meas} is $b-(\sqrt r+b)(1-\gamma)$. Use that theorem along subsequences, strict increase of $C$ and the subcritical estimate when the parameter tends to $-\infty$.
\end{proof}

\section{Critical bounds for arbitrary matroid weights}\label{moving}

There is a way to compare directions at different contractions without selecting an eigenvector on any link. Take a function $u$ of the basis. For each position, subtract the conditional mean of $u$ given all the other positions. The resulting vector has one entry per occupied label. Two quantities enter the argument. The absolute values of these entries should agree if the last-link bound is nearly attained. Also, resampling one position should change the other entries very little. Squaring the generator of the chain pays for both errors at once.

For $s>-\sqrt{3/2}$ define the decreasing function
\begin{equation}\label{env}
 H(s)=
 \begin{cases}
 8/[5(\sqrt{3/2}+s)],& -\sqrt{3/2}<s\le-1/\sqrt{24},\\
 \sqrt t(1+t)^{3/2},& s\ge-1/\sqrt{24},\qquad
 s=(1-2t)/\sqrt{t(1+t)},\quad 0<t\le3/5 .
 \end{cases}
\end{equation}
The two formulas agree at $-1/\sqrt{24}$. Let $K$ be deletion of a uniformly chosen label followed by conditional refill. We take its spectral gap on functions of the unordered basis. Write $\eta(K)$ for the relative entropy contraction coefficient with the stationary reference law.

\begin{theorem}\label{arbitrary}
Let $rq_r\log 2/4=1+(b+o(1))/\sqrt r$, with $b<\sqrt{3/2}$. Uniformly over all weak triangular matroid weights and all positive fields,
\begin{equation}\label{arbmain}
 \liminf r^{3/2}\operatorname{gap}(K)\ge 1/H(-b),
 \qquad \limsup\sqrt r\,\eta_1\le H(-b).
\end{equation}
In particular at $q_r=4/(r\log 2)$,
\[
 \sqrt{12}\frac{\Gamma(3/4)}{\Gamma(1/4)}
 \ \le\ \liminf\sqrt r\,\sup_\mu\eta_1
 \ \le\ \limsup\sqrt r\,\sup_\mu\eta_1\ \le\ 1.224 .
\]
In the same window $b<\sqrt{3/2}$, uniformly for $1\le j<r$,
\begin{equation}\label{allarb}
 \sup_\mu\eta_j\asymp_b \frac{j}{\sqrt r+j},
 \qquad 1-\sup_\mu\eta_j\asymp_b\frac{1-j/r}{1+j/\sqrt r},
 \qquad 1-\sup_\mu\eta(K)\asymp_b r^{-3/2}.
\end{equation}
At $b=0$ the last deficit has lower bound
$\big(\sqrt2/e-o(1)\big)r^{-3/2}$.
\end{theorem}

In fact the proof of the upper bounds only uses the last-link quotient bound $R(W)\le\exp(4(1+(b+o(1))/\sqrt r)/r)$, uniformly on the links, and connectivity. On matroid supports we include all the parallel copies in $W$ and allow the two test vectors to overlap. To see why this is permissible, for a pair matrix with centred eigenvalues at most $L$ under every field take the field $u+v$, scaling $u,v$ to equalize the two internal masses. The score $(u-v)/(u+v)$ has mean zero, second moment at most one and pair product mean $(\sqrt R-1)/(\sqrt R+1)$ for that particular quotient $R$. Approximation handles zero coordinates. This argument and Corollary~\ref{quartet} give the stated bound also with overlapping tests. In particular a deficit in Theorem~\ref{necessary} can be used by replacing $q_r\log 2$ by $q_r\log R_*$ throughout the upper estimate whenever the latter has the indicated expansion.

\subsection{The two costs in the squared generator}\label{twocosts}

Use a uniform ordering and write $E_i$ for conditional expectation given the positions other than $i$. Put $\mathcal L=\sum_i(I-E_i)$, so $\mathcal L=r(I-K)$ on symmetric functions. Take a real eigenfunction $u$ of the smallest positive eigenvalue $\lambda$ in that subspace. Connectivity follows by basis exchange. We may omit a one-basis law. Put
\[
 \varepsilon=r^{-1/4},\qquad g_i=u-E_i u,\qquad
 \E g_i^2=1,\qquad v=\varepsilon\mathcal L u,
 \qquad \beta=\lambda/\varepsilon^2 .
\]
The normalization follows by rescaling. We have $\E v^2=\beta$ since
$\E u\mathcal L u=r$. It suffices to treat sequences on which $\beta$ is bounded.

For $i\ne j$ put $e_{ij}=g_i-E_jg_i$, and set $e_{jj}=0$. For a vector indexed by the positions, a bar denotes its arithmetic mean and the norm uses normalized counting measure. Put
\[
 a=\sqrt{\overline{g^2}},\quad d^2=a^2-\overline{|g|}^{\,2},\quad
 D=\varepsilon^{-2}\E d^2,\quad
 M=\varepsilon^{-6}\E\left[e_{12}^2+\tfrac12(e_{12}-e_{21})^2\right] .
\]
Thus $d$ is the distance in this norm from $g$ to the vectors with constant absolute value. In $M$ the symmetric part of the array $(e_{ij})$ has weight one and its skew-symmetric part has weight three.
\begin{lemma}\label{cost}
With these conventions,
\begin{equation}\label{costineq}
                         D+M\le\beta+b+o(1).
\end{equation}
\end{lemma}
\begin{proof}
Condition on all but positions 1 and 2. On the resulting pair space write the orthogonal decomposition
\[
 u(x,y)=c+f(x)+f(y)+R_0(x,y),\qquad
 \E_p f=0,\qquad \E[R_0\mid x]=\E[R_0\mid y]=0 .
\]
Here $p$ is the conditional one-site law and $P$ the pair transition. Project onto the constants and additive functions to obtain this decomposition, choosing $f$ orthogonal to the $-1$ eigenspace. All norms and brackets in the next calculation are conditional. We have $g_1=f(x)-Pf(y)+R_0$, and $h(x)=E_2g_1=(I-P^2)f(x)$. Consequently
\begin{align*}
 \E[g_1^2\mid\text{link}]&=\ip{f}{(I-P^2)f}+\|R_0\|^2,\\
 \E[g_1g_2\mid\text{link}]&=-\ip{f}{P(I-P^2)f}+\|R_0\|^2,\\
 \E[e_{12}^2\mid\text{link}]&=\ip{f}{P^2(I-P^2)f}+\|R_0\|^2 .
\end{align*}
Write $L=\tanh(q_r\log 2/4)=r^{-1}(1+b\varepsilon^2+o(\varepsilon^2))$. Squaring $\mathcal L u$ gives
\begin{equation}\label{energyslack}
 \E\big[\ip{f}{(L-P)(I-P^2)f}+(1+L)\|R_0\|^2\big]
  =\frac{\lambda-1+(r-1)L}{r-1}
  =(\beta+b+o(1))\varepsilon^6 .
\end{equation}
All summands are nonnegative. For $-1\le z\le L$, $z^2\le L^2+(L-z)$. This gives $M=O(1)$ by the third conditional identity. More precisely the conditional contribution of an eigenvalue $z$ to $\E[(e_{12}-e_{21})^2/2\mid\text{link}]$ is $(1+z)z^2(1-z^2)$ times the squared norm of that component of $f$, since $e_{12}=R_0-Pf(y)+P^2f(x)$.

\proofstep{Keeping the absolute values}
Subtract the third conditional identity from the left of \eqref{energyslack}. The difference on a link is
\[
 L\,\E[g_1^2\mid\text{link}]-\ip{h}{P(I-P)^{-1}h},
\]
where the inverse acts on centred functions. We claim
\begin{equation}\label{inversebound}
 \E\ip{h}{P(I-P)^{-1}h}+\tfrac12\E(e_{12}-e_{21})^2\le L\,\E(\E_p |h|)^2+o(\varepsilon^6).
\end{equation}
The distinction between $h$ and an eigenfunction matters here.

Let $z$ be the orthogonal projection of $h$ onto eigenvalues in $[-\varepsilon,L]$. The discarded part contributes nonpositively even after adding the skew term. For an eigenvalue $-x$ with $0\le x\le1$, its contribution per unit of squared norm of $f$ is
$(-x+x^2)(1-x)(1-x^2)\le0$. By \eqref{energyslack},
\[
 \E\|h-z\|^2=O(\varepsilon^5),\qquad
 \E\|Pz\|^2=O(\varepsilon^7).
\]
Indeed on the retained negative spectrum the squared eigenvalue is at most $\varepsilon$ times its absolute value. Thus replacing $P(I-P)^{-1}$ by $P$ on $z$ and omitting the retained skew term cost $O(\varepsilon^7)$ on average, since $1-z_0^2$ is bounded away from zero on every retained eigenvalue $z_0$.

Write $\pi(u,w)=\ip{u}{Pw}$. For any $w\ge|z|$, apply the quotient bound to $w+z,w-z$. Putting $A=\pi(w,w)$, $B=\pi(z,z)$ and $J=\pi(w,z)$ gives
\[
 (A+B)^2-4J^2\le\left(\frac{1+L}{1-L}\right)^2(A-B)^2 .
\]
If $B\ge0$, then $B\le A$ and hence $B\le L A/(1-L)^2+J^2/A$ for $A>0$. The same upper bound holds for $B<0$.
Take $w=|z|$, except when $\pi(|z|,|z|)<\rho\|z\|^2$, in which case add $\sqrt\rho\|z\|$ to every entry of $w$. Here $\rho=\sqrt\varepsilon$. Omit $z=0$. The extra cost in $A$ is at most $3\sqrt\rho\|z\|^2$ on that event, where
$2\Var_p|z|\ge(1-\rho)\|z\|^2$ by the lower spectral bound $-1$. Since $A\ge\rho\|z\|^2$ and $|J|\le\|z\|\|Pz\|$, we obtain
\[
 B\le L\|z\|^2-(1-o(1))L\Var_p|z|
       +O(L^2)\|z\|^2+\rho^{-1}\|Pz\|^2 .
\]
On averaging we may replace $z$ by $h$ in the first two terms at cost $O(L\varepsilon^{5/2})$. Here we used $\pi(|z|,|z|)\le(\E_p|z|)^2+L\Var_p|z|$. The left side of \eqref{energyslack} then bounds $(1-o(1))L\E\Var_p|h|$ up to $o(\varepsilon^6)$, so $\E\Var_p|h|=O(\varepsilon^2)$. This proves \eqref{inversebound}.

Finally $\E d^2=\E(g_1^2-|g_1g_2|)(r-1)/r$. Replacing $g_1,g_2$ by $h(x),h(y)$ costs $O(\varepsilon^3)$ by the estimate on $M$. We need to compare $\pi(|h|,|h|)$ with $(\E_p|h|)^2$ in the lower direction. Keep the term $\pi(|z|,|z|)$ in $A$ in the preceding estimate. Its replacement by $(\E_p|z|)^2+L\Var_p|z|$ was only an upper bound. The added term on the exceptional event now costs $o(\varepsilon^6)$ after multiplication by $L$ and averaging. We have therefore proved the stronger estimate with $\E\pi(|h|,|h|)$ on the right of \eqref{inversebound}. Substitution gives \eqref{costineq}.
\end{proof}

\subsection{A comparison across all deletions}\label{movetest}

The mean of $g$ is $\varepsilon^3v$. The signs themselves have no such identity. We use a function that agrees with the sign at unit magnitude and has derivative zero there. The derivative in the direction of $g$ and the derivative perpendicular to $g$ have different costs. The two orders of deletion reduce the contribution of the perpendicular derivative by a further factor $2/3$.

\begin{figure}[!htb]
\centering
\begin{tikzpicture}[>=Latex,font=\small,line join=round,line cap=round]
\begin{scope}[xscale=1.43,yscale=1.4]
\draw[->,muted](-1.78,0)--(1.86,0) node[right]{$t$};
\draw[->,muted](0,-1.16)--(0,1.36);
\draw[muted,densely dashed](-1,0)--(-1,-1)--(0,-1) (1,0)--(1,1)--(0,1);
\draw[teal,very thick]plot[domain=-1.58:0,samples=46](\x,{2*\x+\x*\x}) plot[domain=0:1.58,samples=46](\x,{2*\x-\x*\x});
\fill[teal](1,1)circle(1.5pt) (-1,-1)circle(1.5pt);
\node[below]at(1,0){$1$};\node[above]at(-1,0){$-1$};
\node[above,teal]at(1.28,1.03){$\psi(t)$};
\end{scope}
\begin{scope}[shift={(4,-1.18)}]
\coordinate(O)at(0,0);\coordinate(U)at(2.2,0);\coordinate(V)at(2.2,2.24);
\draw[muted,->](O)--(5.25,0)node[right]{$g$};
\draw[blue,very thick,->](O)--(U)node[midway,below]{$\Psi/a$};
\draw[teal,very thick,->](U)--(V)node[midway,right]{$\displaystyle\le\frac{2\sqrt{d^2-\Psi^2}}a$};
\draw[rust,very thick,->](O)--(V)node[pos=.65,above left]{$\nabla\Psi$};
\draw[muted](1.96,0)--(1.96,.24)--(2.2,.24);
\node[align=center]at(2.7,2.91){Components after centring};
\end{scope}
\end{tikzpicture}
\caption{Left, $\psi(t)=2t-t|t|$ has horizontal tangents at the two signs. Right, the derivative of the averaged test at a centred vector. The horizontal component follows from homogeneity. The perpendicular component uses the variance of $|g|$ after projection away from $g$. The squared bounds add to $(4d^2-3\Psi^2)/a^2$.}
\label{fig:sign}
\end{figure}

\begin{lemma}\label{test}
For the eigenfunctions above there are numbers $0\le Y\le D+o(1)$ with
\begin{equation}\label{sharpbalance}
           1\le\sqrt{\beta Y}+\sqrt{M((8D-5Y)/3+o(1))}+o(1).
\end{equation}
\end{lemma}
\begin{proof}
Write $m=\bar g$. For $a>0$ set
\[
 \psi(x)=2x-x|x|,\qquad
 c=\overline{g|g|}/a^2,\qquad
 \Psi(g)=a\,\overline{\psi(g/a)}=2m-ac .
\]
Homogeneous functions below vanish at zero. Cauchy--Schwarz gives $a|c|\le d+|m|$ and $|\Psi|\le d+2|m|$. The derivative in the normalized inner product is
\begin{equation}\label{dg}
 F_i=2(1-|g_i|/a)+c g_i/a,\qquad
 \ip{F}{g}=\Psi,\qquad
 a^2\|F\|^2=8a(a-\overline{|g|})-3a^2c^2+4acm.
\end{equation}
Thus on $d+|m|\le 2\delta a$,
\[
 a^2\|F\|^2\le 4d^2-3\Psi^2+O(\delta^2d^2+a|m|).
\]
The last error has expectation $o(\varepsilon^2)$ as $\delta\to0$, since $\|m\|_{L^2}=\varepsilon^3\sqrt\beta$.

\proofstep{Two truncations}
Choose $\delta=\varepsilon^{1/10}$, $\tau=\delta^4$, and a continuous piecewise linear function $\chi$ equal to one on $[0,1]$, zero on $[2,\infty)$ and linear in between. Write
\[
 C_g=\chi((d+|m|)/(\delta a)),\qquad
 Z(g)=a\,[-\tau\vee(\Psi(g)/a\wedge\tau)],\qquad
 T(g)=C_g Z(g).
\]
Use $Y=\varepsilon^{-2}\E T(g)^2$. The preceding estimates imply $Y\le D+o(1)$. In position $j$ use the vector $h^j$ whose $j$th coordinate is zero and whose remaining entries are $E_jg_i$. It is independent of the choice of the new letter given the other positions. Hence
\begin{equation}\label{deleteid}
 \varepsilon^{-1}\E[v T(g)]
       =\E\sum_j g_j\big[T(g)-T(h^j)\big].
\end{equation}
For fixed $j$ write $a_j=\|h^j\|$ and $u_j=\|e_{\cdot j}\|$. In particular
$\E u_j^2\le\varepsilon^6 M$ and $\|g-h^j\|^2=u_j^2+g_j^2/r$.
The term $(C_g-C_{h^j})Z(h^j)$ has absolute value at most
$O(\tau/\delta)\|g-h^j\|$ by Lipschitz continuity of $d$, $|m|$ and $a$. It vanishes unless
\[
 d+|m|\ge\delta a/2\quad\text{or}\quad
 \|g-h^j\|\ge c_0\delta a
\]
for a numerical $c_0>0$. On this union $E$,
\[
 \E[g_j^2\one_E]=O(\varepsilon^2/\delta^2).
\]
Indeed the first event is symmetric, and for the second use $g_j^2\le r a^2$ when $u_j\ge c_0\delta a/2$. If $|g_j|\ge c_0\delta\sqrt r\,a/2$, then $|g_j|\ge2a$ for large $r$, so $g_j^2\le4(|g_j|-\overline{|g|})^2$. Thus the total contribution of this change of cutoff to \eqref{deleteid} is
\[
 O(\tau/\delta)\left(r\frac{\varepsilon}{\delta}\varepsilon^3+
           \sqrt r\,\frac{\varepsilon^2}{\delta^2}\right)=o(1).
\]

\proofstep{The radial component}
For each $j$ there is a divided difference $\rho_j\in[0,1]$ of the scalar clipping map such that
\[
 Z(g)-Z(h^j)=\rho_j\big(\Psi(g)-\Psi(h^j)\big)
               +(Z(g)-\rho_j\Psi(g))\frac{a-a_j}{a}.
\]
This is also valid when $a_j=0$. On $C_g>0$ one has
\[
 \frac{|g_j|}{a\sqrt r}\le 2\delta+r^{-1/2}.
\]
Deleting coordinate $j$ first, then varying the others, gives
\begin{align}
 Z(g)-Z(h^j)
 &=\frac{\rho_j a}{r}\psi(g_j/a)+\ip{B^j}{e_{\cdot j}}+\mathcal R_j,
 \label{expandz}\\
 B^j&=\rho_j\left(F-\frac{\Psi g}{a^2}\right)+\frac{Zg}{a^2},
 \qquad
 |\mathcal R_j|\le C\left(\delta\frac{g_j^2}{ra}+\frac{u_j^2}a+
              \frac{g_j^2 u_j}{r a^2}\right).\notag
\end{align}
For clarity, at fixed denominator $a$ the change on deleting $j$ is the first summand for $\Psi$ before multiplication by $\rho_j$. Updating the denominator changes $\Psi$ by at most $C(|c|+g_j^2/(ra^2))g_j^2/(ra)$. On the remaining coordinates the derivative changes by $O(g_j^2/(ra^2))$ in norm at this deletion, by \eqref{dg}. Along a segment of length $u_j\le a/4$ the derivatives of $\Psi$ and of the norm are Lipschitz with constant $C/a$, since the norm stays above $a/2$. For $u_j>a/4$ global Lipschitz continuity gives the same quadratic remainder. The multiplier of $a-a_j$ is $O(\delta)$.

The remainders in \eqref{expandz} contribute $o(1)$ after multiplication by $C_g g_j$ and summation in expectation. For the first use $\E[C_g|g_j|^3/a]=O(1)$, obtained by splitting at $2a$ and using $\E[g_j^2\one_{|g_j|>2a}]\le4\E d^2$ above the split. For the second use $|g_j|/a\le 3\delta\sqrt r$ on the cutoff and $r^{3/2}\E u_j^2=O(1)$. The last follows by the arithmetic-geometric mean inequality and $g_j^2/(ra^2)\le 9\delta^2$.

The diagonal term contributes $1+o(1)$. Indeed
$\E[C_g g_j^2\,||g_j|/a-1|]=o(1)$ by the same split, using $\E\overline{(|g|-a)^2}\le2\E d^2$ below $2a$. Also $\E[(1-C_g)g_j^2]=o(1)$. We may take $\rho_j=1$ if both normalized tests have absolute value below $\tau$. The exceptional event has $g_j^2$-weighted probability $O(\varepsilon^2/\tau^2)$ by the preceding cutoff argument with $\tau$ in place of $\delta$, since $|\Psi|\le d+2|m|$.

\proofstep{Using both orders of deletion}
For matrices on the positions use the normalized Hilbert--Schmidt norm (squared entries averaged over all $r^2$ pairs) and set
\[
 \|J\|_*^2=\|\operatorname{sym} J\|^2+\tfrac13\|\operatorname{skew}J\|^2 .
\]
This is the dual norm to the one used in $M$. Put $l_j=\rho_j g_j$ and $F^\perp=F-\Psi g/a^2$. The array for the inner products in \eqref{expandz}, after multiplication by $C_g g_j$, is
\[
 J=\frac{T}{a^2}g\otimes g+C_g F^\perp\otimes l .
\]
These terms are orthogonal also in the dual norm. For $p\perp g$ we have
\[
 \|p\otimes l\|_*^2=\tfrac23\|p\|^2\|l\|^2+\tfrac13\ip{p}{l}^2
          \le\tfrac23\|p\|^2 a^2
\]
because $\|l-g\|^2\le a^2-\|l\|^2$. By \eqref{dg},
\begin{equation}\label{arraybound}
 \|J\|_*^2\le T^2+\tfrac83(d^2-T^2)+O(\delta^2 d^2+a|m|).
\end{equation}
The absolute contribution is at most
$r\varepsilon\sqrt{(8D-5Y)/3+o(1)}\,\varepsilon^3\sqrt M$.
The left side of \eqref{deleteid} is at most $\sqrt{\beta Y}$. This proves \eqref{sharpbalance}.
\end{proof}

\subsection{The constants and the entropy at every depth}\label{alllevels}
\begin{proof}[Proof of the gap and the assertions on sample sizes in Theorem~\ref{arbitrary}]
Take a subsequential finite limit of $\beta$, keeping the notation. With $s=-b$, Lemmas~\ref{cost} and \ref{test} give
\[
 1\le\max\left\{\sqrt{\beta Y}+
 \sqrt{M(8D-5Y)/3}:\quad M\ge0,\quad 0\le Y\le D,\quad D+M\le\beta-s\right\}.
\]
Write $A=\beta-s$. At fixed $Y$ the second term is at most $\sqrt{2/3}(A-5Y/8)$ by the arithmetic-geometric mean inequality. Maximizing the sum of this bound and $\sqrt{\beta Y}$ gives
$1\le \sqrt{2/3}(8\beta/5-s)$.

For $s\ge-1/\sqrt{24}$ evaluate the maximum at the candidate $\beta=1/H(s)$. The maximum of the second term at fixed $Y$ equals the preceding bound for $Y\le8A/11$ and equals $\sqrt{Y(A-Y)}$ thereafter, since $M\le A-Y$. The unconstrained optimizer in the first interval is $24\beta/25\ge8A/11$, using $A/\beta=t+2t^2\le33/25$. In the second interval differentiation gives $A-Y=\beta t$, and the value of the sum there is $\beta\sqrt t(1+t)^{3/2}=1$. Since the maximum increases strictly with $\beta$ at positive values, this proves the gap estimate.
For any label score $f$ the Dirichlet form of $\mathcal L$ on $\sum_i f(X_i)$ is at most $r\Var f(X_1)$. The gap estimate is uniform in fields. The second derivative and entropy argument in Section~\ref{propagate} gives the second bound in \eqref{arbmain}. The split example \eqref{ising} and \eqref{trial} give the lower bound $C(b)$. Indeed Stirling's formula on $|M|\le r/2$ gives, after removing a common factor, a bounded prefactor tending to one on compact intervals of $M/r^{3/4}$. The entropy series bounds the rescaled summands by $C\exp((|b|+1)x^2/2-x^4/12)$ there, and the other terms have exponentially small total. The first two moments converge by Riemann summation.

After $k$ letters the remaining rank is $r-k$ and the effective parameter is $b-k/\sqrt r+o(1)$ for $k=O(\sqrt r)$. Thus for fixed $S>0$, $j\le S\sqrt r$, the conditional chain rule gives
\begin{equation}\label{integrated}
 1-\eta_j\ \ge\ \exp\left(-\int_0^{j/\sqrt r}H(x-b)\dd x+o(j/\sqrt r)\right).
\end{equation}
The error is uniform by compactness and the sequential form of \eqref{arbmain}. For $k=\lfloor S\sqrt r\rfloor$ with $S>\max(0,b)$, use \eqref{down} on the remaining rank. For $k<j<r$ this gives
\[
 1-\eta_j\ge (1-\eta_k)
 \frac{r-j}{r-k}\frac{1-(r-k-1)L}{1-(r-j-1)L}.
\]
The lower bounds on $\sup\eta_j$ in \eqref{allarb} and the matching upper bounds on its deficit follow from \eqref{trial} for the split. The argument of Corollary~\ref{slowfast} then gives the assertion for $K$. In particular,
\[
 \liminf r^{3/2}(1-\eta(K))\ge
 \lim_{S\to\infty}(S-b)\exp\left(-\int_0^S H(x-b)\dd x\right).
\]
At $b=0$ substitute \eqref{env} starting at $t=1/2$. Since $-H(s)\dd s=(1/(2t)+2)\dd t$, the limit is $\sqrt2/e$. The sharper one-site assertion is proved next.
\end{proof}

\subsection{A stronger bound for linear statistics}\label{linearbound}

The gap argument gives $H(0)=3\sqrt3/4$. We can improve this estimate because the one-label problem tests linear statistics. We solve the Poisson equation with that prescribed right side. This allows the test in Figure~\ref{fig:sign} to depend on the value of the statistic and on the length of its conditional gradient.

\begin{proof}[Proof of the bound $1.224$ in Theorem~\ref{arbitrary}]
Take $b=0$. For a centred label score $f$ define
\[
 X=\varepsilon^3\sum_i f(X_i),\qquad
 \varepsilon\mathcal L u=X,\qquad
 z=\frac1r\sum_i f(X_i)g_i,\qquad
 g_i=u-E_i u .
\]
We use $X_i$ for a label and $X$ for the real statistic. Put $Q=\E X^2$. Then
\[
 \E z=Q,\qquad \E a^2\le (H(0)+o(1))Q .
\]
The first identity follows by conditioning on all positions except $i$ in each term of $\E X\varepsilon\mathcal L u$. The second follows by the gap bound on $\mathcal L$. We take $\E f(X_1)^2\le1+o(1)$, so $Q=O(1)$. The squared-generator calculation of Lemma~\ref{cost} applies with
\begin{equation}\label{poiscost}
 m=\varepsilon^3 X,\qquad D+M\le Q+o(1).
\end{equation}
Indeed in \eqref{energyslack} the numerator becomes $\varepsilon^2 Q-(1-(r-1)L)\E a^2$. The remaining estimates use only bounded $\E a^2$.

\proofstep{Scores of small marginal mass}
To obtain a contradiction suppose the maximum $Q$ over unit scores along some sequence stays above $1.224$ by a fixed amount. For a maximizing score the Euler equation, or polarization of $\E z=Q$, gives
\[
                 \E[g_1\mid X_1]=Q f(X_1).
\]
For the polarization, the bilinear form $\E g_1(f)h(X_1)$ equals $\E X(f)X(h)$ for every centred $h$. The conditional expectation of any symmetric observable $W$ given $X_1$ satisfies
\[
 \Var(\E[W\mid X_1])\le \varepsilon^2 Q\,\Var W ,
\]
by duality against unit scores and exchangeability. Apply this to $a$, and use $\E(|g_1|-a)^2\le2\E d^2$. It follows that
\[
 \big\|(|f(X_1)|-\sqrt{H(0)/Q})_+\big\|_2=o(1).
\]
The threshold is less than $1.04$ along this sequence. Clipping $f$ at $\pm1.05$ and recentring therefore changes its norm and the variance $Q$ by $o(1)$, using the uniform variance bound on the removed score. Use the clipped centred score from now on, redefine $Q$ and $u$, and put $\theta=z/a$, with value zero when $a=0$. We have $|\theta|\le1.1$ for all large $r$, and $(|\theta|-1)_+\to0$ in probability. Indeed $\theta^2\le\overline{f^2}$ and the variance of the latter mean is $O(\varepsilon^2)$ by the same bound applied to the bounded score $f^2$.

\proofstep{A scalar inequality for the law of $X$}
Let $B,U,H_1$ be twice continuously differentiable real functions with bounded first and second derivatives, $U,H_1$ bounded and $H_1^2\le3/2$. Evaluate them and their derivatives at $X$. Write $y=T(g)/\varepsilon$, with $T$ from Lemma~\ref{test}. Apply the deletion identity to $B+aU-H_1 y$, evaluating the deleted expression at $X-\varepsilon^3 f(X_j)$ and $h^j$. The result is
\begin{align}\label{poistest}
 \E[X(B+aU-H_1 y)]
  &=\E[z(B'+aU'-H_1'y)-H_1 a^2]\notag\\
  &\quad +r\varepsilon\,\E\ip{J_1}{e}+o(1),\\
 J_1&=U\,g\otimes g/a-H_1 J/\varepsilon .\notag
\end{align}
Here $J$ is the array in \eqref{arraybound}. To check the errors, first change the vector with $X$ fixed. The estimates in \eqref{expandz} apply with a bounded multiplier, and the diagonal term is now $\E H_1 a^2$ before its minus sign. For the change of $a$ alone the remainder after the linear term $\ip{g/a}{e_{\cdot j}}$ is bounded by $C(g_j^2/r+u_j^2)/a$. After summation it costs $O(\varepsilon)$, since $|g_j|\le\sqrt r\,a$ and
$\E|g_j|^3/a=O(1)$ by splitting at $2a$ and using \eqref{poiscost}. Next change $X$. Replacing $h^j$ by $g$ in the coefficient of the first derivative costs $O(\varepsilon)$ by Cauchy--Schwarz, since $\E\|g-h^j\|^2=O(\varepsilon^4)$ and $T$ is uniformly Lipschitz. The latter follows from \eqref{dg}, the radial clipping formula and $\tau/\delta\le1$. The Taylor remainder in $X$ costs $O(\varepsilon^3)$ by bounded scores and the second moment bounds for $a,y$.

Orthogonality in \eqref{arraybound} gives
\[
 \E\|J_1\|_*^2\le \E (aU-H_1 y)^2+
           \tfrac83\E[H_1^2(d^2/\varepsilon^2-y^2)]+o(1).
\]
By Cauchy--Schwarz and $r\varepsilon^4=1$, the last inner product term in \eqref{poistest} is bounded above by $M+\E\|J_1\|_*^2/4$. The difference $d^2/\varepsilon^2-y^2$ has negative part of expectation $o(1)$, since $|T|\le d+2|m|$. Combining \eqref{poiscost}, $\E z=Q$ and $2H_1^2/3\le1$ now gives
\begin{align}
 o(1)\ \ge\ \E\big[&
 X(B+aU-H_1 y) -z(1+B'+aU'-H_1'y)\notag\\
 &\hspace{14mm}+H_1a^2+y^2-(aU-H_1 y)^2/4\big].\label{masterineq}
\end{align}
This inequality uses the same test on all links, even when each link has its own optimizing partition.

\proofstep{Choosing the functions}
For a real variable $x$ put $w=x^2$, and set
\[
 \begin{aligned}
 k&=3.15350,\quad R(w)=\frac{.52828}{1+.06828w},
 &B(x)&=(k-1-R(w))x,\\
 U(x)&=\frac{.31859x}{1+.01585w},
 &H_1(x)&=1.22474-\frac{w^2}{(w+21.5)^2}.
 \end{aligned}
\]
All terminating decimals denote rationals. These choices keep $H_1$ just below $\sqrt{3/2}$ at the origin. Its decrease away from zero makes room for the derivative terms in \eqref{masterineq}. Put $T_0=4-H_1^2$ and, using primes for derivatives in $x$, define
\[
 \begin{aligned}
 K_q&=H_1-qU'-(U^2+qH_1 U H_1'+q^2 H_1'^2)/T_0,\\
 L_q&=q(1+B')-x(4U+2q H_1 H_1')/T_0,\\
 P_0&=1.224(k-8/5)-w(R(w)+H_1^2/T_0-3/5).
 \end{aligned}
\]
Here $q$ is a scalar argument, independent of the power $q_r$. Minimizing the integrand of \eqref{masterineq} in $y$ gives
\begin{equation}\label{minimized}
        (k-8/5)(x^2-1.224)+P_0+K_\theta a^2-L_\theta a .
\end{equation}
The last three terms have nonnegative sum for $|\theta|\le1$ and $a\ge0$. In fact the sum is concave in $\theta$. At the two endpoints use the following polynomial inequalities.
\[
 \begin{gathered}
 K_{\pm 11/10}>0,\quad P_0>0,\quad L_{-1}<0\qquad(w\ge0),\\
 4K_1P_0-L_1^2>0\quad(0\le w\le151/20),\qquad
 L_1<0\quad(w\ge151/20).
 \end{gathered}
\]
For $1<|\theta|\le1.1$ the same sum is bounded below by $-C(|\theta|-1)$. Indeed $K_q$ is bounded away from zero throughout this interval and its negative counterpart, by concavity, the endpoint inequalities and the positive limit at infinity. The functions $L_q$ and the derivatives of $K_q,L_q$ with respect to $q$ are bounded. Minimizing over $a\ge0$ thus gives a uniformly Lipschitz lower envelope. The expected loss is $o(1)$. Equations \eqref{masterineq} and \eqref{minimized} imply $Q\le1.224+o(1)$, as required.

\proofstep{Rational verification}
For reproducibility the following table gives a coefficient check of all five tests. Let $d_0=1+.01585w$, $e_0=1+.06828w$, $f_0=w+21.5$, $N=f_0^4 T_0$. Clear denominators in $K_q,L_q,P_0$ by multiplying by $d_0^2f_0^2N$, $d_0e_0^2f_0N$, $e_0N$, respectively. For $4K_1P_0-L_1^2$ use the square of the denominator of $L_1$. Denote each resulting polynomial by $p$. On a finite interval $[l,h]$ all coefficients of $(1+t)^{\deg p}p((l+ht)/(1+t))$ are positive. For a final interval $[l,\infty)$ the coefficients of $p(l+t)$ are positive. The entries can be verified by expanding each monomial $w^i$ as $(l+ht)^i(1+t)^{\deg p-i}$ in the finite case.
\begin{center}\small
\begin{tabular}{@{}lcl@{}}
\toprule
Expression & Degree & Successive endpoints\\
\midrule
$K_{11/10}$ & 8 & $0,\infty$\\
$K_{-11/10}$ & 8 & $0,1,2,4,8,16,32,\infty$\\
$P_0$ & 6 & $0,1,2,4,6,7,15/2,31/4,8,\infty$\\
$-L_{-1}$ & 8 & $0,\infty$\\
$-L_1$ & 8 & $151/20,\infty$\\
$4K_1P_0-L_1^2$ & 17 & $0,151/40,151/20$\\
\bottomrule
\end{tabular}
\end{center}
\end{proof}

\subsection{Rare labels and the limit of the scalar inequality}\label{barrier}

The absolute values used in the Poisson equation also control statistics whose support has small marginal mass. We give the estimate because a change of partition on very few labels can affect the signed test on its natural scale.

\begin{corollary}\label{rarecritical}
In the window of Theorem~\ref{arbitrary}, for every centred label score $f$,
\[
 \frac{\sqrt{\Var(\sum_i f(X_i))}}{r^{3/4}}
 \le (\sqrt{H(-b)}+o(1))\E|f(X_1)|+O_b(r^{-1/4})\|f(X_1)\|_2 .
\]
In particular, if $N$ counts the labels in a set of one-position probability $p$, then $\Var N=O_b(rp+r^{3/2}p^2)$.
\end{corollary}
\begin{proof}
Scale the statistic $X$ in Section~\ref{linearbound} to have variance one and solve the same equation. Zero variance requires no argument. Then $\E a^2\le H(-b)+o(1)$, and the proof of Lemma~\ref{cost} gives $D+M=O_b(1)$. By duality against unit scores as above, $\E[a\mid X_1]$ differs from $\E a$ by $O_b(\varepsilon)$ in $L^2$. Further, $\||g_1|-a\|_2=O_b(\varepsilon)$. Thus
$1=\E g_1 f(X_1)\le\E a\,\E|f(X_1)|+O_b(\varepsilon)\|f(X_1)\|_2$
for the rescaled score. Undo the scaling and apply the estimate to a centred indicator.
\end{proof}

We next ask whether a better choice of $B,U,H_1$ in \eqref{masterineq} can recover the split constant. The following calculation gives a strict obstruction even with all choices of the three functions. It concerns the scalar inequality alone.

\begin{proposition}\label{scalarobstruction}
There are real random variables $X,a,y,z$ with $a=z>0$, $\E X=0$, $\E a=\E X^2>C(0)$ satisfying \eqref{masterineq} with zero on the left for every admissible test. This remains true when the bound on $|H_1|$ is increased to any constant
\[
 c<\frac{m_5-m_2 m_3}{3(m_3-m_2m_1)}=1.57895\ldots,\qquad
 m_j=12^{j/4}\frac{\Gamma((j+1)/4)}{\Gamma(1/4)} .
\]
\end{proposition}
\begin{proof}
Take $\sqrt{3/2}\le c$ below this threshold and $h>0$. Give $X$ density $p$ proportional to $e^{-V}$, where
\[
 V(x)=x^4/12-h|x|^3/3+h^2 x^2/2+ch|x|,\qquad
 l(x)=x-h\operatorname{sgn}(x).
\]
Then $V''=l^2+2ch\delta_0$ and $l'=1-2h\delta_0$ in distributions. Set
\[
 A(x)=p(x)^{-1}\int_x^\infty t p(t)\dd t,\qquad
 a=z=A(X),\qquad y=A(X)l(X).
\]
The identity $(pA)'=-xp$ gives $\E a=\E X^2$ and
\[
 \E a=\E\big[A'(X)^2+l(X)^2a^2\big]+2ch\,p(0)A(0)^2 .
\]
For the second formula differentiate $A'=V'A-x$ on the two half-lines and integrate against $pA$, keeping the jump in $A'$ at zero. The tails cause no boundary terms since $A(x)=O(|x|^{-2})$. In \eqref{masterineq} integrate the first term by parts with $(pA)'=-xp$, including the jump of $l$. The right side becomes
\[
 -\E\left(A'(X)-\tfrac12 a(U-H_1 l(X))\right)^2
       -2h\big(c-H_1(0)\big)p(0)A(0)^2\le0 .
\]
At $h=0$ the moments of $|X|$ are $m_j$. Differentiation under the integral at $h=0+$ gives
\[
 \frac{\dd}{\dd h}\E X^2\Big|_{0+}
  =(m_5-m_2m_3)/3-c(m_3-m_2m_1)>0.
\]
The denominator in the asserted threshold is positive by strict positive covariance of $|X|$ and $|X|^2$. Small $h>0$ proves the claim.
\end{proof}

\subsection{Which changes of sign can a fixed set detect?}\label{response}

A change of partition on a fraction $r^{-1/4}$ of the labels is large enough to change $y$ by order one. We now use all external fields to exclude a deterministic change visible on a fixed set of this size. This uses information lost in \eqref{masterineq}.

\begin{theorem}\label{motion}
Assume the hypotheses of Theorem~\ref{arbitrary}. Let $X=\varepsilon^3\sum_i f(X_i)$ with centred, uniformly bounded scores, and suppose $X$ converges in law to a variable with a nonconstant atomless law. Let $g_i$ denote the conditional differences for $\varepsilon\mathcal L u=X$, and put $\sigma_i=\operatorname{sgn}g_i$, choosing the positive sign at zero. Suppose
\[
 a^{-1}=O_{\Pr}(1).
\]
An inverse at zero is infinite. Let $w$ be any deterministic real label score, varying with $r$, with
\begin{equation}\label{admissiblew}
 \E |w(X_1)|=O(1),\qquad \varepsilon\|w(X_1)\|_2=o(1).
\end{equation}
Suppose for a bounded Borel function $J$, continuous almost everywhere for the limiting law,
\begin{equation}\label{motioncondition}
             \overline{\sigma w}-J(X)\overline{\sigma f}\longrightarrow0
                   \qquad\text{in probability}.
\end{equation}
Then $J$ is constant almost everywhere for that law.
\end{theorem}

In particular we can take $w=\one_{A_r}/p_r$ for any fixed group of labels with marginal probability $p_r$ satisfying $p_r\sqrt r\to\infty$. If $g$ is asymptotically aligned with a unit sign score so that $\overline{\sigma f}\to1$, a set of mass comparable with $\varepsilon$ cannot change its average sign from $+1$ to $-1$ at $X=0$ under these hypotheses. The set may vary with rank. It is chosen before the basis is drawn.

\begin{proof}
Put $W=\varepsilon^3\sum_i(w(X_i)-\E w(X_1))$. We first show that along the sequence
\begin{equation}\label{primitive}
 W=F(X)-\E F(X)+o_{L^1}(1),\qquad F(x)=\int_0^x J(t)\dd t.
\end{equation}

\proofstep{Comparison of two Poisson equations}
For any centred symmetric random variable $v$ of variance at most one, solve $\varepsilon\mathcal L u_v=v$. Write $h$ for its conditional differences and $a_h=\|h\|$. With $d(h)$ denoting the distance in Lemma~\ref{cost}, we have
\[
 \E a_h^2=O(1),\qquad
 \E\big[d(h)^2+d(g)^2+d(g+h)^2\big]=O(\varepsilon^2).
\]
Indeed the proof of \eqref{poiscost} applies to $v,X,v+X$ by linearity and the gap estimate. Put $s_i=\operatorname{sgn}h_i$. The distances from $g,h$ to $a\sigma,a_hs$ are at most $\sqrt2 d(g),\sqrt2 d(h)$. Therefore $d(a\sigma+a_hs)=O_{\Pr}(\varepsilon)$. If $\rho$ is the fraction of disagreements of $\sigma,s$, this last distance is $2\min(a,a_h)\sqrt{\rho(1-\rho)}$. Choosing the better global sign and using tightness of $a_h/a$ gives a real random $c_v$, $|c_v|=a_h$, such that
\begin{equation}\label{common}
                       \|h-c_v\sigma\|=O_{\Pr}(\varepsilon).
\end{equation}
This conclusion uses the inverse condition only.

Corollary~\ref{rarecritical} gives $\overline{|w|}-\E|w(X_1)|\to0$ in $L^2$, and $\E\overline{w^2}=o(\varepsilon^{-2})$. Consequently \eqref{common} and \eqref{motioncondition} give
$\overline{hw}-J(X)\overline{hf}\to0$ in probability. The convergence holds in $L^1$. Indeed $\overline{|hw|}$ is bounded by $a_h\overline{|w|}$ plus an error of $L^1$ norm $O(\varepsilon\|w(X_1)\|_2)$ by Cauchy--Schwarz. The products $a_h\overline{|w|}$ are uniformly integrable since $a_h$ is bounded in $L^2$ and $\overline{|w|}$ differs from a bounded constant by $o_{L^2}(1)$.

Conditioning away a position gives $\E vW=\E\overline{hw}$. It also gives
$\E vF(X)=\E[J(X)\overline{hf}]+o(1)$ by taking the difference quotient over an interval of length at most $\varepsilon^3\|f\|_\infty$. Boundedness of $J$, tightness of $X$ and the atomless limit justify the substitution by Cauchy--Schwarz. These statements hold for any sequence of the indicated $v$. Use the centred sign of the difference in \eqref{primitive} to prove that formula.

\proofstep{Tilts of the limiting graph}
We prove a fact that also applies to any joint limit of $X,W$ supported on a Lipschitz graph $W=F(X)+\text{constant}$. First truncate $w$ at magnitude $\varepsilon^{-2}$. This preserves the joint limit because the omitted part has $L^1$ norm at most $\varepsilon^2\E w(X_1)^2=o(1)$ and Corollary~\ref{rarecritical} bounds the change of the centred $W$ in $L^2$ by $o(1)$. In the following tilt use the truncated score.

For fixed real $s,t$ tilt by $\exp(\alpha(sX+tW))$ with $0\le\alpha\le1$. This is a positive external field. Let $p(\alpha)=\E_\alpha|w(X_1)|$ and let $W_+$ be defined as $W$ with $|w|$ replacing $w$. The variances of $W,W_+$ are $O_b(p(\alpha)^2+p(\alpha))$ since $\varepsilon^2w^2\le |w|$. The variance of $X$ is bounded independently of the tilt. Thus
\[
 p'(\alpha)=\varepsilon\Cov_\alpha(W_+,sX+tW)
\]
is $O_{s,t}(\varepsilon)$ until $p(\alpha)$ first reaches $p(0)+1$. This excludes such an exit. Integrating the second derivative of the logarithmic moment generating function gives bounded exponential moments for every fixed $s,t$. Using also $2s,2t$ permits passage to each tilt of the limiting graph.

Let $\xi$ denote the limit of $X$. Every tilt of its law by $\exp(s\xi+t F(\xi))$ satisfies the same Poincar\'e inequality
\begin{equation}\label{tiltgap}
                 \Var_{s,t}\phi(\xi)\le C\,\E_{s,t}|\phi'(\xi)|^2
\end{equation}
for smooth functions with bounded first and second derivatives. Indeed in the Dirichlet form for $\phi(X)$ compare with $\phi(X-\varepsilon^3 f(X_i))$ after deleting $i$. The gap of $\mathcal L$ is at least $(1/H(-b)-o(1))\varepsilon^2$, and $r\varepsilon^6=\varepsilon^2$. The bound follows with $C=H(-b)\sup_r\|f\|_\infty^2$.

The closed support $I$ of $\xi$ is an interval, since a smooth step in a gap would contradict \eqref{tiltgap}. Fix any $x_0$ in its interior. For $t\to+\infty$ choose $s=s(t)$ so the tilted mean is $x_0$. This is possible since the mean increases continuously between the endpoints of $I$ as $s$ ranges over the line. The laws are tight by \eqref{tiltgap} and have uniformly integrable first moments. The slopes $s(t)/t$ are bounded. Otherwise, for a subsequence tending to positive infinity, every compact subset below the right endpoint loses its mass by comparison with a bounded interval farther right. The limiting mean would be the right endpoint or tightness would fail. Negative infinity gives the other endpoint.

Along a subsequence with limiting slope $l$ and weak limit $\nu$, comparison of bounded intervals shows that $\nu$ is supported on the global maximizers in $I$ of $F(x)+lx$. Indeed a neighbourhood on which the value stays below that on another interval of positive mass has exponentially vanishing mass. Inequality~\eqref{tiltgap} passes to this weak limit for smooth bounded tests with bounded derivatives, so its support is connected and contains its mean $x_0$. This gives an affine majorant of $F$ touching at $x_0$. Applying the argument to $-F$ gives an affine minorant there. Thus $F$ is affine on $I$. At each interior continuity point of $J$, its value is the slope of $F$, proving the assertion.
\end{proof}

\section{The sharp constant for arbitrary weak triangular matroid laws}\label{reduce}

A deterministic score can have a small projection on the conditional differences of a function of the basis. Even this projection determines all the fluctuations if its sum has a nonconstant limit on the critical scale. We first find its length. We then condition on one label to find its sign.

\Needspace{12\baselineskip}
\begin{theorem}\label{full}
Let $rq_r\log 2/4=1+(b+o(1))/\sqrt r$ with $b\le0$. For arbitrary weak triangular matroid weights and arbitrary positive fields,
\begin{equation}\label{fullconstant}
 \lim_{r\to\infty}\sqrt r\sup_\mu\eta_1(\mu)=C(b),\qquad
 \sup_\mu\eta_j(\mu)\sim C(b)j/\sqrt r\quad(1\le j=o(\sqrt r)).
\end{equation}
The supremum is over the indicated laws of rank $r$. For scores in a fixed Euclidean space with one-position covariance at most the identity, every subsequential limit of the centred sum divided by $r^{3/4}$ has the form
\[
 u(T-\E T),\qquad \|u\|\le1,\qquad
 \Pr(T\in\dd t)\ \propto\ \exp(bt^2/2-t^4/12)\,l(t)\dd t
\]
with $l$ log-concave. Second moments converge along every such subsequence. Equality in the limiting variance in a unit direction requires the unmodified quartic density and a centred score approaching balanced signs in marginal $L^2$.

Whenever a bounded label score has a nonconstant limit on this scale, every joint limit of a symmetric observable of bounded second moment and bounded energy $\mathcal E$ defined below is a measurable function of that limit.
\end{theorem}

The proof of the upper bounds uses the quotient hypothesis after Theorem~\ref{arbitrary}. No interaction is fixed across the contractions. Three issues enter at different scales. At order one we must rule out a second direction of fluctuation. At order $\varepsilon=r^{-1/4}$ a change in the signs can alter the curvature of the limiting law. At order $\varepsilon^2$ we have the bound on the mean squared deviation of the absolute values. To pass between the last two scales we will apply entropy contraction to a Poisson equation on a contraction of the matroid.

\subsection{The projection of a fixed score}\label{projection}
Work on symmetric functions and put
\[
 \mathcal A=\varepsilon^{-2}\mathcal L,\qquad
 \mathcal E(Y)=\E Y\mathcal A Y,\qquad U_v=\mathcal A^{-1}(v-\E v),
 \qquad h_i(v)=\varepsilon^{-3}(U_v-E_i U_v).
\]
The inverse gives a centred function. Write $a_v=\|h(v)\|$. A bar and the norm on positions use normalized counting measure as in Lemma~\ref{cost}. Averages over a deleted position $j$ below always use an independent uniform position. The identities
\begin{equation}\label{partsfull}
 \Cov(v,Y)=\varepsilon^{-3}\E\overline{h_j(v)(Y-Y^{(j)})},\qquad
 \E wU_v=\E\ip{h(w)}{h(v)}
\end{equation}
hold for real inputs and any comparisons $Y^{(j)}$ depending only on the other positions. In particular $\E a_v^2=\mathcal E(U_v)$. Theorem~\ref{arbitrary} bounds this by $(H(-b)+o(1))\Var v$. The calculation of \eqref{poiscost}, with general right side and displacement, gives for $\|v\|_2=O(1)$
\begin{equation}\label{vboch}
 \varepsilon^{-2}\E d(h(v))^2+M(v)\le \Var v+b\E a_v^2+o(1).
\end{equation}
Here $M(v)$ uses $h(v)$ in place of $g$. In particular both terms are $O(\Var v)$ uniformly by normalizing first. These estimates hold on each conditional law after fixing one label, with the rank there and the same limiting $b$.

\proofstep{Bounds for the changes of length}
For a vector $h=h(v)$ compare with $h^j$ having $j$th entry zero and other entries $E_j h_i$. Write $a=\|h\|$, $a_j=\|h^j\|$. Then
\begin{equation}\label{acost}
 \varepsilon^{-6}\E\overline{(a-a_j)^2}\le C\Var v.
\end{equation}
The changes off the diagonal cost at most $M(v)$. Deleting entry $j$ changes the norm by at most $h_j^2/(ra)$, with the ratio zero at zero. Splitting at $2a$ gives
$\E[h_j^4/a^2]\le4\E h_j^2+4r\E d(h)^2$, proving the assertion. For $Z=\overline{fh}$ with any bounded label score $f$ we have the same estimate using $Z^{(j)}=\overline{f h^j}$, with a constant depending on the score bound. Also, $\varepsilon^{-3}\|h-h^j\|$ may be large from the diagonal alone. We always separate that entry.

For bounded centred $v$ the squares $a_v^2$ are uniformly integrable. We give a quantitative version used below. First let
\[
 U=\int_0^t e^{-s\mathcal A}v\,\dd s,\qquad
 h_j=\varepsilon^{-3}(U-E_j U),\qquad A=\|h\|,\qquad P=\E v^2 .
\]
For fixed $t$, $U$ is bounded, $\|\mathcal A U\|_2\le 2\sqrt P$, and
\begin{equation}\label{fintail}
 \E A^2\one_{\{A>2R\}}\le C_t P/R \quad (R\ge1),\qquad
 \E h_j^2\one_{\{|h_j|>4R\}}\le C_t P(R^{-1}+\varepsilon^2).
\end{equation}
Constants here may depend on the uniform bound for $v$. Test $\mathcal A U$ against $U\chi_R(A)$ with $\chi_R$ zero up to $R$, one above $2R$ and linear between. In the form subtract $(E_j U)\chi_R(A_j)$. The term with the change of cutoff is at most $C_tP/R$ by \eqref{acost}. The forcing term satisfies the same bound by Cauchy--Schwarz and $\Pr(A>R)\le CP/R^2$. This proves the first inequality. The second follows by splitting at $|h_j|=2A$ and using $d(h)$. Since $|h_j|\le C_t\varepsilon^{-3}$, this gives a uniform $L^{5/2}$ bound for a random entry. For $U_v$ use the integral to infinity. The omitted gradient after time $t$ has squared norm in expectation at most $C e^{-c t}P$ by the gap. This proves uniform integrability for both the squared norm and a squared entry. It applies also to inputs approximable uniformly in $L^2$ by bounded ones. The full $U_v$ for bounded $v$ has bounded fourth moment by interpolation between the supremum bound and exponential decay in $L^2$.

Fix a uniformly bounded centred label score $f$ for which $X_f=\varepsilon^3\sum_i f(X_i)$ has a nonconstant limiting law. All its exponential moments at fixed arguments are bounded by integrating the variance bound along external fields. For $Z_v=\overline{f h(v)}$ we have $\E Z_{X_f}=\E X_f^2$ by \eqref{partsfull}.

\begin{lemma}\label{overlap}
After passage to a subsequence there is a constant $\rho>0$ such that for every sequence of real inputs $v$ bounded in $L^2$,
\begin{equation}\label{rigidprojection}
            |Z_v|-\rho a_v\longrightarrow0\qquad\text{in probability}.
\end{equation}
Moreover $\rho\le\limsup\E|f(X_1)|$.
\end{lemma}
\begin{proof}
For any fixed finite list of inputs the absolute values of each vector $h$ differ from $a$ by $O_{L^2}(\varepsilon)$ in the position norm. Whenever two limiting lengths are positive their signs agree up to an overall sign on all but a vanishing fraction of the positions. This follows by applying the same estimate to the sum, as in \eqref{common}. In particular the limiting squared ratios $Z_v^2/a_v^2$ agree wherever both are defined.

We prove a useful identity for any such list that includes a bounded input $w$. Pass to a joint limit of the lengths, projections and $w$. Let $F$ be the common squared ratio where any length is positive and zero elsewhere. Then
\begin{equation}\label{flatcov}
                          \Cov(w,F)=0
\end{equation}
in the limit. To see this, choose a smooth odd function $\psi$ bounded by one, equal to the sign for $|t|\ge1/2$. With $k$ indexing the list, use
\[
 D_k=\overline{f\psi(h(k)/a_k)},\qquad
 F_\delta=\sum_k c_kD_k^2,\quad
 c_k=\frac{(a_k-\delta)_+^2}{\delta^2+\sum_l(a_l-\delta)_+^2}.
\]
Here $a_k$ denotes the length for input $k$. In $D_k$ use the denominator $\max(a_k,\delta)$, which makes no change when $c_k>0$. Where $a_k$ has a positive limit above $\delta$, $D_k-Z_k/a_k$ tends to zero in probability. Thus the successive limits of $F_\delta$ as $r\to\infty$ and $\delta\downarrow0$ give $F$.

Use \eqref{partsfull} for $F_\delta$ and $w$, deleting as in \eqref{acost}. At fixed $\delta$, terms from changing $D_k$ with nonzero weight tend to zero. Here are details of the derivative estimate. Replace the diagonal summand by zero at cost $O(1/r)$. At fixed denominator the remaining change has size at most $C_\delta\|e_{\cdot j}\|$ times the square root of the fraction of entries meeting the transition interval, with $e$ from this input. When $a_k>\delta$ this fraction tends to zero in probability, since $d(h(k))\to0$ and $\E\|e_{\cdot j}\|^2=O(\varepsilon^6)$. Changing the denominator costs at most $C_\delta|a_k-a_k^{(j)}|$ times a fraction tending to zero for the same reason. These estimates follow along the segment joining the entries, since a displacement of at least $\delta/4$ is needed for an entry initially above three quarters of the length to reach half the length at fixed denominator. The changes divided by $\varepsilon^3$ are bounded in $L^2$ and tend to zero in probability after weighting. Their products with $h_j(w)$ vanish in $L^1$ by uniform integrability of its square.

The changes of the $c_k$ have first-order coefficients $\sum_k D_k^2\partial_l c_k$. At fixed $\delta$ we may use these derivatives at the original vector of lengths, by continuity, \eqref{acost} and the same uniform integrability. They are bounded by $C/(\delta+\max a_k)$. In the limit where the maximum is positive their products with $a_w$ tend to zero as $\delta\downarrow0$, since the participating squared ratios agree and the sum of the weights tends to one with derivative tending to zero. At a zero maximum all the derivatives vanish, and $a_w=0$. In the iterated limit the bound $a_w/(\delta+\max a_k)\le1$ gives domination, since $w$ was included in the list. For a random entry $|h_j(w)|-a_w\to0$ in $L^2$. Hence Cauchy--Schwarz with \eqref{acost}, first at fixed $\delta$ and then by bounded convergence of the limiting products, gives \eqref{flatcov}.

Fix a convergent joint law of the length and projection for $X_f$ first. Starting on any further subsequence, adjoin an arbitrary prescribed input of bounded second moment and extract a joint limit. Denote its common squared ratio by $F_1$, extended by zero on the inactive set. There is a uniformly bounded symmetric input with that joint limit. Indeed for fixed $\delta$ the difference between $F_\delta$ and the expression with $D_k$ replaced by $Z_k/\max(a_k,\delta)$ tends to zero in probability after weighting. The latter expression is a bounded continuous function of the lengths and projections on their closed constraint set $|Z_k|\le\|f\|_\infty a_k$. Decrease $\delta$ along a diagonal sequence, testing against a countable determining family. This realizes $F_1$ on the original finite spaces without choosing any coupling of different ranks.

Adjoin this bounded input and its length and projection. Repeat, always preserving earlier joint limits. The resulting consistent countable law can be obtained by diagonal extraction, since each coordinate is tight. At stage $n+1$ the ratio $F_{n+1}$ equals $F_n$ on the old active set. These sets increase, and all ratios are bounded by $\|f\|_\infty^2$ and vanish off their respective sets. Hence $F_n$ converges in $L^2$. Equation~\eqref{flatcov} gives $\Cov(F_n,F_{n+1})=0$, so the limit is constant. This constant is positive since $\E Z_{X_f}\to\lim\E X_f^2>0$ with uniformly integrable projections. It is determined by the initially fixed law on the event $a_{X_f}>0$ in the limit. Thus every subsequent extraction and every prescribed input give the same constant $\rho^2$. On zero lengths the projection vanishes as well. This proves \eqref{rigidprojection} by contradiction along subsequences. Replacing $|h|$ by $a$ and using concentration of $\overline{|f|}$ gives the stated upper bound.

\end{proof}

\subsection{Integration in one direction}\label{oplim}

Use $f/\rho$ in place of $f$ and write $X=X_f/\rho$ for the rescaled statistic. In the rest of the proof $f$ and $Z_v$ refer to the rescaled score and its projection. Thus $|Z_v|-a_v\to0$ in probability. For any two real inputs bounded in $L^2$,
\begin{equation}\label{pairproject}
          \ip{h(v)}{h(w)}-Z_v Z_w\longrightarrow0
                          \quad\text{in probability}
\end{equation}
by polarization. For bounded inputs the convergence holds in $L^1$.

\proofstep{One probability space for the limit}
Include $X$ and any prescribed countable collection of tight symmetric observables. Use as inputs rational polynomials in arctangents of finite lists of these coordinates. For each input adjoin the coordinates $U_v,Z_v,a_v$ and repeat countably many times. Every input has a fixed bounded continuous formula on its finite list, evaluated at each rank. For each added coordinate the square is uniformly integrable by \eqref{fintail}, the gap and the semigroup approximation. The whole countable family is tight, by choosing coordinate cutoffs with summable exceptional probabilities. Extract one joint limit and write $x$ for the limit of $X$. The cylinder algebra is dense in $L^2$ of this law by polynomial approximation on the compactified coordinates and approximation by finite-coordinate conditional expectations.

Let $Tv$ denote the limiting coordinate $Z_v$ for an algebra input. Simultaneous linear relations persist on the countable algebra. In particular for any two inputs
\[
 \|Tv-Tw\|_2^2=\lim_r\E a_{v-w}^2
          \le H(-b)\Var(v-w),
\]
by \eqref{rigidprojection} and uniform integrability. Thus the definition descends to equivalence classes, even if different formulas give identical limiting variables. The same reasoning applies to the coordinate $U_v$ by the gap. Extend by continuity and complexification, put $S=T^*$, and take inner products linear in the first argument. We have $T1=0$. A prescribed extra coordinate with only bounded second moments belongs to the limiting $L^2$ by Fatou. Pairings with bounded cylinder tests pass to the limit by uniform integrability of its first power. This argument does not assert convergence of its second moments. We prove the stronger compactness statement for bounded energy in Section~\ref{compactprofile}.

We will use an additional coordinate later. If a tight nonnegative $L_r$ with limit $L$ satisfies
\begin{equation}\label{limd}
        (L_r|Z_v|-d(h(v))/\varepsilon)_+\to0
                        \quad\text{in probability}
\end{equation}
for bounded real inputs, include it now. For the first application take $L_r=0$. We claim that there is a linear operator $R$ such that
\begin{align}
 \|R v\|_2^2+\E[(L^2-b)|T v|^2]&\le\|v-\E v\|_2^2,\label{operatorcost}\\
 S\phi'(x)=\phi(x)-\E\phi(x),\qquad S R v&=T v-\E T v,\qquad
 U_v\longrightarrow S T v .\label{primitiveop}
\end{align}
The arrow identifies the limiting coordinate. The first primitive identity follows by using \eqref{partsfull} on $\phi(X)$ with a summand removed and expanding to first order, for smooth functions with bounded first and second derivatives. For the last identity test $U_v$ against every real cylinder $w$. By \eqref{partsfull} and \eqref{pairproject}, $\lim\E wU_v=\E(Tw)(Tv)$. The cylinder tests include functions of the added coordinates, so density identifies the coordinate itself with $STv$.

For the middle identity we show for real centred bounded tests $v,w$ that
\begin{equation}\label{weakprimitive}
 |\E w T v|\le\|T w\|_2\liminf\sqrt{M(v)} .
\end{equation}
In \eqref{partsfull} test $w$ against the signed length of $h(v)$. More precisely use $\theta(Z_v/\delta)k_\delta(a_v)$ where $\theta$ is smooth, bounded by one and equal to the sign outside $[-1,1]$, and $k_\delta$ is a smooth approximation of the positive part above $2\delta$, vanishing below $2\delta$, with derivative between zero and one and $|k_\delta(a)-a|\le3\delta$ for $a\ge0$. For fixed $\delta$ we may cap the length smoothly at a large height first with derivative at most one. The derivative in $Z_v$ vanishes in the limit since $|Z_v|-a_v\to0$. First-order replacement is justified by \eqref{acost} and uniform integrability of $h_j(w)^2$ as above. On the support of the length derivative the diagonal contribution to the change of length divided by $\varepsilon^3$ tends to zero in probability, since it is at most $\varepsilon h_j(v)^2/(2\delta)$ there. Its second moments are bounded by the proof of \eqref{acost}. The other changes of length have absolute value at most $\|e_{\cdot j}(v)\|$. Cauchy--Schwarz gives \eqref{weakprimitive} after removing the cap and sending $\delta$ to zero.

For the cost, first fix a truncation height $D$. Relation \eqref{limd} implies
\[
 \liminf_r\varepsilon^{-2}\E d(h(v))^2
          \ge \E\min(D,L^2|Tv|^2).
\]
This uses convergence in probability of the one-sided error and a bounded continuous truncation. In \eqref{vboch} the term $b\E a_v^2$ converges with either sign of $b$ by uniform integrability. Send $D$ to infinity. Thus the right side of \eqref{weakprimitive} is at most $\|Tw\|_2$ times the square root of $\Var v-\E[(L^2-b)|Tv|^2]$. On the closure of the range of $T$ represent the functional $Tw\mapsto\E wTv$ for centred real cylinder $w$ by $Rv$, assigning zero to constants in the input $v$. This is well defined by the bound, and uniqueness gives linearity. The adjoint identity yields $SRv=Tv-\E Tv$. For differences of inputs we now have
\[
      \|R v\|_2^2+\|L T v\|_2^2
           \le \Var v+b_+\|Tv\|_2^2,\qquad b_+=\max(b,0).
\]
Hence both maps extend continuously. Almost sure convergence on a further subsequence identifies the second extension with multiplication by $L$ after $T$. Taking limits preserves the original signed inequality \eqref{operatorcost}. The real and imaginary parts give the complex version.

\proofstep{Changing the external field}
For every complex number $t$ we prove
\begin{equation}\label{productop}
 \|S T v\|_2^2-\frac{|\E e^{\bar t x} S T v|^2}{\E e^{2\operatorname{Re}(t)x}}
         \le H(-b)\|T v-t S T v\|_2^2 .
\end{equation}
The score $f$ need not have unit norm. To keep the coefficient of $t$ we must pair its gradient against a second solution of the Poisson equation.

Take a bounded cylinder input $v$. Change the field by $e^{2\operatorname{Re}(t)X}$, with normalizing constant $N_r$. Use primes for the new law. For a uniformly bounded centred test $w$ under that law take
$U'=\int_0^u e^{-s\mathcal A'}w\,\dd s$
at fixed time $u$, and denote its scaled differences by $h'_j$. Replacing $\mathcal A'U'$ by $w$ costs $O(e^{-cu})$ in $L^2$ of the tilted law. We have
\[
 \|\mathcal A U'\|_2=O_{t,u}(1),\qquad
 \|h'_j-\varepsilon^{-3}(U'-E_jU')\|_2=o(1)
\]
under the original law. Indeed the two conditional densities for a refill have ratio $1+O_t(\varepsilon^3)$. Subtracting $E'_jU'$ shows
$|(E_j-E'_j)U'|\le C_t\varepsilon^6 E'_j|h'_j|$.
Now $\mathcal A=\varepsilon^{-6}\overline{(I-E_j)}$. The $L^{5/2}$ estimate in \eqref{fintail} under the new field and all fixed moments of the density ratio in either direction give the two bounds, also with exponent $9/4$ in place of two for these gradients and the forcing.

Apply \eqref{partsfull} under the new law to $Y=e^{-tX}U_v$ with comparison $e^{-t(X-\varepsilon^3 f(X_j))}E_jU_v$. After division by $\varepsilon^3$ the difference is
\[
 e^{-tX}\big(h_j(v)-t f(X_j)U_v+o_{L^2}(1)\big)
\]
with the error inside the parentheses in the original law. On changing measure the outside factor becomes $e^{\bar t X}/N_r$. Write $Z'=r^{-1}\sum_j f(X_j)h'_j$. In the original law apply \eqref{pairproject} to the real and imaginary parts of $\mathcal A U'$ and $v$. The gradient of the former solution is $\varepsilon^{-3}(U'-E_jU')$, which differs from $h'_j$ by $o_{L^2}(1)$ for a uniform position. Thus
\[
  \frac1r\sum_j\overline{h'_j}\big(h_j(v)-t f(X_j)U_v\big)
             -\overline{Z'}(Z_v-t U_v)\longrightarrow0
                        \quad\text{in probability}.
\]
The overlines in this display denote complex conjugation. The convergence holds in $L^1$ after multiplication by $e^{\bar t X}$. Indeed the two factors before this multiplication have exponents $9/4$ and $2$ on the joint space of a basis and a uniform position, and $4/9+1/2<1$. The exponential has all fixed moments. The same estimates handle the Taylor error.

By \eqref{rigidprojection} for the original forcing, the difference of $|Z'|^2$ and $\|h'\|^2$ tends to zero in probability, first in the original law and then in the tilted law by the density moment bound. Apply the assertion to the real and imaginary parts separately. Under the tilted law the squares are uniformly integrable by \eqref{fintail} at fixed $u$. Consequently
$\E'|Z'|^2\le (H(-b)+o(1))\E'|w|^2+o(1)$
by the spectral bound on the truncated inverse. Cauchy--Schwarz with the entire exponential placed on $Z'$ gives
\[
 |\E'\bar wY|\le
 \sqrt{\big((H(-b)+o(1))\E'|w|^2+o(1)\big)/N_r}\,
           \|Z_v-t U_v\|_2+O(e^{-cu})+o(1).
\]
The semigroup error here is uniform for bounded test norm since $N_r\E'|Y|^2=\E |U_v|^2$. For $w$ take the centred radial truncation of $Y$ at a fixed height. Pass first to the joint limit, with tilted density $e^{2\operatorname{Re}(t)x}/N$, $N=\E e^{2\operatorname{Re}(t)x}$. The squared moduli of $Y$ are uniformly integrable under the new laws by cancellation of the exponential and uniform integrability of $|U_v|^2$ under the original laws, using tightness of $Y$ under the original laws. Send $u$ to infinity and then the height to infinity. The left side becomes the tilted variance. Multiplying the resulting variance inequality by $N$ gives \eqref{productop}. Density extends it to all inputs. The proof uses each fixed $t$ on the original joint limit, since it only estimates pairings and takes no joint limit of the tilted gradients.

\proofstep{Exclusion of a second variable}
Write $\mathcal H=L^2(x)$ and $\mathcal N=\mathcal H^\perp$. By \eqref{primitiveop} the space $\mathcal H$ is invariant under $S$, since smooth compactly supported functions have primitives of the permitted kind. Consequently $\mathcal N$ is invariant under $T$. Let $P$ project onto $\mathcal N$ and $A=PS|_{\mathcal N}$. On $\mathcal N$,
\[
                  A^*=T|_{\mathcal N}=A\,P R|_{\mathcal N}.
\]
Since $\|R\|\le1$ by \eqref{operatorcost}, multiplying the factorization by its adjoint gives $A^*A\le AA^*$. Thus $B=A^*$ is hyponormal, meaning $\|B^*v\|\le\|Bv\|$ for every $v\in\mathcal N$. In particular $\|B\|$ is its spectral radius. Indeed
$\|Bv\|^2\le\|v\|\,\|B^*Bv\|\le\|v\|\,\|B^2v\|$,
so the norms of successive powers on any vector are log-convex. Apply the spectral radius formula to unit vectors approaching the norm.

Suppose $B\ne0$. Take $\lambda$ in its spectrum of modulus $\|B\|$ and unit vectors $v_n\in\mathcal N$ with $(B-\lambda)v_n\to0$. Such vectors follow by taking the resolvent at $(1+1/n)\lambda$ and normalizing approximate norm maximizers of the resolvent, whose norm tends to infinity. We also have
\[
       (\lambda/\bar\lambda)v_n-Rv_n\longrightarrow0 .
\]
Indeed with the inner product linear in the first argument, $\lambda+o(1)=\ip{A P Rv_n}{v_n}=\ip{Rv_n}{Bv_n}=\bar\lambda\ip{Rv_n}{v_n}+o(1)$. Use $\|R v_n\|\le1$.

By \eqref{primitiveop}, $S Rv_n=T v_n=Bv_n$. Consequently
\[
                  S v_n=\bar\lambda v_n+o(1),\qquad
                  S T v_n=|\lambda|^2 v_n+o(1).
\]
Take $t=1/\bar\lambda$ in \eqref{productop}. The right side tends to zero. The subtracted mean also tends to zero because $v_n$ is orthogonal to every function of $x$. This contradicts $|\lambda|>0$, so $B=0$.

It follows that $S$ takes values in $\mathcal H$. By \eqref{primitiveop} so does $T$. For a symmetric observable $Y$ of bounded energy and second moment included in the joint limit, the form inequality
\[
 |\E wY|\le (\E a_w^2)^{1/2}\mathcal E(Y)^{1/2}
\]
shows that its limit is orthogonal to $\mathcal N$, since the first factor converges to $\|T w\|_2$ for every centred bounded cylinder input, and we can then use density. This proves the graph assertion.

\proofstep{Recovering the density}
Let $\mu$ denote the limiting law of $x$. Its support is an interval by \eqref{tiltgap} at zero tilt, applied directly to the bounded label score $f$. Suppose the interval is nontrivial. For centred $v\in\mathcal H$ the first identity of \eqref{primitiveop} gives an equality of finite signed measures
\begin{equation}\label{flux}
      (T v)\,\mu = \left(\int_{(x,\infty)}v(t)\,\mu(\dd t)\right)\dd x .
\end{equation}
Indeed apply the identity to a primitive of a compactly supported test and use Fubini's theorem. Write $A_0=T x$ and $m(x)=\int_{(x,\infty)} t\,\mu(\dd t)$. The mean of $x$ is zero, so $m$ is positive and bounded below on compact interior intervals. The same holds on a one-sided neighbourhood of a finite endpoint carrying an atom.

On any of these intervals, $L^2(\mu)$ embeds continuously into $L^1(\dd x)$ by \eqref{flux} with $v=x$ and Cauchy--Schwarz. Hence $S h$ for $h\in\mathcal H$ agrees locally $\mu$-almost everywhere with an absolutely continuous primitive of $h$, by smooth approximation in $L^2(\mu)$ and uniform convergence of the integrals after fixing one additive constant. More explicitly, for approximants $h_n$ the primitives anchored at a fixed interior point converge uniformly on the interval by the $L^1(\dd x)$ embedding. The constants of integration converge by averaging against $\mu$ on a smaller interval of positive mass, since $S h_n\to S h$ in $L^2(\mu)$. The same argument uses the closed one-sided interval at a putative endpoint atom. At the endpoint itself \eqref{flux} forces $A_0$ to vanish if that atom exists. Since $S$ on the full space takes values in $\mathcal H$ and $T$ has range in $\mathcal H$, we have $S=S(I-P)$. Thus $A_0$ has an absolutely continuous representative with $A_0'=(I-P)R x$ by \eqref{primitiveop}.

This representative is positive. In fact $A_0\ge0$ by \eqref{flux} and continuity on the support. The absolutely continuous part of $\mu$ has density $p=m/A_0$ almost everywhere. Consequently $\int |A_0'|^2/A_0\,\dd x$ is finite on the indicated intervals. The square root of $A_0$ has square-integrable derivative there, as seen by first adding a positive constant under the square root. At any zero $x_0$, Cauchy--Schwarz gives $A_0(x)\le C|x-x_0|$, contradicting local integrability of $m/A_0$. Formula \eqref{flux} now excludes every singular part in the interior and any endpoint atom.

On compact interior intervals $p=m/A_0$ is positive and continuous with square-integrable weak derivative, since $m'=-xp$. Write $V=-\log p$. For real smooth $\phi$ supported compactly in the interior, put $v=-(p\phi)'/p$. This is a centred $L^2(\mu)$ function. Then $T v=\phi$ by \eqref{flux}, and $(I-P)R v=\phi'$ by the primitive identity. If $\E[L^2\mid x]\ge G(x)$ for a continuous nonnegative $G$, inequality \eqref{operatorcost} gives
\[
       \int (V'\phi-\phi')^2p\,\dd x\ge
                   \int \big((\phi')^2+(G-b)\phi^2\big)p\,\dd x .
\]
After cancellation the left side less the derivative term is $-\int V'(p\phi^2)'\,\dd x$. By local Sobolev approximation we may use $\phi=\psi/\sqrt p$ for smooth compactly supported $\psi$. This proves $V''\ge G-b$ on squares, hence on every nonnegative test by using a smooth square root after adding a positive constant on a neighbourhood of its support and cutting off. For $G(x)=(x+c)^2$ integration gives the asserted density of $x+c$. The comparison after \eqref{convexreweight} bounds its variance, with equality only for the indicated density.

The construction shows in particular that the joint limits of $Z_X,a_X$ are both the strictly positive function $A_0(x)$ almost surely. For the input $X$ use bounded truncations and the uniform $L^2$ approximation afforded by the exponential moment bound. The same argument applies to any additional countable collection of bounded inputs, including functions of variables adjoined later.

\subsection{Conditioning on one label}\label{pinfull}

Keep the normalized score $f$ and put
\[
 g=h(X),\qquad a=\|g\|,\quad \sigma_i=\operatorname{sgn}g_i,\qquad
 s(z)=\text{a majority sign of }\sigma_1\text{ given } X_1=z .
\]
Use $+1$ at zeros and ties. Write $m_z=\Pr(X_1=z)$ and $p_z=\Pr(\sigma_1\ne s(z)\mid X_1=z)$ for $m_z>0$. We will prove
\begin{equation}\label{badset}
                 \sum_{z:p_z>\delta}m_z=O_\delta(\varepsilon)
                         \qquad(\delta>0).
\end{equation}

We first explain how a test can have small pairing with a Poisson gradient even if it has large energy. For a bounded comparison test $Y$, insert $\chi(a_v)Y$ into \eqref{partsfull}, where $\chi$ is one up to $R$ and zero beyond $2R$ with slope bounded by $1/R$. In the expression for $\E (v-\E v)Y$ the cost of removing the part above $R$ and differentiating the cutoff is bounded by
\begin{equation}\label{highcut}
 C\|Y\|_\infty\|v-\E v\|_2(\E a_v^2)^{1/2}/R .
\end{equation}
Indeed use Chebyshev and \eqref{acost} with the comparison $\chi(a_v^{(j)})Y^{(j)}$, taking the same bound for $Y^{(j)}$. In the remaining pairing use $\chi(a_v)$ at the original basis. There $|h_j(v)|$ is at most $2R$ plus a term of $L^2$ norm at most $C\varepsilon\|v-\E v\|_2$ by \eqref{vboch}. Thus for the normalized change $\Delta_j Y=\varepsilon^{-3}(Y-Y^{(j)})$ the remaining cost is at most
\begin{equation}\label{lowcut}
     2R\,\E|\Delta_jY|+C\varepsilon\|v-\E v\|_2\|\Delta_jY\|_2 .
\end{equation}
We may use these estimates on just one term of a product difference, treating the others before sending $R$ to infinity.

Suppose a set of labels with $p_z>\delta$ has mass $m$ with $m/\varepsilon\to\infty$. For any symmetric $Y$ of bounded second moment and any set $D$ of mass $m$, Corollary~\ref{rarecritical} gives
\begin{equation}\label{condlaw}
 \sum_{z\in D}m_z|\E[Y\mid X_1=z]-\E Y|
       \le C\|Y\|_2(\varepsilon m+\varepsilon^2\sqrt m).
\end{equation}
Indeed test against the signs of the differences on $D$ and use exchangeability. We can therefore choose a sequence of labels $z$ in the indicated set such that, conditionally on $X_1=z$, the joint limit of $X,Z_X,a$ is unchanged, the first two moments of $X$ converge to their previous limits, and
\begin{equation}\label{tagbounds}
 \E_z (|g_1|-a)^2=O(\varepsilon^2/m),\quad
 \E_z g_1^2=O(1/m),\quad
 \E_z (g_1-E_jg_1)^2=O(\varepsilon^6/m).
\end{equation}
Here $j$ is uniform among the other positions and $\E_z$ indicates conditioning. Use \eqref{condlaw} on a countable convergence-determining family and on the first two powers of $X$. The three displayed bounds hold on a common positive fraction of the set by averaging and \eqref{vboch}.

Use primes for the conditional law on the remaining $r-1$ positions with $\varepsilon'=(r-1)^{-1/4}$. Its statistic $X'$ uses the same score centred in that law and scaled by $(\varepsilon')^3$. Then $X'-X\to0$ in conditional $L^2$. The restriction of $U_X$ satisfies
\[
 \mathcal A' U_X=(\varepsilon/\varepsilon')^2(X-\varepsilon g_1)
                  =X'+o_{L^2}(1).
\]
Thus the conditional solution for $X'$ has gradient differing in mean squared position norm by $o(1)$ from the restriction of $g$ to the other positions, by the gap and \eqref{tagbounds}. Its length $a'$ and projection have the same limit $A_0(x)>0$ as before. In particular Lemma~\ref{overlap} has normalization one in this conditional law. We may apply all of Section~\ref{oplim} to the conditional sequence with $\sigma_1$ included in the limiting coordinates.

Write $F$ for the limit of $\sigma_1$. For every smooth $\phi$ supported compactly in the interior of the interval of $x$ and every bounded centred cylinder input $v$ in this conditional construction we claim
\begin{equation}\label{tagflat}
                  \E v F\phi(x)=\E (T v)F\phi'(x).
\end{equation}
Choose $\alpha>0$ with $A_0>6\alpha$ throughout a neighbourhood of the support. Use as test
\[
        \phi(X')\,\chi(a')\,\operatorname{clip}(g_1/\alpha),
\]
where $\chi$ is zero below $3\alpha$ and one above $4\alpha$, with a bounded derivative, and clipping is to $[-1,1]$. The test has the indicated limit by \eqref{tagbounds}. We have $\E_z(|g_1|-a)^2=O(\varepsilon^2/m)$ for the original $a$. To retain that rate in the cutoff, we can sharpen the comparison of $a'$ with $a$ as follows. Use as length instead the norm of the gradient of the restricted $U_X$ with the conditional normalization. This length has bounded energy by \eqref{acost} and differs from $a$ by $O_{L^2}(\varepsilon^2/\sqrt m+\varepsilon^4)$ by removing the first entry and adjusting the scale. Use this length in $\chi$.

Apply \eqref{partsfull} in the conditional law, first with the large cutoff of \eqref{highcut} at $R$. Changing the clip while the length cutoff is nonzero has normalized $L^2$ cost $O_\alpha(1/\sqrt m)$ by \eqref{tagbounds}. Its support has probability $O_\alpha(\varepsilon^2/m)$, since $|g_1|\le2\alpha$ or $|g_1-E_jg_1|>\alpha$ is necessary. Thus \eqref{lowcut} bounds its contribution by $O_{\alpha,R}(\varepsilon/m+\varepsilon/\sqrt m)=o(1)$. The length cutoff changes on the support of $\phi$ with probability tending to zero. Its normalized change is bounded in $L^2$, so uniform integrability of the squared gradient entry makes this contribution vanish. The change in $\phi$ gives the right side of \eqref{tagflat} by Taylor expansion, on removing the large cutoff as $R\to\infty$. The clipping factors at the two endpoints differ by $o_{\Pr}(1)$, which suffices in this term. This proves the claim.

By density we may take $v$ orthogonal to functions of $x$. Then $T v=0$ and \eqref{tagflat} shows $F$ is a function of $x$. With $v=-(p\psi)'/p$ as in the density argument, $Tv=\psi$, so \eqref{tagflat} gives $\int F(p\psi\phi)'=0$ on the interior. Approximate compactly supported functions divided by $p$ in the local first-order Sobolev norm to conclude that $F$ is constant. This contradicts the conditional minority probability at least $\delta$, proving \eqref{badset}.

In particular the expected disagreement of $\sigma$ and $s$ tends to zero. Let
\[
 X_s=\varepsilon^3\sum_i(s(X_i)-\E s(X_1)).
\]
Then $X_s-X\to0$ in $L^2$. To see this, for every bounded cylinder input $v$ the limiting value of $\overline{s h(v)}$ is $Tv$, since $a$ has a positive limit and $Z_X/a\to1$ in probability. Use \eqref{common} and uniform integrability. Identity \eqref{partsfull} gives the same inner products for the limits of $X_s$ and $X$. Include $X_s$ in the joint limit and use the exponential moments to obtain the assertion.

\subsection{What a small set of labels can change}\label{smallsign}

Put $L_r=\bar\sigma/\varepsilon$. This is tight since
$|\bar\sigma|\overline{|g|}\le d(g)+\varepsilon^3|X|$
and $1/a$ is tight. Moreover \eqref{limd} holds for $|L_r|$. Indeed on $a_v$ bounded below, \eqref{common} shows that the signs of $h(v)$ differ from $\sigma$, up to overall sign, on a fraction $O_{\Pr}(\varepsilon^2)$. Use the same inequality for $h(v)$ with $\bar h(v)=\varepsilon^3(v-\E v)$, then let the lower cutoff tend to zero. In \eqref{operatorcost} we can therefore use the square of any limit of $L_r$.

We show that for any deterministic group $D$ of marginal mass $m=O(\varepsilon)$ every limit of
\[
                     J_r=\varepsilon^{-1}\overline{\sigma\one_D}
\]
is constant. Include $J_r$ and the centred sum $W$ with score $w=\one_D/\varepsilon$ in the joint limit. Corollary~\ref{rarecritical} gives bounded second moments, and $\bar w-\E w(X_1)\to0$ in $L^2$. For bounded centred cylinder inputs,
\begin{equation}\label{smallrep}
                  \E vW=\E\overline{h(v)w}=\E Z_v J_r+o(1).
\end{equation}
In fact \eqref{common} gives an error tending to zero in probability since $\varepsilon\|w(X_1)\|_2=o(1)$. The scalar multiplier of $\sigma$ differs from $Z_v$ by $o_{\Pr}(1)$ since $Z_X/a\to1$. Products are uniformly integrable as in Theorem~\ref{motion}. In the limit $W_0=SJ$ is a function of $x$, with bounded derivative $J$ projected on functions of $x$ since $|J|\le\limsup m/\varepsilon$. This follows from the primitive description of $S$ and $T|_{\mathcal N}=0$. The graph argument in Theorem~\ref{motion} makes this Lipschitz function affine. Hence $\E[J\mid x]$ is constant.

We need the stronger conclusion that $J$ itself is constant. This will allow the use of convergence in probability on the complementary group. Replace $\sigma_i$ by $\operatorname{clip}(g_i/\alpha)$, truncate the average divided by $\varepsilon$ at a fixed height above $\limsup m/\varepsilon$, and multiply by a cutoff in $a$ zero up to $3\alpha$ and one from $4\alpha$. Denote this bounded test by $Y$. Its limit is $J$ times the length cutoff, since $\E(|g_i|-a)^2=O(\varepsilon^2)$ makes the average clipping error $O_\alpha(\varepsilon)$ on that support. The normalized changes satisfy
\begin{equation}\label{smallvar}
                \E|\Delta_jY|=O_\alpha(1),\qquad
                \varepsilon\|\Delta_jY\|_2=o(1).
\end{equation}
For the length change use \eqref{acost}. Removing term $j$ costs at most $\varepsilon^{-4}/r=1$. For the remaining terms let $B_j$ be the fraction in $D$ where the clip changes while $a>3\alpha$. Then $\E B_j=O_\alpha(\varepsilon^2)$ by the same transition estimate as in \eqref{tagflat}. The change is bounded by $C_\alpha\varepsilon^{-4}\sqrt{B_j}\|e_{\cdot j}\|$. This proves the first bound. For the second, the truncation permits restriction to bases with $\overline{\one_D}=o(1)$ as follows. Corollary~\ref{rarecritical} gives variance $O(\varepsilon^4)$ for this fraction. A sharper tail follows by tilting its count. With $p$ the current probability of $D$ and $z$ the coefficient of its count in the exponent, $p'(z)\le C(p+\varepsilon^{-2}p^2)$. Thus for $0\le z\le c\varepsilon$ we have $p(z)=O(\varepsilon)$ by integration with $c$ small enough. The probability of a fraction above $\sqrt\varepsilon$ is at most $\exp(-c'\varepsilon^{-5/2})$ by the exponential Markov inequality. On this exceptional set use boundedness of $Y$. Elsewhere $B_j\le\sqrt\varepsilon$, giving the second assertion.

Now take a centred limit input $v$ in the kernel of $T$, approximated in $L^2$ by bounded centred cylinder inputs $v_n$. For each $n$ use \eqref{highcut} and \eqref{lowcut}. At fixed $R$ the upper bound in the limit is
\[
 C_\alpha\|v_n\|_2\|T v_n\|_2/R+C_\alpha R .
\]
Let $n\to\infty$, then $R\downarrow0$. Thus $Y$ in the limit is orthogonal to the kernel of $T$. Since this kernel contains $\mathcal N$, $Y$ is a function of $x$. Letting $\alpha\downarrow0$ proves the same for $J$, as required.

\subsection{Rare changes spread over many labels}\label{diffusefull}

It remains to prove that for any sequence $\delta_r\downarrow0$ and $D=\{z:p_z\le\delta_r\}$,
\begin{equation}\label{negligible}
       \frac{1}{\varepsilon}\overline{\one_D\one_{\{\sigma_i\ne s(X_i)\}}}
                   \longrightarrow0\qquad\text{in probability}.
\end{equation}
We will solve an equation with a centred indicator weighted on these rare events. Entropy contraction will give a small factor in the energy of its solution. This is where a variance bound for the contraction alone would lose the required scale.

\begin{lemma}\label{rareheat}
Consider the law obtained by fixing the first label, allowing a mixture over that label. In this lemma write $\mathcal A,\varepsilon$ for the operator and scale on the remaining positions and $\E_z$ for expectation given the first label. Suppose $0\le Y\le1$ is symmetric in those positions and
\[
          \sup_z\Pr_z(Y\ne0)=o(1),\qquad \E Y^2=O(\varepsilon).
\]
Let $v=Y-\E_zY$ and $U=\int_0^t e^{-s\mathcal A}v\,\dd s$ for fixed $t>0$. Then
\[
               \E U^2=o(\varepsilon),\qquad
               \E U\mathcal A U=o(\varepsilon).
\]
\end{lemma}
\begin{proof}
All conditional estimates used in \eqref{fintail} have the same constants. We have $\E v^2=O(\varepsilon)$, $\E U^2=O_t(\varepsilon)$ and $\E_z U=0$. Apply the entropy loss for one deletion in \eqref{allarb} to $F=U^2+\varepsilon$. With $\operatorname{Ent} F=\E[F\log F]-\E F\log\E F$ and conditional subscripts, the chain rule gives
\[
       \E\operatorname{Ent}_z F
           \le C\varepsilon^{-6}\E\overline{\operatorname{Ent}_j F}.
\]
The inner entropy on the right is over a refill. For two independent refills giving $U=u_1,u_2$, bound it in expectation by half the mean of
\[
 (u_1^2-u_2^2)(\log(u_1^2+\varepsilon)-\log(u_2^2+\varepsilon)).
\]
This follows from Jensen's inequality for the logarithm. The product is at most $C(u_1-u_2)^2$ when $|u_1-u_2|\le\sqrt\varepsilon$ because the two arguments of the logarithm are comparable. Otherwise the bound costs an additional factor $C_t\log(2/\varepsilon)$, by separating comparable arguments from ratios greater than four. On the latter event of large difference one of the scaled differences from the conditional mean exceeds $\varepsilon^{-5/2}/2$ in absolute value. The square of the difference is bounded by four times the larger squared deviation. Thus \eqref{fintail} gives $\E\operatorname{Ent}_z F=O_t(\varepsilon)$.

Write $D_0=\{Y\ne0\}$, and take any $k>0$. The entropy inequality, obtained by tilting by $e^{k\one_{D_0}}$, gives
\[
 k\E[F\one_{D_0}]
 \le \E\operatorname{Ent}_z F+\E F\log(1+e^k\sup_z\Pr_z(D_0)).
\]
Letting $k$ increase after taking the upper limit gives $\E[U^2\one_{D_0}]=o(\varepsilon)$. Hence $\E Uv=\E UY=o(\varepsilon)$. By the spectral theorem $0\le\E U\mathcal A U\le\E Uv$, since the multiplier $1-e^{-t\lambda}$ lies in $[0,1]$. The gap gives the other assertion.
\end{proof}

\proofstep{Normalizing the number of changes}
Fix $\alpha>0$ and let $\chi$ be a Lipschitz cutoff zero up to $3\alpha$ and one from $4\alpha$. For a position $i$ put
\[
 F_i=\one_D(X_i)\min\{1,(-s(X_i)g_i/\alpha)_+\},\qquad
 B=\frac{\sqrt\varepsilon}{\sqrt{\varepsilon+\overline{F^2}}},
 \qquad Y_i=\chi(a) B F_i .
\]
Then $0\le Y_i\le1$, $\overline{Y^2}\le\varepsilon$ and $\Pr_z(Y_1\ne0)\le\delta_r$. The square root in $B$ permits a bound even if many labels change on the same basis.

Fix position $i$ and condition on its letter. In the conditional law delete another position $j$. Use $h^j$ from \eqref{acost} for the original $g$ and recompute $F,B,\chi$ with entry $j$ zero. This comparison is a function of the undeleted positions. Average over distinct $i,j$, which is equivalent to fixing $i=1$ and averaging over the other positions. Split the normalized difference of $Y_i$ into
\[
 \frac{\chi(a)-\chi(a_j)}{(\varepsilon')^3} B F_i
 \quad+\quad
 \frac{\chi(a_j)}{(\varepsilon')^3}\big(B F_i-B^{(j)}F_i^{(j)}\big)
              =D_1+D_2 .
\]
Here $\varepsilon'=(r-1)^{-1/4}$. We claim
\begin{equation}\label{radial}
 \|D_1\|_2=O_\alpha(\sqrt\varepsilon),\qquad
 \|D_2\|_2=O_\alpha(1),\qquad
 \E|D_2|=O_\alpha(\varepsilon).
\end{equation}
The first estimate follows by averaging $B^2F_i^2$ before using \eqref{acost}. For the second term set entry $j$ to zero first. On the other entries this changes only the factor $B$. Its effect in position norm is at most $C/(r\sqrt\varepsilon)$ by differentiation in the squared norm, since that norm changes by at most $1/r$. Off the diagonal the radial map $G\mapsto B(G)G$ is $1$-Lipschitz, so \eqref{vboch} proves the second estimate.

For the absolute first moment discard the event $|a-a_j|>\alpha$ at cost $O_\alpha(\varepsilon^3)$ after normalization by \eqref{acost} and boundedness. We may now take $a>2\alpha$. The expected fraction of entries off the diagonal changing in $F$ is $O_\alpha(\varepsilon^2)$, since $|g_i|\le3\alpha/2$ or $|g_i-E_jg_i|\ge\alpha/2$ is necessary. Their mean absolute change before normalization is $O_\alpha(\varepsilon^4)$ by Cauchy--Schwarz. This also bounds the change in the mean square, including $1/r$ for the diagonal.

We detail why the radial factor preserves this last order. Put $u=\|F\|$, $u'=\|F^{(j)}\|$, and let $d_0$ be the fraction of entries with $0<F_i<1$. Then
\[
 \overline F\le u^2+u\sqrt{d_0},\qquad
 u^2|B-B^{(j)}|\le C|u^2-u'^2|,\qquad
 u|B-B^{(j)}|\le C|u-u'|.
\]
The last two inequalities follow by rationalizing the difference of square roots. For the last term in the first bound we use $\E[d_0\one_{\{a>2\alpha\}}]=O_\alpha(\varepsilon^2)$. In bounding $u|B-B^{(j)}|$ the off-diagonal changes cost $O_\alpha(\varepsilon^3)$ in $L^2$. The deletion of entry $j$ alone costs $O(1/(r\sqrt\varepsilon))$ by the same derivative estimate as above, also with the original $u$ as multiplier. Cauchy--Schwarz proves the first moment bound in \eqref{radial}.

Use Lemma~\ref{rareheat} with $Y=Y_1$ at fixed time $t$. In the pairing of $\mathcal A' U$ with $Y$ insert the large-gradient cutoff as in \eqref{highcut} at any fixed $R>0$. Its cost is $o(\varepsilon)/R$ since the forcing has norm $O(\sqrt\varepsilon)$ and the gradient has norm $o(\sqrt\varepsilon)$ in the mixture. The term with $D_1$ is $o(\varepsilon)$ by Cauchy--Schwarz. For $D_2$ use \eqref{lowcut} with the forcing $\mathcal A' U$. The bound is $C_\alpha R\varepsilon+O_\alpha(\varepsilon^{3/2})$. Since the gap is bounded below, the left side satisfies
\[
 \E Y\mathcal A' U\ge (1-e^{-ct})\E (Y-\E_z Y)^2
            \ge (1-e^{-ct})(1-\delta_r)\E Y^2 .
\]
The second inequality uses conditional Cauchy--Schwarz on the support. Sending $R$ to zero gives $\E\overline{Y^2}=o(\varepsilon)$. On $a\ge4\alpha$ we have
$\overline{Y^2}/\varepsilon=\overline{F^2}/(\varepsilon+\overline{F^2})$.
The fraction of disagreements on $D$ differs from $\overline{F^2}$ there by $O_\alpha(\varepsilon^2)$ in mean, by \eqref{vboch}. Since the limiting length is positive almost surely, sending $\alpha$ to zero proves \eqref{negligible}.

\subsection{The curvature and the entropy constant}\label{conclusion}

\begin{proof}[Completion of the proof of Theorem~\ref{full}]
For each fixed $\delta>0$, the labels with $p_z>\delta$ have mass $O_\delta(\varepsilon)$ by \eqref{badset}. Their contribution to $\overline{\sigma-s}/\varepsilon$ converges along further subsequences to a constant by Section~\ref{smallsign} and Corollary~\ref{rarecritical}. The complementary contribution tends to zero in probability in the iterated limit $r\to\infty$, $\delta\downarrow0$, by the sequential assertion \eqref{negligible}. More explicitly take a decreasing sequence of thresholds and simultaneous joint limits for the large-probability groups. The discrepancies of the resulting constants form a Cauchy sequence by the complementary estimate. Hence $\overline{\sigma-s}/\varepsilon$ has a constant limit along this subsequence. As $L_r$ and $X_s$ are tight, the deterministic means $\E s(X_1)/\varepsilon$ are bounded. Thus
\[
             L_r-X_s=\overline{\sigma-s}/\varepsilon+
                          \E s(X_1)/\varepsilon\ \longrightarrow\ c
\]
after one more extraction. Section~\ref{oplim} now gives $V''(x)\ge(x+c)^2-b$. Integrating and applying \eqref{convexreweight} proves the density and variance assertions for the normalized coordinate.

For each additional centred unit score $w$ its sum $W$ on the same scale has bounded second moment. Its limit is a Lipschitz function of $x$ with Lipschitz constant at most one. Indeed \eqref{partsfull} gives
\[
 |\E vW|\le \E[a_v\overline{|w|}]+O(\varepsilon\|w(X_1)\|_2)
           \le \E a_v\,\E|w(X_1)|+o(1)
\]
for bounded centred inputs. Hence the limiting functional on $Tv$ has norm at most one in $L^1$. Extend it to $L^1$ to write the limit of $W$ as $S h$ with $|h|\le1$. The primitive description and projection on functions of $x$ give the claim. The tilt argument in Theorem~\ref{motion} forces this function to be affine. For unbounded scores the same argument applies by truncation, or by clipping at a fixed height $K$ and using Corollary~\ref{rarecritical}. The centred sum removed in clipping has $L^2$ norm $O(1/K)+o(1)$ for unit scores, since the removed first absolute moment is at most $1/K$. Bounded scores have uniformly bounded fourth moments by the all-field estimate. This proves convergence of second moments. It also shows that any nonzero limiting variance gives a bounded score with nonconstant limit on a further subsequence. Apply the scalar argument to all projections of a fixed-dimensional vector to obtain the assertion with $\|u\|\le1$.

Equality in the limiting variance requires the unmodified quartic density and slope of absolute value one. By the identity $\E X W=\E\overline{g w}$ this requires $|\E s(X_1)w(X_1)|\to1$. Indeed replace $g$ by $a s$ using $L^2$ convergence of their difference in position norm, then use concentration of $\overline{s w}$ and $\E a\to\E x^2$. The signs are balanced in the limit. Cauchy--Schwarz gives the stated score rigidity.

The all-field Hessian identity \eqref{exact} gives the upper bound for one label. The conditional chain rule gives the same leading bound times $j$ for $j=o(\sqrt r)$ because the displacement after any such prefix tends to $b$ uniformly. The split in \eqref{ising} and the linear test \eqref{trial} give both lower bounds.
\end{proof}

\section{The full critical window}\label{continuation}

The sign restriction on $b$ in Theorem~\ref{full} came from the argument with the integration operator. A sample of $s\sqrt r$ positions moves the remaining law from $b$ to $b-s$. We will use this to move the density comparison in the opposite direction. The main point is to find the coefficient of the quadratic term introduced by this conditioning.

\begin{theorem}\label{anyb}
For every fixed $b\in\R$ and $rq_r\log 2/4=1+(b+o(1))/\sqrt r$, arbitrary weak triangular matroid weights satisfy \eqref{fullconstant}, the fluctuation and variance equality conclusions of Theorem~\ref{full}, and the three orders in \eqref{allarb}. Put
\[
                Z(b)=\int_{\R}\exp(bt^2/2-t^4/12)\dd t.
\]
If $j/\sqrt r\to s\ge0$ is finite, then
\begin{equation}\label{deficit}
 \liminf(1-\sup_\mu\eta_j)\ \ge\ \frac{Z(b-s)^2}{Z(b)^2},
 \qquad
 \liminf r^{3/2}(1-\sup_\mu\eta(K))\ \ge\ \frac{2\pi}{Z(b)^2}.
\end{equation}
By \eqref{exact} the largest uniform fractional log-concavity parameter is asymptotic to $1/(C(b)\sqrt r)$. The assertions about $K$ refer to relative entropy. At $b=0$ the lower coefficient $2\pi/Z(0)^2=0.5519339\ldots$ improves the direct estimate $\sqrt2/e$ of Theorem~\ref{arbitrary}.
\end{theorem}

\begin{proof}
We carry the following additional assertion through the proof. For a bounded score with nonconstant limiting sum, divide the centred sum on the critical scale by the positive number $\rho$ of Lemma~\ref{overlap}. Up to translation the resulting limit has density \eqref{convexreweight} at displacement $b$. This is what was proved for $b\le0$ before passing to arbitrary linear statistics.

\proofstep{A short interval with uniform estimates}
Fix a finite target $B>0$. Suppose the assertions about the density and the one-label constant hold up to $b_0\ge0$. We can use all estimates up to and including Lemma~\ref{overlap} on a further interval of length $h>0$ depending only on $B$, up to $B$. Here the bounds on the gap and the variance may use a larger constant. To see this, start at $b=b_0+s$ with $0<s\le h$ and pass down $k_*=\lfloor s\sqrt r\rfloor$ positions. At the remaining rank the displacement tends to $b_0$. There the centred pair eigenvalue in every field is at most $(C(b_0)+o(1))/\sqrt r$ by the variance bound for sums. The recurrence in Section~\ref{propagate} gives a bound $O_B(r^{-1/2})$ back to the original rank if $h(1+C(B))<1/2$. This gives the same order for one-position entropy in every intermediate conditional law. Multiplying the deficits over these positions costs at most a fixed factor in the lower bound for the loss at one deletion. Down to displacement zero one uses the same argument on the preceding intervals, then \eqref{allarb}. In particular the loss at one deletion is at least $c_B r^{-3/2}$, which gives the scaled gap by perturbation about the reference law. All bounds apply along arbitrary sequences in the indicated intervals by subsequence compactness.

The proofs of Corollary~\ref{rarecritical} and Lemma~\ref{overlap} use only these uniform bounds and \eqref{vboch}, which holds with either sign of $b$. In the corollary replace $H(-b)$ by a uniform bound on the reciprocal scaled gap. The corresponding one-site variance bound gives uniform exponential moments for bounded centred sums on the critical scale, also under conditioning when centred anew. In this paragraph and below, the label sets, fields and scores can vary with the rank.

\proofstep{What the next label can learn}
In any sequence with these bounds let $X$ be a centred sum for a bounded score normalized by Lemma~\ref{overlap} so that $|Z_v|-a_v\to0$ in probability. Suppose $X$ has nonconstant limit. For any centred unit marginal score $w$, put $W=\varepsilon^3\sum_i w(X_i)$. Then
\begin{equation}\label{regress}
 \left\| W-\frac{\Cov(W,X)}{\Var X}X\right\|_2\to0,\qquad
 \limsup\frac{|\Cov(W,X)|}{\Var X}\le1 .
\end{equation}
For bounded $w$ we may pass to joint limits. If $W$ or $W+X$ has a constant limit the assertion is immediate. Otherwise apply Lemma~\ref{overlap} also to $w$ and $w+f$, where $f$ is the normalized score of $X$. Polarization gives, for each bounded input $v$,
\[
       Z_v(w)Z_v(f)-\kappa a_v^2\to0
       \quad\text{in probability},\qquad
       \kappa=(\rho_{w+f}^2-\rho_w^2-1)/2.
\]
Here the argument denotes the projecting score. Since $|Z_v(f)|-a_v\to0$, this gives $Z_v(w)-\kappa Z_v(f)\to0$ in probability and in $L^1$. On taking $v$ a bounded truncation of $X$ of nonzero limiting covariance with $X$, we also have $|\kappa|=\rho_w\le1$. Equation~\eqref{partsfull} with the sign of $W-\kappa X$ gives $L^1$ convergence, and the moment bounds give $L^2$ convergence. For unbounded scores clip, centre and use Corollary~\ref{rarecritical} as before. The conclusion is uniform over the unit ball by choosing a violating sequence if necessary.

Let $Q=\Var X$, and for a test $F$ write
$d(F)=\varepsilon^{-1}(\E[F(X)\mid X_1]-\E F(X))$.
Since $\E[d(F)w(X_1)]=\Cov(F(X),W)$ by exchangeability, duality against the unit scores in \eqref{regress} gives for bounded $F$
\begin{equation}\label{incrementall}
 \left\|d(F)-\Cov(F(X),X)\,d(\id)/Q\right\|_2=o(1),
 \qquad \|d(\id)\|_2\le Q+o(1).
\end{equation}
The first formula is uniform for bounded tests with a common bound. Moreover $d(\id)=\E[g_1\mid X_1]$ for $g=h(X)$ by \eqref{partsfull}. Its absolute value exceeds $\E a_X$ only by a term tending to zero in positive-part $L^2$, by \eqref{vboch} and the conditional-mean estimate after \eqref{poiscost}. In particular the ratio $d(\id)/Q$ can be approximated in $L^2$ by bounded scores whenever $Q$ is bounded below.

\proofstep{Preserving the normalization under conditioning}
Return to the original law at $b_0+s$ with normalized $X$ as above. Write $\mathcal F_k$ for the first $k$ letters and $\mu_k$ for the conditional law of $X$, using its original centring. Conditional expectations are denoted by $\E_k$. We need only a set of histories of probability bounded away from zero. On these histories we can require, simultaneously for $0\le k\le k_*$,
\begin{align}
 \E_k\min(a_X,1)&\ge c,\qquad \E_k X^2\le C,\notag\\
 \E_k\left[(|Z_X|-a_X)^2+r^{-1}\sum_{i\le k}g_i^2\right]&=o(1),\qquad
 \E_k\left(\varepsilon\sum_{i\le k}g_i\right)^2\le C .\label{goodhistory}
\end{align}
Indeed $\E a_X\ge(\E X^2)/\|f\|_\infty$ and $\E a_X^2=O(1)$, so $\E\min(a_X,1)$ stays positive. The probability that its conditional expectation ever drops below $c$ is at most $(1-\E\min(a_X,1))/(1-c)$ by stopping the complementary martingale. The first small term tends to zero in mean by uniform integrability. The second is dominated by the sum to $k_*$ whose mean is $O(r^{-1/2})$. Finally
\[
           \E\max_{k\le k_*}\left(\varepsilon\sum_{i\le k}g_i\right)^2=O(1).
\]
Condition on the basis. The entries are in uniform order and $\sum_{i\le k}(g_i-\bar g)/(r-k)$ is a martingale. Its terminal second moment is bounded by $C k_*a_X^2/r^2$ and $\bar g=\varepsilon^3 X$. The maximal inequality proves the display. Apply the nonnegative martingale maximal inequality to the conditional expectations of the dominating variables to obtain \eqref{goodhistory}, with deterministic bounds tending to zero where indicated. We stop immediately on violating one of these conditions.

At any such prefix let $n=r-k$ and $\varepsilon_n=n^{-1/4}$. The restriction of $U_X$ to the remaining positions has forcing
\[
          \mathcal A_n U_X=(\varepsilon/\varepsilon_n)^2
                   \left(X-\varepsilon\sum_{i\le k}g_i\right)
\]
bounded in conditional $L^2$. Its conditional gradient is the restriction of $g$ times $(\varepsilon/\varepsilon_n)^3$. Thus its length remains positive with probability bounded below, and the absolute projection on $f$ differs from this length by $o_{\Pr}(1)$ conditionally, by \eqref{goodhistory}. Centring $f$ anew does not affect this conclusion since the residual gradient mean is $\varepsilon_n^3$ times its forcing. Accordingly on every sequence of these prefixes with a nondegenerate limiting $\mu_k$, Lemma~\ref{overlap} gives normalization one for the remaining score. The factor $(\varepsilon/\varepsilon_n)^3$ in the statistic tends to one.

\proofstep{A quadratic change of measure}
Write $m_k=\mu_k(\id)$ and $Q_k=\Var_{\mu_k}(\id)$. For clarity we work up to an additional stop at $Q_k<d$ with $d>0$ fixed for now. At every preceding prefix \eqref{incrementall} furnishes a function $R_k$ of the next label of conditional mean zero, conditional second moment $I_k\le1$ and bounded absolute value depending on $d$. For bounded functions $F$ of common bound,
\begin{equation}\label{posteriorincrement}
 \mu_{k+1}(F)-\mu_k(F)
     =\varepsilon R_k\mu_k((x-m_k)F)+e_k(F),\qquad
 \E_k e_k(F)=0,\quad \E_k|e_k(F)|^2=o(\varepsilon^2).
\end{equation}
Use $d(\id)/Q$ of \eqref{incrementall}, clip, centre and reduce the norm to one if necessary. The change of scale and centring between $X$ and the residual sum costs $o(1)$ in its coefficient. Uniformity follows by taking a subsequence of any violating prefixes, since the conditional laws have bounded means and all centred exponential moments. The tests may be chosen from the prefix.

Starting at $z_0=t_0=0$ set
\[
  \Delta z_k=\varepsilon R_k+\varepsilon^2 I_k m_k,\qquad
  \Delta t_k=\varepsilon^2 I_k,\qquad
  P_k=\prod_{i<k}(1-\varepsilon R_i m_i).
\]
Freeze at stops. Then $0\le t_k\le s$ and $\max_k(|z_k|+|\log P_k|)$ is tight. Indeed the martingale parts have bounded total second moments, the drifts are bounded, and the log remainder is controlled by $C\sum_k\varepsilon^2 R_k^2$. These tail bounds are uniform in fixed $d$ in the upper limit as $r\to\infty$, since $I_k\le1$ and $|m_k|\le\sqrt C$.

For every continuous compactly supported $\phi$,
\begin{equation}\label{undo}
 \max_{k\le k_*}\left|P_k^{-1}\mu_k\!\left(\phi(x)e^{-z_k x+t_kx^2/2}\right)
                    -\mu_0(\phi)\right|\ \longrightarrow0
                     \quad\text{in probability}
\end{equation}
with all quantities evaluated at stopped times. To verify it first stop also when $|z_k|+|\log P_k|$ exceeds a fixed bound. Put $F=\phi e^{-z_k x+t_k x^2/2}$. The next exponential multiplier is
\[
 1-\varepsilon R_k x+\varepsilon^2\big((I_k+R_k^2)x^2/2-I_km_k x\big)
            +O(\varepsilon^3)
\]
on the support. The first-order term in the new integral is $-\varepsilon R_k m_k\mu_k(F)+e_k(F)$. The conditional mean of the second-order term divided by $\varepsilon^2$ is, up to $o(1)$,
\[
 I_k\mu_k((x^2-m_k x)F)-I_k\mu_k((x-m_k)xF)=0 .
\]
Here the second contribution comes from applying \eqref{posteriorincrement} to $xF$. Products with its error have mean $o(\varepsilon^2)$ by Cauchy--Schwarz. Division by $P_{k+1}$ cancels the first-order multiplier, and replacing $P_{k+1}^{-1}$ by $P_k^{-1}$ on $e_k(F)$ costs $o(\varepsilon^2)$ in mean absolute value. Thus the total drift is $o(1)$ and the sum of conditional variances is $o(1)$. The martingale maximal inequality and removal of the additional stop prove \eqref{undo}.

Choose a bound on $|z_k|+|\log P_k|$ retaining positive probability together with \eqref{goodhistory}. This choice precedes that of $d$. Take two nonnegative continuous functions of disjoint compact supports at positive distance with positive integrals under the initial limit. Formula \eqref{undo} gives positive lower bounds on both conditional masses all the way to and including the stopping time, with error tending to zero in probability. The resulting lower bound on $Q_k$ is independent of $d$. Choose $d$ smaller than this bound. The event of hitting the variance stop while the other restrictions hold now has probability tending to zero. For each fixed finite subfamily of a countable determining family in $C_c(\R)$ the errors in \eqref{undo} are simultaneously small outside a set of probability tending to zero. Increase the finite subfamily sufficiently slowly while keeping positive probability. Select one history at each rank from this event, without conditioning the initial law on the selection. These histories reach $k_*$ and have all the required estimates. Their conditional means are bounded by \eqref{goodhistory}, and the uniform centred exponential moment bound gives convergence of second moments whenever the conditional laws converge.

Take a subsequential limit along the selected histories. Write $\nu$ for the original limiting law and $\nu_*$ for the terminal one. The terminal law is tight by \eqref{goodhistory} and nondegenerate by the two masses. For some real $z$, $0\le t\le s$, and $P>0$,
\[
                     \nu_*(\dd x)=P e^{z x-tx^2/2}\nu(\dd x).
\]
Indeed the identity on compact tests determines the measures. The terminal displacement is $b_0$ and its normalization is one. By induction the negative log density $V_*$ satisfies $V_*''\ge(x+c)^2-b_0$ for some translation. Thus $\nu$ has negative log density satisfying
\[
                     V''=V_*''-t\ \ge\ (x+c)^2-b .
\]
This proves the required density assertion on the next interval.

By \eqref{regress} and the clipping estimate, arbitrary fixed-dimensional scores have the stated limiting form. For equality with a centred unit score $w$, its slope relative to $X$ must have absolute value one. For a bounded score with its own nonzero limiting variance the initial scale is at most the limiting marginal first absolute moment by Lemma~\ref{overlap}. Its variance is thus bounded by $C(b)(\limsup\E|w|)^2$. Clipping at $K$ and letting $K$ increase gives the same bound for arbitrary centred unit scores along any subsequence on which the first absolute moment converges. Equality forces that moment to approach one. Hence $\E(|w|-1)^2\to0$ and the signs are asymptotically balanced. The equality assertion on the density follows from \eqref{convexreweight}. The argument for \eqref{fullconstant} is the same as at the end of Theorem~\ref{full}. This finishes the induction in finitely many intervals.

Finally the conditional chain rule over $s\sqrt r$ labels gives the lower bound $\exp(-\int_0^s C(b-u)\dd u)$ for the limiting deficit. Since $C=2(\log Z)'$ this is the first bound in \eqref{deficit}. As in the proof of \eqref{integrated}, apply \eqref{down} after this prefix for $s>b$, then let $s$ increase. The limit $Z(-v)\sqrt v\to\sqrt{2\pi}$ as $v\to\infty$ follows by Gaussian domination. This gives the second bound and the uniform orders of \eqref{allarb} by the split lower tests and Corollary~\ref{slowfast}.
\end{proof}

\subsection{An observation of the limiting direction}\label{weakexperiment}

\begin{theorem}\label{gaussall}
In the window of Theorem~\ref{anyb}, suppose
\[
    \liminf_r\sup_{\Var f(X_1)\le1}
            \Var\!\left(r^{-3/4}\sum_i f(X_i)\right)>0
\]
under the reference laws. Then the posterior approximation \eqref{fullposterior} of Theorem~\ref{experiment} and the comparison of experiments in Theorem~\ref{decision} hold for arbitrary weak triangular matroid laws. The scores $a$ can be chosen to be centred signs.
\end{theorem}
\begin{proof}
We first extend the graph assertion about bounded-energy observables in Theorem~\ref{full} to all $b$. Carry it through the induction in Theorem~\ref{anyb}. In the passage from $b_0$ to $b_0+s$ include a symmetric observable $Y$ with bounded second moment and bounded $\mathcal E(Y)$, and pass to an initial joint limit with $X$. In \eqref{incrementall} and \eqref{posteriorincrement} the test may be any bounded function of the basis. Indeed \eqref{regress} bounds the error of the covariance against any such test, uniformly for each fixed bound. Hence \eqref{undo} holds for compactly supported continuous $\phi(x,y)$ with the same multiplying factor depending only on $x$. On the selected histories we may require bounded conditional second moment and bounded conditional energy of $Y$ at $k_*$. Their expectations are bounded, since the conditional energy uses only the remaining summands of the full form, with a bounded change of scale. To do so fix the probability margin in \eqref{goodhistory} first, then choose both bounds to discard less than half that margin by Markov's inequality. Apply the preceding diagonal choice to compactly supported joint tests. The conditional second moment bound gives tightness in the extra coordinate. The identity of the two limiting laws on compact tests determines them as finite measures, even if the limiting $Y$ has lost some second moment. Thus the limiting joint laws before and after these observations differ by the strictly positive factor $P e^{zx-tx^2/2}$. The terminal law lies on a graph by induction. The same holds for the initial law.

In the proof in Section~\ref{oplim}, both $Z_v$ and $U_v$ have bounded energy for bounded cylinder inputs, by \eqref{acost} and the gap. The graph assertion therefore puts the range of $T$ and the limit of $U_v$ in $\mathcal H=L^2(x)$ for all $b$. Since $S$ preserves $\mathcal H$ by the primitive identity and kills $\mathcal H^\perp$ by the range assertion for $T$, we again have $T|_{\mathcal H^\perp}=0$. The derivation of \eqref{operatorcost} and \eqref{primitiveop} works with $L=0$ and the bound $\|Rv\|_2^2\le\Var v+b\|Tv\|_2^2$ for positive $b$. In particular the density argument and Section~\ref{pinfull} apply without the spectral argument used for $b\le0$.

On any subsequence, clip and centre a score of nonvanishing variance by Corollary~\ref{rarecritical}. Pass to a further subsequence with normalized statistic $X$ as in Lemma~\ref{overlap}. We have proved that $a_X$ converges in law to a strictly positive variable and that
\[
                      \E\|g-a_X s\|^2\to0
\]
for the majority signs $s$ of Section~\ref{pinfull}. Here use uniform integrability and \eqref{badset}. Their one-site means tend to zero by $\bar g=\varepsilon^3 X$ and positivity of the limiting length. Take $a$ in Theorem~\ref{experiment} equal to the centred $s$. For each $k\le D\sqrt r$ restrict $U_X$ to the remaining positions. Its conditional forcing has bounded second moment on average by the calculation in \eqref{goodhistory}. Its scaled differences are the corresponding entries of $g$ times $(\varepsilon/\varepsilon_n)^3$, where $n=r-k$. Their norm has tight reciprocal in probability under the joint law, since the expected sum of removed squares divided by $r$ tends to zero. They are aligned with $s$ in mean square.

Let $V$ be any bounded basis test, allowed to depend on the prefix. In the conditional law write $h$ for its Poisson gradient. By \eqref{vboch} applied also to the restricted forcing and the sum, the argument in \eqref{common} shows
\[
               \E\|h-\overline{s h}\,s\|^2=o(1)
\]
with averages now over the remaining positions. Indeed the comparison holds in probability under the joint law by the preceding length and direction estimates. Uniform integrability for $h$ follows from \eqref{fintail} conditionally with uniform constants. The same statement holds for any sequence of prefix lengths in this range.

For a next-label score $w$ of conditional mean zero and conditional second moment one perpendicular to $a$, $\E_k(\overline{s w})^2=O_D(\varepsilon^2)$ by the conditional variance bound. By \eqref{partsfull}, $\varepsilon_n^{-1}\Cov_k(V,w(X_{k+1}))=\E_k\overline{h w}$. Its mean square tends to zero by conditional Cauchy--Schwarz using the last two estimates and $\E_k\|h\|^2=O_D(1)$. Choose the maximizing $w$ at each prefix, omitting empty orthogonal complements. This proves the error estimate in \eqref{predict}. The conditional variance of $a$ tends to one in mean by concentration of its empirical mean and the bound on the fraction removed. Formula \eqref{increment} holds by exchangeability. The proof from \eqref{predict} through Theorem~\ref{decision} now applies. The limiting law used there is given by Theorem~\ref{anyb}, since $X_s-X\to0$ in $L^2$ by the argument at the end of Section~\ref{pinfull}.

Finally a single choice of signs works along the full sequence. For each fixed integer $m\ge2$ minimize over raw sign assignments the sum of the absolute one-site mean of the raw signs and the maximum posterior error in \eqref{fullposterior} for $1/m\le t_j\le m$, using their centred scores in the quotient. These minima tend to zero by the subsequence argument. Let $m$ increase sufficiently slowly and choose the minimizing signs. The sampling normal approximation and the quantile argument then hold on each fixed compact positive time interval. If variance of the chosen sum were to vanish along a subsequence, \eqref{fullposterior} would make every bounded posterior asymptotically constant. For precision, a bounded centred score with scaled sum $W$ of variance bounded below has $\Cov(W,\varepsilon\sum_{i\le j}f(X_i))=t_j\Var W$ by exchangeability, and the second factor has bounded second moment for $t_j\to1$. Hence $\|\E[W\mid\mathcal F_j]\|_2$ stays bounded below. Clipping $W$ at a sufficiently large fixed height preserves this conclusion by its uniform fourth moment, contradicting constancy of bounded posteriors.
\end{proof}

\section{The sharp profile for a Gaussian observation}\label{heatprofile}

Write
\[
 \pi_b(\dd x)=Z(b)^{-1}e^{bx^2/2-x^4/12}\dd x,\qquad
 Y_s=sX+\sqrt s\,G,\qquad G\sim N(0,1)
\]
with $G$ independent of $X$. For $s>0$ put
\begin{equation}\label{phidef}
 \Phi_b(s)=\sup_{f\in L^2(\pi_b),\,\Var f>0}
        \frac{\Var(\E[f(X)\mid Y_s])}{\Var f(X)},\qquad X\sim\pi_b,
 \qquad \Phi_b(0)=0 .
\end{equation}
This is a linear eigenvalue problem. To use it for relative entropy we must control finite changes of density. We must also compare the different priors allowed by Theorem~\ref{anyb}.

\begin{theorem}\label{gaussprofile}
Suppose the law $\mu$ of $X$ is proportional to $l\,\pi_b$ with $l$ log-concave. Write $\mu_s$ for the law of $Y_s$ and $\nu_s$ for the output with input $\nu$. For every $s>0$,
\begin{equation}\label{sharpgauss}
       D(\nu_s\Vert\mu_s)\le\Phi_b(s)D(\nu\Vert\mu).
\end{equation}
The bound holds also after translating $X$ and multiplying it by a number of modulus at most one. It is sharp for $\mu=\pi_b$. The supremum in \eqref{phidef} is attained by an odd function. Moreover
\begin{equation}\label{strictphi}
 \frac{sC(b)}{1+sC(b)}<\Phi_b(s)<
           1-\frac{Z(b-s)^2}{Z(b)^2}.
\end{equation}
If $\lambda_b$ is the best constant in
$\lambda_b\Var_{\pi_b}f\le\int |f'|^2\dd\pi_b$, then
\begin{equation}\label{lambdaeq}
 \Phi_b(s)\le\frac{s}{s+\lambda_b},\qquad
 \lim_{s\to\infty}s(1-\Phi_b(s))=\lambda_b.
\end{equation}
\end{theorem}

\begin{figure}[!htb]
\centering
\begin{tikzpicture}[font=\small,line join=round,line cap=round]

\begin{scope}[xshift=0.0cm]

\foreach \y/\l in {0/0,1.5/{.5},3/1}{
 \draw[muted!25] (0,\y)--(4.15,\y);
 \node[font=\scriptsize,muted,anchor=east] at (-.03,\y){$\l$};}
\foreach \x in {0,1,2,3,4}
 \node[font=\scriptsize,muted,anchor=north] at (\x*1.0375,-.04){$\x$};
\draw[muted!65] (0,3)--(0,0)--(4.15,0);
\node[dark] at (2.075,3.29){$b=0$};
\node[muted] at (4.44,-.23){$s$};
\draw[rust,dashed,thick] plot coordinates {(0.0000,0.00000) (0.0519,0.16775) (0.1038,0.32092) (0.1556,0.46113) (0.2075,0.58977) (0.2594,0.70805) (0.3113,0.81705) (0.3631,0.91769) (0.4150,1.01081) (0.4669,1.09714) (0.5188,1.17731) (0.5706,1.25190) (0.6225,1.32142) (0.6744,1.38632) (0.7263,1.44700) (0.7781,1.50383) (0.8300,1.55713) (0.8819,1.60719) (0.9338,1.65427) (0.9856,1.69861) (1.0375,1.74042) (1.0894,1.77990) (1.1413,1.81723) (1.1931,1.85255) (1.2450,1.88602) (1.2969,1.91777) (1.3488,1.94791) (1.4006,1.97657) (1.4525,2.00383) (1.5044,2.02979) (1.5563,2.05454) (1.6081,2.07816) (1.6600,2.10071) (1.7119,2.12226) (1.7638,2.14288) (1.8156,2.16262) (1.8675,2.18152) (1.9194,2.19965) (1.9713,2.21704) (2.0231,2.23374) (2.0750,2.24979) (2.1269,2.26521) (2.1787,2.28005) (2.2306,2.29433) (2.2825,2.30809) (2.3344,2.32135) (2.3862,2.33414) (2.4381,2.34648) (2.4900,2.35839) (2.5419,2.36990) (2.5938,2.38102) (2.6456,2.39177) (2.6975,2.40217) (2.7494,2.41223) (2.8013,2.42198) (2.8531,2.43142) (2.9050,2.44057) (2.9569,2.44945) (3.0088,2.45805) (3.0606,2.46640) (3.1125,2.47451) (3.1644,2.48238) (3.2163,2.49003) (3.2681,2.49747) (3.3200,2.50470) (3.3719,2.51173) (3.4238,2.51856) (3.4756,2.52522) (3.5275,2.53170) (3.5794,2.53801) (3.6313,2.54416) (3.6831,2.55015) (3.7350,2.55599) (3.7869,2.56169) (3.8388,2.56724) (3.8906,2.57266) (3.9425,2.57795) (3.9944,2.58311) (4.0463,2.58815) (4.0981,2.59307) (4.1500,2.59788)};
\draw[blue,densely dotted,very thick] plot coordinates {(0.0000,0.00000) (0.0519,0.16591) (0.1038,0.31443) (0.1556,0.44816) (0.2075,0.56921) (0.2594,0.67929) (0.3113,0.77983) (0.3631,0.87202) (0.4150,0.95686) (0.4669,1.03520) (0.5188,1.10775) (0.5706,1.17513) (0.6225,1.23788) (0.6744,1.29646) (0.7263,1.35127) (0.7781,1.40266) (0.8300,1.45094) (0.8819,1.49639) (0.9338,1.53925) (0.9856,1.57974) (1.0375,1.61804) (1.0894,1.65433) (1.1413,1.68876) (1.1931,1.72147) (1.2450,1.75260) (1.2969,1.78224) (1.3488,1.81050) (1.4006,1.83749) (1.4525,1.86327) (1.5044,1.88794) (1.5563,1.91156) (1.6081,1.93420) (1.6600,1.95591) (1.7119,1.97676) (1.7638,1.99679) (1.8156,2.01605) (1.8675,2.03459) (1.9194,2.05244) (1.9713,2.06964) (2.0231,2.08623) (2.0750,2.10224) (2.1269,2.11770) (2.1787,2.13263) (2.2306,2.14707) (2.2825,2.16103) (2.3344,2.17455) (2.3862,2.18763) (2.4381,2.20031) (2.4900,2.21260) (2.5419,2.22451) (2.5938,2.23607) (2.6456,2.24729) (2.6975,2.25819) (2.7494,2.26877) (2.8013,2.27906) (2.8531,2.28906) (2.9050,2.29879) (2.9569,2.30826) (3.0088,2.31747) (3.0606,2.32644) (3.1125,2.33518) (3.1644,2.34369) (3.2163,2.35199) (3.2681,2.36008) (3.3200,2.36798) (3.3719,2.37568) (3.4238,2.38319) (3.4756,2.39053) (3.5275,2.39769) (3.5794,2.40469) (3.6313,2.41152) (3.6831,2.41820) (3.7350,2.42473) (3.7869,2.43112) (3.8388,2.43737) (3.8906,2.44348) (3.9425,2.44946) (3.9944,2.45531) (4.0463,2.46104) (4.0981,2.46665) (4.1500,2.47214)};
\draw[teal,very thick] plot coordinates {(0.0000,0.00000) (0.0519,0.16596) (0.1038,0.31475) (0.1556,0.44900) (0.2075,0.57080) (0.2594,0.68182) (0.3113,0.78345) (0.3631,0.87681) (0.4150,0.96288) (0.4669,1.04246) (0.5188,1.11625) (0.5706,1.18485) (0.6225,1.24879) (0.6744,1.30850) (0.7263,1.36440) (0.7781,1.41683) (0.8300,1.46610) (0.8819,1.51247) (0.9338,1.55619) (0.9856,1.59749) (1.0375,1.63654) (1.0894,1.67353) (1.1413,1.70861) (1.1931,1.74193) (1.2450,1.77360) (1.2969,1.80376) (1.3488,1.83249) (1.4006,1.85991) (1.4525,1.88609) (1.5044,1.91112) (1.5563,1.93506) (1.6081,1.95800) (1.6600,1.97998) (1.7119,2.00107) (1.7638,2.02132) (1.8156,2.04078) (1.8675,2.05949) (1.9194,2.07749) (1.9713,2.09483) (2.0231,2.11154) (2.0750,2.12765) (2.1269,2.14319) (2.1787,2.15820) (2.2306,2.17269) (2.2825,2.18670) (2.3344,2.20025) (2.3862,2.21336) (2.4381,2.22605) (2.4900,2.23834) (2.5419,2.25025) (2.5938,2.26180) (2.6456,2.27300) (2.6975,2.28387) (2.7494,2.29443) (2.8013,2.30467) (2.8531,2.31463) (2.9050,2.32431) (2.9569,2.33372) (3.0088,2.34288) (3.0606,2.35179) (3.1125,2.36046) (3.1644,2.36890) (3.2163,2.37713) (3.2681,2.38515) (3.3200,2.39296) (3.3719,2.40058) (3.4238,2.40801) (3.4756,2.41526) (3.5275,2.42234) (3.5794,2.42925) (3.6313,2.43599) (3.6831,2.44258) (3.7350,2.44902) (3.7869,2.45531) (3.8388,2.46146) (3.8906,2.46748) (3.9425,2.47336) (3.9944,2.47911) (4.0463,2.48474) (4.0981,2.49026) (4.1500,2.49565)};
\end{scope}
\begin{scope}[xshift=5.14cm]

\foreach \y/\l in {0/0,1.5/{.5},3/1}{
 \draw[muted!25] (0,\y)--(4.15,\y);
 \node[font=\scriptsize,muted,anchor=east] at (-.03,\y){$\l$};}
\foreach \x in {0,1,2,3,4}
 \node[font=\scriptsize,muted,anchor=north] at (\x*1.0375,-.04){$\x$};
\draw[muted!65] (0,3)--(0,0)--(4.15,0);
\node[dark] at (2.075,3.29){$b=1$};
\node[muted] at (4.44,-.23){$s$};
\draw[rust,dashed,thick] plot coordinates {(0.0000,0.00000) (0.0519,0.35141) (0.1038,0.64995) (0.1556,0.90481) (0.2075,1.12342) (0.2594,1.31182) (0.3113,1.47489) (0.3631,1.61667) (0.4150,1.74043) (0.4669,1.84891) (0.5188,1.94436) (0.5706,2.02867) (0.6225,2.10340) (0.6744,2.16988) (0.7263,2.22921) (0.7781,2.28234) (0.8300,2.33006) (0.8819,2.37306) (0.9338,2.41190) (0.9856,2.44710) (1.0375,2.47908) (1.0894,2.50821) (1.1413,2.53480) (1.1931,2.55915) (1.2450,2.58149) (1.2969,2.60203) (1.3488,2.62095) (1.4006,2.63843) (1.4525,2.65460) (1.5044,2.66959) (1.5563,2.68351) (1.6081,2.69646) (1.6600,2.70853) (1.7119,2.71980) (1.7638,2.73034) (1.8156,2.74020) (1.8675,2.74946) (1.9194,2.75815) (1.9713,2.76633) (2.0231,2.77403) (2.0750,2.78129) (2.1269,2.78814) (2.1787,2.79462) (2.2306,2.80076) (2.2825,2.80657) (2.3344,2.81208) (2.3862,2.81732) (2.4381,2.82229) (2.4900,2.82702) (2.5419,2.83153) (2.5938,2.83583) (2.6456,2.83993) (2.6975,2.84385) (2.7494,2.84759) (2.8013,2.85117) (2.8531,2.85460) (2.9050,2.85788) (2.9569,2.86103) (3.0088,2.86405) (3.0606,2.86695) (3.1125,2.86973) (3.1644,2.87241) (3.2163,2.87499) (3.2681,2.87747) (3.3200,2.87986) (3.3719,2.88216) (3.4238,2.88438) (3.4756,2.88652) (3.5275,2.88859) (3.5794,2.89059) (3.6313,2.89252) (3.6831,2.89439) (3.7350,2.89619) (3.7869,2.89794) (3.8388,2.89963) (3.8906,2.90127) (3.9425,2.90286) (3.9944,2.90440) (4.0463,2.90590) (4.0981,2.90735) (4.1500,2.90875)};
\draw[blue,densely dotted,very thick] plot coordinates {(0.0000,0.00000) (0.0519,0.33843) (0.1038,0.60824) (0.1556,0.82838) (0.2075,1.01142) (0.2594,1.16600) (0.3113,1.29828) (0.3631,1.41276) (0.4150,1.51281) (0.4669,1.60099) (0.5188,1.67931) (0.5706,1.74932) (0.6225,1.81228) (0.6744,1.86920) (0.7263,1.92092) (0.7781,1.96811) (0.8300,2.01135) (0.8819,2.05111) (0.9338,2.08780) (0.9856,2.12176) (1.0375,2.15328) (1.0894,2.18261) (1.1413,2.20998) (1.1931,2.23558) (1.2450,2.25957) (1.2969,2.28210) (1.3488,2.30330) (1.4006,2.32328) (1.4525,2.34215) (1.5044,2.35999) (1.5563,2.37689) (1.6081,2.39293) (1.6600,2.40816) (1.7119,2.42264) (1.7638,2.43643) (1.8156,2.44958) (1.8675,2.46213) (1.9194,2.47412) (1.9713,2.48558) (2.0231,2.49656) (2.0750,2.50708) (2.1269,2.51716) (2.1787,2.52685) (2.2306,2.53615) (2.2825,2.54509) (2.3344,2.55370) (2.3862,2.56198) (2.4381,2.56997) (2.4900,2.57766) (2.5419,2.58509) (2.5938,2.59226) (2.6456,2.59919) (2.6975,2.60588) (2.7494,2.61236) (2.8013,2.61863) (2.8531,2.62469) (2.9050,2.63057) (2.9569,2.63626) (3.0088,2.64179) (3.0606,2.64714) (3.1125,2.65234) (3.1644,2.65739) (3.2163,2.66230) (3.2681,2.66706) (3.3200,2.67169) (3.3719,2.67620) (3.4238,2.68058) (3.4756,2.68485) (3.5275,2.68900) (3.5794,2.69305) (3.6313,2.69699) (3.6831,2.70083) (3.7350,2.70458) (3.7869,2.70823) (3.8388,2.71180) (3.8906,2.71528) (3.9425,2.71867) (3.9944,2.72199) (4.0463,2.72522) (4.0981,2.72839) (4.1500,2.73148)};
\draw[teal,very thick] plot coordinates {(0.0000,0.00000) (0.0519,0.33951) (0.1038,0.61376) (0.1556,0.84100) (0.2075,1.03256) (0.2594,1.19614) (0.3113,1.33731) (0.3631,1.46022) (0.4150,1.56802) (0.4669,1.66322) (0.5188,1.74778) (0.5706,1.82330) (0.6225,1.89106) (0.6744,1.95214) (0.7263,2.00742) (0.7781,2.05765) (0.8300,2.10344) (0.8819,2.14533) (0.9338,2.18376) (0.9856,2.21914) (1.0375,2.25178) (1.0894,2.28197) (1.1413,2.30998) (1.1931,2.33601) (1.2450,2.36026) (1.2969,2.38290) (1.3488,2.40407) (1.4006,2.42391) (1.4525,2.44253) (1.5044,2.46004) (1.5563,2.47654) (1.6081,2.49209) (1.6600,2.50679) (1.7119,2.52069) (1.7638,2.53386) (1.8156,2.54634) (1.8675,2.55820) (1.9194,2.56948) (1.9713,2.58021) (2.0231,2.59044) (2.0750,2.60019) (2.1269,2.60950) (2.1787,2.61840) (2.2306,2.62692) (2.2825,2.63507) (2.3344,2.64288) (2.3862,2.65037) (2.4381,2.65756) (2.4900,2.66447) (2.5419,2.67111) (2.5938,2.67749) (2.6456,2.68364) (2.6975,2.68956) (2.7494,2.69527) (2.8013,2.70078) (2.8531,2.70609) (2.9050,2.71122) (2.9569,2.71618) (3.0088,2.72098) (3.0606,2.72561) (3.1125,2.73010) (3.1644,2.73444) (3.2163,2.73865) (3.2681,2.74273) (3.3200,2.74669) (3.3719,2.75053) (3.4238,2.75425) (3.4756,2.75787) (3.5275,2.76138) (3.5794,2.76479) (3.6313,2.76811) (3.6831,2.77133) (3.7350,2.77447) (3.7869,2.77753) (3.8388,2.78050) (3.8906,2.78340) (3.9425,2.78622) (3.9944,2.78897) (4.0463,2.79165) (4.0981,2.79426) (4.1500,2.79681)};
\end{scope}
\begin{scope}[xshift=10.28cm]

\foreach \y/\l in {0/0,1.5/{.5},3/1}{
 \draw[muted!25] (0,\y)--(4.15,\y);
 \node[font=\scriptsize,muted,anchor=east] at (-.03,\y){$\l$};}
\foreach \x in {0,1,2,3,4}
 \node[font=\scriptsize,muted,anchor=north] at (\x*1.0375,-.04){$\x$};
\draw[muted!65] (0,3)--(0,0)--(4.15,0);
\node[dark] at (2.075,3.29){$b=2$};
\node[muted] at (4.44,-.23){$s$};
\draw[rust,dashed,thick] plot coordinates {(0.0000,0.00000) (0.0519,0.69310) (0.1038,1.21159) (0.1556,1.60231) (0.2075,1.89891) (0.2594,2.12568) (0.3113,2.30031) (0.3631,2.43573) (0.4150,2.54148) (0.4669,2.62463) (0.5188,2.69046) (0.5706,2.74291) (0.6225,2.78498) (0.6744,2.81894) (0.7263,2.84653) (0.7781,2.86907) (0.8300,2.88761) (0.8819,2.90294) (0.9338,2.91569) (0.9856,2.92635) (1.0375,2.93531) (1.0894,2.94289) (1.1413,2.94933) (1.1931,2.95482) (1.2450,2.95954) (1.2969,2.96360) (1.3488,2.96711) (1.4006,2.97017) (1.4525,2.97284) (1.5044,2.97518) (1.5563,2.97724) (1.6081,2.97906) (1.6600,2.98067) (1.7119,2.98210) (1.7638,2.98338) (1.8156,2.98453) (1.8675,2.98555) (1.9194,2.98648) (1.9713,2.98732) (2.0231,2.98808) (2.0750,2.98877) (2.1269,2.98940) (2.1787,2.98997) (2.2306,2.99049) (2.2825,2.99098) (2.3344,2.99142) (2.3862,2.99183) (2.4381,2.99220) (2.4900,2.99255) (2.5419,2.99288) (2.5938,2.99318) (2.6456,2.99345) (2.6975,2.99372) (2.7494,2.99396) (2.8013,2.99419) (2.8531,2.99440) (2.9050,2.99460) (2.9569,2.99479) (3.0088,2.99496) (3.0606,2.99513) (3.1125,2.99528) (3.1644,2.99543) (3.2163,2.99557) (3.2681,2.99570) (3.3200,2.99583) (3.3719,2.99595) (3.4238,2.99606) (3.4756,2.99617) (3.5275,2.99627) (3.5794,2.99637) (3.6313,2.99646) (3.6831,2.99655) (3.7350,2.99663) (3.7869,2.99671) (3.8388,2.99679) (3.8906,2.99686) (3.9425,2.99694) (3.9944,2.99700) (4.0463,2.99707) (4.0981,2.99713) (4.1500,2.99719)};
\draw[blue,densely dotted,very thick] plot coordinates {(0.0000,0.00000) (0.0519,0.63181) (0.1038,1.04379) (0.1556,1.33367) (0.2075,1.54873) (0.2594,1.71462) (0.3113,1.84648) (0.3631,1.95380) (0.4150,2.04285) (0.4669,2.11793) (0.5188,2.18209) (0.5706,2.23755) (0.6225,2.28596) (0.6744,2.32860) (0.7263,2.36642) (0.7781,2.40022) (0.8300,2.43059) (0.8819,2.45803) (0.9338,2.48295) (0.9856,2.50568) (1.0375,2.52650) (1.0894,2.54563) (1.1413,2.56328) (1.1931,2.57960) (1.2450,2.59475) (1.2969,2.60885) (1.3488,2.62200) (1.4006,2.63429) (1.4525,2.64581) (1.5044,2.65663) (1.5563,2.66680) (1.6081,2.67639) (1.6600,2.68544) (1.7119,2.69400) (1.7638,2.70211) (1.8156,2.70980) (1.8675,2.71710) (1.9194,2.72404) (1.9713,2.73065) (2.0231,2.73695) (2.0750,2.74296) (2.1269,2.74871) (2.1787,2.75420) (2.2306,2.75946) (2.2825,2.76450) (2.3344,2.76933) (2.3862,2.77396) (2.4381,2.77842) (2.4900,2.78270) (2.5419,2.78682) (2.5938,2.79079) (2.6456,2.79461) (2.6975,2.79829) (2.7494,2.80185) (2.8013,2.80528) (2.8531,2.80859) (2.9050,2.81180) (2.9569,2.81489) (3.0088,2.81789) (3.0606,2.82079) (3.1125,2.82361) (3.1644,2.82633) (3.2163,2.82897) (3.2681,2.83153) (3.3200,2.83402) (3.3719,2.83643) (3.4238,2.83878) (3.4756,2.84106) (3.5275,2.84327) (3.5794,2.84543) (3.6313,2.84752) (3.6831,2.84956) (3.7350,2.85155) (3.7869,2.85348) (3.8388,2.85537) (3.8906,2.85720) (3.9425,2.85900) (3.9944,2.86074) (4.0463,2.86245) (4.0981,2.86411) (4.1500,2.86573)};
\draw[teal,very thick] plot coordinates {(0.0000,0.00000) (0.0519,0.64261) (0.1038,1.08620) (0.1556,1.41435) (0.2075,1.66616) (0.2594,1.86414) (0.3113,2.02264) (0.3631,2.15134) (0.4150,2.25711) (0.4669,2.34491) (0.5188,2.41844) (0.5706,2.48053) (0.6225,2.53333) (0.6744,2.57852) (0.7263,2.61744) (0.7781,2.65115) (0.8300,2.68050) (0.8819,2.70618) (0.9338,2.72876) (0.9856,2.74870) (1.0375,2.76639) (1.0894,2.78213) (1.1413,2.79621) (1.1931,2.80884) (1.2450,2.82021) (1.2969,2.83048) (1.3488,2.83978) (1.4006,2.84824) (1.4525,2.85596) (1.5044,2.86301) (1.5563,2.86947) (1.6081,2.87541) (1.6600,2.88088) (1.7119,2.88593) (1.7638,2.89061) (1.8156,2.89495) (1.8675,2.89898) (1.9194,2.90274) (1.9713,2.90625) (2.0231,2.90952) (2.0750,2.91259) (2.1269,2.91547) (2.1787,2.91818) (2.2306,2.92073) (2.2825,2.92313) (2.3344,2.92540) (2.3862,2.92754) (2.4381,2.92957) (2.4900,2.93149) (2.5419,2.93331) (2.5938,2.93504) (2.6456,2.93669) (2.6975,2.93826) (2.7494,2.93975) (2.8013,2.94118) (2.8531,2.94254) (2.9050,2.94385) (2.9569,2.94509) (3.0088,2.94628) (3.0606,2.94743) (3.1125,2.94853) (3.1644,2.94958) (3.2163,2.95059) (3.2681,2.95156) (3.3200,2.95250) (3.3719,2.95340) (3.4238,2.95427) (3.4756,2.95510) (3.5275,2.95591) (3.5794,2.95669) (3.6313,2.95744) (3.6831,2.95817) (3.7350,2.95887) (3.7869,2.95955) (3.8388,2.96021) (3.8906,2.96085) (3.9425,2.96147) (3.9944,2.96206) (4.0463,2.96264) (4.0981,2.96321) (4.1500,2.96375)};
\end{scope}

\draw[rust,dashed,thick] (1.3,-.92)--(2.1,-.92);
\node[anchor=west] at (2.14,-.92){Integrated bound};
\draw[teal,very thick] (5.9,-.92)--(6.7,-.92);
\node[anchor=west] at (6.74,-.92){Sharp profile $\Phi_b$};
\draw[blue,densely dotted,very thick] (10.6,-.92)--(11.4,-.92);
\node[anchor=west] at (11.44,-.92){Linear regression};
\end{tikzpicture}
\caption{The fraction of relative entropy retained at $j\sim s\sqrt r$. The two strict inequalities in \eqref{strictphi} hold even where the curves nearly coincide. Numerical quadrature of \eqref{halfkernel} gives $\Phi_b(1)$ about $0.54551$, $0.75059$ and $0.92213$, respectively.}\label{fig:profiles}
\end{figure}
\subsection{A comparison at two points}\label{twopoint}
We give the proof in the noise variance $t=1/s$. Observing $Y_s/s$ gives $X+\sqrt t\,G$. For the centred Gaussian density $p_t$ of variance $t$ write
\[
 P_t h=p_t*h,\qquad
 R_t^\mu f=\frac{p_t*(f\mu)}{p_t*\mu},\qquad
 q_t^\mu=(\log(p_t*\mu))'.
\]
Use a superscript $0$ for $\pi_b$. The operators $P_t$ and $R_t^\mu$ are adjoints for the input and output probability spaces. The first takes an output test to its expectation given the input. The second takes an input test to its posterior mean.

For $y>x$ and $d=(y-x)/2$ we have
\begin{equation}\label{driftdiff}
              q_t^\mu(y)-q_t^\mu(x)\le 2q_t^0(d).
\end{equation}
Indeed the posterior is proportional to $e^{a z}l(z)\pi_{b-1/t}(\dd z)$, where $a=y/t$. Write $m_l(a)$ for its mean and $m_0$ for the corresponding function with $l=1$. Define $h$ by $m_0(h(a))=m_l(a)$. Differentiation and the comparison at equal means following \eqref{convexreweight} give
$0<h'(a)=m_l'(a)/m_0'(h(a))\le1$.
The function $m_0'$ is even and strictly decreasing on the positive half-line. To recall the strictness, for two independent draws write $U$ for their half-sum and $V$ for their half-difference. The conditional density of $V$ is proportional to
\[
       \exp\{-V^4/6+(b-1/t-U^2)V^2\}.
\]
Thus $\E[V^2\mid U]$ decreases strictly with $|U|$. Increasing the absolute tilt reweights $|U|$ by an increasing ratio of hyperbolic cosines, and the variance is $2\E V^2$. Consequently the integral of $m_0'$ over the interval from $h(x/t)$ to $h(y/t)$ is largest for the full length $(y-x)/t$ centred at zero. Since $q_t^\mu(y)=(m_l(y/t)-y)/t$, this proves \eqref{driftdiff}.

Let $w$ be bounded, Lipschitz, odd and nondecreasing. Suppose that a bounded function $g$ satisfies
\begin{equation}\label{modulus}
                  |g(y)-g(x)|\le2w((y-x)/2),\qquad y\ge x .
\end{equation}
Then $P_tg$ satisfies \eqref{modulus} with $P_tw$ on the right. Pair the two sides of the convolution about $(x+y)/2$. At distance $z>0$ the weight of the difference is $p_t(z-d)-p_t(z+d)\ge0$. The corresponding nonlinear assertion is
\begin{equation}\label{nonlinmod}
 \left|\log R_t^\mu(e^g)(y)-\log R_t^\mu(e^g)(x)\right|
                    \le 2R_t^0 w(d).
\end{equation}
Both new moduli are odd and nondecreasing. For the posterior this follows from symmetry and the covariance of two increasing functions.

\begin{proof}[Proof of \eqref{nonlinmod}]
Set $u=\log R_t^\mu(e^g)$ and $v=R_t^0w$. The heat equation gives
\[
  u_t=\tfrac12 u_{yy}+\tfrac12 u_y^2+q_t^\mu u_y,\qquad
  v_t=\tfrac12 v_{yy}+q_t^0 v_y .
\]
At an interior spatial maximum of $u(t,y)-u(t,x)-2v(t,d)$ the two first derivatives of $u$ are equal to $v_y(t,d)$. Hence the squares cancel. Differentiation twice in the direction $(-1,1)$ gives
$u_{yy}(t,y)-u_{yy}(t,x)\le 2v_{yy}(t,d)$.
The drift contribution has the required sign by \eqref{driftdiff}.

Here are details at the boundary and at infinity. First take $l$ smooth and strictly positive. On $0<t\le T$ we have
\[
 (q_t^\mu)'(y)\le (C(b-1/t)-t)/t^2\le C_T,\qquad
 0\le v_y\le \operatorname{Lip}(w) C(b-1/t)/t\le C'_T .
\]
For small $t$ use $C(-a)\le1/a$ for $a>0$, by integration by parts. The bound for $v_y$ follows by writing the covariance with the posterior coordinate using two copies. Since $q_t^\mu(0)$ stays bounded, $yq_t^\mu(y)\le C(1+y^2)$.

Subtract $\alpha(t)(1+x^2+y^2)$ with $\alpha(t)=\delta e^{Mt}$ from the difference at issue. It is negative at time zero and on $y=x$, and any first contact with zero lies in a compact set. The derivatives at $y,x$ are now $v_y+2\alpha y,v_y-2\alpha x$. As long as $\alpha\le1$, the error in the evolution from the squares, the drifts and the second derivatives is at most $C\alpha(1+x^2+y^2)$, with $C$ independent of $M,\delta$. Taking $M>C$ excludes contact. The same argument works with $-u$, for which the square has the opposite sign. Let $\delta\downarrow0$.

For a general $l$, take the lower semicontinuous convex representative of $-\log l$, allowing $+\infty$ and ignoring endpoints of measure zero. It is the supremum of countably many affine minorants, by separation of its epigraph and second countability. Approximate the maximum of the first $n$ by $n^{-1}\log\sum_{i\le n}e^{n a_i}$ for these affine functions $a_i$. The error is at most $(\log n)/n$ and the first minorant gives an integrable majorant after exponentiation against $\pi_b$. Dominated convergence proves \eqref{nonlinmod}.
\end{proof}

\subsection{From relative entropy to an odd eigenfunction}\label{oddnorm}
Put $A=P_t R_t^0$ on the input space and $B=R_t^0 P_t$ on the output space for the quartic law. They are positive self-adjoint contractions with the same nonzero spectrum, also on the odd subspaces. Both are trace class. In fact $R_t^0$ is Hilbert--Schmidt since, writing $m=p_t*\pi_b$,
\[
 m(y)\ge c_t p_t(y),\qquad
 \int\frac{p_t(y-x)^2}{m(y)}\dd y\le c_t^{-1}e^{x^2/t}.
\]
The first inequality follows from symmetry, and the second bound is integrable in $x$ under $\pi_b$. Positivity of the observation density makes equality in conditional Jensen possible only for a constant. Compactness therefore gives $\Phi_b(s)<1$.

Let $\beta$ be the norm of $B$ on odd functions. We prove \eqref{sharpgauss} with $\beta$ in place of $\Phi_b(s)$. If it fails at some $\eta>\beta$, the variational formula for relative entropy gives a bounded Lipschitz output test $g$ with
\begin{equation}\label{dualj}
 J(g)=\eta\log\int e^{P_tg/\eta}\dd\mu-\log\int e^g\dd(P_t\mu)>0 .
\end{equation}
Here $P_t\mu$ denotes the law of the noisy observation. Bounded Lipschitz tests suffice by approximation under the two output laws. The first term optimizes $\int P_tg\dd\nu-\eta D(\nu\Vert\mu)$ over $\nu$. Keeping its maximizer fixed and then optimizing the output test gives, up to constants,
\[
        g_{\rm new}=\log R_t^\mu(\exp(P_tg/\eta)).
\]
The output density of the maximizing input gives this test directly. Reoptimizing the input shows $J(g_{\rm new})\ge J(g)$.

Start with $g_0=g$ and take as $w_0$ an odd extension of $\min(\operatorname{Lip}(g)z,\|g\|_\infty)$ for $z\ge0$. The two comparisons show that $g_n$ satisfies \eqref{modulus} with $w_n=\eta^{-n}B^nw_0$. These moduli remain bounded and Lipschitz at each step. Their output $L^2$ norms tend to zero, so monotonicity gives $w_n(1)\to0$. Normalize $g_n(0)=0$ and divide the segment from zero to $y$ into pieces of length at most two. Then
\[
                |g_n(y)|\le 2(1+|y|)w_n(1).
\]
The quartic and Gaussian tails allow dominated convergence in \eqref{dualj}, giving $J(g_n)\to0$, a contradiction. For the bare law, perturbation by a bounded centred density increment and $L^2$ approximation give the reverse bound $\Phi_b(s)\le\beta$. This proves equality and odd attainment. Translation and a decrease of the absolute scale are realized by translating the output, rescaling it and adding independent Gaussian noise.

In particular $\Phi_b(s)$ is the largest eigenvalue on $(0,\infty)$ with measure $\pi_b$ restricted to that half-line and kernel
\begin{equation}\label{halfkernel}
 k_t(x,z)=\int_0^\infty
 \frac{[p_t(y-x)-p_t(y+x)][p_t(y-z)-p_t(y+z)]}{m(y)}\dd y.
\end{equation}
There is no factor of two, since each half of each integral has already been paired with its reflection. The kernel is strictly positive. A maximizer on the half-line has constant sign by the Rayleigh quotient and is strictly positive up to sign by its equation, which also gives simplicity there. If $H$ denotes this operator, its positive eigenvalues give convergent bounds
\[
      \frac{\Tr H^{n+1}}{\Tr H^n}\le\Phi_b(s)\le(\Tr H^n)^{1/n}
                   \qquad(n\ge1).
\]
These formulas use only ordinary integrals of the specified densities.

\subsection{Strict inequalities and the large-sample limit}\label{phitail}
For $f(X)=X$ the linear regression on $Y_s$ explains fraction $sC(b)/(1+sC(b))$ of the variance. The posterior mean is nonlinear because its derivative in $Y_s$ is the strictly varying variance of the tilted $\pi_{b-s}$. This proves the first strict inequality in \eqref{strictphi}.

For $X\sim\pi_b$ put $L_f(s)=\E\Var(f(X)\mid Y_s)$. We have
\begin{equation}\label{mmse}
             L_f'(s)=-\E\Cov(f(X),X\mid Y_s)^2 .
\end{equation}
Indeed differentiating $\int (P_t(f\pi_b))^2/(P_t\pi_b)\dd y$ in noise variance and integrating by parts gives $-\int |(R_t^0 f)'|^2(P_t\pi_b)\dd y$. The spatial derivative is the posterior covariance divided by $t$. This calculation holds first for bounded $f$, by Gaussian smoothing and cutoff on expanding intervals. On compact positive time intervals the posterior variance bound $C(b-s)$ bounds the squared covariance in expectation by $C(b-s)\|f\|_2^2$. Approximation thus gives the integrated identity for every $L^2$ test, also down to zero since the explained variance tends to zero there. The latter follows for bounded tests by convergence in total variation of $(X,\sqrt s X+G)$ to $(X,G)$ and then by truncation.

For every nonconstant $f$, posterior variance of $X$ is strictly less than $C(b-s)$ off $Y_s=0$ and the posterior has full support with positive density. Thus $L_f'(s)>-C(b-s)L_f(s)$ almost everywhere. Integrate for the eigenfunction attaining \eqref{phidef} at the prescribed final time. This gives the strict upper bound, since $C=2(\log Z)'$.

The constant $\lambda_b$ is positive. On the positive half-line use Cauchy--Schwarz on $f(x)-f(0)$ with the density $p$ of $\pi_b$. The integral of $p(x)\int_0^x p^{-1}$ is finite, since the integrand is $O(x^{-3})$ at infinity by differentiation of the exponential. Use symmetry on the negative half-line. For any bounded test $h$ of the noisy output, Gaussian integration by parts yields
\[
 \lambda_b\Var_{\pi_b}(P_th)\le\int |(P_th)'|^2\dd\pi_b
             \le t^{-1}\E\Var(h(X+\sqrt tG)\mid X).
\]
The norm on the output side now gives the first part of \eqref{lambdaeq}. Conversely use $f(X+\sqrt tG)$ to estimate $f(X)$ for smooth compactly supported $f$. The mean squared error divided by $t$ tends to $\int|f'|^2\dd\pi_b$. Taking the infimum after division by $\Var f$ proves the limit by cutoff and smooth approximation. This completes the proof of Theorem~\ref{gaussprofile}.

The function $\Phi_b(s)$ is continuous jointly in $(b,s)$ for $s>0$. Conjugate the posterior operator to Lebesgue spaces with kernel $p_t(y-x)\sqrt{p(x)/m(y)}$. The Hilbert--Schmidt estimate above gives locally uniform integrable tails in $x$ and, on bounded $x$, uniform Gaussian tails in $y$. Dominated convergence on compact sets gives norm continuity on odd functions. At zero \eqref{strictphi} gives $\Phi_b(s)\sim sC(b)$ locally uniformly. At infinity, \eqref{mmse} implies
\[
 (1-\Phi_b(S))\,Z(b-S)^{-2}\ge
 (1-\Phi_b(s))\,Z(b-s)^{-2}\qquad(S\ge s).
\]
Consequently $\lambda_b>2\pi/Z(b)^2$, by fixing any positive $s$.

\begin{corollary}\label{quarticlsi}
For every $\mu$ proportional to $l\,\pi_b$ as in Theorem~\ref{gaussprofile},
\[
  \operatorname{Ent}_\mu(g^2)\le \frac{2}{\lambda_b}\int |g'|^2\dd\mu,\qquad
  \operatorname{Ent}_\mu(F)=\E_\mu F\log F-(\E_\mu F)\log(\E_\mu F).
\]
The coefficient is sharp for $\pi_b$.
\end{corollary}
\begin{proof}
For smooth bounded $F$ bounded away from zero, constant outside a compact set, the derivative in $t$ of $\operatorname{Ent}_{P_t\mu}(R_t^\mu F)$ equals
$-\tfrac12\int |(R_t^\mu F)'|^2/(R_t^\mu F)\dd(P_t\mu)$
by the same integration by parts. As $t\downarrow0$ the integral tends to $\int |F'|^2/F\dd\mu$. Indeed the derivative is bounded by $\operatorname{Lip}(F)C(b-1/t)/t$ and converges locally in the interior to $F'$ by rescaling the posterior around the observation by $\sqrt t$. The density of $\mu$ is positive and continuous there, so the rescaled posterior tends to a standard Gaussian with its first two moments, uniformly on compact interior intervals. Couple the observations using the same $X,G$ and apply dominated convergence, also to the entropy at zero. Now \eqref{sharpgauss} and \eqref{lambdaeq} give the assertion with $F=g^2$ by taking $F=g^2+\delta$ and then $\delta\downarrow0$. Truncation, cutoff and local smooth approximation extend the bound to locally absolutely continuous $g$ of finite norm and energy. At a finite endpoint one may first extend a bounded truncation constantly from an interior point to the endpoint, then let that point approach the endpoint. Linearization about constants proves sharpness.
\end{proof}

\section{The entropy profile for all weak triangular laws}\label{profile}
For each rank use the supremum over the matroids, weights and fields of Theorem~\ref{phase}, and put
\[
 b_r=\sqrt r\,(rq_r\log 2/4-1),\qquad
 \eta^*_{r,j}=\sup_\mu\eta_j(\mu).
\]
We can now determine the fraction retained when it is small and the fraction lost when it is small, as well as the limiting curve between these regimes.

\begin{theorem}\label{allprofile}
Let $b_r\to b\in\R$. For $1\le j<r$ we have
\begin{align}
 \eta^*_{r,j}&\sim C(b)\,j/\sqrt r &&(j/\sqrt r\to0),\notag\\
 \eta^*_{r,j}&\longrightarrow\Phi_b(s) &&(j/\sqrt r\to s\in(0,\infty)),\label{profileres}\\
 1-\eta^*_{r,j}&\sim\lambda_b(1-j/r)\sqrt r/j &&(j/\sqrt r\to\infty).\notag
\end{align}
The split law \eqref{ising} attains all three asymptotics. The same answers hold for the supremum of the squared maximal correlation between the basis and the observed $j$-set. In the middle regime the convergence to $\Phi_{b_r}(j/\sqrt r)$ is uniform on compact sets of the two parameters with $s>0$.
\end{theorem}

We prove the middle assertion first. Write $P_jF=\E[F\mid\mathcal F_j]$ on the ordered probability space, for a test of the basis. Its value is independent of the order of the observed set. For a density $F$, the ratio in question is $\operatorname{Ent}(P_j F)/\operatorname{Ent}(F)$. Two difficulties arise in passing to the limit. Even for bounded tests the best score could have vanishing variance. Also, an additive error in entropy can be arbitrarily large compared with the denominator. We treat these difficulties separately. Throughout, constants in uniform estimates can be chosen for $b_r$ in a fixed compact interval and $0\le j\le D\sqrt r$, with $D$ fixed. At a prefix of length $k$ the remaining rank $n=r-k$ has displacement $b_r-k/\sqrt r+o(1)$.

\subsection{Bounded tests and vanishing scores}\label{stopprofile}
For a law at rank $n$ with marginal $p$ define
\[
 W_h=n^{-3/4}\sum_{i=1}^n (h(X_i)-p h),\qquad
 Q=\sup_{\Var_p h\le1}\Var(W_h).
\]
For each fixed $A<\infty$ and $j/\sqrt r\to s>0$ we claim, uniformly for $0\le F\le A$, that
\begin{equation}\label{boundedprofile}
   \operatorname{Ent}(P_j F)\le\Phi_b(s)\operatorname{Ent}(F)+o(1).
\end{equation}
The same assertion holds with variance for $|F|\le A$.

First suppose $Q\ge d>0$ at the initial rank. Pass to a joint limit $(T,F_\infty)$ of the centred statistic $T_r$ of Theorem~\ref{gaussall} and $F$. In \eqref{fullposterior} the ratio as a function of the reported score converges locally uniformly by boundedness of the test and the Gaussian factor. Its denominator is bounded away from zero on compact sets. The reported score converges in law to $sT+\sqrt s G$. Thus $P_jF$ converges in distribution to $\E[F_\infty\mid sT+\sqrt s G]$, where $G$ is independent of the limiting pair. Boundedness gives convergence of entropies and variances. Apply Theorem~\ref{gaussprofile} to $\E[F_\infty\mid T]$, using homogeneity of entropy and Jensen's inequality. For variance use linearization. This argument is uniform by subsequence extraction, also for observation times tending to zero by Theorem~\ref{anyb}.

Now stop at the first prefix where the remaining $Q$ is at least $d$, or at $j$ if that occurs first. Before the stop, duality against centred unit scores of the next letter gives
\[
       \Var_k(P_{k+1}F)\le n^{-1/2}d\,\Var_k F .
\]
Indeed $\Cov_k(F,h(X_{k+1}))=n^{-1/4}\Cov_k(F,W_h)$. For a nonnegative test the conditional entropy increment is at most this variance divided by $P_kF$, interpreted as zero at zero. It is bounded by $n^{-1/2}d A$. The accumulated expected increment before stopping is $O_D(d A)$, and the corresponding variance cost is $O_D(d A^2)$.

After a hit at $k/\sqrt r\to u$ the preceding nondegenerate bound uses $\Phi_{b-u}(s-u)\le\Phi_b(s)$. Indeed $\pi_{b-u}$ has log-concave density relative to $\pi_b$ and shortening the observation adds noise after rescaling. The bound applies uniformly to the conditional tests by choosing a violating history otherwise. The expected conditional entropy at the stop is at most the initial entropy by the chain rule, and the same holds for variance. Sending $d\downarrow0$ proves \eqref{boundedprofile}.

\subsection{Alternatives of large entropy}\label{largeprofile}
We need the following strengthening of the one-label bound. For every $\zeta>0$ there is a finite $A_\zeta$ such that, for all sufficiently large ranks in the given window and all alternatives,
\begin{equation}\label{largeone}
        \sqrt n\,D_1\le A_\zeta+\zeta D_n .
\end{equation}
The constant in front of $D_n$ can be made arbitrarily small. The additive term in \eqref{largeone} makes this useful first for $D_n\to\infty$.

\proofstep{The cost of changing a marginal}
Let $p'$ be the alternative marginal, $u=p'-p$, $a=\sum_i|u_i|$ and $p_\theta=p+\theta u$. Omit loops. For $0\le\theta<1$ let $I(\theta)$ be the minimum full relative entropy with marginal $p_\theta$. Its minimizer is an external field of the original law. To see this, the possible marginals form the convex hull of the vectors $\one_B/n$, and $p_\theta$ is in its relative interior. Minimize the log partition function of the score $\sum_{i\in B}z_i$ minus $n p_\theta\cdot z$ on the span of the differences of the basis vectors $\one_B$. The objective is coercive there by relative interior, and its Hessian is the positive definite covariance on that span. Differentiation gives the marginal equation and the entropy identity by the chain rule for a change of field. Differentiating once more, or using Cauchy--Schwarz in the covariance form, gives for every score $h$
\[
  (u\cdot h)^2\le \frac{I''(\theta)}{\sqrt n}\Var_\theta(W_h).
\]
In fact $n u$ is the covariance matrix times the derivative of the field and $I''$ is its quadratic form on that derivative. The variance refers to the minimizing field, with centring immaterial.

Put $z_i=u_i/(p_\theta)_i$. Then
\[
 D_1=\int_0^1(1-\theta)\E_{p_\theta} z^2\dd\theta,\qquad
 \int_0^1(1-\theta)I''(\theta)\dd\theta\le D_n .
\]
For the latter use $I(0)=I'(0)=0$ and the feasible mixture of the two full laws up to each interior endpoint, then monotone convergence. For $L\ge1$ take $h=z\one_{\{|z|>La\}}$. The support has $p_\theta$-mass at most $1/L$. By Corollary~\ref{rarecritical} and its extension in Theorem~\ref{anyb},
\[
 \Var_\theta(W_h)\le C\big((\E_{p_\theta}|h|)^2+n^{-1/2}\E_{p_\theta}h^2\big)
             \le C(L^{-1}+n^{-1/2})\E_{p_\theta}h^2 .
\]
Here $u\cdot h=\E_{p_\theta}h^2$. The remaining part of $\E_{p_\theta}z^2$ is bounded by $La^2$. Integration gives
\begin{equation}\label{rareone}
     \sqrt n\,D_1\le L\sqrt n\,a^2+C(L^{-1}+n^{-1/2})D_n .
\end{equation}

\proofstep{Uniform improvement for large tilts}
For $|h|\le1$ write $\Lambda(t)=\log\E e^{t W_h}$. All fields obey $\Lambda''\le C$, by Theorem~\ref{anyb}. Moreover for each fixed $t$,
\begin{equation}\label{fixedtilt}
  \limsup_{n\to\infty}\ \sup_{\mu,h}\Lambda(t)
                    \le C_0(1+|t|^{4/3})
\end{equation}
with $C_0$ independent of $t$. Indeed take a limiting score distribution by Theorem~\ref{anyb}, using the all-field bound for uniform integrability. Its form is $c(X-\E X)$ with $|c|\le1$ and $X$ of density proportional to $l\,\pi_\beta$ for a limiting displacement $\beta$. Jensen bounds its exponential moment by that of $c(X-X')$ for an independent copy $X'$. Conditional on $U=(X+X')/2$, the half-difference $V$ has density proportional to
\[
 e^{-V^4/6+B V^2}
   e^{-(B-\beta+U^2)V^2}l(U+V)l(U-V),
\]
where $B$ is an upper bound on the displacements. The last three factors after the first exponential form an even nonincreasing function of $|V|$. The expectation of $\cosh(2ctV)$ is thus at most its expectation under the first exponential alone. Absorbing the linear term in half the quartic gives \eqref{fixedtilt}.

The same bound holds for the centred cumulant after any field shift. Fix $T>1$. For all sufficiently large $n$, uniformly in $u\in\R$,
\[
 0\le\Lambda'(u+T)-\Lambda'(u)
 \le\frac{\Lambda(u+2T)-\Lambda(u)-2T\Lambda'(u)}{T}
 \le C_1 T^{1/3}.
\]
The upper bound follows by integrating the increasing derivative over the second half of the interval. Sum in intervals of length $T$, using monotonicity for the remainder and changing $h$ to $-h$ for negative arguments. Integration and then $T\to\infty$ give
\[
          \Lambda(t)=o(t^2)\qquad(n\to\infty,\ |t|\to\infty)
\]
uniformly. Taking $h_i=\operatorname{sgn}u_i$ in the entropy variational inequality yields
\[
 n^{1/4}a=\E_\nu W_h\le(D_n+\Lambda(t))/t\qquad(t>0).
\]
The quadratic bound gives $\sqrt n\,a^2\le C D_n$ always. If $D_n\to\infty$, take $t=M\sqrt{D_n}$ and then $M\to\infty$ to get $\sqrt n\,a^2=o(D_n)$. In \eqref{rareone} take $L$ large. This proves \eqref{largeone}, using the uniform linear estimate for bounded $D_n$.

Applying \eqref{largeone} under each alternative prefix and summing by the chain rule gives, after adjusting $\zeta$,
\begin{equation}\label{largej}
       \operatorname{Ent}(P_jF)\le A_{\zeta,D}\E F+\zeta\operatorname{Ent}(F)
                           \qquad(F\ge0,\ j\le D\sqrt r).
\end{equation}
Indeed the expected remaining divergence under the alternative prefix law is at most the initial divergence. In particular the retained fraction tends to zero whenever the initial divergence tends to infinity.

\subsection{Compactness for variance and entropy}\label{smallprofile}
The possible concentration of a test on very small sets matters even when its variance is one. We first remove this problem for the linear operator. For any event $E$ on bases of probability $p\downarrow0$,
\begin{equation}\label{smallset}
               \E(P_j\one_E)^2=o(p)
\end{equation}
uniformly as $r\to\infty$. In fact the output under conditioning on $E$ has divergence $o(\log(1/p))$ by \eqref{largej}. The set where $P_j\one_E>\delta$ has reference probability at most $p/\delta$. Its conditional probability under $E$ tends to zero by the binary entropy inequality
$D(Q\Vert P)\ge Q(A)\log(1/P(A))-\log 2$.
Taking expectation of the posterior under that conditional law and then letting $\delta\downarrow0$ gives \eqref{smallset}.

Let $B,B'$ be independent posterior bases given the same sample. For $h$ supported on a set of probability tending to zero, integration of \eqref{smallset} over the level sets of $h^2$ gives
\[
 \E\min(h(B)^2,h(B')^2)=o(\E h^2).
\]
The expected maximum is at most $2\E h^2$. Cauchy--Schwarz applied to the square roots of the minimum and maximum gives $\|P_jh\|_2^2=o(\|h\|_2^2)$. The errors are uniform over all subsets of the shrinking support, by a violating sequence argument. Clip any centred unit test at heights $\pm A$. The remainder is supported on a set of probability at most $A^{-2}$. Apply the variance version of \eqref{boundedprofile} to the clipped test, whose variance is at most one. Taking the upper limit first in rank and then in $A$ proves
\begin{equation}\label{l2profile}
           \Var(P_jh)\le(\Phi_b(s)+o(1))\Var h
\end{equation}
for all square-integrable tests. The same truncation argument works along any sequence of laws for which the bounded-test coefficient is known.

For densities $F$ with $H=\operatorname{Ent}(F)$ bounded above and bounded away from zero, write $F=(F\wedge A)+(F-A)_+$. The second summand has mass $O((H+1)/\log A)$ and entropy at most $H+o_A(1)$ uniformly for bounded $H$. Indeed $(F\wedge A)\log(F\wedge A)+(F-A)_+\log (F-A)_+\le F\log F$ pointwise, and normalization adds only the binary entropy of the tail mass to the sum of the two entropies. Apply subadditivity of entropy, \eqref{boundedprofile} to the first summand and \eqref{largej} to the second. Taking $r\to\infty$, $A\to\infty$ and $\zeta\downarrow0$ proves the sharp ratio bound in this case.

\proofstep{Perturbations on small sets}
It remains to consider $H\downarrow0$. The quadratic approximation to entropy is uniform only near one. We prove that if $v\ge0$ satisfies
\[
       m=\E v=O(H),\qquad \E v\log_+v=O(H),
\]
then
\begin{equation}\label{spike}
       \operatorname{Ent}(1+P_jv)=o(H)
                \qquad(0\le j\le D\sqrt r).
\end{equation}
Write $m_k=P_kv$ and $H_k=\operatorname{Ent}_k(1+v)/(1+m_k)$, where the subscript denotes entropy conditional on the prefix. We have
\[
 \E(1+m_k)H_k\le \operatorname{Ent}(1+v)=O(H),\qquad
 \E[m_k\one_{\{m_k>\delta\}}]=o(H)
\]
for each fixed $\delta>0$, uniformly in $k\le j$. The first bound follows from $(1+x)\log(1+x)\le C(x+x\log_+x)$ for $x\ge0$. For the second, if $m=o(H)$ use its mean. On any subsequence with $m/H$ bounded below, the density $v/m$ has entropy at most $\log(1/m)+O(1)$. By \eqref{largej} its output entropy is $o(\log(1/m))$. Apply the binary inequality to $\{m_k>\delta\}$ of reference mass at most $m/\delta$. These two cases exhaust subsequences.

At a prefix apply the one-label estimates to the density $(1+v)/(1+m_k)$ and denote its one-label divergence by $D_{1,k}$. The chain rule sums $\E(1+m_k)D_{1,k}$ over $k<j$. We bound this increment after multiplication by $\sqrt n$, $n=r-k$.

On $\{H_k>M\}$, \eqref{largeone} gives a contribution at most $O(H)(\zeta+A_\zeta/M)$. On $\{H_k\le M,\ m_k>\delta\}$ the uniform linear one-label bound gives $o(H)$ for fixed $M,\delta$. On $m_k\le\delta<1/e$ use \eqref{rareone}. The term with $D_n$ contributes $O(H)(L^{-1}+n^{-1/2})$. To bound the marginal distance $a_k$, the marginal change for the normalized density is $m_k/(1+m_k)$ times that for $v/m_k$. The quadratic tilt estimate after \eqref{fixedtilt} therefore gives
\[
 (1+m_k)\sqrt n\,a_k^2\le C m_k\operatorname{Ent}_k(v)
       \le C\big(\delta\E_k v\log_+v+m_k^2|\log m_k|\big)
\]
with value zero at $m_k=0$. Its expectation on this set is $O(\delta+\delta|\log\delta|)H$. Since $\sum_{k<j}n^{-1/2}=O_D(1)$, choose $\zeta$ small, then $M,L$ large and finally $\delta$ small. This proves \eqref{spike}.

\proofstep{The sharp coefficient near one}
Set $\Psi(x)=(1+x)\log(1+x)-x$ for $x\ge-1$, with the continuous endpoint value. From \eqref{spike},
$\E\Psi(P_jv)=o(H)$ since $\Psi(m)=O(m^2)$. Fix $0<\delta<1/4$ and write
\[
      F-1=u+v_+-v_-,\qquad
      u=\max(-\delta,\min(F-1,\delta)),
\]
where $v_\pm$ are the positive and negative parts of the remainder. Each satisfies the hypotheses of \eqref{spike} with constants depending on $\delta$, since $\E\Psi(F-1)=H$. Also $\E u^2\le2(1+\delta)H$. For $|a|\le\delta$, $b',c'\ge0$, $a+b'-c'\ge-1$,
\[
 \Psi(a+b'-c')\le
 \frac{1+\delta}{2(1-2\delta)}a^2+
           C_\delta\big(\Psi(b')+\Psi(c')\big).
\]
For $|b'-c'|\le\delta$ use Taylor's bound and the quadratic inequality for the sum, controlling $(b'-c')^2$ by a constant times $\Psi(|b'-c'|)$. Otherwise use monotonicity on the positive half-line, boundedness on $[-1,0]$ and the growth of $\Psi$ at infinity. Apply this to the three conditional means and use \eqref{l2profile}, since $|\E u|=O_\delta(H)$. Letting $\delta\downarrow0$ gives
$\limsup\operatorname{Ent}(P_jF)/H\le\Phi_b(s)$.
Together with \eqref{largej} and the bounded-entropy case this treats every sequence of alternatives.

\subsection{Attainment and the loss after long samples}\label{longprofile}
In the split law \eqref{ising}, let $T_r=M/r^{3/4}$. By the quartic limit and uniform sampling without replacement,
\[
     (T_r,r^{-1/4}M_j)\ \Longrightarrow\ (X,sX+\sqrt s G),
                \qquad X\sim\pi_b .
\]
Indeed propose an independent uniform index at each draw, replacing any previously used index by a uniform unused one. The expected number changed is $j(j-1)/(2r)=O(1)$, so its effect on the rescaled sum tends to zero. For independent draws the centred conditional characteristic function tends to that of $N(0,s)$ since $M/r\to0$ in probability. Testing the two coordinates by bounded continuous functions gives the lower bound $\Phi_b(s)$ for the squared maximal correlation by $L^2$ density. Linearizing relative entropy gives the same lower bound for $\eta_j$. This proves the middle line of \eqref{profileres}, including uniformity by the continuity of the profile and subsequence extraction. The first line follows from Theorem~\ref{anyb} and \eqref{trial}.

Now let $j/\sqrt r\to\infty$ and fix $S>\max(b,0)$. After $k=\lfloor S\sqrt r\rfloor$ draws apply \eqref{down} to the remaining rank $r-k$, with $L=\tanh(q_r\log 2/4)$. The chain rule gives
\[
 1-\eta^*_{r,j}\ge (1-\eta^*_{r,k})\frac{r-j}{r-k}
                  \frac{1-(r-k-1)L}{1-(r-j-1)L}.
\]
Here the final numerator is asymptotic to $(S-b)/\sqrt r$ and the final denominator to $j/r$. Divide by $\tau_r=(1-j/r)\sqrt r/j$ and then let $S\to\infty$. Equation~\eqref{lambdaeq} gives the lower coefficient $\lambda_b$.

For the reverse direction estimate $T_r$ by $\widehat T=r^{1/4}M_j/j$ in the split law. Conditionally on the basis this is unbiased and
\[
 \E[(\widehat T-T_r)^2\mid B]=
      \tau_r\,\frac r{r-1}\big(1-(M/r)^2\big),\qquad
 \E[|\widehat T-T_r|^4\mid B]\le C\tau_r^2 .
\]
For the fourth moment use the smaller of the sample and its complement. The centred sum of $m=\min(j,r-j)$ sampled signs has fourth moment $O(m^2)$, since revealing its draws gives a martingale of conditional means with differences bounded by two. The exponential moment bound from these differences, integrated in the tail, proves the claim after scaling by $r^{1/4}/j$. Thus for smooth compactly supported $f$,
\[
 \limsup_r\frac{\E\Var(f(T_r)\mid\mathcal F_j)}{\tau_r}
 \le\lim_r\frac{\E(f(T_r)-f(\widehat T))^2}{\tau_r}
 =\int |f'|^2\dd\pi_b .
\]
The Taylor remainder is $O(\tau_r^{3/2}+\tau_r^2)$ before division. Optimize after dividing by $\Var f(T_r)$. Linearization again transfers the bound, proving Theorem~\ref{allprofile}.

\section{Entropy loss under conditional refill}\label{refillprofile}
Let $K_j=P_j^*P_j$ keep a uniform $j$-subset and resample its complement conditionally. In particular $K_{r-1}=K$. For a reversible kernel $J$ put
\[
 \rho(J)=\inf_{F>0,\,\operatorname{Ent}(F)>0}
             \frac{\E[(F-JF)\log F]}{\operatorname{Ent}(F)} .
\]
This fixes our convention for the modified logarithmic Sobolev constant.

\begin{theorem}\label{gapprofile}
Under the hypotheses of Theorem~\ref{allprofile}, for each fixed positive integer $a$,
\begin{equation}\label{Kfinite}
        \sup_\mu\eta(K_j^a)\longrightarrow\Phi_b(s)^{2a}
                   \qquad(j/\sqrt r\to s\in(0,\infty)).
\end{equation}
If $j/\sqrt r\to\infty$ and $\tau_r=(1-j/r)\sqrt r/j$, then
\begin{equation}\label{Klong}
 \inf_\mu\operatorname{gap}(K_j)\sim\lambda_b\tau_r,\qquad
 1-\sup_\mu\eta(K_j)\sim\inf_\mu\rho(K_j)\sim2\lambda_b\tau_r .
\end{equation}
In particular a single deletion and refill loses a sharp fraction $2\lambda_b r^{-3/2}(1+o(1))$ of relative entropy in the worst case. For $a_r\tau_r\to t\ge0$ the worst coefficient of $K_j^{a_r}$ tends to $e^{-2\lambda_b t}$. The same limit holds for $\exp(a_r(K_j-I))$.
\end{theorem}

\subsection{Refilling after a critical sample}
First the Gaussian reverse channel, with posterior $R_t^\mu$ from the observed value back to the input, also contracts relative entropy by at most $\Phi_b(s)$ for $t=1/s$. In \eqref{dualj} interchange the spaces and use $R_t^\mu$ in place of $P_t$. The iteration is now
\[
                  g_{\rm new}=\log P_t\exp(R_t^\mu g/\eta).
\]
The linear $R_t^\mu$ carries modulus $w$ to $R_t^0w$ by applying \eqref{nonlinmod} to a small multiple of $g$ and differentiating at zero. The logarithmic heat operator carries modulus $w$ to $P_tw$, by the proof of \eqref{nonlinmod} with both drifts zero. The iterated modulus is therefore $\eta^{-n}(P_tR_t^0)^n w_0$. This proves the reverse bound by the same contradiction. For an affine rescaling with slope of modulus at most one, the reverse of the extra observation noise is a Markov kernel under the reference law, so the bound persists. Composition gives the square of the coefficient for the two steps.

For bounded nonnegative $F$ and $Q\ge d$, the proof of \eqref{boundedprofile} works for $K_jF$ with coefficient $\Phi_b(s)^2$. Here are the additional details. The posterior is within $o(1)$ in $L^1$ of a bounded function of the reported score converging locally uniformly to the Gaussian posterior test. Averaging this approximation given the basis preserves the error bound. Given the basis, the centred reported score converges conditionally to $N(0,s)$ in probability, by the coupling of Section~\ref{longprofile} and convergence of the empirical sign variance to one. The conditional mean is $(j/\sqrt r)T_r$. Tightness and local uniform convergence therefore identify the resulting limit as the Gaussian posterior test averaged over the observation given $T$. Entropy converges by boundedness. If the remaining observation time tends to zero, data processing suffices.

For general $Q$ use the stopping time $\sigma$ of Section~\ref{stopprofile}. In the experiment with a uniformly ordered sample, retain the stopped prefix as well as the final basis after refill. Conditional on this prefix the remaining experiment keeps $j-\sigma$ letters in the contracted law and refills. Indeed the posterior given the whole ordered sample depends only on its set. Under the reference the joint law of prefix and final basis equals that of prefix and initial basis. Dropping the prefix can only decrease divergence. The chain rule thus charges the same $O_D(d A)$ before the stop, and the squared coefficient on each history afterwards. This proves the bounded-test estimate. The large-entropy estimate and \eqref{spike} pass through $P_j^*$ by Jensen. For the quadratic argument use the centred norm $\|K_j\|=\|P_j\|^2\le\Phi_b(s)+o(1)$ by \eqref{l2profile}. The truncations in Section~\ref{smallprofile} now give the full upper bound. Perturb along a top centred eigenfunction of the split chain for the lower bound. Taking powers uses submultiplicativity above and the same eigenfunction below, proving \eqref{Kfinite}.

\subsection{A test on the omitted labels}\label{omit}
For long samples the error in a comparison of limiting experiments can exceed the entire loss. We use a finite identity with the same test on both sides of refill. Write $B$ for the basis and $C$ for its uniform $j$-subset, $m=r-j$. For a bounded centred test $v$ solve $\mathcal A U_v=v$ as in Section~\ref{projection}. Using the corresponding gradients put
\[
            \xi=\frac{r^{3/4}}m\sum_{i:X_i\notin C} h_i(v).
\]
Each $h_i(v)$ has zero conditional mean given all other positions. Its average over the full array, $r^{-1}\sum_i h_i(v)$, is $r^{-3/4}v$. Choose the omitted positions independently of the ordered basis and condition first on this choice. Thus
\begin{equation}\label{omitted}
 \E[\xi\mid C]=0,\qquad \E[\xi\mid B]=v,\qquad
 \tau_r\E\xi^2=\tau_r\E v^2+
          \frac r{r-1}\E\big(a_v^2-r^{-3/2}v^2\big).
\end{equation}
The last equality is the variance of a uniform sample mean without replacement. In particular, for $j/\sqrt r\to\infty$ its right side is $\mathcal E(U_v)+o(1)$.

For uniformly bounded $v$, the family $\tau_r\xi^2$ is uniformly integrable. To see this first subtract the position mean from the entries. The omitted mean of this centred array has the variance factor in \eqref{omitted}. Clip the original entries at height $L$ and subtract their new mean. The contribution of the remainder to $\sqrt{\tau_r}\xi$ tends to zero in $L^2$ as $L\to\infty$, uniformly in the upper limit in rank by \eqref{fintail}. For fixed $L$ the centred part has bounded fourth moment after scaling. Indeed its sum over the smaller of the two groups has fourth moment $O(L^4\min(j,m)^2)$ as in Section~\ref{longprofile}, and its multiplier is $\sqrt{r/(jm)}$. The removed mean gives $\sqrt{\tau_r}v$. This proves the assertion, also for $m=1$.

Let $F$ be a basis density, $G=P_jF$, $J=K_jF$, $H=\operatorname{Ent}(F)>0$. Define $d(x,y)=x\log(x/y)-x+y$ with the usual limiting conventions. The two successive losses are
\begin{equation}\label{twod}
         D^-=\E d(F(B),G(C)),\qquad D^+=\E d(G(C),J(B)).
\end{equation}
We may assume along a sequence that $D^-+D^+\le M\tau_r H$ for fixed $M$, since we seek a lower bound on this scale. For each fixed $S>\max(b,0)$, $k=\lfloor S\sqrt r\rfloor$, the conditional application of \eqref{down} in Section~\ref{longprofile} gives
\begin{equation}\label{retain}
 \operatorname{Ent}(P_kF)\ge
            (1-M/(S-b)+o(1))H .
\end{equation}
For $S$ sufficiently large, \eqref{largej} forces $H$ bounded. Take a subsequence on which $H$ has a limit. Since $d(x,y)\ge(\sqrt x-\sqrt y)^2$, the three square roots differ pairwise in $L^2$ by $O(\sqrt{\tau_r H})$ on the joint law.

\proofstep{A lower bound for each loss}
Use one of the following bounded functions $h$ on the basis, with $0<c<A$ fixed. The notation $[z]_a^b$ means clipping to $[a,b]$.
\[
\begin{array}{c|c|c}
 & h & \gamma\\ \hline
 \lim H>0 & [\sqrt F]_c^A &1\\
 H\to0 & [(\sqrt F-1)/\sqrt H]_{-A}^A &\sqrt H
\end{array}
\]
For either choice and any uniformly bounded centred $v$, we claim
\begin{equation}\label{dualomit}
 |\E hv|
 \le \left(\frac{D^\pm}{(2-o(1))\tau_r\gamma^2}\right)^{1/2}
                  \big(\mathcal E(U_v)+o(1)\big)^{1/2}+o(1)
\end{equation}
separately for each sign. For $D^-$ replace the pairing by the expectation of $\xi$ times the difference of the clipped functions evaluated at $F$ and $G$, by \eqref{omitted}. For $D^+$ use the functions at $J$ and $G$. The pairing at $J$ differs from that at $F$ by $O(\sqrt{\tau_r H}/\gamma)=o(1)$. On the set where the two square roots differ by at most $\tau_r^{1/4}$ and the clipped values differ, both roots are bounded below by a positive constant. There $d(x,y)\ge(2-o(1))(\sqrt x-\sqrt y)^2$ by Taylor expansion in their ratio, in either order. The clipped difference is bounded by the root difference divided by $\gamma$. On the exceptional set the same argument uses coefficient one, and its probability is $O(\sqrt{\tau_r}H)$. Uniform integrability of $\tau_r\xi^2$ and Cauchy--Schwarz make that contribution $o(1)$. This proves \eqref{dualomit}.

For fixed $\alpha>0$ let $W=(I+\alpha\mathcal A)^{-1}h$, and choose $v=\mathcal A W=(h-W)/\alpha$. The resolvent averages the Markov semigroup with exponential time, so $W$ stays within the clipping interval and $v$ is uniformly bounded and centred. Then $U_v=W-\E W$ and
\[
              \E hv=\mathcal E(W)+\alpha\|v\|_2^2 .
\]
Consequently \eqref{dualomit} implies, for fixed cutoffs and $\alpha$,
\begin{equation}\label{regomit}
 \frac{D^\pm}{\tau_r\gamma^2}\ge 2\mathcal E(W)-o(1),
       \qquad \limsup_r\|W-h\|_2^2\le C_M\alpha .
\end{equation}
Indeed $H/\gamma^2$ is bounded, and the displayed pairing first bounds the energy and then $\alpha\|v\|^2$. The energy conclusion follows by taking subsequences, including when the limiting energy vanishes.

\proofstep{Recovering the entropy from the bounded tests}
If $H$ stays away from zero, $c\le W\le A$. The deletion inequality at rank $r$ with one omitted label from Theorem~\ref{allprofile} applied to $W^2$ gives
\begin{equation}\label{smoothlsi}
        (\lambda_b-o(1))\operatorname{Ent}(W^2)
                    \le 2\mathcal E(W)+o(1).
\end{equation}
For detail, write $W_0=\E[W\mid C']$ with $C'$ a uniform $(r-1)$-subset. The deletion loss is bounded above by $\E d(W^2,W_0^2)$ because the conditional mean of $W^2$ minimizes this cost. The latter expectation times $r^{3/2}$ equals $2\mathcal E(W)+o(1)$, by Taylor expansion on small differences and uniform integrability of $r^{3/2}(W-W_0)^2$ from \eqref{fintail} for the bounded forcing $v$. The ratio to $(W-W_0)^2$ is bounded on the clipping interval. This proves \eqref{smoothlsi}.

At fixed $c,A$, send $\alpha\downarrow0$ after taking the upper limit in the error of replacing $W$ by $h$ in the entropy, using \eqref{regomit}. As $c\downarrow0$ this gives $\operatorname{Ent}(F\wedge A^2)$. For each fixed $S$ in \eqref{retain}, the excess $(F-A^2)_+$ contributes arbitrarily little to $\operatorname{Ent}(P_kF)$ by \eqref{largej} and subadditivity, first taking $A\to\infty$ and then $\zeta\downarrow0$. Thus \eqref{retain} and data processing recover at least $(1-M/(S-b))\lim H$ in the limit of the clipped entropies. Letting $S\to\infty$ yields $\liminf D^\pm/(\tau_r H)\ge\lambda_b$ for each sign.

If $H\to0$, the spectral part of Theorem~\ref{allprofile} at one omitted label gives $\mathcal E(W)\ge(\lambda_b-o(1))\Var W$. We show
\begin{equation}\label{cliplower}
           \liminf_{A\to\infty}\liminf_r 2\Var h\ge1 .
\end{equation}
Use $u=[F-1]_{-\delta}^\delta$ as in Section~\ref{smallprofile}. For fixed $S$, the proof using \eqref{spike} gives
\[
 \operatorname{Ent}(P_kF)/H
 \le \frac{1+\delta}{2(1-2\delta)}
                    \|P_k(u/\sqrt H)\|_2^2+o(1).
\]
Put $w=(\sqrt F-1)/\sqrt H$. We have $\|w\|_2\le1$ and $\E w=-\sqrt H\,\E w^2/2$. On $|w|\le A$ we have $u/\sqrt H=2h+O(\sqrt H A^2)$ for large $r$. The difference on $|w|>A$ has bounded $L^2$ norm, since $\E u^2\le2(1+\delta)H$, and that set has mass at most $1/A^2$. The consequence of \eqref{smallset} for functions on shrinking supports shows its image under $P_k$ tends to zero in $L^2$ in the iterated limit. Thus we can use $2h$ in the last norm. Also $|\E h|\le|\E w|+1/A$. By contraction in $L^2$, \eqref{retain}, and then $\delta\downarrow0$ and $S\to\infty$, we obtain \eqref{cliplower}. Now \eqref{regomit} with $\alpha\downarrow0$ followed by $A\to\infty$ gives the same lower coefficient $\lambda_b$ for each loss.

\proofstep{The dynamics}
Summing the two lower bounds proves the required lower bound for the entropy loss in \eqref{Klong}. The gap follows from $K_j=P_j^*P_j$ and Theorem~\ref{allprofile}. For each law, convexity and linearization give
\[
        1-\eta(K_j)\le\rho(K_j)\le 2\operatorname{gap}(K_j).
\]
The split law therefore gives the reverse bounds. For integer times use submultiplicativity and linearize along a centred eigenfunction in the split example. For continuous time integrate the entropy derivative using $\rho(K_j)$ and use the same eigenfunction. This proves Theorem~\ref{gapprofile}.

\section{Compactness and the limiting operators}\label{compactprofile}
The limiting probability law determines more than the uniform coefficient. Here we identify the operators for a given sequence, including what happens when all critical variances vanish. This also gives a variational answer for the entropy derivative at a fixed positive sampling time.

Pass to a subsequence along which $Q$ of Section~\ref{stopprofile} converges. If its limit is positive use the centred sign coordinate $T_r$ of Theorem~\ref{gaussall} and pass to a further limit $T_r\Rightarrow T$ of law $\theta$. This law is a translate of a probability proportional to $l\,\pi_b$ with $l$ log-concave. If $Q\to0$ take $T_r=T=0$. Let $R_s$ in this section denote conditional expectation from $T$ to $sT+\sqrt s G$ and $A_s=R_s^*R_s$. Thus in Section~\ref{twopoint}'s noise convention $A_s=P_{1/s}R_{1/s}^\theta$. For nonconstant $T$ let $\lambda_\theta,\alpha_\theta$ be the best constants in
\[
  \lambda_\theta\Var_\theta f\le\mathcal D_\theta(f),\qquad
  \alpha_\theta\operatorname{Ent}_\theta(f^2)\le2\mathcal D_\theta(f),
       \qquad \mathcal D_\theta(f)=\int |f'|^2\dd\theta .
\]
Use the domain of locally absolutely continuous functions on the interior with finite norm and energy, with no imposed boundary values.

\begin{theorem}\label{operatorprofile}
In this subsequence, for $j/\sqrt r\to s\in(0,\infty)$, every fixed centred eigenvalue of $K_j$ in decreasing order converges to its counterpart for $A_s$, padding by zeros. Also
\[
    \eta_j(\mu)\to\eta(R_s),\qquad \eta(K_j)\to\eta(A_s).
\]
Here contraction is relative to the indicated reference laws, and on a single point the coefficients are zero.

If $j/\sqrt r\to\infty$, the forms of $(I-K_j)/\tau_r$ are compact in the following sense. Every sequence with bounded second moments and bounded form has, after extraction along a subsequence realizing the lower limit, a joint limit with $T_r$ of the form $(T,f(T))$, with convergence of second moments and
\begin{equation}\label{lowerenergy}
        \mathcal D_\theta(f)
           \le\liminf_r \tau_r^{-1}\E\Var(F_r\mid\mathcal F_j).
\end{equation}
Every finite-energy $f$ has a sequence with equality. Each fixed eigenvalue in increasing order converges to that of the operator of $\mathcal D_\theta$. When $T=0$ every nonconstant rate diverges. For nonconstant $T$ we have
\begin{equation}\label{individualrate}
 \frac{\operatorname{gap}(K_j)}{\tau_r}\to\lambda_\theta,\quad
 \frac{1-\eta_j(\mu)}{\tau_r}\to\alpha_\theta,\quad
 \frac{1-\eta(K_j)}{\tau_r},\ \frac{\rho(K_j)}{\tau_r}\to2\alpha_\theta .
\end{equation}
\end{theorem}

\subsection{Conditioning when the variance vanishes}\label{noovershoot}
If $Q\to0$, the maximum of the residual $Q$ after one label tends to zero, uniformly over all labels of positive mass. Otherwise choose a violating label $z$ along a subsequence. Corollary~\ref{rarecritical} applied after conditioning and clipping gives a uniformly bounded score whose remaining centred sum has variance bounded below on the critical scale. Extend the score by zero on $z$. Given inclusion of $z$ the basis has precisely the law given first letter $z$, with the deterministic letter restored. Under the original law the scaled full sum has vanishing variance by hypothesis. Thus the inclusion probability tends to zero and the conditional variance given exclusion tends to zero as well.

Tilt the single field of $z$ to give inclusion probability $1/2$. Neither conditional law changes. The difference of their means is now bounded on the critical scale by the uniform all-field variance estimate. After centring in the tilted law, extract both conditional limits. The bounded score has uniformly bounded fourth moment on this scale by the all-field exponential moment bound. Thus one conditional limit is a point mass and the other is nonconstant. Their equal mixture is nonconstant and has an atom, contradicting Theorem~\ref{anyb}. The proof applies to every sequence of contractions with displacement in a compact interval.

Return to the stop of Section~\ref{stopprofile}. For $Q\to0$ the upper limit of the largest possible $Q$ at a first hit tends to zero as $d\downarrow0$, by the preceding one-label assertion applied just before a hit. For fixed $d$, on histories reaching $Q\ge d$ the limiting variance of the centred sign coordinate is at most the upper limit of this $Q$, since the marginal sign variance is at most one. For a bounded test $|F|\le1$ in the Gaussian experiment the posterior variance of the conditional mean tends uniformly to zero with $\Var T$ at bounded observation times. Indeed the total variation between the joint law of $(T,F,\sqrt sT+G)$ and that with an independent $G$ in the last position is at most $C\sqrt{s\Var T}$ for centred $T$. Test against $(F-\E F)$ times the sign of the output conditional mean difference. This bounds its mean absolute value, and boundedness bounds its second moment. Use subsequence extraction at fixed $d$ as in Section~\ref{stopprofile}, then send $d\downarrow0$. Thus $P_jF-\E F\to0$ in $L^2$ uniformly for bounded tests. The restriction in Theorem~\ref{gaussall} now has a complementary conclusion covering every other subsequence.

\subsection{Convergence on bounded sets in the Hilbert spaces}
If $\sup_r\E F_r^2<\infty$ and $(T_r,F_r)\Rightarrow(T,F)$, then for $k/\sqrt r\to S\in(0,\infty)$,
\begin{equation}\label{weakstrong}
      \|P_kF_r\|_2^2\longrightarrow\|R_S\E[F\mid T]\|_2^2 .
\end{equation}
For bounded tests this is Section~\ref{stopprofile} in the nonconstant case and Section~\ref{noovershoot} otherwise. For general tests clip at height $L$. The remainder has bounded second moment and support of mass $O(L^{-2})$, so its image has vanishing norm in the iterated limit by \eqref{smallset} and the minimum--maximum argument following it. In the limiting law use ordinary $L^2$ approximation.

For clarity, we detail the spectral consequence. The Gaussian posterior is Hilbert--Schmidt also for $\theta$. The observation density at noise variance $t$ is bounded below by a constant times $p_t(y)\exp(-C|y|)$ by using positive mass on a compact interval. Square integrability of the kernel follows by Gaussian integration and the quartic tail, since $l$ has an affine upper bound on its logarithm. For each fixed list of continuous bounded tests in $T_r$, all Gram matrices of the inputs and of the projected tests converge by \eqref{weakstrong} and polarization. Density and the variational characterization give the lower bound for each decreasing eigenvalue. Conversely take a fixed number of orthonormal centred eigenvectors whose eigenvalues are bounded below by $c>0$. Pass jointly to a limit. Every linear combination with coefficient vector $a$ has limiting conditional mean $f_a(T)$ with $\|f_a\|_2\le\|a\|$ by Fatou. By \eqref{weakstrong}, $\|R_S f_a\|^2\ge c\|a\|^2$. The image therefore has the full dimension and Rayleigh quotient at least $c$. Taking $c$ up to the limiting eigenvalue proves the upper bound.

In the bounded-density arguments of Sections~\ref{stopprofile} and~\ref{refillprofile} one may now use the coefficients of the individual Gaussian channels, using Section~\ref{noovershoot} in the constant case. For the small-entropy argument the squared centred norms are bounded by the corresponding relative entropy coefficients by linearization. The remaining truncations are unchanged. Conversely use bounded continuous nonnegative functions of $T_r$ as input densities after normalization. These suffice in the limit by truncating any finite-entropy density first, approximating the truncations by bounded continuous functions, and using lower semicontinuity of output entropy under $L^1$ convergence. This proves the two individual coefficient limits.

\subsection{The limit of the energy}
Let $\mathcal D_r(F)=\tau_r^{-1}\E\Var(F\mid\mathcal F_j)$ for a long sample. Conditional on the first $k=\lfloor S\sqrt r\rfloor$ positions, linearize \eqref{down} as in Section~\ref{longprofile}. For $S>\max(b,0)$ this gives
\[
 \mathcal D_r(F_r)\ge(S-b+o(1))
                   \big(\E F_r^2-\|P_kF_r\|_2^2\big).
\]
Extract a joint limit $(T,F)$ and a limit $M$ of the input second moments. Put $f(T)=\E[F\mid T]$. Equation~\eqref{weakstrong} gives
\[
       \liminf_r\mathcal D_r(F_r)\ge (S-b)(M-\|R_S f\|_2^2).
\]
For bounded energies let $S\to\infty$. Since $M\ge\E F^2\ge\|f\|^2\ge\|R_S f\|^2$, all loss of second moment and all conditional variance of $F$ given $T$ vanish. This proves strong compactness in the stated sense.

To identify the constant in the derivative, put $g_S=A_S f$. Conditional Jensen gives $g_S\to f$ in $L^2(\theta)$ since $\|f\|^2-\|R_S f\|^2\to0$. Gaussian differentiation and the conditional variance identity give
\[
 \int |g_S'|^2\dd\theta\le S\big(\|R_S f\|^2-\|g_S\|^2\big)
                         \le S\big(\|f\|^2-\|R_S f\|^2\big).
\]
For unbounded tests first approximate the output test in $L^2$ by bounded ones. The inequality passes to the limit by weak lower semicontinuity on compact interior intervals, where the density is bounded above and below. The second inequality uses $\|(I-A_S)f\|^2\ge0$. Taking $S\to\infty$ and exhausting the interior gives \eqref{lowerenergy}.

For smooth compactly supported $f$ take $F_r=f(T_r)$. Estimate it by $f$ of the rescaled sample mean, as in Section~\ref{longprofile}. The empirical variance of the signs tends to one since their one-label mean tends to zero and the centred empirical mean tends to zero in probability. The same Taylor estimate therefore gives the matching upper bound. Bounded truncation, constant extension from compact interior intervals at finite endpoints, cutoff at infinity and mollification give density of these tests in norm and energy. A diagonal choice yields the general recovery sequence.

The limiting energy has compact unit ball when the $L^2$ norm is bounded as well. Indeed the estimate just obtained by recovery gives
$\|f-A_Sf\|^2\le\|f\|^2-\|R_Sf\|^2\le\mathcal D_\theta(f)/(S-b)$,
and $A_S$ is compact. The form is closed by interior Sobolev convergence and exhaustion. Its operator is $-p^{-1}(p f')'$ in the weak sense for the density $p$ of $\theta$, with the natural boundary condition given by this form. For increasing eigenvalues the upper bound follows from finite lists of smooth tests and polarization of the converging energies. For the lower bound use joint extraction of the first finitely many eigenvectors with bounded rates. Strong compactness preserves orthonormality, and \eqref{lowerenergy} applies to every linear combination. This proves eigenvalue convergence by the variational characterization, including divergence of the centred rates when the limit is a point.

\subsection{Individual entropy constants}
For the lower bounds in \eqref{individualrate}, use \eqref{retain} for any sequence of bounded normalized losses. For the sample alone assume only $D^-\le M\tau_r H$ and use only the minus sign throughout. For the smaller of the two scales in the clipping argument, namely $H\to0$, replace the gap by the convergent individual gap at one deletion. Since $\lambda_\theta\ge\alpha_\theta$ by linearization this gives the required bound. For $\lim H>0$ replace \eqref{smoothlsi} by
\[
         2\mathcal E(W)\ge\alpha_\theta\operatorname{Ent}(W^2)-o(1).
\]
This follows directly from \eqref{lowerenergy} at one omitted label, since $W$ is bounded with bounded energy and entropy passes to its joint limit. The rest of the proof of \eqref{regomit} through \eqref{cliplower} applies verbatim.

For upper bounds test with $F=f(T_r)^2$ for smooth $f$ constant off a compact set and bounded away from zero. The values of $F$ lie in a fixed positive compact interval. Write $\widehat F$ for the same function of the rescaled sample mean. As in \eqref{smoothlsi}, the deletion loss is at most $\E d(F,\widehat F)$, which divided by $\tau_r$ tends to $2\int|f'|^2\dd\theta$ by Taylor expansion and the fourth moment estimate. Also
\[
 \E[(F-K_j F)\log F]=\E\Cov(F,\log F\mid\mathcal F_j).
\]
Expand the covariance around $\widehat F$. It equals $\E[\Var(F\mid\mathcal F_j)/\widehat F]+o(\tau_r)$ since the third absolute moment of $F-\widehat F$ is $O(\tau_r^{3/2})$. Bounding conditional variance by the error of $\widehat F$ gives an upper coefficient $4\int|f'|^2\dd\theta$. Divide by $\operatorname{Ent}(F)$ and approximate in the logarithmic Sobolev quotient by bounded truncation of $|f|$, positive regularization and the smooth approximations above. This proves \eqref{individualrate}, using $1-\eta(K_j)\le\rho(K_j)$.

\subsection{Varying the number of labels kept}
The operators for two sample sizes need not be diagonalized together. Their forms have the same limiting eigenfunctions after division by their respective time scales.

\begin{theorem}\label{varstep}
Let $b_r\to b$ and prescribe a nonempty finite list $j_1,\ldots,j_m$ at each rank with $j_i<r$ and $\min_i j_i/\sqrt r\to\infty$. Put
\[
 t_i=(1-j_i/r)\sqrt r/j_i,\qquad
 t_r^*=\sum_i t_i,\qquad J_r=K_{j_m}\cdots K_{j_1}
\]
on densities. The list length is unrestricted. If $t_r^*\to t\in[0,\infty]$, then
\[
 \sup_\mu\eta(J_r)\to e^{-2\lambda_b t},\qquad
 1-\sup_\mu\eta(J_r)\sim 2\lambda_b t_r^*\quad\text{if }t=0 .
\]
The split law attains these asymptotics.

In the subsequence of Theorem~\ref{operatorprofile} let $0<t<\infty$. If $(T_r,G_r)$ converges in law to $(T,G)$ with bounded second moments, then
\[
 (T_r,J_rG_r)\ \Longrightarrow\
 (T,(e^{-tL_\theta}g)(T)),\qquad g(T)=\E[G\mid T],
\]
with convergence of second moments. Here $L_\theta$ is the nonnegative operator of $\mathcal D_\theta$. On a point only the mean survives.
\end{theorem}
\begin{proof}
Submultiplicativity and Theorem~\ref{gapprofile} give the upper bound $\exp(-(2\lambda_b-o(1))t_r^*)$ uniformly, since a violating step would itself be a sequence of long samples. This also settles infinite time.

For the remaining cases put $D_i(v,w)=\ip{v}{(I-K_{j_i})w}/t_i$, $D_i(v)=D_i(v,v)$. Let $f$ be a normalized real eigenfunction of $L_\theta$ of eigenvalue $\lambda$ for a nonconstant limit. There is one sequence $f_r$ converging jointly with $T_r$ to $f(T)$ in law and second moment with
\[
 \|f_r\|_2=1,\qquad
 |D_i(f_r,v)-\lambda\ip{f_r}{v}|
 \le \delta_r\big(D_i(v)+\|v\|_2^2\big)^{1/2},\qquad \delta_r\to0
\]
simultaneously for all $i,v$. Use centred representatives for positive eigenvalues. Indeed each smooth approximant from the energy proof has converging energy uniformly in $i$ by taking a violating sequence. Choose the approximants diagonally, centring as indicated and normalizing, to get $D_i(f_r)\to\lambda$ uniformly. For a hypothetical violation take $D_i(v)+\|v\|_2^2=1$ and extract a joint limit. Compactness gives $v\to h(T)$ with convergence of norms. Take limits of the bounded form entries along a further subsequence. The lower energy bound on $f_r+u v$ for all rational $u$ gives a quadratic inequality with equality at zero. Differentiation at zero identifies the mixed entry as $\mathcal D_\theta(f,h)=\lambda\ip{f}{h}$. The inner products converge by joint convergence and uniform integrability of the squares. This proves the estimate.

At fixed rank denote the input by $G_0$ and its successive images by $G_i=K_{j_i}G_{i-1}$. Positivity and contractivity give
\[
 \sum_{i\le k} t_i D_i(G_{i-1})\le \|G_0\|_2^2-\|G_k\|_2^2 .
\]
Putting $z_i=\ip{f_r}{G_i}$ and $u_k=\sum_{i\le k}t_i$, iterate the preceding mixed estimate. For all sufficiently large ranks the factors $1-\lambda t_i$ belong to $[0,1]$, so Cauchy--Schwarz gives
\[
 \left|z_k-z_0\prod_{i\le k}(1-\lambda t_i)\right|
 \le\delta_r\sqrt{u_k}
 \left(\|G_0\|_2^2-\|G_k\|_2^2+u_k\|G_0\|_2^2\right)^{1/2}.
\]
For the split law take $\lambda=\lambda_b$ and $G_0=f_r$. Linearization of entropy at one gives $\eta(J_r)\ge\|G_m\|_2^2\ge z_m^2$. The product tends to $e^{-\lambda_b t}$ since $\max t_i\to0$. If $t=0$, write $x=1-z_m$. The right side is at most $\delta_r\sqrt{u_m(2x+u_m)}$, giving first $x=O(u_m)$ and then $x=\lambda_b u_m+o(u_m)$. This proves both sharp assertions.

For general inputs the initial pairings tend to $\ip{f}{g}$ by bounded second moments and approximation of $f_r$ by bounded continuous functions of $T_r$. Thus all final pairings have the asserted limits. The same holds at any intermediate times converging to a prescribed positive time, and for constants by stationarity. To check norms, fix $0<d<t$. Among the steps starting in $[t-d,t-d/2]$ some $G_{i-1}$ has $D_i(G_{i-1})=O(1/d)$ by the energy sum and vanishing mesh. Extract a limiting time $u$ in this interval. Compactness and the pairings against a complete eigenbasis give norm convergence there to $\|e^{-uL_\theta}g\|_2$. On a point compactness gives just the constant. The final norm is no larger. Let $d\downarrow0$ and use strong continuity. In any final joint limit the conditional mean is fixed by the pairings, so Jensen and Fatou give the matching lower bound and force the claimed joint limit.
\end{proof}

\subsection{The entropy derivative at a critical sample size}\label{mlsi}
Write $\mathcal P_b$ for the probability measures proportional to $l\,\pi_b$ with $l$ log-concave, and $A_s^\theta$ for the posterior resampling operator with reference $\theta$. In the following variational formula one may take bounded positive continuous densities bounded away from zero in the definition of $\rho(A_s^\theta)$.

\begin{theorem}\label{rhoprofile}
If $j/\sqrt r\to s\in(0,\infty)$, then
\[
 \lim_r\inf_\mu \rho(K_j)=\inf_{\theta\in\mathcal P_b}\rho(A_s^\theta),
 \qquad
 1-\Phi_b(s)^2\ \le\ \inf_{\theta\in\mathcal P_b}\rho(A_s^\theta)
           \ \le\ \min\{1,2(1-\Phi_b(s))\}.
\]
Every $\theta\in\mathcal P_b$ occurs up to centring as the limit of a weak triangular split law, with convergence of the individual modified logarithmic Sobolev constants.
\end{theorem}
\begin{proof}
For a reversible kernel $J$ on densities of mean one the quantity to maximize is
\[
 1-\rho(J)=\sup_F
 \frac{\E (JF)\log F}{\operatorname{Ent}(F)}
 =\sup_F\frac{\operatorname{Ent}(JF)-D(JF\Vert F)}{\operatorname{Ent}(F)} .
\]
The divergence on the right compares densities relative to the same reference. On the line $1-\rho(A_s^\theta)\ge0$ by mixing the constant density and a normalized indicator of an arbitrarily small interval in equal proportions. The entropy diverges while the numerator is at least $-\log 2$. Truncations between $1/L$ and $L$ suffice in the variational formula. Indeed the entropy production is the integral of $(F(x)-F(y))(\log F(x)-\log F(y))/2$ against the stationary pair. Truncation decreases both absolute differences and increasing the interval restores the integral monotonically. Normalization cancels in the quotient, and bounded continuous approximation within each fixed interval preserves the integrals. This also proves the upper bound by one. The other bounds follow from Theorems~\ref{gaussprofile} and~\ref{gapprofile} or directly from convexity, linearization and the two Gaussian channel comparisons.

Use the subsequences in Theorem~\ref{operatorprofile}. Put $c=1-\rho(A_s^\theta)$ for a nonconstant limit, and $c=0$ in the constant case. We prove that the upper limit of the displayed supremum is at most $c$. For a positive density $F_r$ write $H_r=\operatorname{Ent}(F_r)$ and $J_r=K_jF_r$. If $H_r\to\infty$ use \eqref{largej} and Jensen.

If $H_r\to H\in(0,\infty)$, extract $(T_r,F_r)\Rightarrow(T,F)$ and set $f=\E[F\mid T]$. The bounded entropies give uniform integrability of $F_r$, so $\E f=1$. We have joint convergence with $J_r$ to $A_s^\theta f(T)$, interpreting the operator on constants in the point case. For bounded input this follows from the two-step approximation in Section~\ref{refillprofile}, or Section~\ref{noovershoot}. For general input use $L^1$ contraction on the tail. Also $\limsup\operatorname{Ent}(J_r)\le\operatorname{Ent}(A_s^\theta f)$ by the tail truncation using \eqref{largej}. For detail, the bounded input truncations converge at the output in entropy, the omitted output entropy is arbitrarily small, and the limiting output truncations increase to $A_s^\theta f$, which has finite entropy. The nonnegative lower semicontinuous cost $d$ of \eqref{twod} and conditional Jensen give
\[
 \liminf_r D(J_r\Vert F_r)\ge\E d(A_s^\theta f(T),F)
                       \ge D(A_s^\theta f\Vert f).
\]
If the last divergence is infinite the upper limit of the numerator is $-\infty$. Otherwise in the nonconstant experiment the strict positivity of the kernel forces $f>0$ almost everywhere. Both entropies are finite. The stationary pair truncation above extends the inequality to this $f$, since $\Psi$ of the clipped density increases to $\Psi(f)$ and the clipped means tend to one. If $f$ is constant the limiting numerator is at most zero. We thus obtain the upper bound $c\operatorname{Ent}(f)\le cH$ in every case.

Finally let $H_r\to0$. Set $u_r=(F_r-1)/\sqrt{H_r}$, extract $(T_r,u_r)\Rightarrow(T,u)$ and write $h=\E[u\mid T]$. These variables $u_r$ are tight and uniformly integrable in first power. Indeed $u_r^2$ has bounded integral on $|F_r-1|\le1/2$ and the omitted first absolute moment is $O(\sqrt{H_r})$ by $\Psi$. Thus $\E u=0$ and $\E u^2\le2$ by the local quadratic expansion of $\Psi$ and Fatou. Jointly,
\[
 \frac{J_r-1}{\sqrt{H_r}}\ \Longrightarrow\ A_s^\theta h(T),
 \qquad
 \limsup_r\frac{\operatorname{Ent}(J_r)}{H_r}
                                  \le\tfrac12\|A_s^\theta h\|_2^2 .
\]
For the first assertion truncate $u_r$ at a fixed height, apply the bounded two-step approximation and remove the truncation in $L^1$. For the second use the proof after \eqref{spike} with $K_j$. At fixed $\delta$ the central test $[F_r-1]_{-\delta}^\delta/\sqrt{H_r}$ has bounded second moment and joint limit $u$. Its image under $K_j$ has squared norm converging to $\|A_s^\theta h\|_2^2$ by the bounded two-step approximation and \eqref{smallset}. Then let $\delta\downarrow0$.

For clarity, multiply $d(1+\sqrt{H_r}x,1+\sqrt{H_r}y)/H_r$ by a continuous cutoff on a compact square, with values between zero and one. There the rescaled cost tends uniformly to $(x-y)^2/2$. Apply joint convergence and then increase the cutoffs to one. Nonnegativity gives
\[
 \liminf_r D(J_r\Vert F_r)/H_r
                 \ge\tfrac12\E(A_s^\theta h(T)-u)^2 .
\]
The upper limit of the quotient is consequently at most
$\ip{h}{A_s^\theta h}-\E u^2/2\le c$,
by $\E u^2\le2$ and linearization of the variational formula at one. For a nonconstant limit bounded positive continuous tests of $T_r$ give the reverse bound by the same joint convergence. This proves convergence of the individual constants for a nonconstant limit. In the point case only the lower bound on $\rho$ was needed.

To realize a prescribed $\theta$, multiply the split weights in \eqref{ising} by $l(M/r^{3/4})$, first for a smooth strictly positive log-concave factor. In a two-against-two quartet the two cross products remain equal. The ratio of the within-group product to either cross product is multiplied, before the $1/q_r$ power, by
\[
                 l(x+h)l(x-h)/l(x)^2\le1,\qquad h=2r^{-3/4}.
\]
All other quartets have equal products. Thus the weak triangular inequalities hold. The quartic limit for the sign sum is reweighted as asserted, by the affine upper bound on $\log l$ and the uniform exponential moments. General factors follow by the approximation in Section~\ref{twopoint} and a diagonal choice with convergence of second moments. We verify that the unscaled group signs give the limiting experiment for these examples.

Given the sign count, the basis consists of independent uniform subsets of the two groups. For a bounded basis test subtract its mean given the count. If the full and sample counts are specified, the posterior mean of this residual has squared norm at most the larger sampled fraction in either group times its original conditional second moment. Indeed the two subset channels are independent, and in each group \eqref{down} at $L=0$, linearized, bounds the squared norm by the sampled fraction. The product bound follows by the orthogonal decomposition into functions of each group and their tensor product. A group of size zero contributes no variable. With probability tending to one both full counts are at least $r/4$, so the residual posterior tends to zero in $L^2$ by Jensen. For count tests the sign sample with $j=O(\sqrt r)$ has, on bounded full rescaled counts, total variation distance $o(1)$ from sampling independent signs with the population bias. Indeed at draw $i$ the conditional success probability differs from the original one by at most $i/(r-i)$, so the divergence cost is $O(\sum_{i\le j} i^2/r^2)=o(1)$. The independent likelihood relative to fair signs is $\exp(X_jT_r-t_jT_r^2/2+o(1))$ uniformly on compact rescaled counts and reports, by Taylor expansion using the raw sign sum. Restricting the count to a compact interval costs at most the missing prior mass in mean posterior probability, and the reported score is tight. This proves the same bounded posterior approximation with the group sign sum. The two-step argument and all subsequent limits apply with this coordinate, allowing a deterministic translation when it is centred. Hence every law in the infimum is attainable.
\end{proof}

\section{A dimension-free Gaussian comparison}\label{multisec}
The comparison at two points has a consequence beyond the one-dimensional limiting experiment. We use the modulus of convexity of Andrews and Clutterbuck \cite{ac}. Klartag and Ordentlich \cite{ko} study strong data processing along the heat flow and its relation to Poincar\'e and logarithmic Sobolev inequalities. Here the same one-dimensional operator controls both directions of the Gaussian experiment in every dimension.

\begin{theorem}\label{multithm}
Let $\mu$ on $\R^n$ have density proportional to $e^{-V}$ with $V\in C^2$. Assume that for every $x,y$,
\begin{equation}\label{quarticmod}
 (\nabla V(y)-\nabla V(x))\cdot(y-x)
            \ge |y-x|^4/12-b|y-x|^2 .
\end{equation}
For observation $\sqrt s X+G$ with independent standard Gaussian $G$ in $\R^n$, the forward and posterior relative entropy coefficients are at most $\Phi_b(s)$. Posterior resampling has coefficient at most $\Phi_b(s)^2$. Moreover
\[
    \lambda_b\operatorname{Ent}_\mu(f^2)\le 2\int|\nabla f|^2\dd\mu .
\]
All these bounds and the resulting Poincar\'e bound are sharp in each dimension. They apply in particular to $V(x)=|x|^4/12-b|x|^2/2+W(x)$ with $W$ smooth convex.
\end{theorem}
\begin{proof}
Write $q(t,x)=\nabla\log P_t\mu(x)$ for the vector score of the noisy density and $v(t,d)=q_t^0(d)$ for the scalar quartic score of Section~\ref{twopoint}. We claim
\begin{equation}\label{vecdrift}
        (q(t,y)-q(t,x))\cdot e\le 2v(t,d),\qquad
        d=|y-x|/2,\quad e=(y-x)/(2d).
\end{equation}
At zero time this is \eqref{quarticmod}. The scores converge locally uniformly down to zero time. On a neighbourhood of each compact set use a smooth cutoff and differentiate the cut off density. On the remaining part differentiate the Gaussian kernel, whose derivative tends uniformly to zero at positive distance from the origin. Both scores satisfy
$\partial_t q=\tfrac12\Delta q+(Dq)q$
in their respective dimensions, by differentiation of the logarithmic heat equation. We give the bounds at infinity before using a maximum principle.

Condition \eqref{quarticmod} integrated on rays gives a quartic lower bound on $V$ up to lower order terms. Also $D^2V\ge-b I$. For $t$ small, $Dq(t,\cdot)\le b(1-bt)^{-1}I$. Indeed after multiplication by $\exp(-b|y|^2/(2(1-bt)))$ the Gaussian convolution is log-concave. Complete the square to write the integrand as a constant times
\[
  \exp\{-V(z)-b|z|^2/2\}
  \exp\left\{-\frac{1-bt}{2t}\left|z-\frac{y}{1-bt}\right|^2\right\}.
\]
Its marginal is log-concave. For completeness, to integrate out a single coordinate use the increasing transport $T$ between the normalizations of the positive sections $f_0,f_1$ at two base points, of masses $M_0,M_1$. In the interpolated section at fraction $a$ substitute $(1-a)u+aT(u)$. Joint log-concavity and $(1-a)+aT'\ge(T')^a$, with $T'=f_0M_1/(f_1(T)M_0)$ for the unnormalized sections, give the integral lower bound $M_0^{1-a}M_1^a$. Repeat by coordinates.

For $t$ bounded away from zero, use the posterior potential $U(z)=V(z)+|z-y|^2/(2t)$ and a minimizer $z_*$. With $R=|z-z_*|$ we have
\[
           (z-z_*)\cdot\nabla U(z)\ge R^4/12+(1/t-b)R^2 .
\]
Integrating the divergence of $(z-z_*)e^{-U}$ on balls centred at $z_*$ gives $\E[R^4/12+(1/t-b)R^2]\le n$ under this posterior, by the sign of the boundary term and exhaustion. This bounds the fourth moment around $z_*$ uniformly in $y,t$. Thus the posterior covariance formula for $Dq$ gives an upper bound for $Dq$ on every bounded time interval, including the small times treated above. Consequently $x\cdot q(t,x)\le C(1+|x|^2)$ there, since $q(t,0)$ is bounded by local convergence at zero time. The scalar score satisfies $|v(t,d)|\le C(1+d^3)$. Indeed its scalar posterior mode lies between $-\max(d,\sqrt{3b_+})$ and $\max(d,\sqrt{3b_+})$ by the equation at a minimum. Average the initial cubic score against the posterior and use the fourth moment estimate.

Subtract $\alpha H$, $H=(1+|x|^2+|y|^2)^2$, $\alpha=\delta e^{Mt}$, from the left side of \eqref{vecdrift} less the right side. The upper bound on $Dq$ and the cubic bound on $v$ confine first contact to a compact set, away from the diagonal by continuity. Denote by $z$ the component of $q(t,y)-q(t,x)$ perpendicular to $e$. At contact the gradients of the difference give, by symmetry of $Dq$,
\[
 Dq(t,y)e=v'e-z/(2d)+\alpha\nabla_yH,\qquad
 Dq(t,x)e=v'e-z/(2d)-\alpha\nabla_xH .
\]
Take second derivatives along $(-e,e)$ and along $(u,u)$ for an orthonormal basis of vectors $u\perp e$. These directions keep $e$ fixed, and the resulting sum gives
$\tfrac12(\Delta q(t,y)-\Delta q(t,x))\cdot e\le v''+C\alpha H$.
The difference of the drift terms projected on $e$ is at most
\[
            2vv'+\alpha H v'-|z|^2/(2d)+C\alpha H,
\]
using the radial bound on $q$. Since $v'$ is bounded above, $M$ sufficiently large excludes first contact. Send $\delta\downarrow0$ to prove \eqref{vecdrift}.

Apply the proof of \eqref{nonlinmod} with $d=|y-x|/2$. The two gradients at contact agree with the vector $v_y e$ up to the quadratic penalty errors, where now $v=R_t^0w$ as in that proof. The same axial and common transverse directions bound the Laplacian difference, and \eqref{vecdrift} controls the drift. The ordinary heat comparison follows by reflection in the perpendicular bisector, integrating over transverse coordinates. Thus the iterations of Sections~\ref{oddnorm} and~\ref{refillprofile} still use scalar moduli, with the same odd operators and the same coefficients. This proves both channel bounds. For the entropy inequality repeat Corollary~\ref{quarticlsi}. The derivative bound needed there follows from the covariance formula, since $\operatorname{Cov}(Z\mid y)\le t(1-bt)^{-1}I$ at small times and $\Var(F(Z)\mid y)\le\operatorname{Lip}(F)^2\Tr\operatorname{Cov}(Z\mid y)$. The local Gaussian limit gives convergence of the gradient.

For the radial quartic write $m=(x+y)/2$, $h=y-x$. The quartic part of the gradient difference paired with $h$ is
$|h|^4/12+|m|^2|h|^2/3+2(m\cdot h)^2/3$.
Convex addition preserves the inequality. Take $W(x)=L\sum_{i=2}^n x_i^2$ and let $L\to\infty$. Rescaling the transverse variables by $\sqrt L$ and using dominated convergence gives the one-dimensional quartic marginal in the limit. Testing only the first coordinates of input and output recovers the squared maximal correlation $\Phi_b(s)$ by bounded continuous approximation. Linearization gives sharpness for both channels and their composition, and smooth tests of the first coordinate give sharpness for the functional inequalities.
\end{proof}

\subsection{Sharp hypercontractivity}\label{powerssec}
The same comparison determines all the power norms at which the Gaussian operators are contractions. For a channel here the operator on functions is conditional expectation, with input and output norms taken under their reference marginals.

\begin{theorem}\label{powersharp}
Under the assumptions of Theorem~\ref{gaussprofile} or Theorem~\ref{multithm}, let $1<p\le q<\infty$. In either direction of the Gaussian experiment the conditional expectation $J$ satisfies
\[
       \|J f\|_q\le\|f\|_p
              \qquad\text{if}\qquad (q-1)\Phi_b(s)\le p-1 .
\]
For $a\ge1$ successive posterior resampling steps, with $a$ integral, the condition is $(q-1)\Phi_b(s)^{2a}\le p-1$. Both conditions are necessary at the bare quartic law and sharp uniformly in each dimension. They persist for independent products of these experiments with the same bounds.
\end{theorem}
\begin{proof}
First omit the optional change of scale. Suppose the inequality fails with $(q-1)\Phi_b(s)<p-1$. By positivity and approximation there is a bounded positive test $f$ bounded away from zero, with Lipschitz logarithm, for which $\|J f\|_q/\|f\|_p>1$. For example, approximate a bounded truncation by Lipschitz functions taking values in the same positive interval in input $L^1$. Boundedness and Jensen give convergence in the required finite powers.

Optimize the bilinear quotient $\E[gJ f]/(\|g\|_{q/(q-1)}\|f\|_p)$ first in $g$ and then in $f$. Equality in H\"older's inequality gives the iteration
\[
       g=(J f)^{q-1},\qquad
       f_{\rm new}=(J^* g)^{1/(p-1)}
\]
up to constant factors. Thus the norm ratio cannot decrease. In logarithms this uses precisely the nonlinear comparisons for $\log R_t^\mu e^h$ and $\log P_t e^h$ proved above. Starting with a bounded odd modulus $w_0$ for $\log f$, the modulus after $n$ iterations is
\[
       \left(\frac{q-1}{p-1}\right)^n B_0^n w_0 ,
\]
where $B_0$ is $P_tR_t^0$ or $R_t^0P_t$ on the scalar model, according to direction. Its norm on odd functions is $\Phi_b(s)$. As in Section~\ref{oddnorm}, normalization of the logarithm at zero gives $|\log f_n(x)|\le o(1)(1+|x|)$. Thus $f_n\to1$ in input $L^q$ by exponential integrability and $J f_n\to1$ in output $L^q$ by Jensen. This contradicts a persistent ratio greater than one. Decrease $p$ to the endpoint from above when $p<q$. Equality of the exponents follows from Jensen.

A contraction of the signal scale adds a Gaussian channel at the output, with a Markov reverse under the reference. Both are contractions at each unchanged exponent. Composition multiplies the admissible factors for $p-1$, which proves the assertion about posterior steps. For products, apply the one-coordinate estimates successively and use Minkowski's integral inequality to interchange the mixed norms, since $p\le q$. Perturbing one by a small bounded centred test forces $(q-1)\|J\|_{2,0}^2\le p-1$, where the norm is on centred functions. The spectral formula and the transverse concentration argument give necessity and sharpness.
\end{proof}

Uniform hypercontractivity of this form would fail for arbitrary finite matroids. Give one nonloop that is not a coloop a field tending to zero and test the indicator that the basis contains it. If its probability is $u$, the test has input norm $u^{1/p}$ and its conditional expectation is one whenever the sample contains the letter, an event of probability $uj/r$. For fixed $r,j>0$ this rules out every $q>p$ uniformly in fields. The entropy and Hilbert space compactness arguments of Section~\ref{smallprofile} therefore matter even with a full hypercontractivity theorem for the limiting experiment.

\section{The modified logarithmic Sobolev constant at small times}\label{weaksec}

At small sampling times the extremal law changes when we pass from the entropy after one step to its derivative at time zero under the continuous time chain. Write
\[
 c_s(\theta)=1-\rho(A_s^\theta),\qquad
 c_b^*(s)=\sup_{\theta\in\mathcal P_b}c_s(\theta),\qquad
 \mu_h(\dd x)=e^{hx}\pi_b(\dd x)/\E_{\pi_b}e^{hX}.
\]
Thus the sharp modified logarithmic Sobolev constant in Theorem~\ref{rhoprofile} is $1-c_b^*(s)$. We first identify its leading correction at $s=0$. Section~\ref{finitesec} gives a formula with error bounds at every positive time.

For $h\in\R$, $u\ne0$ and $0<w<1$, put
\begin{equation}\label{mixturecoef}
 M_{h,u,w}=(1-w)\mu_h+w\mu_{h+u},\qquad
 B_b(h,u,w)=\frac{12}{wu^4}\big\{D(M_{h,u,w}\Vert\mu_h)+\log(1-w)\big\}.
\end{equation}
\begin{theorem}\label{weaksharp}
For every real $b$ and every fixed $h$,
\begin{align}
 \lim_{s\downarrow0}s^{-4}c_s(\mu_h)&=\max_{u,w}B_b(h,u,w)>0,\label{fixedfieldlimit}\\
 \lim_{s\downarrow0}s^{-4}c_b^*(s)&=\max_{h,u,w}B_b(h,u,w)
                          >\max_{u,w}B_b(0,u,w).\label{movetilt}
\end{align}
At every maximizer of \eqref{movetilt} with $u>0$ we have $h<-u/2$. In particular an external field on a split law strictly improves on the unmodified quartic for all sufficiently small positive $s$. For every $s>0$,
\[
             0<c_s(\pi_b)\le c_b^*(s)\le\Phi_b(s)^2<1,\qquad
             1-c_b^*(s)\sim 2\lambda_b/s\quad(s\to\infty).
\]
\end{theorem}

A mass $w$ at distance $u/s$ pays $wu^4/(12s^4)$ in entropy. On return from the observation it sees the field $u$. The remaining input mass can then match the whole output law, at a cost of $-\log(1-w)$ in reverse divergence. We will recover both costs from arbitrary near maximizers.

\subsection{Uniform estimates}\label{rowsec}
For a reference $\theta$ write $A=A_s^\theta$. For $F>0$ with $\E_\theta F=1$ set $q=F\theta$, $H=D(q\Vert\theta)$ and
\begin{equation}\label{Nform}
 D_A=D(qA\Vert\theta),\qquad
 N=\E_\theta[(AF)\log F]=D_A-D(qA\Vert q).
\end{equation}
The ratio is invariant under translation of the experiment. We centre the reference, denoting its translate by $\nu$ and the corresponding translated input again by $q$. The translate need not belong to $\mathcal P_b$.

For two independent copies under the original law, put $U=(X+X')/2$, $V=(X-X')/2$. Given $U$, the density of $V$ is proportional to
\[
 e^{-V^4/6+bV^2}\,e^{-U^2V^2}l(U+V)l(U-V).
\]
The factor following the first exponential is even and nonincreasing on the positive half-line. Jensen's inequality conditioning on $X$, followed by comparison in $|V|$, gives
\begin{equation}\label{Jbound}
 a=1/192,\quad
 \E_\nu e^{aX^4}\le \E e^{a(X-X')^4}\le
 J_b=\frac{\int_{\R}e^{-v^4/12+bv^2}\dd v}{\int_{\R}e^{-v^4/6+bv^2}\dd v}.
\end{equation}
For $\mu_h$, the conditional second moment of $V$ is strictly decreasing in $|U|$ and tends to zero at infinity. As $|h|$ increases the law of $|U|$ is reweighted by ratios of hyperbolic cosines increasing in $|U|$, and escapes to infinity as $|h|\to\infty$. Thus $\Var_{\mu_h} X=2\E V^2$ decreases strictly to zero with $|h|$.

Each original law is dominated in convex order by the $\mu_h$ of the same mean. Indeed subtract from a convex test the line through its values at the two crossings in \eqref{convexreweight}. Hence whenever the centred laws converge to a nonconstant limit, their original means stay bounded by \eqref{Jbound} and the variance comparison. Along such a sequence
\begin{equation}\label{strongJ}
             \sup \E_\nu e^{a'X^4}<\infty\qquad(0<a'<1/12)
\end{equation}
by convex order and boundedness of the matching fields.

With $\phi$ the standard Gaussian density, the kernel relative to $\nu$ is
\begin{equation}\label{rowkernel}
 k_s(x,z)=\int\frac{L_x(y)L_z(y)}{m(y)}\phi(y)\dd y,\quad
 L_x(y)=e^{\sqrt s xy-sx^2/2},\quad m(y)=\E_\nu L_X(y).
\end{equation}
Jensen gives $m\ge e^{-s\Var_\nu X/2}$, so $k_s(x,z)\le e^{s\Var_\nu X/2+sxz}$. For $0<s\le1$ this gives
\begin{equation}\label{rowcost}
 D(A(x,\cdot)\Vert\nu)\le\log\|k_s(x,\cdot)\|_2^2\le C_b(1+|sx|^{4/3})
\end{equation}
by maximizing $2sxz-az^4$ and using \eqref{Jbound}. Here and below $C_b$ denotes a finite bound depending only on $b$. At any $s$ the left side is also at most $s(x^2+\Var_\nu X)/2$ by data processing from the Gaussian output and the lower bound on $m$.

If $\nu\Rightarrow\nu_0$ and $s\downarrow0$, we have locally uniformly in $(u,z)$
\begin{equation}\label{rowtilt}
 k_s(u/s,z)=\E_{t=u+\sqrt sG}
 \frac{e^{tz-sz^2/2}}{\int e^{tv-sv^2/2}\nu(\dd v)}
 \ \longrightarrow\ \frac{e^{uz}}{\int e^{uv}\nu_0(\dd v)} .
\end{equation}
Indeed the denominators converge uniformly on compact sets of $t$ by \eqref{Jbound} and are bounded below by Jensen. Gaussian tails then justify the expectation. On bounded $u$ the preceding pointwise bound on $k_s$ gives uniform integrability in every fixed power under the varying laws. In particular $\|k_s(x,\cdot)-1\|_2\to0$ whenever $sx\to0$.

\subsection{The two entropy costs}\label{twocost}
\begin{proof}[Proof of Theorem~\ref{weaksharp}]
Take a sequence of inputs with $0<H<\infty$ and $N\ge0$ as $s\downarrow0$. Extract weak limits of centred references. Put $L=s^4H$. The entropy inequality gives
\begin{equation}\label{fourpay}
          a\E_q|sX|^4\le L+s^4\log J_b.
\end{equation}
If $L\to\infty$, convexity and \eqref{rowcost} give $N\le D_A=O_b(1+L^{1/3})=o(L)$.

\proofstep{Excluding small input cost}
Suppose $L\to0$. By the triangle inequality for the Hellinger distance, \eqref{Nform} and $N\ge0$,
\[
         \int(\sqrt F-1)^2\dd\nu\le 2D(qA\Vert q)+2D_A\le4D_A .
\]
For fixed $T\ge1$ remove $E=\{|sx|>T,\ \log F> ax^4/2\}$, of input mass $p$. Write $\Psi(t)=t\log t-t+1$. On $E$ for small $s$, $\Psi(F)\ge ax^4F/4$. Therefore
\[
 p\le 4L/(aT^4),\qquad \int_E F D(A(x,\cdot)\Vert\nu)\dd\nu\le C_b L/T^{8/3}.
\]
Set $F_0=F\one_{E^c}$. Subtract the constant one inside the integral of $F_0(k_s-1)$ and apply Cauchy--Schwarz to obtain
\[
 \|AF_0-(1-p)\|_2^2\le
 2(4D_A+p)\int (F_0+1)\|k_s(x,\cdot)-1\|_2^2\nu(\dd x).
\]
The integral is $o(1)$ for fixed $T$. On $|sx|\le T$ use \eqref{fourpay}, \eqref{rowtilt} and the bounded squared norms. On its complement $F_0\le e^{ax^4/2}$, so \eqref{rowcost} and \eqref{Jbound} absorb that tail. The entropy of the normalized retained output is bounded by its chi-squared divergence. Convexity on recombining the outputs yields
\[
 D_A\le o(1)(D_A+p)/(1-p)+C_b L/T^{8/3}.
\]
Absorb the first term in $D_A$, divide by $L$ and let $T$ increase. This proves $N=o(L)$ even for $H$ tending to zero.

\begin{figure}[!htb]
\centering
\begin{tikzpicture}[>=Latex,font=\small]
\node[anchor=west,text=muted] at (0,3.4) {Input at scale $sX$};
\node[anchor=west,text=muted] at (4.75,3.4) {Field $sX+\sqrt{s}G$};
\node[anchor=west,text=muted] at (10,3.4) {Resampled $X$};
\foreach \y/\v/\t/\lab/\col in {2.55/0/0/{1-w}/teal,1.25/u/u/{w}/rust}{
 \draw[thick,\col] (.9,\y) circle(3pt);
 \node[left,\col] at (.68,\y) {$\v$};
 \draw[->,thick,\col] (1.15,\y)--(5.85,\y)node[midway,above] {mass $\lab$};
 \node[\col] at (6.23,\y) {$\t$};
 \draw[->,thick,\col] (6.65,\y)--(10.35,\y);
}
\node[anchor=west,teal] at (10.45,2.55) {$\mu_h$};
\node[anchor=west,rust] at (10.45,1.25) {$\mu_{h+u}$};
\draw[->,blue,thick,rounded corners] (12,2.55)--(12.8,2.55)--(12.8,.25)--(1.7,.25)--(1.7,2.25);
\draw[blue,thick] (12,1.25)--(12.8,1.25);
\node[fill=white,blue] at (7,.25) {The central input has conditional law $M_{h,u,w}$};
\end{tikzpicture}
\caption{The two scales in \eqref{movetilt}. Both parts of the resampled law return to bounded distances. Their mixture determines the input near the origin.}
\label{twoscales}
\end{figure}

\proofstep{Positive finite cost}
Pass to $L\to L_0\in(0,\infty)$ and $\Law_q(sX)\Rightarrow\eta$. Write $\nu_{0,u}$ for the exponential tilt by $u$ of the limiting centred reference and $Q=\int\nu_{0,u}\eta(\dd u)$. Then
\begin{equation}\label{mixlimit}
                 qA\Rightarrow Q,\qquad D_A\longrightarrow D(Q\Vert\nu_0).
\end{equation}
To verify this first condition the input on $|sX|\le T$ at continuity radii of positive limiting mass. By \eqref{rowtilt} the resulting output densities converge locally uniformly, with uniformly bounded second moments as densities, so their entropies converge. The omitted component contributes at most $O_b((1+L)T^{-8/3})$ in weighted entropy by \eqref{rowcost} and \eqref{fourpay}. The same bound holds for the limiting mixture by the limiting row estimate. The difference between the weighted sum of component entropies and the mixture entropy lies between zero and the entropy of the binary choice, by the chain rule. This proves \eqref{mixlimit}.

Put $m_0=\eta\{0\}$. Apply data processing to $D(qA\Vert q)$ on the event $|sX|\le\delta$. Its output probability tends to one by tightness. Sending continuity radii $\delta$ to zero gives
\begin{equation}\label{repay}
 \liminf D(qA\Vert q)\ge-\log m_0 .
\end{equation}
Thus a positive upper limit of $N/L$ requires $0<m_0<1$ and nonconstant $\nu_0$. Now \eqref{strongJ} allows $a$ in \eqref{fourpay} to approach $1/12$ after passage to the limit. Consequently
\[
              L_0\ge\tfrac1{12}\int u^4\eta(\dd u).
\]

Let $w=1-m_0$. For each nonzero $u$, compare the original uncentred reference to a $\mu_h$ matching $\E e^{uX}$. The matching field exists since the expectation varies strictly between zero and infinity. The two crossings used in \eqref{convexreweight} are preserved under $x\mapsto e^{ux}$. In this coordinate the comparison is in convex order. Applying it to
\[
      z\longmapsto(1-w+wz/m)\log(1-w+wz/m),
      \qquad m=\E e^{uX},
\]
bounds the divergence of the two-component mixture relative to the reference by $D(M_{h,u,w}\Vert\mu_h)$. The left side is translation invariant and converges for each $u$ by \eqref{Jbound}. If the reference was already a fixed $\mu_h$, use that field throughout. By convexity of divergence, with $\bar\eta$ the conditional law off zero,
\[
 \limsup N\le
 \int \big[D((1-w)\nu_0+w\nu_{0,u}\Vert\nu_0)+\log(1-w)\big]\bar\eta(\dd u)
 \le \sup B_b\,\frac{w}{12}\int u^4\bar\eta(\dd u).
\]
Here and below the supremum uses the permitted fields. This proves the upper estimates once positivity is established.

\proofstep{Matching inputs}
Fix $h,u,w$ and take the uncentred reference $\mu_h$. Put $M=M_{h,u,w}$ and
\[
 q_s=(1-w)M+w\mu_h(\cdot\mid [u/s,u/s+1]).
\]
Convexity gives $\limsup s^4H\le wu^4/12$ since the negative logarithm of the interval probability is $u^4/(12s^4)+O_{b,h,u}(s^{-3})$. The output converges weakly to $M$ by \eqref{rowtilt}. The input log density dominates $\log(1-w)+\log(\dd M/\dd\mu_h)$, continuous and bounded below. Hence $\liminf N\ge\log(1-w)+D(M\Vert\mu_h)$. This proves the lower estimates for each positive test value.

For any fixed $s>0$ we can also make $N>0$ for $\pi_b$. Use a central input with density proportional to $e^x$ and give half the mass to $\pi_b$ conditioned on $[R,R+1]$. The log density is bounded below by $x$ minus a fixed constant. The posterior mean is an increasing function of the Gaussian report and tends to infinity with it, by exponential tilting. Its average over the noise for input $R$ tends to infinity by monotone convergence, using integrability at $R=0$ from \eqref{rowkernel}. The claimed strict positivity follows. The large time equivalent follows by squeezing between $1-\Phi_b(s)^2$ and $2(1-\Phi_b(s))$ using Theorems~\ref{gaussprofile} and~\ref{rhoprofile}.

\proofstep{Attainment and the sign of the field}
For fixed $h$, $D(\mu_{h+u}\Vert\mu_h)\to\infty$ as $u\to\infty$ by escape of mass. Mixing decreases the weighted divergence by at most the binary entropy, so positive values occur. Uniformly in $h$,
\[
 D(M\Vert\mu_h)\le wD(\mu_{h+u}\Vert\mu_h)
 \le w\min\{C(b)u^2/2,\ C_b(1+|u|^{4/3})\}.
\]
Integrate the tilted variance for the first bound. For the second, the centred log moment generating function $K$ satisfies $0\le K(v)\le C_b(1+|v|^{4/3})$ by \eqref{Jbound}, and $uK'(u)-K(u)\le K(2u)-2K(u)$. Thus positive maximizing sequences keep $|u|$ bounded and bounded away from zero. The penalty excludes $w\to1$, and $D(M\Vert\mu_h)\le w^2(\exp(K(2u)-2K(u))-1)$ excludes $w\to0$. Tilted variance tends to zero at infinite field, excluding $|h|\to\infty$. Continuity proves attainment.

The maximizing mass for any fixed $h,u$ giving positive values is unique. Write $D(w)=D(M\Vert\mu_h)$, $A(w)=D(w)+\log(1-w)$ and $L_u=\dd\mu_{h+u}/\dd\mu_h$. Then
\[
 (1-w)^2D''(w)=\int\frac{(1-w)^2(L_u-1)^2}{1+w(L_u-1)}\dd\mu_h
\]
decreases strictly to zero by differentiation and domination. The derivative of $wA'-A$ is $wA''$, so $wA'-A$ starts at zero, increases and then decreases to $-\infty$ in the case of positive values. Its unique interior zero gives the maximizing mass.

By reflection take $u>0$. Write $p_h$ and $m_h$ for the density and mean of $\mu_h$, and
\[
 \tau_h(x)=\frac{\int_x^\infty(y-m_h)p_h(y)\dd y}{p_h(x)},\qquad
 g(x)=\log(1-w+wL_u(x)).
\]
The Stein kernel $\tau_h$ is positive and tends to zero at both ends by l'H\^opital's rule. Differentiation and integration by parts using
$\E_{\mu_h}(X-m_h)f=\E_{\mu_h}\tau_h f'$ give
\begin{align*}
 \partial_h D(M\Vert\mu_h)
 &=\E_{\mu_h}[(X-m_h)(1-w+wL_u)g]-w(m_{h+u}-m_h)\E_{\mu_{h+u}}(1+g)\\
 &=uw\Cov_{\mu_{h+u}}(\tau_h,g).
\end{align*}
In fact $\E_{\mu_{h+u}}\tau_h=(m_{h+u}-m_h)/u$. Differentiating this last equality in $u$ gives
\[
 \Cov_{\mu_{h+u}}(\tau_h,X)
  =\frac1u\left(\Var_{\mu_{h+u}}X-\frac1u\int_h^{h+u}\Var_{\mu_t}X\dd t\right)<0
                  \qquad(h\ge-u/2)
\]
by strict decrease of variance with the absolute field.

For every $a_0>0$, the function $p_h(\tau_h-a_0)$ tends to zero at both ends and has derivative
\[
               p_h(x)\{a_0(x^3/3-bx-h)-x+m_h\}.
\]
The cubic has at most three zeros. Hence $p_h(\tau_h-a_0)$ has at most two zeros, since there is a critical point on either outer interval as well as between consecutive zeros. At $a_0=\E_{\mu_{h+u}}\tau_h$ the difference is positive between its crossings. Subtract from the increasing strictly convex $g$ its chord through the crossings. The resulting function has opposite sign to $\tau_h-a_0$, and the chord has positive slope. The covariance with $g$ is therefore strictly negative for $h\ge-u/2$. This excludes that entire half-line at a maximizer. Starting at a maximizing pair for the bare law, a small negative field gives the strict improvement in \eqref{movetilt}.
\end{proof}

\begin{corollary}\label{weakrigid}
Suppose $N/H=c_b^*(s)+o(s^4)$ as $s\downarrow0$. Along a subsequence, in the original coordinates the reference converges to $\mu_h$ and the input satisfies
\[
 \Law_q(sX)\Rightarrow (1-w)\delta_0+w\delta_u,\qquad
 qA\Rightarrow M_{h,u,w},\qquad s^4H\longrightarrow wu^4/12 ,
\]
where $(h,u,w)$ maximizes \eqref{mixturecoef}. In addition $q$ converges on compactly supported continuous tests to $(1-w)M_{h,u,w}$. If $\mathcal S_b$ consists of the priors in $\mathcal P_b$ symmetric about any point, then
\[
        \limsup_{s\downarrow0}s^{-4}\sup_{\theta\in\mathcal S_b}c_s(\theta)
                          <\max_{h,u,w}B_b(h,u,w).
\]
\end{corollary}
\begin{proof}
All the upper estimates at positive finite cost must be equalities in the limit. Strict convexity in the mixture step forces $\bar\eta$ to be a point mass since distinct fields yield distinct tilts of a nonconstant reference. The original means are bounded. The uncentred weak limit lies in $\mathcal P_b$. Indeed on compact intervals the measures obtained by dividing by the quartic density are log-concave and converge locally as measures. To see closure directly, convolve these measures with normalized interval indicators. The convolutions are log-concave by the one-coordinate integration argument in Theorem~\ref{multithm}, and converge at continuity endpoints. On a compact subinterval of the interior of the limiting support their logarithms are bounded below by using positive masses on both sides and concavity. They are bounded above by local mass bounds and the same lower bounds on a larger interval. Thus the limiting measure has a log-concave density there by local equicontinuity as interval lengths decrease. An endpoint atom would give unbounded averages there and hence in the interior by concavity. This also proves closure for any nonconstant limit used below.

The comparison at matching exponential moment is strict for unequal laws by strict convexity in $z$, so the limit is $\mu_h$. To see the last assertion, choose continuity radii $\delta_s$ tending to zero slowly enough that $|sX|\le\delta_s$ has probabilities tending to $1-w$ and one under input and output. Equality in \eqref{repay} and the chain rule force the conditional divergence there to vanish. The conditional laws then have vanishing total variation distance. We can take $\delta_s/s\to\infty$. Finally the centres of symmetric priors are their means, which remain bounded along any such maximizing sequence. A symmetric limit $\mu_h$ would force $h=0$ by the cubic and linear terms in the log density about its centre. The field inequality excludes this, proving the strict separation.
\end{proof}

\begin{center}\small
\begin{tabular}{@{}rrrrrr@{}}
\toprule
$b$ & $B_b(0,u_0,w_0)$ & $h$ & $u$ & $w$ & $B_b(h,u,w)$\\
\midrule
$-2$ & .023713 & $-3.2192$ & 4.5782 & .64343 & .050006\\
$-1$ & .031537 & $-2.6452$ & 3.7005 & .63982 & .110013\\
0 & .032771 & $-2.0265$ & 2.7658 & .63348 & .318220\\
1 & .019779 & $-1.4334$ & 1.9004 & .62414 & 1.252972\\
2 & .009064 & $-1.0194$ & 1.3255 & .61608 & 4.826246\\
\bottomrule
\end{tabular}
\end{center}
These are numerical tests of \eqref{mixturecoef}, optimizing separately at $h=0$ and with a free field by quadrature on $[-9,9]$. The entries illustrate the size of the effect. The strict comparison follows from the derivative in the proof.

\subsection{An explicit interval of strict inequality}\label{explicits}
\begin{proposition}\label{strictfield}
Let $b=100$, $m=\sqrt{300}$ and $0<s\le10^{-5}$. Then
\[
            c_s(\pi_{100})\le 100s^4,\qquad
            c_s(\mu_{-3/m})>1152s^4 .
\]
\end{proposition}
\begin{proof}
We include the constants to give a comparison at specified positive times. Under the bare law put $d=|X|-m$. Its density is bounded by $20e^{-25d^2}$. Indeed the unnormalized density is $e^{-d^2(2m+d)^2/12}$ on $d\ge-m$. On $[-.1,.1]$ it is bounded below by $e^{-1.1}$. Hence
\[
 \E|d|\le .8,\quad \E d^2\le .15,\quad \E X^2\le400,\quad
 \E\cosh(td)\le e^{.072t^2}.
\]
For the last bound integrate $\cosh(td)-1$ against the Gaussian majorant to get $20\sqrt{\pi/25}(e^{t^2/100}-1)$ and use $1+K(e^x-1)\le e^{Kx}$ for $K\ge1$. Symmetrizing with an independent copy and using convexity of $\cosh$ gives
$\log\E e^{t(d-\E d)}\le .288t^2$.
Also $\E e^{tX}\le e^{600t^2}$ by splitting $\cosh(t(m+d))$ between $\cosh(2tm)$ and $\cosh(2td)$.

\proofstep{The bare law}
For the posterior at field $t=sx+\sqrt sG$ the entropy of the sign relative to a fair sign is at most $\log 2$. Given a sign the exponent added to the law of $d$, up to constants, is $V=(\pm t-sm)d-sd^2/2$. The conditional divergence is at most
\[
 \log\E e^{2V}-2\E V\le 1.152(\pm t-sm)^2+.15s
\]
by comparison with the second moment of the likelihood. Use $(\pm t-sm)^2\le1.1t^2+11s^2m^2$ and average. Convexity and \eqref{rowkernel} give, for $u=sx$,
\begin{equation}\label{concreterow}
 D(A(x,\cdot)\Vert\pi_{100})\le .70+1.3u^2,\qquad
 \|k_s(x,\cdot)-1\|_2^2\le e^{400s+2400u^2}-1 .
\end{equation}
Take $N\ge0$, and repeat the small input cost argument, now with $E=\{|s x|>.0005,\ \log F>x^4/24\}$, $p=q(E)$ and $F_0=F\one_{E^c}$. On $E$ we have $|x|>50$, $\Psi(F)\ge Fx^4/25$ and $\pi_{100}(E)\le e^{-2000}p$. On $|u|\le .0005$ the squared norm in \eqref{concreterow} is less than $.0047$. On the complement the integral of $(F_0+1)$ times this squared norm is below $10^{-6}$, since $F_0\le e^{x^4/24}$ there and the integrand including the bare density is bounded by $3e^{-.02x^4}$ for $|x|>50$.

If $p\le .1$ the weighted divergence from $F_0$ is thus at most
\[
        2(4D_A+p)(.0094+10^{-6})/.9\le .09 D_A+.05 p .
\]
If $p>.1$, simply average the squared row norms about one over $F_0$, giving less than $.0047+10^{-6}\le .05p$. Recombining the two parts gives
\[
             .91 D_A\le .75p+1.3\int_E u^2\dd q.
\]
The entropy inequality with $1000\one_E$ gives $1000(qA)(E)\le D_A+e^{-1000}p$. With $-4\one_E$ it gives $D(qA\Vert q)\ge(1-e^{-4})p-4(qA)(E)$. Consequently
\[
 N\le 1.004 D_A-.98p\le\int_E(1.5u^2-.15)\dd q
       \le 4\int_E u^4\dd q\le100s^4 H .
\]

\proofstep{A field on the same quartic}
Take $h=-3/m$, $u=5/m$ and write $p_+=\mu_h(X>0)$. We have $e^{-7}<p_+<e^{-5}$. Indeed the odds of the positive sign equal $e^{2hm}\E e^{hd}/\E e^{-hd}$, and the logarithm of the last ratio has absolute value at most $1.6|h|+.288 h^2$. Let $q_0$ keep the two conditional laws given the sign but make the sign fair. Use
\[
         q=.4q_0+.6\mu_h(\cdot\mid [u/s,u/s+1]).
\]
Since $m<17.33$, from the distant interval the field after observation is at least $h+u-.02>.095$ with probability at least $.975$ by Chebyshev. The returned positive sign then has probability at least $.95$. To see this, use monotonicity in the field and evaluate at $.095$ for the quartic with parameter $100-s$. Its centre $\sqrt{3(100-s)}$ exceeds $17$ and the same density estimate holds with $20e^{-24.99d^2}$ in the translated coordinate. Thus the negative odds are at most
$\exp(-2\cdot .095\cdot17+1.62\cdot .095+.30\cdot .095^2)<.05$.
This gives $(qA)(X>0)>.55$. The input log density is bounded below by $-\log5-\one_{\{x>0\}}\log p_+$, so $N>-\log5+.55\cdot5>1$.

Finally $D(q_0\Vert\mu_h)\le7$, and at $R=u/s>28000$ the negative log probability of $[R,R+1]$ is at most
\[
       (R+1)^4/12+|h|(R+1)+10^5<R^4/5 .
\]
Here $10^5$ bounds the log normalizer, for instance by splitting the integral at $|x|=50$ and using a quartic tail. Convexity gives $H\le .4\cdot7+.6R^4/5\le R^4/8$. Hence $N/H>8s^4/u^4=1152s^4$.
\end{proof}

\section{A formula at every positive time}\label{finitesec}

We give a convergent series for the sharp constant, with a prescribed absolute error after any number of terms. Its terms use finite matrices and one-dimensional integrations. The number of terms inside each finite calculation can be large. A useful feature of the formula is that it applies equally when the supremum comes from infinitesimal perturbations and when the maximizing inputs concentrate far out in a tail.

For a symmetric stochastic matrix $P$ of size $n\ge2$ let $\lambda(P)$ be its largest eigenvalue on the orthogonal complement of constants. Write $H_i=\sum_{j=1}^i 1/j$, $H_0=0$. For nonnegative integers $k_1+\cdots+k_n=d$, put $\alpha_i=2k_i+1$, $D=2d+n$, $p_i=\alpha_i/D$ and
\begin{equation}\label{harmonic}\begin{aligned}
 T_k(P)&=\sum_{i,j}P_{ij}p_j
       \left(\log n+H_{\alpha_i-1}-H_D+\frac{\one_{i=j}}{\alpha_i}\right),\\
 U_d(P)&=\max\left\{0,\,2\lambda(P)-1,\,\max_{|k|=d}\frac{T_k(P)}{T_k(I)}\right\}.
\end{aligned}\end{equation}
For a point mass use zero. A list of $n$ equally weighted points gives the matrix $P_{ij}=k_s(x_i,x_j)/n$ by \eqref{rowkernel} with its own empirical reference.

\begin{theorem}\label{allrho}
For $b\in\R$, $s>0$ and $m\ge1$, form the finite list in Section~\ref{listsec} at precision $\epsilon=2^{-m}$ and let $U_m^*$ be the largest value of \eqref{harmonic} on the list with the indicated degree. Then
\begin{align}
 |U_m^*-c_b^*(s)|&\le 2^{-m},\label{enclose}\\
 \lim_{r\to\infty}\inf_\mu \rho(K_j)
 &=1-U_1^*-\sum_{m\ge1}(U_{m+1}^*-U_m^*)
          \qquad (b_r\to b,\ j/\sqrt r\to s).\label{seriesrho}
\end{align}
The series converges absolutely. Using just the truncated quartic in the construction gives the same bounds and series for $c_s(\pi_b)$ and $\rho(A_s^{\pi_b})$, respectively, with values denoted by $U_m^0$. In particular the set of parameters where the bare law fails to minimize the constant is
\begin{equation}\label{phaseset}
          \bigcup_{m\ge1}\{(b,s): U_m^*-U_m^0>2^{1-m}\}.
\end{equation}
All the estimates allow rounding each finite answer with the margin reserved below.
\end{theorem}

\subsection{Relative error from cutting off a density}\label{cutden}
For a Markov operator with stationary reference, allow unnormalized positive tests and write
\[
 H(F)=\E F\log F-r\log r,\quad N(F)=\E(AF)\log F-r\log r,\qquad r=\E F .
\]
Let $c_+(A)$ be the supremum of $N(F)/H(F)$ for nonconstant tests, with zero adjoined. On the nonconstant continuous references under study it is $c_s(\theta)$. In this section all centred references satisfy \eqref{Jbound}, including the approximating discrete laws. Write $J=J_b$, $V_*=1+J/a$ and
\[
 D_* = e^{sV_*}J\exp(3s^2/(4a)),\quad
 \epsilon_L=s\left(\sqrt{2/(aL)}+V_*/L\right)
       +2\sqrt{D_*J/L}+2/L+2(L+2)e^{-L}.
\]
For integer $M\ge32$ put $L=\log M$. For $F$ of mean one, set $g=\max(M^{-1},\min(F,M))$. We claim
\begin{equation}\label{relclip}
 H(g)\le H(F),\qquad N(F)\le N(g)+\epsilon_L H(F).
\end{equation}
The first assertion follows by centring $H(g)$ at one, since $\E\Psi(g)\le\E\Psi(F)$. Write $H=H(F)$, $h=(F-M)_+$, $G=F-h$, $p=\E h\le2H/L$. Then
\[
 N(F)-N(G)=\E h A\log F+\E(AG)\log(F/G)+(1-p)\log(1-p).
\]
The middle term is bounded by $p$ since $AG\le M$. In the first term use $A\log F(x)\le D(A(x,\cdot)\Vert\nu)$. Where $\log F\ge ax^4/2$ and $F>M$ we have $x^2/\log F\le\sqrt{2/(aL)}$ and $F\log F\le2\Psi(F)$. The Gaussian bound after \eqref{rowcost} gives the first term of $\epsilon_L$ times $H$. Elsewhere on $h>0$ use
\[
 A\log F(x)\le\sqrt{2H}\,\|k_s(x,\cdot)\|_2,\qquad
 \|k_s(x,\cdot)\|_2^2\le D_* e^{ax^4/2}.
\]
These follow from $(\log_+ F)^2\le2\Psi(F)$ and $2sxz\le sx^2+sz^2$ in \eqref{rowkernel}, absorbing the squares in $ax^4/2+az^4$. By Cauchy--Schwarz and $h\le e^{ax^4/2}$ on this part, its contribution is at most $\sqrt{2HpD_*J}$. Raising the lower tail adds mass at most $2H/M$ since $\Psi(F)\ge1/2$ there. The log test increases, its new minimum is $-L$, and the derivative of $r\log r$ is at most two up to $1+1/M$. This proves \eqref{relclip}. We may first work with bounded positive tests separated from zero, by the stationary pair truncation in Theorem~\ref{rhoprofile}.

\subsection{Changing the reference}\label{changeref}
Couple centred laws by $(X,X')$ and take an independent copy $(Z,Z')$. Let $d_K$ be the $L^2$ norm of $k_s(X,Z)-k'_s(X',Z')$. The kernels lift to Markov operators on this common space. Both fix constants, so their numerators on $g$ differ by at most
\[
      d_K\|g-1\|_2\|\log g\|_2\le 2M^2 d_K H(F).
\]
Indeed $(g-1)^2\le2M\Psi(g)$ and $|\log g|\le M|g-1|$. At the second reference, conditional averaging to $g'=\E[g\mid X']$ increases the lifted numerator by Jensen for $\log$ and decreases entropy. Thus
\begin{equation}\label{lift}
 c_+(A)\le \epsilon_L+2M^2d_K+
 \sup_{1/M\le g'\le M}\left(\frac{N'(g')}{H'(g')}\right)_+ ,
\end{equation}
where constants contribute zero. Interchanging the references also gives $|c_+(A)-c_+(A')|\le\epsilon_L+2M^2d_K$.

Here is one explicit modulus. Set
\[
 C=10(1+s),\quad B=10C^3e^{sV_*},\quad
 B'=1+4J\sup_x (1+x^2)e^{8Cx^2-ax^4},\quad C_*=4B(B')^2.
\]
With $\Delta=|X-X'|$ and $U=e^{C(X^2+X'^2)}$, use subscripts 1 and 2 for the two copies. Then
\begin{equation}\label{modkernel}
                        d_K\le C_*(\E\Delta^2)^{1/4}.
\end{equation}
Indeed $L_x$ and its $x$ derivative in absolute value are bounded by $C e^{Cx^2+y^2/8}$ by completing squares. The difference in the denominators in \eqref{rowkernel} is at most $C e^{y^2/8}\E\Delta U$. Using both lower bounds on denominators and $\int e^{3y^2/8}\phi(y)\dd y=2$ bounds the kernel difference by
$BU_1U_2(\Delta_1+\Delta_2+\E\Delta U)$.
Now $\E U^2$ and $\E\Delta^2 U^4$ are at most $B'$ by taking the larger absolute coordinate. Also $\E\Delta^2 U^2\le(\E\Delta^2)^{1/2}(B')^{1/2}$. These estimates and independence give \eqref{modkernel}, using $\E\Delta U\le(\E\Delta^2 U^2)^{1/2}$.

\subsection{Harmonic numbers and the constant direction}\label{dirtest}
Let $P$ have uniform stationary law and be symmetric. Put $0<\delta<1/4$. For
\begin{equation}\label{polyd}
                       d\ge 10^4 n^2 M^6/\delta^3
\end{equation}
we have
\begin{equation}\label{dirapprox}
 \sup_{1/M\le g\le M}(N(g)/H(g))_+\le U_d(P)+20\delta,\qquad
                                      U_d(P)\le c_+(P).
\end{equation}
Indeed for $x$ Dirichlet with parameters $\alpha_i$, the expectations of $N(nx)$ and $H(nx)$ are $T_k(P)$ and $T_k(I)$. This follows by multiplying the density by $x_j$ and differentiating the beta integral in coordinate $i$. The derivative difference at integers is the harmonic sum in \eqref{harmonic} by the gamma recurrence. The denominator is positive. This averaging and linearization at one give the second assertion.

Normalize $g$ to mean one, obtaining $M^{-2}\le f_i\le M^2$. If $\|f-1\|_\infty\le\delta$, put $v=f-1$. Taylor expansion gives
\[
 |H(f)-\|v\|_2^2/2|\le\delta\|v\|_2^2,\qquad
 |N(f)-\ip{v}{Pv}+\|v\|_2^2/2|\le 2\delta\|v\|_2^2
\]
in uniform probability norm. For the second estimate expand $\log(1+v)$ to second order in its mean and to first order against $Pv$. Thus $N(f)\le (U_d(P)+20\delta)H(f)$.

Otherwise $H(f)\ge\delta^2/(2nM^2)$. Round $df_i/n$ to integers $k_i$ of sum $d$, with errors at most one, by distributing the leftover units among the largest fractional parts. Then $|np_i-f_i|\le n(3+M^2)/D$ and $np_i\ge1/(2M^2)$. Replacing $f$ by $np$ in either functional costs at most $16 n M^4/D$ by the derivative bound for the logarithm and the uniform bound on $|\log f|$. The difference from the corresponding $T_k$ is at most $4nM^2/D$, since
\[
 0\le H_D-H_{\alpha_i-1}-\log(D/\alpha_i)\le1/\alpha_i
\]
by integral comparison. As $U_d\le1$, the combined error in $N(f)-U_d H(f)$ is at most $40nM^4/D\le\delta H(f)$. This proves \eqref{dirapprox}.

\subsection{The finite list and its error}\label{listsec}
\begin{proof}[Proof of Theorem~\ref{allrho}]
Choose an integer $M\ge32$ with $\epsilon_{\log M}<\epsilon/4$, a positive rational $\gamma<1/4$ with $2M^2 C_*\sqrt{3\gamma}<\epsilon/4$, and $\delta=\epsilon/100$. We describe a list of admissible references. After centring, every member of $\mathcal P_b$ will be within $2\gamma$ of a list member in quadratic Wasserstein distance, allowing the point mass at zero as well. We use the infimum of root mean square distances over couplings. Subtracting means decreases this distance.

Choose a positive integer $h_0$ with $\Var_{\mu_{h_0}}X<\gamma^2$. By the equal-mean comparison a reference of mean outside $[-m_*,m_*]$, $m_*=\E_{\mu_{h_0}}X$, is covered by the point mass. For the remaining references, truncate by conditioning on $[-R,R]$ for an integer $R>m_*+1$ so large that
\[
         4J\sup_{t\ge R-m_*}(t+m_*)^2 e^{-at^4}<\gamma^2 .
\]
Indeed replace each omitted point by an independent draw from the conditioned law. The squared displacement is at most four times the omitted squared coordinate, and \eqref{Jbound} gives the claim. In particular the conditioning event has positive mass.

On this interval let $K$ be the maximum of the bare quartic density divided by its minimum. Normalize the log-concave factor to have supremum one, with upper semicontinuous endpoint values. Put $I=\int_{-R}^R l(x)\dd x$ and $\iota=\gamma/(10e^3K)^{1/2}$. If $I<\iota$ the conditioned law is within $\gamma$ of a point after centring. In fact $\{l\ge e^{-1}\}$ has length $v\le eI$. At distance $t>v$ from a mode, concavity gives $l\le e^{-t/v}$. Integrating squared distance to the mode gives a second moment at most $10Kv^3/I\le10e^3KI^2$.

For $I\ge\iota$, take a uniform grid including the endpoints, of spacing $\ell$, and an integer $N_0$ so large that
\[
                 K(2\ell+2R/N_0)/\iota<(\gamma/(2R))^2 .
\]
Use \emph{all} grid lists with ordinates in $\{0,1/N_0,\ldots,1\}$ and at least two positive ordinates. On the hull of their positive nodes exponentiate the least concave majorant of the logarithms at those nodes, setting the factor to zero outside. Multiply by the quartic density and normalize. To see the approximation property round the values of $l$ down to construct one such list. The new factor is below $l$ and on each cell is at least the smaller rounded endpoint value. Thus the integral missed is at most $2\ell+2R/N_0$ by unimodality and total variation at most two. This also forces at least two positive nodes, since otherwise the integral of the cell minima would be zero. The total variation distance in probability is bounded by the relative mass missed, at most $K(2\ell+2R/N_0)/\iota$. Couple the common mass identically to get the required distance.

Replace each continuous list member by the means on $n$ consecutive intervals of probability $1/n$, with $n\ge\max(2,(2R/\gamma)^2)$. The sum of squared interval lengths is at most $4R^2$, so the additional distance is at most $\gamma$. Centre these discrete laws. Jensen preserves \eqref{Jbound}. For the bare calculation use just $\pi_b$ conditioned on $[-R,R]$ and this last discretization. Take the degree in \eqref{polyd} rounded up.

For the upper bound use \eqref{lift} from each original law to its approximation, then \eqref{dirapprox}. For the lower bound compare each matrix to the admissible continuous law that gave it by \eqref{lift} in reverse and $U_d\le c_+$. In the bare calculation compare directly back to $\pi_b$. In both directions the error is at most
\[
             \epsilon_{\log M}+2M^2 C_*\sqrt{3\gamma}+20\delta
                        < 7\epsilon/10 .
\]
The zero option is valid by Theorem~\ref{rhoprofile}. This leaves $\epsilon/4$ for finite evaluations. The strict parameter bounds may use any certified upper estimates and can be met by increasing the relevant integers. Grid hull comparisons reduce to integer products. Quartic tails for the initial integrations are bounded by integrating a constant times $e^{-x^4/24}$ beyond a sufficiently large interval. The conditional means use strictly increasing distribution functions on their support. In \eqref{rowkernel} the integrand for a discrete entry after division by $n$ is bounded by $\phi(y)L_{x_i}(y)$, giving Gaussian tails. Thus the finite prescription permits arbitrary precision by interval subdivision for computable $b,s$. The denominators in \eqref{harmonic} are strictly positive and the centred eigenvalue is stable in operator norm. This proves \eqref{enclose}. Telescoping and Theorem~\ref{rhoprofile} give \eqref{seriesrho}, with absolute summability by the geometric error. The two bounds imply \eqref{phaseset}. Strict failure therefore has a finite witness. Equality may require all the bounds.
\end{proof}

\subsection{Attainment and nonlinear optimizers}\label{attain}
The finite formula separates linearization from the other possibilities. The next result restricts the laws that can attain the latter values.

\begin{theorem}\label{shape}
For each $b\in\R$ and $s>0$ some $\theta\in\mathcal P_b$ attains $c_b^*(s)$. If $c_b^*(s)>2\Phi_b(s)-1$, every attaining law admits a nonconstant maximizing density $F$. Whenever a nonconstant density attains the optimum, the logarithm of the prior factor $l$ is piecewise affine with only finitely many changes of slope in each bounded interval, including at finite ends of the support. In particular a positive differentiable factor on the whole line must be an exponential. The maximizing density has a positive real analytic representative and belongs to every finite $L^p$.

For a positive optimum the same assertions hold when all priors are confined to a fixed compact interval of positive length, replacing $\Phi_b(s)$ by the largest centred eigenvalue in that class. In this case the number of affine pieces is finite.
\end{theorem}
\begin{proof}
The centred laws are precompact in quadratic Wasserstein distance by \eqref{Jbound}, using quantile coupling and uniform integrability. The nonconstant limits arise from original laws by the bounded mean argument and the closure proof of Corollary~\ref{weakrigid}. Equations \eqref{lift} and \eqref{modkernel} give continuity by taking $L$ large first. The point mass has value zero, so positive suprema are attained. In a compact interval a zero supremum is attained by every nonconstant prior since $c_s\ge0$. The same coupling on centred functions bounds the difference of the largest centred eigenvalues by $d_K$, since the lifted operators vanish on functions of zero conditional mean. This proves the analogous attainment for the largest eigenvalue, which is positive for a nonconstant input by the correlation with its report.

Fix an attaining reference with positive value $c$. For a maximizing sequence, $H\to\infty$ is impossible by the row estimate as in Section~\ref{twocost}, with constants now depending on $s$. If $H\to H_0\in(0,\infty)$, the inputs have uniformly bounded fourth moments by \eqref{Jbound} and the entropy inequality. Extract a weak limit $q$. It has divergence at most $H_0$. Truncating the input coordinate as in \eqref{mixlimit} gives output entropy convergence since row costs are $O_{b,s}(1+|x|^{4/3})$ and the kernel is continuous with locally bounded row norms. Lower semicontinuity of the second divergence in \eqref{Nform} gives $N(q)\ge cH_0$. Thus $q$ has positive density almost everywhere, is nonconstant relative to the reference and attains the quotient.

For $H\to0$ use \eqref{relclip} at fixed $M$. Both $(g-1)/\sqrt H$ and $(\log g)/\sqrt H$ are bounded in $L^2$ and have the same subsequential weak limit $v$ since their difference is $O_M(\sqrt H)$ in $L^1$. The mass of $g$ is $1+O_M(H)$ by the bounds on the two clipped tails. Hence $v$ is centred. We have
\[
 \tfrac12\|v\|_2^2\le1,\quad
 \liminf H^{-1}\E(g-1-\log g)\ge\tfrac12\|v\|_2^2 .
\]
Indeed on $|g-1|\le t$ use the local quadratic lower estimates for $\Psi(g)$ and $g-1-\log g$ and weak lower semicontinuity. The complement has vanishing probability so removing it preserves the weak limit. Let $t\downarrow0$. Compactness of $A$ by \eqref{rowkernel} and \eqref{Jbound} now gives
\[
  \limsup N(g)/H\le\ip{v}{Av}-\|v\|_2^2/2
        \le\max(0,2\lambda(A)-1).
\]
Sending $M$ to infinity proves the attainment alternative.

\proofstep{Variation of both laws}
Write $R$ for conditional expectation given $Y=\sqrt s X+G$ and $P$ for its adjoint, so $A=PR$. Assume that a nonconstant maximizing density exists, and centre the reference for the tail estimates. Since $N$ and $D_A$ are finite, $\E[(AF)|\log F|]<\infty$. For instance the positive part is bounded using $\log_+ F\le\log(1+F)$ and the entropy inequality. Thus multiplying $F$ by $1+t h$ for bounded $h$ and differentiating $N-cH$ gives almost everywhere
\begin{equation}\label{EL}
               A\log F+AF/F-c\log F=1 .
\end{equation}
We need integrability also where the optimizing input has very little mass. By the entropy inequality $A\log F(x)\le C_{b,s}(1+|x|^{4/3})$. On $F>AF/2$, equation \eqref{EL} bounds $F$ by $B(x)=\exp(C(1+|x|^{4/3}))$ for a suitable constant. Hence
\[
                  F\le B+\tfrac12 AF .
\]
Iteration bounds $F$ by $\sum_{j\ge0}2^{-j}A^j B$ since the remainder tends to zero in $L^1$. This series converges in every finite $L^p$ by \eqref{Jbound}.

For $0<d<1/2$ take $G=\max(F,d)$. Then $H(G)\le H(F)$, so $N(G)\le N(F)$ by optimality. As $\E G\le1+d$ this implies
\[
   (\log 2)\int_{\{F<d/2\}}AF\dd\theta
      \le\E(AF)\log(G/F)\le d(|\log d|+2).
\]
Indeed the other varying log term is $\E A(G-F)\log G\ge d\log d$. Restricting the report to a bounded interval in \eqref{rowkernel} and integrating over a bounded input set of positive $F\theta$-mass gives $AF(x)\ge c_1 e^{-c_2(1+x^2)}$ with $c_1,c_2>0$. Hence $\E(1/AF)<\infty$ and Cauchy--Schwarz bounds $\theta(F<d/2)$ by $O(\sqrt{d(1+|\log d|)})$. In particular $\log F$ also belongs to every finite $L^p$.

Put $g=\log F$, $u=AF$, $v=Ag$. The functions $u,v,P[(RF)(Rg)]$ extend to entire functions of $z$ bounded by $C e^{C|z|^2}$. In fact their arguments under $P$ belong to $L^2$ of the report by Jensen and H\"older. Apply Cauchy--Schwarz to $\int f(y)e^{\sqrt s zy-sz^2/2}\phi(y)\dd y$ using the lower bound on $m$ in \eqref{rowkernel}. This also justifies complex differentiation on compact sets. For each real $x$ the left side of \eqref{EL} with the local value $F(x)$ replaced by $z>0$ decreases strictly from infinity to minus infinity. The implicit function theorem therefore gives a positive real analytic representative on the entire line.

Return to the original coordinates, which preserve the analytic bounds after translation. For the reference reweighted by $e^{t h}$ and normalized, hold this $F$ fixed. The derivative of $N-cH$ is $\Cov_\theta(h,\psi)$ where
\begin{equation}\label{priorpsi}
          \psi=cF-AF+(\log F)AF-P[(RF)(R\log F)],\qquad \E_\theta\psi=c-1.
\end{equation}
Indeed differentiating the two unnormalized posterior integrals and their common denominator gives $F A\log F+(\log F)AF-P[(RF)(R\log F)]$ before the mass and entropy terms. Those contribute $-F-cF\log F+cF$. Substitute \eqref{EL} to obtain \eqref{priorpsi}. This differentiation is valid also for $h$ of at most linear growth. For $|t|\le1$ the reciprocal of $R(e^{th})$ is bounded by $R(e^{|h|})$ by Jensen. Each factor from differentiating the posterior integrals is bounded by a conditional moment of $(1+|h|)e^{|h|}(1+F+|g|)$. These moments have every finite power by the preceding estimates and the quartic tail.

Put $W=-\log l$ on the interior. Taking $h(x)=-(x-t)_+$ gives
\[
           J(t)=\int (x-t)_+(\psi(x)-c+1)\theta(\dd x)\ge0.
\]
Conversely for a compact interior set $E$ use $h(x)=\int_E(x-t)_+W''(\dd t)$ where $W''$ is the nonnegative second derivative measure. This direction is feasible up to unit size. Thus $\int_E J\dd W''\le0$ and the support of $W''$ lies in the zeros of $J$. Since $J''=(\psi-c+1)\dd\theta/\dd x$ in the interior, infinitely many such zeros in a bounded interval would force infinitely many zeros there of $\psi-c+1$ by Rolle's theorem. The latter function is analytic on the whole real line, including at finite endpoints. It remains to exclude the identity $\psi=c-1$.

\proofstep{Excluding the analytic identity}
Suppose $\psi\equiv c-1$. Put $w=P[(RF)(Rg)]+c-1$. On the real line the two equations read
\[
                  v=1+cg-u e^{-g},\qquad w=c e^g+u(g-1).
\]
Differentiating cancels the derivative of the unknown in $w'=v'e^g+u'g$. Hence
\begin{equation}\label{elim}
 \left(u'-uv'/c\right)g=w'-(w+u)v'/c .
\end{equation}
If the coefficient vanishes identically then $\log u-v/c$ is constant. Substituting $v$ shows that $\log(u/F)+(u/F)/c$ is constant. Thus $AF/F$ is constant, necessarily one by integration. Strict positivity of the kernel then forces $F$ constant by the stationary pair identity.

Otherwise let $D$ and $G$ be the coefficient and right side in \eqref{elim}. Then $g=G/D$ extends meromorphically and
\[
                  e^g=\frac{(w+u)D-uG}{cD}.
\]
The identity holds off the discrete zeros of $D$ by analytic continuation. A pole of $g$ would give an essential singularity on the left, so $g$ is entire. Both numerator and denominator on the right are bounded by $C e^{C|z|^2}$ by the bounds above and Cauchy's estimate. Centre circles at a real point where $D\ne0$. Jensen's formula bounds the circular mean of $\log^-|D|$ by that of $\log^+|D|$ minus $\log|D|$ at the centre. Consequently the mean of $(\Re g)_+$ is $O(1+R^2)$ at radius $R$, and the mean value property gives the same bound for $|\Re g|$. The Fourier coefficients of $\Re g$ on these circles bound every Taylor coefficient of degree $k>0$ by $O((1+R^2)/R^k)$. Thus $g$ is a polynomial of degree at most two.

For such a polynomial the posterior kernel in centred coordinates gives $|v(x)|+|\log u(x)|=O(1+|x|^{2/3})$. Indeed for $|z|\le C_0(1+|x|^{1/3})$ the polynomial has this bound. Outside, take $C_0$ large enough that $s|xz|+|g(z)|\le az^4$ and apply the row bound preceding \eqref{rowcost} with \eqref{Jbound} to integrate $e^{|g|}$. This gives the claimed bound by Jensen. Along a ray where a nonconstant $g$ grows to positive infinity, $u e^{-g}\to0$, contradicting $v=1+cg-u e^{-g}$. On a ray of growth to negative infinity that identity is impossible already from $v\le1+cg$. These estimates apply also beyond a finite endpoint because the conditional expectations and the analytic representative are defined on the entire real line. Thus $\psi$ cannot be constant. The zero set argument proves the assertion on the slopes.
\end{proof}

\subsection{Equality at the largest eigenvalue}\label{eigenuniqsec}
\begin{theorem}\label{eigenuniq}
For every $b\in\R$ and $s>0$, the only member $\theta$ of $\mathcal P_b$ for which $A_s^\theta$ has centred eigenvalue $\Phi_b(s)$ is $\pi_b$. Its top centred eigenspace is one-dimensional and is spanned by a strictly increasing odd function.
\end{theorem}
\begin{proof}
Use the convention of Section~\ref{twopoint}, $t=1/s$, $A=P_tR_t^\theta$, $A^0=P_tR_t^0$ and $\beta=\Phi_b(s)$. Suppose $A$ has centred eigenvalue $\beta$. Start with a centred bounded increasing Lipschitz function $f_0$ having nonzero projection on that eigenspace. Such functions span a dense subspace of the centred space by approximation of half-line indicators. By compactness, positivity as a quadratic form and Theorem~\ref{gaussprofile}, $f_n=(A/\beta)^n f_0$ converges in $L^2$ to its orthogonal projection $f$. Convergence also holds locally uniformly on the whole line after one application of the kernel, whose row norms are locally bounded by \eqref{rowkernel}. Use the continuous extension $f=Af/\beta$ everywhere. The $f_n$ are nondecreasing by monotone likelihood ratios and Gaussian translation.

Take a bounded increasing odd Lipschitz modulus $w_0$ as in \eqref{modulus}. Linearizing \eqref{nonlinmod} and applying reflection for $P_t$ show that $f_n$ has modulus $(A^0/\beta)^n w_0$. These moduli converge locally uniformly to an odd nondecreasing eigenfunction $w$, nonzero since $f$ is nonconstant. In particular $f$ is globally Lipschitz by the bound at zero from the smooth $w$. Define
\[
 H(d)=\tfrac12\sup_m(f(m+d)-f(m-d))\qquad(d\ge0),
\]
extended oddly. It is nondecreasing and Lipschitz, and $0\le H\le w$ on the half-line. Applying the comparison again gives $\beta H\le A^0 H$ there. For unbounded $f$ apply the linearized comparison first to its clipping at $\pm L$ with modulus $H\wedge L$ on the positive half-line and pass to the limit by linear growth. Taking the inner product with the strictly positive half-line eigenfunction of \eqref{halfkernel} forces equality everywhere by continuity. Thus $H$ is a positive multiple of that eigenfunction.

The supremum defining $H(d)$ is attained for $d>0$. In fact the derivative of $R_t^\theta f$ is bounded in absolute value by $\operatorname{Lip}(f)$ times the posterior variance divided by $t$. The variance tends to zero at both infinities. At a finite support endpoint the tilted law concentrates there, with second moment convergence by exponential tilting. At an infinite endpoint the tilted mean diverges in absolute value, so the equal-mean variance comparison at $b-1/t$ gives the claim. Thus $(R_t^\theta f)'$ is bounded and tends to zero at both ends. The same holds for $f'$ by the convolution equation.

Choose a maximizing midpoint $m$ at one $d>0$. Reflection in the convolution with $P_t$ has strictly positive weights at every positive distance. Equality at $m,d$ therefore forces
\begin{equation}\label{allequal}
 R_t^\theta f(m+z)-R_t^\theta f(m-z)=2R_t^0 H(z)\qquad(z>0).
\end{equation}
Equality here forces equality in \eqref{driftdiff} at time $t$. Indeed set $U(a,x)=R_a^\theta f(x)$ and $V(a,z)=R_a^0 H(z)$ for $a>0$. The comparison bounds $U(a,y)-U(a,x)-2V(a,(y-x)/2)$ by zero at all positive times. At contact its time derivative is zero, the two spatial derivatives of $U$ equal $V_z>0$, and the second derivative in direction $(-1,1)$ is nonpositive. Strict positivity of $V_z$ follows from the posterior covariance with $H$. Substitute $U_a=U_{xx}/2+q_a^\theta U_x$ and its analogue for $V$. A strict drift inequality is impossible.

By the equal-mean comparison in Section~\ref{twopoint}, equality of the posterior variance with the matched quartic variance at even one field forces $l(x)$ proportional to $e^{hx}$. Indeed equality of the two drift increments requires the full tilted interval length, so the derivative of the matching field is one throughout. The centring of that interval then gives $m=-ht$. Since $R_t^\theta f(y)=R_t^0 f(y+ht)$, \eqref{allequal} implies that the odd part of $f$ equals $H$. Here $R_t^0$ is injective on functions of linear growth, since the bilateral Laplace transform after multiplication by $e^{-x^2/(2t)}\pi_b(\dd x)$ determines the signed measure.

The midpoint zero now maximizes the increment of $f$ at every distance. Differentiating in the midpoint gives $f'(z)=f'(-z)$, so $f$ is $H$ plus a constant. The eigenfunction equation gives $H(x+ht)-H(x)$ constant. It tends to zero at infinity by the derivative bound, and $H$ increases strictly by its own posterior equation. Thus $h=0$. The argument applies to the projection of every increasing test chosen at the start. Their span is dense, so the whole top centred eigenspace of the bare law has dimension one.
\end{proof}

\subsection{Near equality on the original bases}\label{nearbasissec}
\begin{theorem}\label{nearbasis}
Fix $b_r\to b\in\R$, $j/\sqrt r\to s>0$ and write $c=c_b^*(s)$. Consider weak triangular reference laws $\mu_r$ and positive densities $F_r$ of mean one with $H_r=\operatorname{Ent}_{\mu_r}F_r>0$ and
\[
                      \E_{\mu_r}(K_jF_r)\log F_r\,/H_r\longrightarrow c .
\]
Every subsequence has a further subsequence with a nonconstant limiting centred sign statistic $T$ as in Theorem~\ref{gaussall}. One of the following holds.
\begin{enumerate}[label=\textup{(\roman*)}]
\item $H_r\to0$, $c=2\Phi_b(s)-1$ and $T$ has law $\pi_b$. Jointly with $T_r$, $(F_r-1)/\sqrt{H_r}$ converges in law to a top centred eigenfunction evaluated at $T$, of squared norm two.
\item $H_r$ tends to a finite positive limit. A unique translation $T+a$ has law $\theta\in\mathcal P_b$. This law attains $c$ and satisfies the structure conclusion of Theorem~\ref{shape}. For a positive analytic maximizing density $F$ under $\theta$,
\begin{equation}\label{approxrelative}
 H_r\to\operatorname{Ent}_\theta F,\qquad
 D\left(F_r\mu_r\,\middle\Vert\,
       \frac{F(T_r+a)}{\E_{\mu_r}F(T_r+a)}\mu_r\right)\to0 .
\end{equation}
\end{enumerate}
In particular, if $c>2\Phi_b(s)-1$ every near extremizer has the second description after extraction. This applies throughout an interval of positive times at each $b$.
\end{theorem}
\begin{proof}
By Theorem~\ref{weaksharp}, $c>0$. The proof of Theorem~\ref{rhoprofile} excludes the point case and divergence of $H_r$. In its small entropy case, with the notation there, the bound before linearization was
\[
 c\le\ip{h}{A_s^\theta h}-\tfrac12\E u^2
 \le(\Phi_b(s)-\tfrac12)\E u^2,\qquad \E u^2\le2 .
\]
Positivity and the opposite bound from linearization force equality, $\E u^2=2$, $u=h(T)$ and the top eigenvalue. Theorem~\ref{eigenuniq} applied after translation proves (i).

When $H_r\to H>0$ let $(T,Y)$ be the joint limit of $(T_r,F_r)$. Translate to a member $\theta$ of $\mathcal P_b$ and write $F(T+a)=\E[Y\mid T]$. The chain of inequalities in Theorem~\ref{rhoprofile} now gives
\[
           cH\le N_\theta(F)\le c\operatorname{Ent}_\theta F
                      \le c\operatorname{Ent}(Y)\le cH.
\]
Strict convexity gives $Y=F(T+a)$ almost surely. Theorem~\ref{shape} applies to every admissible translation, since each has the same quotient. Two different translations would give two representations with piecewise affine log factors. On an open subinterval avoiding both sets of changes of slope, the second derivatives of the two log densities in the original coordinate would be $b-(x+a_i)^2$ for $i=1,2$. Equality forces $a_1=a_2$.

We justify evaluating the limiting density on the finite signs. The proof of Theorem~\ref{shape} gives $\E_\theta e^{\delta|\log F|}<\infty$ for $0<\delta<1/2$. Thus $|A\log F(x)|\le C(1+|x|^{4/3})$ by the entropy inequality for each row. Also $\log AF(x)\le C(1+|x|^{4/3})$ by Cauchy--Schwarz and \eqref{rowcost} at fixed $s$. Equation \eqref{EL} gives the same two-sided bound on $\log F$ by using $AF/F\ge0$ for the lower bound and splitting at $F=AF/2$ for the upper bound.

The centred signs $T_r$ have uniformly subgaussian tails. Indeed the log moment generating function has bounded second derivative at every field by the all-field variance bound in Theorem~\ref{anyb} applied to the same bounded sign score. Consequently $\E_{\mu_r} F(T_r+a)\to1$. The products $F_r\log F(T_r+a)$ have convergent means. On bounded $T_r$ use uniform integrability of $F_r$. On the tail use the entropy inequality with $L|\log F(T_r+a)|\one_{\{|T_r|>R\}}$, first sending $R\to\infty$ for fixed $L$ and then $L\to\infty$. Thus the limiting mean is $\operatorname{Ent}_\theta F$. Expanding the divergence proves \eqref{approxrelative}. Finally $\Phi_b(s)\to0$ at zero, so case (i) is excluded for all sufficiently small $s$.
\end{proof}

\subsection{Ordering the sharp rates}\label{ordersec}
\begin{theorem}\label{ordering}
Put $\rho_*(b,s)=1-c_b^*(s)$. For all real $b$ and $s>0$ this is continuous, with
\[
                  1-\Phi_b(s)^2<\rho_*(b,s)<1.
\]
It is strictly decreasing from one to zero in $b$ at fixed $s$. More generally for $k>1$ and $b'\ge kb$ we have $\rho_*(b',ks)<\rho_*(b,s)$. In particular it decreases strictly in $s$ at fixed $b\le0$. For every $a>0$,
\begin{equation}\label{diagonal}
                   \lim_{s\to\infty}\rho_*(-as,s)=1-(1+a)^{-2}.
\end{equation}
For each $0<\sigma<1$ and $s>0$ there is a unique $b_\sigma(s)$ giving rate $\sigma$. The ratio $b_\sigma(s)/s$ decreases strictly to $1-(1-\sigma)^{-1/2}$ as $s\to\infty$.
\end{theorem}
\begin{proof}
If $c_b^*(s)=\Phi_b(s)^2$, it exceeds $2\Phi_b(s)-1$ since $\Phi_b(s)<1$. By Theorem~\ref{shape} a nonconstant density attains it. Equation \eqref{Nform} and the one-step contraction by $\Phi_b(s)^2$ imply $qA=q$. But the maximizing density belongs to $L^2$ and the centred norm is less than one. This proves strictness.

For continuity it suffices in \eqref{lift} to consider signal laws, the laws of $\sqrt s X$, with noise of variance one. On compact parameter sets the centred signal laws have a common bound of the form \eqref{Jbound}, reducing $a$ if necessary. Thus \eqref{lift} and \eqref{modkernel} give continuity in quadratic Wasserstein distance. Each fixed factor $l$ gives continuity in $(b,s)$ by domination using an affine upper bound on $\log l$, so the supremum defining $c_b^*$ is lower semicontinuous. For the upper limit take optimizing priors. Their centred laws have a convergent subsequence. A point limit would give zero, excluded by positivity and lower semicontinuity. The means stay bounded by comparison with the tilted quartics, uniformly for nearby $b$. Indeed the two-copy estimate of Section~\ref{rowsec} is uniform on compact $b$-intervals by monotonicity in the absolute field and continuity at each fixed field. Dividing locally by the converging quartic densities and using the closure argument of Corollary~\ref{weakrigid} now gives an admissible limit. This proves continuity.

To see the strict ordering, carry an optimizer for $(b,s)$ to $(b',ks)$ by $X\mapsto X/\sqrt k$. Its signal law stays fixed. The new factor is proportional to
\[
             l(\sqrt k x)\exp\{-(k^2-1)x^4/12-(b'-kb)x^2/2\}.
\]
This works also for $k=1$ and $b'>b$. In either case its logarithm is strictly concave on every open subinterval of the support. In case of equality the transported optimizer would be optimal. A nonconstant maximizing density would contradict Theorem~\ref{shape}. If none exists, the attainment proof there forces the value to equal $2\lambda(A)-1$ for this transported chain. It must then achieve the top centred spectral bound by linearization at the bare law. This contradicts Theorem~\ref{eigenuniq}.

As $b\to-\infty$ the integral bound in Theorem~\ref{gaussprofile} gives $\Phi_b(s)\to0$. As $b\to+\infty$ the variance $C(b)$ tends to infinity by escape of the absolute coordinate, so linear regression gives $\Phi_b(s)\to1$. This proves the two end limits in $b$.

\proofstep{The Gaussian limit on a ray}
For $b=-as$, the integral bound and $Z(-v)\sqrt v\to\sqrt{2\pi}$ give $\limsup\Phi_b(s)\le\kappa=1/(1+a)$. The bare signal law has density proportional to $\exp(-ax^2/2-x^4/(12s^2))$, converging to $\gamma=N(0,1/a)$. Write $\gamma_t$ for its Gaussian limit shifted by $t$. The Gaussian posterior chain with unit observation noise sends $\gamma_t$ to $\gamma_{\kappa t}$ by linear regression. For $0<d<1/2$ use
\[
                q=(1-2d)\gamma_R+d\gamma_{\kappa R}+d\gamma .
\]
Its divergence from $\gamma$ is at most $(1-2d+d\kappa^2)aR^2/2$ by convexity. Its log density relative to $\gamma$ is at least $\log d$ everywhere, and also at least $\log d+\log(\dd\gamma_{\kappa R}/\dd\gamma)$. Thus the numerator in \eqref{Nform} is at least $\log d+(1-2d)a\kappa^2 R^2/2$. These tests transfer to the converging signal laws. For fixed $R,d$ truncate the likelihood above and normalize, using the stationary pair approximation of Theorem~\ref{rhoprofile}. For each bounded continuous test separated from zero the two-step integrals converge by conditioning on bounded reports and using tightness on the complement. Remove the cutoff, then send $R\to\infty$ and $d\downarrow0$. This gives $\liminf c_{-as}^*(s)\ge\kappa^2$, proving \eqref{diagonal}.

Finally strict ordering gives $b_\sigma(ks)<kb_\sigma(s)$. Comparing with the rays in \eqref{diagonal} on either side of $a=(1-\sigma)^{-1/2}-1$ proves the stated limit.
\end{proof}

\section{Products of two Ptolemaic metrics}\label{productlinksection}
The extremal split in Section~\ref{split} has a metric realization. The two factors exchange their long and short distances within the two groups. A change of their common length then represents the curvature of a count weight at each prefix.

Fix $u\ge\log_2 3$. We return to the notation of \eqref{pt}, with weak exchange parameter $q>0$. On the same sites let $d_1,d_2$ be Ptolemaic metrics, so each satisfies the ordinary triangle inequality and the four-point inequality \eqref{pt}. Set
\[
 p=2\log_2((1+2^u)/2),\qquad t=qu/p,\qquad
 D=\big((d_1^u+d_2^u)/2\big)^{1/u}.
\]
A last link of a positive weight on $r$-subsets has entries $W_{ij}=w(U+i+j)$ at distinct remaining sites, with $|U|=r-2$. Say that it has the required representation if
\begin{equation}\label{productform}
                 W_{ij}=z_i z_j D(i,j)^t
\end{equation}
for positive fields and two Ptolemaic metrics on those sites. Both fields and metrics may depend on $U$. Since $t/q=u/p$, the product estimate below gives the Ptolemy inequalities for $W^{1/q}$ on every such link. The fields cancel in each comparison.

\begin{producttheorem}[Two groups]\label{productsplit}
Partition the ground set into two groups of size at least $r$ each. Write $k$ for the number of sites of the first group in a basis. For positive weights $w(B)=a_k\prod_{i\in B}y_i$ on all $r$-sets the following conditions are equivalent.
\begin{enumerate}[label=\textup{(\roman*)}]
\item The weights are weak triangular with parameter $q$.
\item Each last link has representation \eqref{productform}.
\item $a_{k-1}a_{k+1}\le 2^q a_k^2$ for $1\le k<r$.
\item Up to the fields and a constant the law is
\[
                h_k\prod_{\{i,j\}\subset B}D_0(i,j)^t ,
\]
where $h$ is a positive log-concave sequence and $D_0$ is a single product as above. Its factors have cross distances one and respective within-group distances $(2,1)$ and $(1,2)$.
\end{enumerate}
\end{producttheorem}
\begin{proof}
For a prefix with $k-1$ sites in the first group, the three kinds of entries after removal of fields are $a_{k+1},a_k,a_{k-1}$. The only nontrivial quartet has two sites in each group. Its products are $a_{k-1}a_{k+1},a_k^2,a_k^2$. Such a quartet exists for every $k$. This proves the equivalence of (i) and (iii).

Write $R=a_{k-1}a_{k+1}/a_k^2$ and $c=\sqrt R$. By positive diagonal scaling we require only cross distance one and internal weight $c$ in each group. For $c\le1$, take both metrics with both internal distances $c^{1/t}$ and cross distance one. For $1<c\le 2^{q/2}$ choose
\[
                   v=(2c^{u/t}-1)^{1/u}\in(1,2].
\]
Take internal distances $(v,1)$ in one factor and $(1,v)$ in the other. Cross distances are one. These arrays satisfy the triangle inequalities. On a two-against-two quartet the products are $c^{2/t},1,1$ in the first construction and $v,1,1$ in the second. The other quartets have equal products. Each factor is Ptolemaic. In both cases the internal weight in $D^t$ is $c$. Restoring fields $\sqrt{a_{k+1}/c}$ and $\sqrt{a_{k-1}/c}$ gives the three required entries. The original fields and the prefix constant are absorbed in $z$. This proves (iii) implies (ii), and we proved (ii) implies (i) above.

At $v=2$ the weight of an internal pair is $2^{q/2}$. Put $m(k)=\binom{k}{2}+\binom{r-k}{2}$. Since $m(k-1)+m(k+1)-2m(k)=2$, the sequence $h_k=a_k2^{-qm(k)/2}$ is log-concave precisely under (iii). This gives (iv).
\end{proof}

\begin{productcorollary}\label{productrate}
In Theorems~\ref{phase}, \ref{allprofile}, \ref{gapprofile} and \ref{rhoprofile}, the sharp asymptotic contraction and fractional log-concavity conclusions over all weak triangular matroid laws remain valid when restricted to positive weights on uniform matroids with \eqref{productform} in every last link. The same holds in the smaller class \textup{(iv)}. For the subcritical and supercritical examples and the sharp critical sampling and refill profiles of Theorems~\ref{allprofile} and \ref{gapprofile}, one may set $h=1$.
\end{productcorollary}

\begin{proof}
\phantomsection\label{productproof}The general bounds follow by inclusion. For attainment let both groups have size $N$ with $N/r^2\to\infty$. Set $M=2k-r$, $c_r=rq_r\log 2/4$ and take unit fields. The exponent contributed by $D_0$ is
\[
 \tfrac12 q_r\log 2\,m(k)
  =\tfrac18 q_r\log 2\,(r^2-2r)+\frac{c_r M^2}{2r}.
\]
Thus $h=1$ gives the same finite law as the split construction in Section~\ref{split}, including its falling factorial correction. This proves the assertions for the unmodified examples.

For $c_r=1+(b+o(1))/\sqrt r$ and $j/\sqrt r\to s>0$, put $\pi_b(dx)\propto\exp(bx^2/2-x^4/12)\,dx$. Theorem~\ref{rhoprofile} realizes each limiting reference $\theta\propto l\,\pi_b$ with log-concave $l$ by taking
\[
                 h_k=l\big((2k-r)/r^{3/4}\big).
\]
For positive $l$ this sequence is log-concave on the full range. For a vanishing factor take the positive approximants and diagonal sequence used in that theorem. Every approximating law belongs to (iv). The convergence of the individual modified logarithmic Sobolev constants in Theorem~\ref{rhoprofile} therefore gives the reverse inequality for the infimum. No uniformity over approximating factors is needed.
\end{proof}

\noindent
In particular the critical value of the original distance power is
\[
             t_{\rm crit}=\frac{4u}{rp\log 2}.
\]
At $u=2$ this is $4/(r\log(5/2))$. The two factors in Theorem~\ref{productsplit} therefore fix a critical scale for powers of distances. In the modified logarithmic Sobolev problem, the factors in \eqref{productform} may vary with the prefix. Whether a single global product with fields alone attains that entire profile requires a separate argument.

\subsection{The product estimate used in Theorem~\ref{productsplit}}
We give the four-point argument to make the implication from products to weak triangular weights independent of any identification theorem. In this subsection alone write $q$ for the product exponent $u\ge\log_2 3$. We need the Ptolemy inequality for the power $q/(2b)$ of the product distance, where the exponent parameter $b=\log_2((1+2^q)/2)$ will enter only in the last step. The norm uses the uniform probability on the two factors.

On a cyclic quartet temporarily denote the diagonals by $a,b$ and the opposite side pairs by $x,z$ and $y,w$. Thus
\[
a\le\min(x+y,z+w),\quad b\le\min(x+w,z+y),\quad ab\le xz+yw .
\]
These are functions of the index of the pseudometric. All norms in this section are $L^q$ norms in that index, with $q>1$. Put
\[
C=\|x\|_q\|z\|_q,\quad D=\|y\|_q\|w\|_q,\quad
 E=\|a\|_q\|b\|_q .
\]

For $H,J\ge0$ write $X=H^{1/q}$, $Y=J^{1/q}$ and
\[
G_q(H,J)=\frac12\left((X+Y)^q+
 \left(\frac{X^2+Y^2}{X+Y}\right)^q\right),\qquad G_q(0,0)=0 .
\]
Two adjustments are useful. Scaling opposite sides reciprocally preserves each side product. Scaling the diagonals reciprocally preserves their product too. The next calculation ties the diagonal scale to the two side scales so that one matrix controls both diagonals.

\subsubsection{A matrix with the four sides as entries}

Take any $t,u>0$. Put
\[
(v_1,v_2,v_3,v_4)=(\sqrt t\,x,z/\sqrt t,\sqrt u\,y,w/\sqrt u),
 \quad M=\begin{pmatrix}v_1&v_3\\v_4&v_2\end{pmatrix},
 \quad \theta^2=(t+u)/(1+tu).
\]
The square of the largest singular value is denoted by $U$. Put $P=v_1v_2+v_3v_4$ and $L=v_1v_2-v_3v_4$. The important point is that \textbf{both} $a/\theta$ and $b\theta$ are at most $\sqrt U$. Indeed average the two bounds for $a$ with weights $tu,1$ divided by $1+tu$, and the two for $b$ with weights $t,u$ divided by $t+u$. After scaling the diagonals, the resulting linear forms on $v$ have coefficient lists
\[
\frac{(u\sqrt t,\sqrt t,t\sqrt u,\sqrt u)}{\sqrt{(1+tu)(t+u)}},
 \qquad
 \frac{(\sqrt t,u\sqrt t,t\sqrt u,\sqrt u)}{\sqrt{(1+tu)(t+u)}} .
\]
In the layout of $M$ each has rank one and Frobenius norm one. This gives the bounds by the variational definition of a singular value.

Also $P\le U$ by the product of the two column norms and Cauchy--Schwarz, applied with one column reversed. Ptolemy gives the bound $P$ on the product of the scaled diagonals. Therefore
\[
(a/\theta)^q+(b\theta)^q\le U^{q/2}+(P^2/U)^{q/2}. \tag{P3}
\]
Indeed for numbers $A,B\le\sqrt U$, $(U^{q/2}-A^q)(U^{q/2}-B^q)\ge0$. Use $AB\le P$. Interpret (P3) by continuity at zero.

By the balancing argument below the right side of (P3) is at most $2G_q(H,J)$ with $2H=v_1^q+v_2^q$ and $2J=v_3^q+v_4^q$. For any continuous concave homogeneous majorant $G$ we thus have
\[
E^{q/2}\le \frac{\|a/\theta\|_q^q+\|b\theta\|_q^q}{2}
 \le G\left(\int H,\int J\right).
\]
For a general index measure apply Jensen with probability proportional to $H+J$, using homogeneity. Choose $t=\|z\|_q/\|x\|_q$ and $u=\|w\|_q/\|y\|_q$. This gives $\int H=C^{q/2},\int J=D^{q/2}$. If a norm vanishes, take a limit in $t,u$.

\subsubsection{Balancing the two pairs}
For four positive numbers $v_i$ with prescribed $v_1^q+v_2^q$ and $v_3^q+v_4^q$, the right side of (P3) is largest when each pair is equal. This is the reason that two oppositely oriented examples suffice. The choice of which pair to balance first lets the proof include $1<q<2$.

Order the two values in each pair, and choose the pair with \textbf{smaller ratio of the smaller value to the larger}. Call this pair $v_1,v_2$ and its ratio $s\le1$. These rearrangements preserve the expression since it depends only on $P$, $L^2$ and $S=\sum v_i^2$. Increase $v_1v_2$ at fixed $v_1^q+v_2^q$, initially leaving the other pair fixed. Write
\[
d=L/U,\quad p=P/U,\quad
 f(s)=\frac{s^{q-1}}{1-s^q},\qquad
 g(s)=s-(1-s^2)f(s)=\frac{s-s^{q-1}}{1-s^q}.
\]
When the chosen pair is unequal $0<p<1$ and $|d|\le p$. Indeed equality $P=U$ would force both column norms to equal the top singular value, impossible with strictly positive columns. The value $g(1)$ is taken by continuity. With a prime denoting differentiation in $v_1v_2$, one has $P'=L'=1$, $S'=2g(s)$ by differentiating the fixed sum of powers. The identity $U+L^2/U=S$ gives $U'=2(g(s)-d)/(1-d^2)$. Differentiating the right side of (P3), its derivative is nonnegative just when
\[
g(s)\ \ge\ d-(1-d^2)f(p). \tag{P4}
\]
The two ratio bounds are
\[
d\le s,\qquad 1+d^2=S/U\le (s+1/s)p .
\]
The first uses $U\ge\max(v_1^2,v_2^2)$. The second uses the choice of pair.

If $|d|\le s$, set $h=|d|$ and $v=s(1+h^2)/(1+s^2)$. Then $p\ge v$ and $2v\le1+h^2$. Since $f$ is increasing it suffices to prove that
\[
B(h)=h-(1-h^2)f\left(\frac{s(1+h^2)}{1+s^2}\right)
\]
is increasing on $[0,s]$, for $B(s)=g(s)$. Indeed
\[
B'(h)=1-\frac{2h f(v)}{1+h^2}
 \left(\frac{q(1-h^2)}{1-v^q}-2\right).
\]
The average of $z^{q-1}$ on $[v,1]$ is at least the harmonic mean of its endpoint values. Log concavity first bounds it below by the average of the geometric interpolants, which is at least the geometric mean by Jensen. Therefore
\[
\frac{q(1-h^2)}{1-v^q}-2
 \le\frac{2q(1-v)}{1-v^q}-2
 \le v^{1-q}-1 \le 1/f(v) .
\]
This gives $B'(h)\ge0$. If $d<-s$, (P4) is immediate for $q\ge2$ because $g(s)\ge0$. For $1<q<2$ the right side is at most $g(|d|)-2|d|$ since $p\ge |d|$. Here $g$ is decreasing, as follows from $g(e^{-2r})=-\sinh((2-q)r)/\sinh(qr)$ and the increase of $r\coth r$ for $r>0$. This proves (P4) in every case.

Increase the smaller ratio until it reaches the other. Increase both together from there, using the nonnegative derivative for each pair at a tie. At equality $v_1=v_2=X$, $v_3=v_4=Y$, the singular value is $X+Y$ and $P=X^2+Y^2$, giving precisely $2G_q(H,J)$. All inequalities extend to zero entries by continuity.

\subsubsection{The concave majorant}
Put $q_0=\log_2 3$. Take $q\ge q_0$, and let
\[
b=\log_2((1+2^q)/2),\qquad \alpha=q/b .
\]
Thus $b\ge1$ and $\alpha>1$. We prove
\[
G_q(X^q,Y^q)\ \le\ (X^\alpha+Y^\alpha)^b . \tag{P5}
\]
The right side is a concave homogeneous function of $X^q,Y^q$, by concavity of the positive power mean with power $1/b$. Equivalently one can differentiate $(1+t^{1/b})^b$ twice and use its perspective. By the matrix estimate above this will give $E^{q/(2b)}\le C^{q/(2b)}+D^{q/(2b)}$.

Take $X=e^u$, $Y=e^{-u}$, $u\ge0$, by symmetry and homogeneity. Both sides agree at $u=0$, and their ratio tends to one at infinity. Let $h=\tanh u$ and $r=(1+h^2)/2=\cosh(2u)/(2\cosh^2 u)$. The derivative of the logarithm of the right side divided by the left, divided again by $q$, is
\[
\tanh(\alpha u)-h-\frac{2r^q}{1+r^q}(\tanh(2u)-h).
\]
By the addition formula for $\tanh$, this has the sign of
\[
(\alpha-1)u-\phi(u),\qquad
 \phi(u)=\operatorname{arctanh}\frac{h}{r^{-m}+1-r},\quad m=q-1>0 .
\]
We show $\phi$ is convex. This means the logarithmic ratio first increases and then decreases, allowing an empty interval of either sign. Its endpoint values zero will prove (P5).

Differentiation gives $\phi'(u)=N(r)/D(r)$, where
\[
N=1+r^{m+1}+m(2-1/r),\qquad
 D=\frac{r^{-m}-r^m}{2(1-r)}+1+r^m(1+(1-r)/2).
\]
The first term of $D$ decreases to $m$. Indeed at $r=e^{-v}$ it equals $\sinh(mv)/(1-e^{-v})$, whose logarithmic derivative in $v$ is positive since $m\coth(mv)>1/v>1/(e^v-1)$. In particular $N\le D+1$, $D\ge m$, so $N/D\le1+1/m$. For derivatives with respect to $r$,
\[
\frac{N'}{m r^{m-1}}
 =r^{-m-1}+(1+1/m)r
 \ge 1+(m+1)(1-r)+(1+1/m)r,
 \qquad
 \frac{D'}{m r^{m-1}}\le1+\frac{1-r}{2}-\frac{r}{2m}.
\]
The first lower bound exceeds $1+1/m$ times the second upper bound. The difference is affine in $r$. At $1/2$ it is $3/4+m/2-1/(2m)+1/(4m^2)>0$ and at one it is $1+(1+1/m)/(2m)>0$. Thus $N'D-ND'>0$ when $D'>0$ and also when $D'\le0$. As $r$ increases with $u$, this proves the convexity and (P5).

Substituting $H=C^{q/2}$ and $J=D^{q/2}$ in the concave bound gives $E^{q/(2b)}\le C^{q/(2b)}+D^{q/(2b)}$. Since $2b=p$ for the original product exponent $u$, this is the required inequality for the power $u/p$.

\section{An open question}
\begin{question}
For each real $b$, is the set of $s>0$ in \eqref{phaseset} a single interval $(0,s_b)$ with $s_b<\infty$?
\end{question}
Theorem~\ref{weaksharp} gives an initial interval. A sufficient condition for extremality of the unmodified law is $c_b^*(s)=2\Phi_b(s)-1$. The large time equivalent alone does not decide this equality.

\end{document}